\documentclass[11pt,a4paper]{article}
\ifdefined\pdfcompresslevel\pdfcompresslevel=9\fi
\ifdefined\pdfobjcompresslevel\pdfobjcompresslevel=3\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[top=27mm,bottom=27mm,left=26mm,right=26mm,headheight=15pt,headsep=8mm,footskip=14mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,array}
\usepackage{fancyhdr,xcolor,enumitem}
\definecolor{ink}{HTML}{000000}
\definecolor{accent}{HTML}{000000}
\definecolor{quiet}{HTML}{222222}
\usepackage[bookmarksnumbered=true,pdfencoding=auto,hidelinks,pdfhighlight=/N,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Deterministic Quadratic-Time Sorting of X+Y with Only Pair-Sum Comparisons},
pdfauthor={Mingxuan Yin},
pdfsubject={Deterministic sorting of indexed sums using only original pair-sum comparisons on a word RAM},
pdfkeywords={X+Y sorting, deterministic algorithms, word RAM, comparison oracles}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}

\allowdisplaybreaks

\setlist[itemize]{leftmargin=1.8em,itemsep=.22em,topsep=.4em,parsep=0pt}
\setlist[enumerate]{leftmargin=2.0em,itemsep=0.22em,topsep=0.4em,parsep=0pt}
\makeatletter
\renewcommand{\l@section}[2]{\addpenalty{\@secpenalty}\vskip .64em plus .06em\relax\begingroup\@dottedtocline{1}{0pt}{2.3em}{#1}{#2}\endgroup}
\renewcommand{\l@part}[2]{\ifnum\c@tocdepth >-2\relax
  \addpenalty{-\@highpenalty}\addvspace{1.15em plus .2em}
  \begingroup\bfseries\color{ink}\@dottedtocline{0}{0em}{2.3em}{#1}{#2}\endgroup
  \nobreak\fi}
\makeatother
\newcommand{\one}{\mathsf{C}_{1}}
\numberwithin{equation}{section}
\newcommand{\sgn}{\operatorname{sgn}}

\title{\bfseries Deterministic Quadratic-Time Sorting of \(X+Y\)\\
with Only Pair-Sum Comparisons}
\author{Mingxuan Yin\\[.25em]
\normalsize Southern University of Science and Technology (SUSTech)}
\date{}

\begin{document}
\pdfbookmark[0]{Deterministic Quadratic-Time Sorting of X+Y with Only Pair-Sum Comparisons}{titlepage}
\maketitle
\vspace{-1.5em}
\begin{abstract}
Given two lists of \(n\) arbitrary real numbers, we seek to write all
\(n^2\) index pairs in order of their sums, breaking ties in
lexicographic index order. We propose a deterministic algorithm
with worst-case running time \(O(n^2)\) on a word RAM with
\(\Theta(\log n)\)-bit words. The only operation on the input reals
compares two original pair sums.

We start from Korogi's partition into globally ordered groups of
polylogarithmic size. We give a procedure for sorting within the
groups in linear total time. A first family of predictions gives a
partial order. After sorting a subset recursively, we predict the
order of pairs whose possible insertion intervals overlap. At most one
long-vector probe per insertion suffices to maintain the information for
these predictions. We check the proposed order by pair-sum
comparisons and sort a group directly on a failed check.

We bound the number of direct sorts by analyzing the comparisons
retained for later predictions. A common integer representation
limits the length of a sequence of decreasing gaps. The gaps enter
only the proof. The time bound includes preprocessing, all word
operations on long integers and the cost of writing the output.
\end{abstract}

\section*{Overview of the results}
\renewcommand{\arraystretch}{1.18}
\noindent
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Construction & Worst-case time & Statement\\
\midrule
Indexed order of all sums & \(\Theta(n^2)\) & Theorem~\ref{thm:main}\\
Sorting within ordered ranges & \(O_c(n^2)\) in total & Proposition~\ref{prop:ranges}\\
Sorting disjoint small tasks & \(O(n^2)\) per wave & Proposition~\ref{prop:wave}\\
Checking the full output & \(O(n^2)\) & Section~\ref{sec:14.5}\\
\bottomrule
\end{tabular*}\par
\renewcommand{\arraystretch}{1}\par\medskip

\noindent
Part~I describes the integer computations and the sorting procedure.
Part~II bounds the errors of the predictors.
Part~III proves termination of the dense histories and bounds the total work.
The appendices give the integer representation and the matrix algorithms.

\clearpage
\pdfbookmark[0]{Contents}{contents}
\tableofcontents
\clearpage
\bookmarksetup{startatroot}
\section*{The problem and the model}
\addcontentsline{toc}{section}{\protect\numberline{}The problem and the model}
\label{sec:intro}

Let \(X=(x_1,\ldots,x_n)\) and \(Y=(y_1,\ldots,y_n)\) be lists of
arbitrary real numbers. A \emph{label} is a pair \(e=(i,j)\) of
indices. Write \(s_e=x_i+y_j\), \(N=n^2\) and
\(w=\lceil\log_2(8n)\rceil\). For \(e=(i,j)\) and \(f=(k,l)\)
the order to be computed is
\[
                 e\prec f
      \quad\Longleftrightarrow\quad (s_e,i,j)<_{\rm lex}(s_f,k,l).
\]
All \(N\) labels must be written, even if the sums coincide.

\subsection*{Comparisons and words}
The only operation on the input reals is the unit-cost query
\[
                 \one(e,f)=\sgn(s_e-s_f).
\]
Either index may be repeated. A zero answer is resolved by comparing
the indices. For example, fixing the second index gives a comparison
on the first axis. Neither the value of a sum nor the size of a
difference is returned.

A word holds \(\Theta(\log(2n))\) bits with a sufficiently large
constant for addressing. We use integer arithmetic, including
multiplication, quotient and remainder, Boolean operations, shifts,
comparisons and indirect addressing. Longer integers occupy arrays
of words. We charge for all operations on the arrays, for building
the tables and for initializing the memory used. The algorithm is
uniform and uses no random bits.

\begin{theorem}[Deterministic sorting with pair-sum comparisons]\label{thm:main}
The proposed algorithm writes all \(N\) labels in the order \(\prec\)
in worst-case \(\Theta(N)\) time in the model above.
\end{theorem}

\paragraph{Information available to the algorithm.}
Consider \(X=(0,2)\) and \(Y=(0,b)\) with \(b>2\). The four sums
in order are \(0,2,b,b+2\). Every pair-sum comparison has the same
answer throughout this family. The order of the first two gaps,
\(2\) and \(b-2\), changes at \(b=4\). Thus a step that compares
two such gaps cannot in general be simulated by asking more
pair-sum questions on the same input. We instead use the signs of
earlier comparisons as constraints on auxiliary vectors. Only the
proof considers the sizes of the true gaps.

\subsection*{Previous work}
Fredman~\cite{fredman} proved a quadratic bound on the number of
comparisons, and Lambert~\cite{lambert} gave a construction using
a quadratic number of comparisons. The total running time includes
the work of choosing each comparison and recovering the order.
See also Problem~41 of the Open Problems Project~\cite{topp}.
Kane, Lovett and Moran~\cite{klm} obtained a near-linear decision-tree
bound in a model that also permits comparisons of differences.

The operations available on real inputs distinguish several recent
time bounds. Chen and Yin~\cite{cy} propose quadratic bounds on an
additive real RAM, and Korogi~\cite{korogi-real} gives a deterministic
algorithm on an exact real RAM. Zamir~\cite{zamir} and
Okechukwu~\cite{oke} study randomized algorithms using comparisons
of bounded sums. With pair-sum and gap comparisons,
Korogi~\cite{korogi-two} gives a randomized algorithm and
Yin~\cite{yin} proposes a deterministic algorithm, both with
quadratic time bounds in their respective settings.

With pair-sum comparisons alone, Korogi~\cite{korogi-pair} gives
an expected quadratic-time algorithm. His deterministic
construction~\cite[Theorem~1.1 and Corollary~1.2]{korogi-det}
partitions all labels into globally ordered ranges in \(O(N)\) time
and sorts the ranges internally in \(O(N(1+\log\log(2n)))\)
total time. We use the second partition of that theorem.
The question here is how to remove the additional factor from
the internal sorting step.

\subsection*{Reduction to sorting small tasks}
A \emph{range} is a set of labels. A sequence of ranges is ordered
if every member of each earlier range precedes every member of
each later range. No internal order is supplied.

\begin{proposition}[Sorting within ordered ranges]\label{prop:ranges}
Fix \(c>0\). Given an ordered partition of all labels into ranges
of size at most \(w^c\), one can sort the ranges internally in
\(O_c(N)\) worst-case total time using only \(\one\) on the real
inputs. The procedure uses no other information about how the
partition was constructed.
\end{proposition}

\begin{proposition}[Sorting a wave of small tasks]\label{prop:wave}
For a sufficiently small fixed \(a>0\), put \(g=\lfloor w^a\rfloor\).
In one wave of Section~\ref{sec:3.1}, disjoint tasks of size at
most \(g\), each inheriting the color of its rank group, can be
sorted in \(O(N)\) worst-case total time.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main} from the propositions]
Apply the deterministic range construction of
Korogi~\cite[Theorem~1.1]{korogi-det}. Its ranges satisfy
Proposition~\ref{prop:ranges} for a fixed \(c\). To deduce that
proposition from Proposition~\ref{prop:wave}, intersect each range
with the rank groups of Section~\ref{sec:3.1}. That section reduces
the intersections to a constant number of waves and gives the
merges recovering the full order. The total cost outside those
waves is \(O_c(N)\). Writing all \(N\) labels gives the lower bound.
\end{proof}

\paragraph{Scope of the argument.}
The proof of Proposition~\ref{prop:wave} occupies the rest of the
paper. Only Theorem~\ref{thm:main} requires the external range construction.
We adapt the flow and expansion arguments of~\cite{korogi-pair}
and the numerical constructions of~\cite{yin} to lists of verified
comparisons. We give the modifications for these lists explicitly.
The claimed time bound depends on these arguments as well as the
cited results. Section~\ref{sec:14.5} gives a separate verification
of the output that does not require any bound on prediction errors.

\subsection*{Outline of the algorithm}
A \emph{site} is a position on one of the two axes. We also write
\(e\) for the vector of the two incidences of a label. The following
distinctions will be useful.

\begin{itemize}
\item A \emph{record} is a row \(h=e-f\) whose positive direction
has been checked by \(\one\) with the tie rule. Its true gap after
perturbation is used only in inequalities in the proof.
\item A \emph{score} is a number computed from the earlier records.
The algorithm can compare, round and subtract scores.
\item A \emph{marker} is the indicator of a set of sites. Testing a
marker asks whether the two labels use the same number of sites in
that set. A disagreement can be reported even when no direction
was predicted.
\end{itemize}

Within a wave, a first family of predictions, denoted by L, gives
a series-parallel partial order on a small task. Recursively sort
a subset containing at most three quarters of the labels. The
remaining labels have intervals of possible positions in the
sorted subset. If two such intervals overlap, the first family
has left the corresponding pair incomparable.

The second family, H, supplies directions on these overlaps.
An interval sweep maintains a certificate for every active pair.
Updating the certificates takes at most one probe of a long
integer vector per insertion. A probe with low multiplicities
across the two labels can instead end the task with a report
to L. When all directions are supplied they form a tournament. A directed Hamilton path proposes a total order.
We check consecutive pairs on this path and merge with the recursively
sorted subset as in Lemma~\ref{lem:verify}. On the first failed check we obtain a verified
record and sort the task directly.

\paragraph{Counting reports.}
Partition a batch into packets and each packet into subcolors.
Retain the packet with the most reports, then the subcolor with
the most remaining sparse candidates in that packet. The decisions
are made after seeing the reports. Section~\ref{sec:2.2} gives a
bound uniform over the relevant selections, and
Section~\ref{sec:4.4} applies it to the probes that affected the
retained tasks.

Write \(D\) and \(S\) for the numbers of dense records and sparse
candidates retained before sparse validation in a batch with \(P_0\) packets and \(P_1\) subcolors
per packet. The original number of reports is at most
\[
                         P_0 D+P_0P_1 S.
\]
The two coefficients in \eqref{eq:4.1} explain why dense and
sparse reports require different bounds. Section~\ref{sec:14.4} obtains
\(O(Nw^{-\lambda})\) tasks requiring direct sorting, apart from
separately charged exceptions, for a fixed \(\lambda>a\).
Their total sorting cost is bounded by
\[
     O\bigl(Nw^{-\lambda}g\log(2g)\bigr)=O(N).
\]

\paragraph{Where gap comparisons are avoided.}
The earlier algorithm~\cite[\S4.1]{yin} sorts admitted comparisons
by their true gaps before thinning each list. Here a record enters a
list according to its date, the first test that stops the prediction
and the selection in Section~\ref{sec:4.2}. The construction of
Section~\ref{sec:4.3} specifies exactly which of those records can
be read at the next update. The numerical procedures of
Sections~\ref{sec:5}--\ref{sec:7} receive those lists as input.

For example, a test on a row \(h\) can compare a computed score
\(hp\) against a threshold using the stored integer representation
of \(p\). Its true orientation comes from \(\one\). The quantity
\(hx\), where \(x\) realizes the strict order of the input, enters the
analysis of this test. Even the maximum \(M_i\) in
Section~\ref{sec:13} can involve records from future dates. No
step of the algorithm selects a record attaining that maximum.

\paragraph{Order of the proof.}
Sections~\ref{sec:1} and~\ref{sec:2} give the batched integer
procedures. Sections~\ref{sec:3} and~\ref{sec:4} describe the
sorting procedure and the order in which observations are used.
Sections~\ref{sec:5}--\ref{sec:7} construct the strong predictors
and their indicator tests. Section~\ref{sec:8} bounds new
disagreements over time. Sections~\ref{sec:9}--\ref{sec:11}
control the errors of the weak predictors and the width tests.

Sections~\ref{sec:12} and~\ref{sec:13} concern the unknown
input. The maximum true gap on appropriate records decreases
rapidly with the stage. If too many stages are reached, a common
integer representation gives a short linear dependence that
contradicts this decrease. Section~\ref{sec:14} specifies the
order of the parameter choices and proves the time bound.
Appendix~\ref{sec:A} derives the integer representation on the
original sites. Appendices~\ref{sec:B} and~\ref{sec:C} give the
matrix constructions used in the computation.

\paragraph{Conventions.}
A polynomial without a specified variable in the parameter
estimates denotes \(w^{O(1)}\). A small power is
\(w^{O(\kappa_\ell)+o(1)}\), where the constants in the exponent
are fixed before \(\kappa_\ell>0\) is made sufficiently small.
A reference degree bounds the number of occurrences per site
in the indicated interval up to a constant factor. Matrix norms
without a subscript are Euclidean operator norms. Gram matrices
count each occurrence weight once. All numerical data used in
the computation are digital. When an argument uses an arbitrary
real vector or an orthogonal projection, we specify separately
any approximation needed by the algorithm.

\clearpage
\part{Ordering the labels within ranges}\label{part:1}

\section{Batched arithmetic on integers}\label{sec:1}

Write \(w=\lceil\log_2(8n)\rceil\), \(N=n^2\). A word has a sufficiently large
constant multiple of \(w\) bits. We use the ordinary uniform word RAM with
arithmetic including integer quotient, shifts and Boolean operations. The word
length covers addresses. We allow an arbitrary fixed polynomial in \(w\) for the
length of a multiple-precision integer and charge for all its limbs. A table on
\(o(w)\) input bits with explicit decoding in \(n^{o(1)}\) work per entry can be
prepared in \(n^{o(1)}\) time. In particular such a table per site is affordable
in \(n^{1+o(1)}\) time. An ordered list of at most \(w^a\) numbers from
polynomial-in-\(w\) alphabets costs \(O(w^a\log w)\) bits. Throughout we leave
strict slack in all the inequalities on bit exponents. A power of \(w\) used for a
count may be rounded, or rounded to a power of two. Use ceilings for minimum sizes
and floors for maximum sizes.

All arrays in this section consist of integers supplied to the algorithm. An
original real number is never supplied to these primitives. Four sites in a query
have fixed roles and signs \(+,+,-,-\). They may use copies of the same array. The
two positive sites together form a label, as do the two negative sites. Write
\(hV\) for the signed sum of rows of a digital array \(V\). The work bounds below
include routing. Lists of \(m\) records with \(O(1)\) word fields can be grouped
and returned in \(O(m+n)\) work by radix sorting on a fixed number of words. The
linear terms used below have this additive allowance.

\subsection{Short inner products}\label{sec:1.1}

\begin{lemma}[Batched inner products]\label{lem:products}
For fixed \(A,C>0,\ 0<\beta<1,\ 0\le u<1-\beta\), take at most \(w^C\) products
\(XY\) of shapes \(n\times d,d\times n\), \(d\le w^C\), entries integers of
\(O(w^\beta)\) bits. A request specifies one position and a menu of up to \(w^u\)
product numbers. A batch of \(m\) requests can be answered in \(O(m+N/w^A)\) work,
with the whole menu answer in packed form. The batch must be exposed before the
answers. Data may change between batches.
\end{lemma}

\begin{proof}
Here are details of the use of Alman and Vassilevska Williams~\cite[Theorem~30 and
its proof]{aw}. Pad the inner dimension to \(D=4^p\) of order \(w^c\),
\(c\ge\max(C,1)\). Choose \(\epsilon>0\) with \(u+\beta+5\epsilon<1\), and then
\(\theta>0\) small enough that, for \(t=\lceil\theta p\rceil\),
\[
  \sum_{j=0}^t 9^j \binom{p}{j}\le w^\epsilon .
\]
Take \(L=\lceil c' p\rceil,\ c'>10\) so large that \(\rho^t\le w^{-A-C-12}\),
where \(\rho=9p/(L-p+1)\). Put \(K=\binom{L}{p}\), \(s=3^{L-p}\). Choose block
size \(b\) a polynomial in \(w\) large enough to exceed \(\sqrt K s\) and give
\(10^L/b\le w^{-A-C-12}\).

On each \(b\) by \(b\) output block the construction in that proof takes
\[
  O\left(Lp\,\frac{\rho^t}{1-\rho}b^2+\frac{b\,10^L}{\sqrt K s}\right)
\]
steps and cells per product. The query reads \(O(\sum_{j\le t}9^j\binom{p}{j})\)
numbers, combining stored sums and products. Two properties of the proof are used
here. The encoding and box indices and all query probes depend only on the local
indices and the common parameters. The construction uses signed sums and products
of the input integers with at most polynomial-in-\(w\) expansion in the number of
terms, hence \(O(w^\beta+\log w)\) bits suffice. This is the reason for using the
explicit construction with the ambient word size even though the stated theorem
for a \(b\) by \(b\) block assumes polynomial-in-\(b\) input magnitude. Precompute
the local probe lists and combination layouts by simulation on every local index
pair only once. The factors polynomial in \(L,p\) fit the slack in \(\epsilon\).

Group requests by block and process chunks of at most \(b^2\) requests, repeating
the local data for each chunk. Over all chunks the total size of the repeated data
is \(O((N+m)/w^{A+6})\). Local identifiers take \(O(\log w)\) bits. A table issues
packed probe slots for one request. Sort local sources and slots by address with
source first, propagate the source values and sort back by request and slot.
Evaluate one request by a table. For \(h\) requests and \(S\) sources, these
packed operations take
\[
  O\left(\left(1+\frac{(S+h w^{u+2\epsilon})(w^\beta+\log w)}
 {w^{1-\epsilon}}\right)\log^2 w\right).
\]
Indeed pad to powers of two and use a bitonic network with a power-of-two number
of fields per word, occupying at most \(w^{1-\epsilon}\) active bits. Each level
operates inside words or between aligned word pairs. Tables give these actions and
the in-word propagation, and a scan handles boundaries. Concatenating short slot
lists and extracting answers adds \(O(h)\). The number of chunks is
\(O((N+m)/b^2)\). This proves the bound. The same proof works for rectangular axes
of sizes \(n_1,n_2\ge n^{.01}\), replacing \(N\) by \(n_1n_2\) in the setup and
allowing a global radix-routing pass. Sparse collections of such rectangles use a
common template. Initializing their two families of site data takes
\((n_1+n_2)w^{O(1)}\) per rectangle.
\end{proof}

We use Lemma~\ref{lem:products} in particular for sums of squares of \(hV\) on
specified sets of coordinates. Expand into sixteen inner products. Signed residues
reduce to the same computation. An arbitrary menu of \(w^u\) coordinate intervals
chosen from a polynomial number uses a constant number of menu queries. Each
answer can be reduced modulo a prescribed power of two by a table.

\subsection{Equality of residues with word-size moduli}\label{sec:1.2}

\begin{lemma}[Simultaneous residue tests]\label{lem:residues}
For \(k\le w^{.02}\) coordinates with moduli powers of two of \(O(w)\) bits, test
simultaneous equality of \(hV\) to a specified correction in every coordinate,
returning a mask of \(k\) bits. Corrections have a joint description of \(o(w)\)
bits and can be computed during table preparation. Time is \(O(m+N/w^A)\) for
arbitrary fixed \(A\).
\end{lemma}

\begin{proof}
Split into limbs of width at most \(2w^{.6}\), of at least a sufficiently large
constant width, multiplying both operands and modulus by the same small power of
two if needed. The total number of limbs is \(O(w^{.42}+w^{.02})\). At limb \(j\)
let \(B_j\) be its radix and \(r_j\) the signed sum of operand limbs, including
the correction with a minus sign. Compute the nearest integer \(q_j\) to the sum
of the leading constant fractional bits of the individual signed digits divided by
\(B_j\). The leading bits suffice to give
\[
  d_j=r_j-B_j q_j+q_{j-1},\qquad |d_j|\le .60B_j
\]
with \(q_{-1}=0\) at each new coordinate. All these \(q_j\) have bounded size and
are supplied in one table lookup on short inputs. Telescoping and successive
reduction modulo the radices show that cyclic equality is equivalent to every
\(d_j=0\). Compute the sum of squares in each coordinate in parallel by
Section~\ref{sec:1.1}. Terms involving the correction and the carries are
tabulated at the individual sites for all codes. Each square sum has
\(O(w^{.6}+\log w)\) bits. This proves the assertion. In particular one can test
circular distance to zero at most \(P=w^{O(1)}\) by using the centered residue
modulo a power of two \(>4P\) as the candidate correction for each coordinate,
first rejecting a candidate of magnitude \(>P\). If the modulus is small simply
read the full residue.
\end{proof}

\subsection{First differing component for longer integers}\label{sec:1.3}

\begin{lemma}[First differing component]\label{lem:first}
For a list of \(m\le O(N)\) four-site requests with each label used at most
\(w^{O(1)}\) times, let each site have a vector of \(w^{O(1)}\) signed \(H\)-bit
numbers, \(H\le w^{2-\epsilon}\), \(0<\epsilon<1/2\). Each request may have an
additional target vector of the same shape and bit bound from an enumerated
dictionary of size \(n^{o(1)}\) with a short code. Find the first differing
component of \(hV\) and the target or certify equality. There is a fixed \(c>0\)
with total cost \(O(m+n^{2-c})\), including corrections of all detected failures.
The same bound holds with a change in \(c\) if the dictionary takes \(n^{o(1)}\)
time to enumerate.
\end{lemma}

We give the proof because a pointwise fast equality test on arbitrary long label
sums would be a stronger assumption than needed.

\subsubsection*{Representing elements of true equations}

The training data for a single application of this construction consist of true
equations in an abelian group, with the same four roles and a target on the right.
The desired representation is a signed sum of constantly many actual site symbols
and target symbols. The symbols refer to their true values and can be shared among
independent constructions. In this purely digital representation use a separate
name for a site in each role, even when its value is copied from another role. The
four roles are separate lists of symbols throughout peeling and clustering. No
equation relating different copies is required.

Classify the original list once by counts. A pair across signs is frequent if it
appears at least \(n^{.01}\) times. If both disjoint pairs in some matching across
signs are frequent, precompute both differences, with every possible target on one
of them, in \(n^{1.99+o(1)}\) work. Sort their vectors together. A range minimum
table on adjacent common prefix lengths then answers the full first-difference
problem, using two overlapping dyadic length intervals. The remaining lists
consist of type A with every pair count at most \(n^{.55}\), and four types B
according to one fixed pair \(p\) across signs with count \(>n^{.55}\). Its
complementary pair has count \(<n^{.01}\). These caps persist on every sublist
used for training.

In A represent all four sites on each surviving training row. In B represent the
two complementary sites and the value of the signed difference on \(p\). We show
that, after dropping at most \(O(n^{1.985})\) training rows per application,
dictionaries of at most \(n^{.63}\) symbols suffice. Work beyond linear scans,
grouping and adjacency-list peeling is at most \(O(n^{1.986})\). Use sparse
indices and timestamps for all local lists.

The common procedure groups the sites to be represented into clusters. A site is
its current center with a possible sign and a bounded signed offset of dictionary
symbols. Freeze a cluster of size \(>n^{.4}\), using its center as an anchor. Keep
all such freezes, at most \(4n^{.6}\) in total. In one round, each remaining
center finds an attachment to a frozen center or to any of \(a_0=\lceil
n^{.004}\rceil\) distinct other active centers. An attachment is an expression for
that site's value in terms of a signed target site and a bounded number of anchors
and targets of equations. Substitute the target site's old expression. Greedily
hit the lists of \(a_0\) choices by \(O(r\log n/a_0)\) centers out of \(r\) active
ones. Carry every chosen center unchanged into the next round and attach all other
centers simultaneously. If \(r\le n^{.6}\) anchor all of them. There are
constantly many rounds since \(r\) decreases by a factor at least \(n^{.003}\) in
a full round. The offset lengths remain bounded by an absolute constant. More
explicitly, if a member \(u\) has expression \(\sigma_u c+a_u\) at center \(c\),
and a witness gives \(c=\tau v+b'\) for \(v\) in a retained cluster of center
\(c'\), substitute
\[
  u=\sigma_u\tau\sigma_v c'+a_u+\sigma_u(b'+\tau a_v).
\]
Here the signs are in \(\{-1,1\}\) and the new witness offset \(b'\) has constant
length before substitution. All members of a moving cluster use this same chosen
attachment. The length recurrence is \(L'\le2L+O(1)\) over a constant number of
rounds. Frozen centers are terminal dictionary symbols and the newly chosen
anchors in either rule below can always be kept as actual site symbols,
independently of moves of their own clusters.

In A peel sites of degree \(<\lceil n^{.985}\rceil\) until stable. Keep \(\lceil
n^{.98}\rceil\) witness rows for each surviving site. Use its partner as the left
anchor, one opposite site as right anchor and the last site as target. In each of
\(a_0\) stages exclude targets in the center's own cluster and previously used
target clusters for this center. Stop seeking choices after a frozen hit.
Exclusions delete at most \(O((a_0+1)n^{.4}n^{.55})=o(n^{.98})\) rows per active
list. Expose at least \(n^{.41}\) distinct right anchors per list by choosing
common left anchors greedily. Before completion, only \(O(n^{.41}n^{.55})\) rows
in a list have exposed right anchors. Each left occurs at most \(L=w^{O(1)}\)
times in a list by the label cap. For \(r'\) unfinished lists the largest gain in
distinct (list, right) incidences is \(\Omega(r'n^{.98}/(Ln))\). Overshoot per
list is at most \(L\). While the unfinished count is between \(r'/2\) and \(r'\),
each greedy choice increases the exposed count by \(\Omega(r'n^{-.02}/L)\). The
total possible increase for these lists is \(O(r'n^{.41})\), including overshoot.
Summing over halvings requires \(O(Ln^{.43}\log n)\) left anchors. Greedily hit
the exposed sets by \(O(n^{.59}\log n)\) right anchors. One witnessing equation
gives the attachment. Heaps and adjacency deletions after collapsing duplicate
incidences implement the two choices in \(O(n^{1.98}\log^{O(1)} n)\) work per
stage.

In B there are \(O(n^{1.45})\) names \(p\). Peel a complementary site with degree
\(<\lceil n^{.985}\rceil\) or a name with \(<\lceil n^{.50}\rceil\) rows until
stable. This costs \(O(n^{1.985}+n^{1.95})\) rows. In each name every
complementary site occurs at most \(L\) times by the same-sign partner cap. Each
site in the complementary roles has at least \(\Omega(n^{.97})\) distinct
complementary neighbors among \(n^{.98}\) retained witnesses. Hit these lists in
each direction with \(O(n^{.03}\log n)\) anchors. For each center \(j\) use its
witnessing neighbor \(l\) and name \(p\). A second row of that name with sites
\(j',l'\) gives, up to the two target terms, \(x_j=x_l-x_{l'}+x_{j'}\). Use \(l'\)
as anchor and \(j'\) as target. The cluster exclusions discard
\(O((a_0+1)n^{.4}L)=o(n^{.50})\) of \(n^{.50}\) witnesses at that name. To avoid
enumerating all choices at every center, first produce \(a_0+1\) distinct target
clusters per name or a frozen target. This works since the center can omit its own
cluster. Greedy hitting for \(l'\) costs \(O(L n^{.50}\log n)\) anchors per stage
and \(O(n^{1.95}\log^{O(1)} n)\) work. The roles can be exchanged. Finally one
surviving equation of each name gives its expression. This proves the
representation claims. All hit bounds used here follow by choosing a point of at
least the average remaining incidence and summing the resulting geometric
decrease.

For clarity about the scan counts, retain at most the indicated \(n^{.98}\)
witnesses per complementary site and \(n^{.50}\) per name after peeling in B,
rounding up. The lists need not agree on their retained witnesses. Cluster
exclusions are tested by membership in a timestamped set of forbidden cluster
names, in constant time per witness. The greedy hitting step keeps a list of
active incidences at each possible point. On a hit, erase the covered lists,
decrement scores at their points and update a heap. For the two-stage exposure in
A, first collapse incidences to triples (list, left, right), keeping one permitted
witness. On exposing a right in a list, erase all triples for that (list, right).
On completing a list erase its remaining triples. This implements the gain on
distinct incidences. Bounds on the total chosen anchors per clustering round are
\[
  O\big(n^{.6}+a_0 (L n^{.43}+n^{.59}+L n^{.50})\log n
                   +n^{.03}\log n\big).
\]
Even using \(a_0+1\) stages, the extra work is at most \(O(n^{1.984}\log^{O(1)}
n)\). In particular neither the number of names in B nor the number of original
requests multiplies the anchor count.

\subsubsection*{Testing through the represented prefix}

Let \(q\le n^{.64}\) be the dictionary size, including all target symbols. Give
each position in its coordinate interval a known group element. The representation
is valid on a prefix of the interval. Test \(K=\lceil w^{\epsilon/10}\rceil\)
child intervals simultaneously. Suppose first the represented group is ordinary
integer vectors. On child \(I\), let \(U\) be the queried signed sum of symbol
vectors restricted to \(I\). It is zero exactly when
\[
  \langle v_i,U\rangle=\sum_j b_j G_I(i,j)=0
\]
for each occurring symbol \(i\), with \(G_I(i,j)=\langle v_i,v_j\rangle\).
Sufficiency follows by signed summation again. Entries of \(G_I\) have \(O(H+\log
w)\) bits. For fixed \(i\) use the digit procedure of Section~\ref{sec:1.2} with
limb width \(O(w^{1-\epsilon/2})\), including an extra high digit equal to the
last carry on an ordinary integer. Use signed digits of the absolute value with
the original sign distributed to each digit. The constant number of signed terms
may require increasing the minimum radix and the number of leading bits per term
by constants. For ordinary equality the last carry must vanish, since \(\sum_j
d_j\prod_{\ell<j} B_\ell\) differs from the full integer by minus that final carry
times the product of all radices. Over all \(K\) children the number of carries is
\(O(w^{1-.4\epsilon})\). Their codes cost \(o(w)\) bits. Use precomputed Gram
tables directly on the limbs of \(G_I(i,j)\) and \(G_I(i,j')\), one entry per
triple, including tables against all correction codes. All \(K\) square sums
together occupy \(o(w)\) bits. Hence this takes constant time with \(q^3
n^{o(1)}\) setup. A shortened represented prefix just ignores the later children.

For a single ordinary component use a second tree on bits from low to high, with
the same branching. At a child ending at cut \(k\) test the entire prefix modulo
\(2^k\). A training success means an exact equation in that cyclic group and hence
in all shorter prefixes. Use the same digit method directly on symbol values for
these \(K\) moduli, without the preliminary inner products. At the very bottom a
single bit test is possible even for unrepresented sites. For a cut, take the two
label sums modulo \(2^k\), adding the target to one of them. Their low \(k-1\)
bits are known equal. Compute the carries into position \(k-1\) by exact ranks of
the lower operand remainders and the complementary thresholds, breaking ties at
equality to give the carry. Precompute these ranks including every possible target
assigned to one operand. This costs \(n^{1+o(1)}\). Pad to enough high bits to
detect every nonzero signed difference.

\subsubsection*{Obtaining the representations and paying for failures}

In each original type use the three or four objects just specified. Split the list
of incidences of each object \(x\) of frequency \(d_x\) into \(J=\lceil
n^{.00005}\rceil\) nearly equal chunks. Give a request the tuple of its chunk
numbers. Process the at most \(J^4\) batches in order. An object occurs at most
\(\lceil d_x/J\rceil\) times in a batch. For each node and object retain the
longest prefix ending at a child boundary with a verified expression. Initially it
has length zero. All dictionaries use actual original values, so expressions from
different batches can be used together.

At a node test the common represented prefix. If a child fails, descend into the
first failure. If all children pass, return equality. Otherwise, after all
represented children passed, try just the next unrepresented child. If its
recursive answer gives a mismatch, use it. If it gives equality, send this request
for training on the extended prefix and flag the request for direct computation,
terminating the entire search for it. Propagate descendant flags immediately. At a
bit node, entering the node means equality below its starting cut, so a successful
extended prefix is the required whole cyclic equality. There is only one
descending path of constant length per request. Train at each node separately for
each extended prefix at the end of the batch, using the true equations from the
successful trials. An unpeeled training record increases some object's covered
length. To count such flags, charge each to an object whose covered prefix at
batch start was the shortest. The old length strictly increases by the end of this
batch whenever that object gets a charge. A larger simultaneous extension only
helps. An object is charged in at most \(K\) batches at this node, and in each
such batch only its own chunk can be charged. Per node this accounts for at most
\[
  K\sum_x\lceil d_x/J\rceil=O(K(m/J+n^{1.45}))
\]
flags. Other flags cost \(O(J^4 n^{1.985}w^{O(1)})\). Dictionary union over calls
stays below \(n^{.64}\), and the \(J^4\) rebuilds, node tables, extra scans on
bounded witness lists, and direct multiple-precision computation on flagged
requests all cost \(O(n^{2-c})\) for a sufficiently small fixed \(c\), for
instance any sufficiently small \(c<10^{-5}\). Grouping and adjacency scans on the
full list occur only a constant number of times per record. This proves
Lemma~\ref{lem:first}.

\subsection{Binary prefixes and tries for small groups}\label{sec:1.4}

For up to \(w^{.01}\) fields of length at most \(w^{2.3}\), the first differing
field can be found by Section~\ref{sec:1.3}. Split into limbs of width about
\(w^{1.6}\). Use bounded carries as in Section~\ref{sec:1.2}, now on the whole
menu of fields and with ordinary top digits, and give the vector of corrections as
coded target. The \(O(w^{.71})\) codes are short. In particular this trick applies
after adding a single small carry to the low end of each operand sum.

We also need the common binary prefix of the two actual shifted nonnegative label
sums. For one field split into blocks of width about \(w^{1.6}\). At every cut the
carry for a label is obtained by the rank comparison of the preceding proof.
Shorten the ranks to buckets of \(\lceil 2n/w^F\rceil\) ranks in the joint sorted
list. Different buckets give a correct decision. Equal buckets give an explicit
flag. There are \(O(N/w^F+n)\) flagged labels per cut by summing squared bucket
sizes. Choose \(F\) after all prescribed polynomial savings and numbers of calls.
All ranks for a field fit in \(o(w)\) bits. With these actual carries the
difference of the two blocks of a label pair is the difference of the raw blocks
plus a coded vector of incoming and outgoing corrections. Find the first differing
block by Section~\ref{sec:1.3}. Repeat within this block with width about
\(w^{.85}\), using the true global cuts. Read the actual differing word and take
its top different bit by a table. All calls, including grouping by the chosen
block, use \(O(m+N/w^A)\) time, with arbitrary fixed \(A\) and polynomial label
multiplicity. Recover flags directly. The same procedure applies to floors after a
fixed shift and division by a power of two. Include the cut at the discarded low
bits. Only polynomially many sets of actual cuts and shifts are used for these
long fields.

For an array of disjoint groups of \(g\le w^a,\ a<.001\), build a compact binary
trie of the labels of each group using these keys. Insert one label in each
unfinished group per round. Read its bits at all existing branch positions in one
site menu, follow the indicated path, and query the common prefix with the
resulting leaf. Until the first differing compressed edge the path is correct, and
the rest of that edge is common to its entire subtree. This identifies the point
to insert. Equal strings can share a leaf. The tree on local indices and the list
of branch positions fit in \(o(w)\) bits, as does the table input for each update.
Reading any \(g\) branch bits uses the same shortened ranks on the associated
carries. Sync each round across groups. Total work is linear in the number of
labels plus \(O(N/w^A)\), adjusting \(A,F\) for the polynomial number of rounds.
Rare flagged labels can be handled by direct computation on their whole group.

There is also a version with \(w^{O(1)}\) fields of \(O(\log w)\) bits each. Use
Section~\ref{sec:1.3} directly, with no shortened ranks. One can locate branch
bits by reading the two operands for each position. The setup then has a fixed
power saving, which allows \(n^\gamma\) different postings for sufficiently small
fixed \(\gamma>0\).

For a family of indicator tests on sites, the label string must preserve equality
of sums of indicators. Name the tests within each ordered category by distinct
nonnegative integers polynomial in \(n\). A site belongs to at most a polynomial
in \(w\) of them. For each of the first polynomially many primes keep the
histogram of names modulo that prime, padding counts so sums are exact. If a name
has unequal multiplicities, a prime separates it from all other names at those
four sites. Indeed the product of the nonzero differences has only polynomially
many distinct prime factors. The primes and all fields have polynomial-in-\(w\)
size or count, by elementary prime density. This gives equality in a category
exactly, and identifies the first failing category in the required order. A single
application of the short-field trie thus gives all pairwise first failing
categories in each tiny group. The output is packed, with \(O(g^2\log w)\) bits
per group.

\section{Tests on long vectors of integers}\label{sec:2}

The long integer arrays in this section can have \(w^C\) columns of \(w^C\) bits
for any fixed \(C\). The relevant batches are much less frequent than the
short-field postings in Section~\ref{sec:1.4}. We give explicit error bounds
because selection after observing the answers presents a dependence issue.

\subsection{Sparse lists and linear forms modulo a power of two}\label{sec:2.1}

\begin{lemma}[Separating a list from an additive grid]\label{lem:forms}
Consider a list of \(m_0\) anchors \(a\) in dimension \(p\le w^C\) and a full grid
\(q=u_i+v_j\) of two lists of length \(n\), with signed dyadic coordinates of
polynomial-in-\(w\) size including denominators. A difference in place of a sum
uses negated operands. Fix a power of two \(W\ge 1\), and \(Q=2^b W\). All numbers
in this statement have polynomially many bits. Write \(|\cdot|_Q\) for distance
from zero modulo \(Q\). We construct \(O(1+w/b)\) dyadic linear forms \(z_l\) of
coefficient magnitude at most 3 such that, except on \(N/w^A\) grid positions
\(q\), simultaneously for all anchors,
\begin{equation}\label{eq:2.1}
  \bigl(\forall l,\ |z_l(q-a)|_Q\le W\bigr)
       \ \Longrightarrow\ \|q-a\|_\infty<4Q.
\end{equation}
Work is \(O(N/w^A)\) for any fixed requested \(A\) under either of the following
conditions.

\begin{itemize}
\item
  For \(b=64w\), take \(m_0\le N/w^H\) with \(H\) sufficiently large after \(A,C\)
  and the bit exponent of \(W\). The required \(H\) is at most a constant times
  the sum of these exponents and 1.
\item
  For fixed \(0<\nu<1/20\), take \(b\) even of order \(w^{1-\nu/4}\) and \(m_0\le
  N2^{-w^\nu}\).
\end{itemize}

For two explicit lists of total length \(m_0\le n^4\) there is an exception-free
version costing \((1+m_0)w^{O(1)}\). The exponent here is bounded linearly in the
bit and dimension exponents. In all cases \(W\) may be chosen with slack for
rounding.
\end{lemma}

\subsubsection*{Counting on the implicit grid}

For \(r\) coordinates of \(b'\) bits after clearing the dyadic denominators, we
need an approximate count on a disjoint family of \(J\) boxes on additive
coordinates. Take powers of two \(L,P\) and split each operand list into \(L\)
nearly equal blocks. Bisect each block for \(\log_2 P\) levels and take positions
with equal leaf colors. There is a deterministic choice yielding the sample
\(\mathcal S\), of size \(O(N/P+nL+L^2)\), with
\begin{equation}\label{eq:2.2}
  \sum_D \left|P\,|\mathcal S\cap D|-|\mathrm{grid}\cap D|\right|
 \le P L (2b'w)^{O(r)}\sqrt{JN}.
\end{equation}
It costs \(O((N/L+nL+N/P)(2b'w)^{O(r)})\) for the parameter ranges used here.

Here is the discrepancy calculation. In each split of size \(t\), give paired
sites opposite signs, with one possible unpaired sign. For every ordered
difference of site vectors enter the product of its signs in the product dyadic
cells containing the difference. Choose the signs to minimize conditionally the
sum of squared signed cell masses. At each depth tuple there are \(O(t)\) terms
constant under random paired signs and at most eight appearances of each unordered
pair of different sign variables. The expected sum is \(O(t^2)(2b')^{O(r)}\). In a
cell with polynomial \(d+\sum b_i\xi_i+\sum_{i<j}a_{ij}\xi_i\xi_j\), fixing
\(\xi_i=s\) changes the conditional square by \(2s(db_i+\sum_{j\ne i}b_j
a_{ij})\), with indices of \(a\) symmetrized. Adjacency lists, updating the linear
and constant coefficients, give \(t^2(2b'w)^{O(r)}\) work. Dyadic decomposition
and Cauchy--Schwarz now give the same squared-mass bound up to \((2b'w)^{O(r)}\)
for any disjoint boxes on differences.

For two such signed lists, consider signed product masses on sums. Translate a
product grid uniformly, using consistent translations across dyadic scales. At one
scale the probability that two points share a cell is the product of triangular
kernels on their coordinate differences. Therefore the expected sum of squared
masses for sums equals the expected inner product of the two arrays of signed
difference masses, reversing the second differences. It is at most
\(t_Xt_Y(2b'w)^{O(r)}\). Every box on lattice points decomposes on every such
translated hierarchy into \((2b')^{O(r)}\) cells, using cells at unit scale and a
bounded number of coarse roots. Sum the bounds over the depth tuples and apply
Cauchy--Schwarz within each box. This proves the squared-mass bound on sums. On a
block pair, the sample indicator minus \(1/P\) telescopes over matching color
prefixes of length \(j\) using products of the splitting signs with coefficients
\(2^j/P\). At each level the sum of \(\sqrt{t_Xt_Y}\) over matching nodes is at
most the geometric mean of the original block sizes. Sum the coefficients and use
the triangle inequality across block pairs, then Cauchy--Schwarz over boxes. This
proves \eqref{eq:2.2}. Explicit sample counts in all boxes cost a further
\(O((|\mathcal S|+J)(2b'w)^{O(r)})\) by dyadic orthogonal range counting. We use
separate axes for every primitive sum test and split circular intervals into their
disjoint preimages.

\subsubsection*{Construction of the forms}

Use \(T=\lceil40w/b\rceil\) rounds adding triples of forms. Choose a power of two
\(S\) between \(16T\) and \(32T\). For each \(s=0,\ldots,S-1\) partition old form
values on the circle into cells of side \(H_1=4SW\) translated by \(sH_1/S\), and
call the list of cell names the context. Any pair close to \(W\) on all forms
agrees in context for some one shift throughout, since each scalar excludes at
most one shift. Put \(H_2=4H_1\). The cell size divides \(Q\) for large \(n\).

For coordinate \(j\) use lengths \(\ell=2^t Q\) from \(t=0\) through the full
coordinate range. A mark specifies \(j,\ell\) and an offset in
\(\{\pm2,\ldots,\pm5\}\) in the bin indices \(\lfloor X_j/\ell\rfloor\). A marked
pair has difference of magnitude at least \(Q\) on \(j\), and some mark applies
whenever the difference is at least \(4Q\). For a grid point, a shift and a mark,
take the anchors with the specified offset and the same old context, of count
\(P_0\). The aim is to reduce each positive count by the factor \(2^{-b/2}\) or
better in this round, allowing a small union of exceptional grid points.

Start \(z=0\) in three axes. Process coordinates \(i=1,\ldots,p\). At \(i\), add
\(R\omega X_i\) to \(z(X)\), halving the radius \(R\) from 1 until all
\(R|q_i-a_i|\le H_2\), then setting it to zero. For a pair put
\[
  g(q,a)=\frac{H_2}{\max(H_2,d_Q(z(q)-z(a)),R|q_i-a_i|)}
\]
where \(d_Q\) is Euclidean length using the centered lifts of the three circular
coordinates. For marks with \(j\le i\) use the sum, over \(q,s\) and marks with
\(P_0>0\), of
\[
  \min\left(1,\frac{2^{b/2}}{P_0}\sum_{a\ {\rm eligible}}g(q,a)\right).
\]
At the start of coordinate \(i\), old terms can only decrease and each new summand
costs at most \(2^{b/2}H_2/Q\).

For a uniform sphere direction \(\omega\) in dimension three, the mean reciprocal
length after adding a vector of length \(r\) to a fixed vector of length \(d\) is
\(1/\max(r,d)\), by integrating in the cosine. Here \(r=R|q_i-a_i|\). If
\(r<Q/16\) and the old distance is below \(Q/4\), there is no wrap in the nearest
lift. The mean of the new \(g\) is at most its old value, using the upper cap of 1
and the new lower denominator \(r/2\). If \(r\ge Q/16\) the new value is at most
\(32H_2/Q\). In the remaining case the new distance is at least \(3Q/16\).
Concavity of the cap proves the mean increase is at most
\(Nw^{O(1)}2^{b/2}H_2/Q\). Rounding to a dyadic \(\eta\)-net of the sphere
increases the terms by a factor at most \(1+O(\eta)\) since the next denominator
includes \(r/2\). Choose inverse polynomial \(\eta\) after the step count, keeping
the accumulated factor bounded. The sum of the coefficient magnitudes contributed
on a coordinate is below 3.

For each net candidate approximate the objective to factor \(1+O(\eta)\) and
additive \(N/w^D\), for \(D\) arbitrarily large after the step count and the
required accuracy. For one shift and mark there are at most \(m_0\) nonempty
anchor groups indexed by context and bin. In each group approximate the uncapped
sum in the remaining four coordinates \(z(q)\bmod Q,Rq_i\) by subdividing dyadic
cubes. For one anchor stop at side at most \(\eta/20\) times the minimum
denominator on the cube, using maximum norm in the stopping test if desired. The
denominator varies by relative \(O(\eta)\). A cube needing subdivision at side
\(\ell'\) meets a ball of radius \(O(\ell'/\eta)\) in maximum norm around one of
at most 27 relevant periodic centers. Thus only \(O(\eta^{-4})\) cubes per level
per anchor need subdivision, for polynomially many levels. Use common root bounds.
Overlay trees by taking the union of internal nodes. Sum contributions at leaves
by accumulating constants down this common refinement, using dyadic bisection to
sufficient relative accuracy. Take the cap last. This gives bounded values on
\(m_0 w^{O(1)}\) disjoint boxes, before wrap splits. Degenerate coordinates can be
fixed. For old context and new circular tests reduce operand entries separately
modulo \(Q\), then split at wraps. The total number of axes is \(O(1+w/b)\), with
a \(2^{O(1+w/b)}\) factor in box counts.

Use \eqref{eq:2.2}. For \(b=64w\), choose \(P,L\) large polynomial powers to pay
for the work, then \(H\) large enough for the error and for the explicit box
lists. All the exponents here are bounded by absolute multiples of \(1+A+C\) plus
the bit exponent of \(W\) times an absolute constant. For the second regime take
\(P,L\) powers of two of order \(2^{w^{\nu/2}}\). The factor \(2^{O((1+w/b)\log
w)}\) is harmless compared with \(2^{w^\nu/2}\). Both the scaled errors and the
costs are within the stated budgets. Choose a candidate with least estimated
objective at each step. The final objective is at most \(N/w^{A+2}\) with the
slack just described. Any failure of contraction contributes one since retained
anchors have distance at most \(\sqrt{3}H_1\) and thus \(g=1\). Sum the
exceptional counts over rounds. Every other count becomes less than 1. The
common-shift and mark properties imply \eqref{eq:2.1}.

For two explicit lists take their union and instead count all ordered marked pairs
per old context, summing \(g\) without any cap or normalization. If the old number
of marks is \(M\), the same mean estimate, rounding and deterministic minimization
give a final potential at most \(w^{O(1)}H_2 M/Q\). Each retained mark contributes
one. Evaluate within each group by the same constant-dimensional dyadic
approximation, counting on explicit points directly. Use positive rational
approximations to relative \(O(\eta)\) throughout, with all terms between
\(2^{-w^{O(1)}}\) and 1. No additive grid error is needed. The number of initial
marks is at most \(n^8 w^{O(1)}\), so the stated number of rounds suffices. This
proves the explicit version.

\subsection{A bound uniform over selected queries}\label{sec:2.2}

Fix \(\kappa_m=10^{-9}\), \(\nu=\kappa_m/200\), and abbreviate \(\kappa_m\) to
\(\kappa\) in this subsection. Consider \(O(n)\) sites, reference degree
\(d=n/w^{O(1)}\), and a sequence of polynomially many tests on matrices \(V\) of
the size described at the start of the section. The tests have thresholds
\(R=w^{O(1)}\). Suppose a list of four-distinct-site queries satisfies the
following bounds.

\begin{enumerate}
\item
  Each site has load at most \(Cd\). Each pair of sites has load at most
  \(2^{2w^\nu}\).
\item
  Same-sign partner occurrences between any two sets \(X,Y\) are bounded by
\begin{equation}\label{eq:2.3}
  Cd\left(|X||Y|/n+n^{-c}\sqrt{|X||Y|}\right)
\end{equation}
for a fixed \(c>0\) and constant \(C\).
\end{enumerate}

\begin{lemma}[A uniform bound for selected queries]\label{lem:sign}
For each matrix independently one can construct an \(s\times p\) sign matrix
\(L_0,\ s=\lceil w^{.003}\rceil\), in \(n^{1+o(1)}\) work, before seeing the
queries. A query passing the test satisfies \(\|L_0(hV)^{\mathsf T}\|_\infty\le
pR\), a necessary condition for \(\|hV\|_\infty\le R\). For a sufficiently large
constant \(E\), there are at most \(O(nd/w^{2\kappa})\) queries which pass their
assigned test but have \(\|hV\|_\infty>w^E\) there, provided each is truly small
at every earlier test. The exponent \(E\) can be chosen after the polynomial
number of tests. The list may itself be chosen after the tests.
\end{lemma}

\subsubsection*{A decreasing system of equations}

Keep the list of the putative exceptions, deleting queries as tests are considered
from the first to the last. Normalize weights by \(C'd\) so degrees are at most 1.
In this proof \(D=2^{3w^\nu}\) upper bounds \(n\) times each normalized pair
occurrence. Write \(G\) for the Gram of the remaining rows with their weights. On
a subset of active sites we maintain sets preserved by all rows, in the sense of
either zero or one occurrence on each side. Inactive sites have no incident rows.
Let \(\mathcal K\) be the span of the preserved indicators on active sites. We
claim, at total additional cost \(O(n/w^{2\kappa})\) in normalized weight, that at
every step

\begin{itemize}
\item
  the active sites have at most \(2^{w^{8\nu}}\) distinct membership patterns,
\item
  on \(\mathcal K^\perp\) at most \(w^{.00005}\) eigenvalues of \(G\) are below
  \(w^{-110\kappa}\).
\end{itemize}

We adapt the argument of~\cite[\S11.1]{korogi-pair}. Peel sites of degree below
\(2\alpha,\ \alpha=w^{-6\kappa}\), deleting their rows. For a preserved set the
internal graph joins its opposite occurrences with the row weight. Split at cuts
with boundary below \(\alpha\) times the smaller side, deleting crossing rows.
Restore after every change. A surviving nonempty part has size at least \(2\alpha
n/D\). For \(Q_0=w^{100\kappa}\), test the analytical condition
\begin{equation}\label{eq:2.4}
  \|z\|_\infty\le Q_0(\|Gz\|_\infty+\|z\|_2/\sqrt n),\qquad z\perp\mathcal K.
\end{equation}
Suppose it fails at a vector of sup norm 1. At a site of absolute value 1 every
row whose other values have magnitude below \(1/5\) contributes at least \(2/5\)
in that site's signed direction to \(Gz\). Other rows cost at most 4. Hence at
least \(\Omega(\alpha n/D)\) sites have magnitude at least \(1/5\). Put \(J=\lceil
w^{10\kappa}\rceil,\ A_j=\{|z|\ge j/J\}\). For \(1\le j\le\lfloor J/5\rfloor\),
increase \(b'\) from zero to first contact
\[
  |A_l|\le B_l=n w^{-55\kappa}2^{-b'l/J},\qquad |A_j|=B_j .
\]
The lower bound just proved gives \(b'=O(w^\nu+\log w)\) and \(\|z\|_2\) gives
\(j>20\). All these \(B_l\) are \(n^{1-o(1)}\).

Put \(\sigma=\operatorname{sgn}(z)1_{A_j}\). Sum \((h\sigma)(hz)\) with the row
weights. This is at most \(|A_j|/Q_0\). Special rows have an \(A_j\) site with
partner in \(A_1\), or have opposite sites to such an \(A_j\) site both in \(A_1\)
with sum of their levels at least \(j-6\), using levels \(\min(j,\lfloor
J|z|\rfloor)\). By \eqref{eq:2.3} and the product of barriers their total weight
is \(O(J^2 w^{-55\kappa}|A_j|)\). For a nonspecial row touching the set, orient
the chosen site positively on the left and negate \(z\) if necessary. Its partner
has magnitude below \(1/J\). If both opposites are in \(A_1\) their absolute
values sum to below \((j-4)/J\). If one lies in \(A_j\) and the other outside
\(A_1\), equal signs give zero product and opposite signs give a positive product.
Otherwise the product is at least \(-2/J\), and at least \(1/J\) unless a site
belongs to \(A_{j-4}\setminus A_j\). That strip costs \(O(b'/J)|A_j|\). Special
products cost at most 16 each. Thus the mass violating preservation is at most
\[
  O(J/Q_0+b'/J+J^3 w^{-55\kappa})|A_j|\le\alpha |A_j| .
\]

For an old part \(S\), its internal Laplacian applied to \(z_S\) has 1-norm
\(O(|S|/Q_0)\). Indeed restrict \(Gz\) and bound the outside partner terms by
\eqref{eq:2.3} integrated over \(|z|\). They cost
\(O(|S|\|z\|_1/n+n^{-c}\sqrt{|S|n})\). The lazy walk with transition weights half
the internal weights mixes from every vertex to variation \(w^{-12\nu}\) in \(t\le
w^{15\kappa}\) steps. The no-move probability in the first half is at most
\((1-\alpha)^{\lfloor t/2\rfloor}\), the first move has conditional point mass at
most \(D/(2\alpha n)\), and the spectral gap is \(\Omega(\alpha^2)\) by the
ordinary graph Cheeger inequality with self loops. This gives the claimed time by
\(\ell_2\) contraction after the first move. The symmetric walk contracts
mean-zero vectors in 1-norm by a factor at most \(1/2\) at that time. Telescoping
yields \(\|z_S\|_1\le O(t |S|/Q_0)\). Consequently \(A_j\) overlaps each old part
in at most \(w^{-10\nu}\) of its size.

Delete the violations, split and peel the new set first, and register the
surviving parts as roots. Then restore old roots too. Future rows are a sublist of
those at each registration. We give the membership argument to specify the
dependence on \(D\). In a size band of ratio \(1.05\) use \(r=\lceil
w^{3\nu}\rceil\). Any \(l\le r\) roots in that band satisfy
\begin{equation}\label{eq:2.5}
  \frac{|\bigcap S|}{n}
 \ \le\ (C_1 r(t+1))^l\prod_S(|S|/n)+ n^{-c+o(1)}.
\end{equation}
Start at a common site with one mark per root, and walk for at most \(t\) steps on
the most recently registered root of this group, using its graph at registration.
A traversed row transmits each mark to its unique opposite endpoint inside its
root. This is valid by preservation at that time. If the marks separate, continue
independently on the two groups. A group of size at least two fails to separate
with probability at most \(1/(100r^2)\), since the latest walk mixes and the older
root intersects the latest one in a fraction at most \(O(w^{-10\nu})\). To see the
latter, sum the overlap bounds over its surviving parts at the latest proposal. A
site removed earlier is inactive. Simultaneous roots are disjoint. The probability
all marks become singleton groups exceeds \(0.9\).

For an upper bound start uniformly in the ambient sites and fix a binary tree of
splits, assignments of marks, and waiting times. An unsplit segment is
substochastic in columns by symmetry on the latest root. At a split the two
destinations are partners. Against the two continuation probabilities in
\([0,1]\), the average over uniform starts is at most a constant times the product
of their averages plus \(O(n^{-c})\), by integrating \eqref{eq:2.3}, with at most
two possible starting occurrences. At a leaf the average is bounded by the root
fraction. The number of choices is at most \((C_2 r(t+1))^l\) using ordered binary
trees, a leaf permutation and the split times. Constants from the normalization of
the ambient universe are absorbed here. This proves \eqref{eq:2.5}.

If \(r\) roots in this band contain one live site at the last registration, every
incident row transmits at least half the marks to one endpoint. Some fixed subset
of \(\lfloor r/2\rfloor\) marks has intersection at least \(2\alpha n/(2^r D)\) by
the pair cap. Equation \eqref{eq:2.5} contradicts this since all root fractions
are at most \(w^{-55\kappa}\). Thus the number of registrations per site is
\(O(r\log(D/\alpha))\le w^{5\nu}\). Removed sites before registration are charged
to peeling, and smaller sides of splits charge each registered occurrence
\(O(1+\log(D/\alpha))\) times, including a last fragment which is then peeled.
This pays all the claimed deletions. The process terminates since each proposal
removes a site, deletes rows, or adds a membership. The size lower bound and
membership bound give at most \(2^{w^{8\nu}}\) patterns. On the spectral subspace
of \(\mathcal K^\perp\) below \(1/(2Q_0)\), let \(a\) be the largest sup norm of a
unit vector. For a maximizer \(\|Gz\|_\infty\le a/(2Q_0)\) by invariance. Equation
\eqref{eq:2.4} gives \(a\le2Q_0/\sqrt n\). Summing the projection diagonal bounds
the dimension by \(O(Q_0^2)\), as required.

\subsubsection*{A deterministic sign projection}

Pad to a square universe of \(m=\Theta(n)\) sites. Use a lazy constant-degree
symmetric Margulis--Gabber--Galil expander on this universe and the endpoint
multisets \(U_c\) of walks of length \(\lceil w^{.0009}\rceil\) from every center
\(c\). Their sizes are \(2^{O(w^{.0009})}\) and the averaging matrix has operator
error \(2^{-\Omega(w^{.0009})}\) from uniform averaging. Construct \(L_0\) so that
in at least \(19/20\) of the neighborhoods, for every span of at most \(r_0=\lceil
w^{.0002}\rceil\) input rows \(V_i\) in that neighborhood,
\begin{equation}\label{eq:2.6}
  \tfrac12s\|v\|^2\le\|L_0v\|^2\le \tfrac32s\|v\|^2 .
\end{equation}
Enumerate these tuples. Use rational orthogonal bases of their spans. For every
two basis members \(x,y\) require
\[
  \left|\langle L_0x,L_0y\rangle/s-\langle x,y\rangle\right|
 \le \|x\|\|y\|/(4r_0).
\]
This implies \eqref{eq:2.6} by a row-sum bound after normalization. For
independent signs take the \(2k\)-th moment divided by this tolerance to the
\(2k\)-th power, \(k=\lceil w^{.0012}\rceil\). Its expectation is at most
\[
  (C_3 k^2 r_0^2/s)^k .
\]
Indeed for unit vectors a centered single-row product has absolute \(j\)-th moment
at most \((Cj)^j\), by the elementary subgaussian moment estimate for signed sums
and Cauchy--Schwarz. In the multinomial expansion singleton row indices vanish.
Using \(j^j\le e^j j!\), the total for the unnormalized sum is at most \(s^k
2^{2k}(2k)!\,C_4^{2k}\). Since \(2(.0012)+2(.0002)-.003=-.0002\), the sum of
normalized expectations per neighborhood is \(o(1)\), including all
\(2^{O(w^{.0011})}\) tuples. Fix signs by conditional expectations. For each term
expansion costs \((sp^2)^{O(k)}=n^{o(1)}\), and the rational arithmetic for one
moment has polynomial bit lengths by common denominator clearing. Across terms use
absolute rounding to \(n^{-5}\) per expectation. Total loss over all signs is
\(o(1)\). This gives \eqref{eq:2.6} in \(n^{1+o(1)}\) work.

\subsubsection*{Transferring a real bound through the projection}

At the earliest remaining test, every surviving row has the projected bound, since
later assigned queries are genuinely small on this test. Write
\(Y_i=L_0V_i^{\mathsf T}\). Decompose every column of \(Y\) into \(\mathcal K\),
the extra low spectral subspace and its remaining component. The sum of squared
norms of the latter components is \(n w^{O(1)}\) by the eigenvalue bound and the
row bounds on \(hY\). Consequently
\[
  Y_i=\beta_{\text{class}(i)}+H t_i+e_i,\qquad
 \sum_i\|e_i\|^2\le n w^{O(1)},\qquad \dim t_i\le w^{.00005}.
\]
Classes are membership patterns. Take \(t_i\) from orthonormal columns, and round
to a common dyadic grid of polynomial bit length, adding at most 1 to the residual
norms. This suffices since \(\log_2(2+\|H\|)\) is polynomial in \(w\). Exclude
sites with \(\|e_i\|>w^{E_0}\), choosing \(E_0\) after the number of tests to lose
\(o(n/w^{2\kappa})\) sites in total over them.

Set \(a_i=(1,t_i)\). For each class and each original scalar component \(x_i\) of
\(V_i\), take the tensor power of \((a_i,x_i)\) of order \(k'=\lceil
w^{.0004}\rceil\). Clear common denominators. Trim sites from all these systems
until the leverage of every row of every system is at most \(\tau/n,\ \tau=w^{4
k'}\). This is an existence argument. A system has dimension \(D'\le w^{.001k'}\)
for large \(n\). While rank is fixed, the product of the positive eigenvalues of
the Gram falls by at least a factor \(1-\tau/n\) at each charged removal by the
determinant lemma. It is at least 1 by integral minors, and initially at most
\(2^{D' w^{O(1)}}\). Other removals cannot increase it except at a rank drop.
Restarting at rank drops costs at most \((D')^2 w^{O(1)}n/\tau\) removals per
system. Over all systems this is \(n2^{-\Omega(w^{.0003})}\).

Whiten each surviving system on its range, writing its rows as \(v_i\), extended
by zero elsewhere. Thus \(\sum v_iv_i^{\mathsf T}=I,\ \|v_i\|^2\le\tau/n\). At a
uniform center \(c\), the expected squared Frobenius error of \(m\) times the
neighbor average of \(v_iv_i^{\mathsf T}\) from \(I\) is at most
\[
  2^{-\Omega(w^{.0009})}m\sum_i\|v_i\|^4
 \le 2^{-\Omega(w^{.0009})}(m/n)\tau D'.
\]
This follows by applying the walk operator to each centered entry. A union bound
gives one center obeying \eqref{eq:2.6} and dominating half the full quadratic
form for every system. Taking \(2k'\)-th roots gives, simultaneously for all
linear functionals \(f\), on each class,
\[
  |f(a_i,x_i)|\le w^3
 \max_{j\text{ in the surviving class in }U_c}|f(a_j,x_j)|,
\]
since the loss is at most \((2m\tau/n)^{1/(2k')}\).

In each class take a maximum-volume basis of the \(a_j\) on those sample sites. It
spans all the surviving \(a_i\). The coefficients \(b_{ij}\) in this basis are at
most 1 on the sample in absolute value and at most \(w^3\) everywhere by the
preceding inequality. Put \(u_i=V_i-\sum b_{ij}V_j\). The affine term and the
class constant cancel under the projection. Thus \(\|L_0u_i^{\mathsf T}\|\le
w^{O(1)}\). On the sample \eqref{eq:2.6} gives \(\|u_i\|\le w^{O(1)}\). Each
component is a linear functional of \((a_i,x_i)\), so the bound transfers to all
surviving sites. For a row \(h\) avoiding exclusions, \(h(V-u)\) uses at most
\(4(1+w^{.00005})\) sample rows in the single neighborhood. Its projected norm is
polynomial in \(w\) by the bound on \(hY\). Apply \eqref{eq:2.6} once more to
obtain \(\|hV\|_\infty\le w^E\) for sufficiently large \(E\).

All remaining putative exceptions of the first test therefore meet the excluded
sites. Delete those rows and the first test, and restore the decreasing system.
The charge to excluded sites is at most \(Cd\) per site, and the structural
deletion cost was paid once over all tests. This proves Lemma~\ref{lem:sign},
without a probability assumption on how the rows were chosen.

\subsection{First crossings and width tests}\label{sec:2.3}

Fix one posted integer vector array with \(p=w^{O(1)}\) coordinates. The incoming
four-site comparisons are exposed in polynomially many batches. A pair across
signs is called heavy in a batch if its count is at least \(w^{H_0}\). We use
these procedures only on queries with some heavy pair. The exponent \(H_0\) can be
chosen after the desired inverse polynomial absolute savings, the number of
batches and the digital size exponents, growing at most linearly in these
exponents. The cost is linear in the requests plus \(O(N/w^A)\) for arbitrary
prescribed \(A\) per batch. Exponents in the short inner product lemma can depend
on all these choices.

Choose one heavy pair, giving the anchor \(a\) as a signed contrast. Use the
complementary contrast as \(q\) so that \(q-a\) is the queried difference. If any
pair across signs has count at least \(2^{\lceil w^\nu\rceil}\), give priority to
one such pair and call this case large. Otherwise call the case medium. Prepare
the anchor names by radix grouping on the full batch, before any descent through
coordinates. Reuse them even when only a few queries reach a node. Where the
complementary pair has count at least \(w^{h_0}\), use the explicit construction
of Section~\ref{sec:2.1} on the two lists. Choose \(h_0\) large enough to pay for
their use on all relevant nodes. Else use its grid construction, with an
additional \(w^{h_0}\) saving on the grid exceptions. Choose \(H_0\) last. Apply
the construction separately per matching and choice of role, of which there are
constantly many. The cost of forming the lists is linear plus the radix allowance.
The number of anchors is at most \(O(N/w^{H_0})\) in the medium case and
\(O(N2^{-w^\nu})\) in the large case. Constant factors in the latter do not affect
the proof. Except for the bounded multiplicity on the grid side no distributional
hypothesis is used in Section~\ref{sec:2.1}.

First consider a single width query on a rounded array of dimension \(p\). Use
\(b=64w\) for both cases and \(W\) a power of two between \(1000(p+1)\) and
\(2000(p+1)\). Round each projected site value to an integer before reduction. If
a projected difference has circular magnitude above \(W/2\), the original rounded
vector difference has some coordinate of magnitude above 10, by the bound of 3 on
coefficients and a rounding error of at most 2. Otherwise all true projected
magnitudes modulo \(Q\) are at most \(W\). Thus the vector difference has all
coordinates below \(4Q\) apart from an arbitrarily small \(O(N/w^A)\) count of
undetected exceptions. This takes \(O(1)\) word accesses per query after
preparation. It can be used for a vector originally divided by \(2^{B_0/18}\) at
the sites, with \(B_0\gg w+\log p\). Including this extra rounding, rejection
implies norm at least \(2^{B_0/19}\) in original units, and acceptance implies
norm at most \(2^{B_0/16}\) except for those exceptional queries. This step has no
medium-case structural loss.

Next we seek the first \(t\) with
\[
  \sum_{j=1}^t (hV_j)^2\ge R^2
\]
or infinity, where \(R\) is polynomial in \(w\). Use a constant-depth tree of
fanout \(\lceil w^{\nu/40}\rceil\) on the ordered columns. At a node test its
child intervals together. For each interval first apply \eqref{eq:2.1} on that
restriction, using the larger of 1 and \(R\) times the preceding choice of \(W\),
rounded up to a power of two. Reject if any rounded projected difference has
circular magnitude above \(W/2\). This cannot reject a vector of sup norm at most
\(R\). In the large case take \(b\) of order \(w^{1-\nu/4}\). For a passing
interval the true squared energy is recovered by Section~\ref{sec:1.1} on residues
modulo a power of two greater than \(100p Q^2\), except for the arbitrary absolute
loss. The entry bit exponent \(1-\nu/4\) leaves room for the branching exponent
\(\nu/40\), choosing the slack in Section~\ref{sec:1.1} accordingly.

In the medium case take \(b=64w\). For each interval also choose the permanent
sign projection of Section~\ref{sec:2.2} independently of the subbatch and use the
further test \(\|L_0(hV)^{\mathsf T}\|_\infty\le pR\) there. Since acceptance by
\eqref{eq:2.1} ensures \(\|hV\|_\infty\le4Q\) off the absolute exceptions, the
sign projection can be tested on residues modulo \(2^{70w}\) exactly. One can use
\(p\) equal to the full dimension by zero padding. After passing this additional
test recover energy modulo a power of two greater than \(100p w^{2E}\). It is
exact when the norm bound of Section~\ref{sec:2.2} holds. All projected threshold
decisions in both cases, including the \(O(1+w/b)\) forms, use
Section~\ref{sec:1.2}. Indeed the total number of lanes in a node is
\(O(w^{\nu/40}(w^{.003}+w^{\nu/4}+1))\), the thresholds are polynomial, and the
necessary low residues and correction codes fit in one short table input. This is
why a large modulus for the preliminary test does not require fetching a word per
axis. All the projections and reductions are computed at sites, at polynomial cost
per site and node. Only Section~\ref{sec:2.1} requires construction on explicit
contrast lists.

Descend to the first rejected child or the first on which the running total
reaches \(R^2\), whichever comes first. Keep the preceding total and saturate at
the threshold. At a leaf a rejection by itself certifies a crossing. For a query
with no true crossing every interval is genuinely small. For any other query the
only possible error, apart from absolute exceptions, occurs at an interval
containing the true crossing, where a pass was used with a norm above \(w^E\) in
the medium case. At that depth all earlier intervals are genuinely small. Thus
apply Section~\ref{sec:2.2} on the list selected for charging, in the
left-to-right order of the intervals at each depth. No factor for the number of
intervals is lost. It suffices that the selected list across all batches sharing
this posting obey the load conditions in Section~\ref{sec:2.2}. Unrelated postings
have their own reference degrees. Medium queries sharing an original site can be
taken out for direct sorting at cost \(n^{1+o(1)}\) since the pair of that site
with itself occurs fewer than \(2^{w^\nu}\) times per batch. For all other medium
queries, a pair across signs occurs at most \(2^{2w^\nu}\) times across
polynomially many batches. Same-sign occurrences have the label cap in the
application.

Suppose also the column differences obey \(|d_j|\le 128(1+\max_{l<j}|d_l|)\),
starting with maximum zero. On a finite true crossing \(t\), every magnitude
through \(t\) is at most \(256R\) when \(R\ge1\). For the first \(t\) coordinates
descend by maximum mean square to find some index with magnitude at least
\(R/\sqrt{p}\). Use Section~\ref{sec:1.1} again with short residues and a modulus
larger than \(10^6pR^2\). This step needs no additional statistical statement. On
malformed answers use a bounded default output. The later application verifies
actual order with \(\one\) in all cases.

\section{Sorting small groups by two families of predictions}\label{sec:3}

Let the two input lists be \(X,Y\). A label \(e=(i,j)\) stands for the vector with
a 1 on the \(i\)-th \(X\) site and a 1 on the \(j\)-th \(Y\) site. Use the
prescribed order of the sums, with ties broken by \(i\) then \(j\). Throughout the
proof let \(x\) be a real vector on the two disjoint site sets which realizes this
strict order. It exists by an arbitrarily small perturbation proportional to
\(ni+j\) in a consistent indexing convention. The algorithm does not compute it. A
verified orientation \(h=e-f\) always has \(hx>0\). This uses just one \(\one\)
query and integer tie handling. We count incidence by occurrence, including in
comparisons with a shared site unless cancellation is specified. Word operations
use no bits of the input reals.

\subsection{Initial ranges and assignment to dates}\label{sec:3.1}

Start with the ordered ranges in Proposition~\ref{prop:ranges}. For
Theorem~\ref{thm:main} use the second partition in~\cite[Theorem~1.1]{korogi-det},
obtained in \(O(N)\) work. The construction below uses only the labels of each
range and the order of the ranges. We also need an independent grouping with a
prescribed number of colors \(T\le n^\gamma\), \(\gamma\) a sufficiently small
fixed constant. We adapt the grouping in~\cite[Section~13]{yin} and give the
dependence on the number of colors.

Sort the axes by \(\one\) with the other coordinate fixed. Divide the whole order
into rank intervals of size \(\lceil n^{1.4}\rceil\) and a possible tail. Select
each boundary from \(h\) sorted segments in \(O(h w^{O(1)})\) work. Take a
weighted median of middle elements weighted by segment lengths, rank the pivot by
binary search and discard the unwanted side, including the pivot when appropriate.
At least a quarter disappears at every step. Initially \(h=n\), and there are
\(O(n^{.6})\) boundaries. Record the interval endpoints per row and column.

In an interval call a row or column heavy if its segment length exceeds
\(n^{.99}\). Enlarge to its whole consecutive axis block of side comparable to
\(n^{.38}\). At most \(O(n^{.41})\) sites per axis are then heavy. Indeed the
lengths are differences of monotone endpoint sequences of total variation
\(O(n)\). Blocks straddling \(n^{.99}/2\) and \(n^{.99}\) use \(O(n^{.38+.01})\)
sites and the rest follow by volume. Remove heavy-heavy labels, \(O(n^{1.42})\)
overall.

\begin{itemize}
\item
  The remaining light-light labels form one group per interval. Remove grid cells
  of side comparable to \(n^{.38}\) split by interval boundaries. The cost is
  \(O(n^{.98+1})\) by monotonicity. The retained groups occupy a compressed array
  with both dimensions \(O(n^{.62})\).
\item
  Among heavy rows of one interval use consecutive pieces of size at most \(\lceil
  n^{.99}\rceil\) as groups. Include the heavy-heavy labels for this selection
  only. There are \(O(n^{1.01})\) pieces and each selection uses \(O(n^{.41})\)
  sorted segments. Along each row keep whole column blocks of length comparable to
  \(n^{.54}\), removing also blocks meeting a heavy-heavy position of the piece.
  Partial ends and the heavy-heavy positions cost \(O(n^{1.42+.54})\) labels. This
  array has shape \(n\) by \(O(n^{.46})\).
\item
  Transpose for heavy columns.
\end{itemize}

Group size is \(O(n^{1.4})\), per-site load \(O(n^{.99})\). Assign colors
separately in each array of shape \(M\) by \(K\), with \(MK^2=O(n^{1.92})\). For
each color \(t\) the expanded matrix \(A_t\) is \(1_{\rm color=t}-1/T\) on
occupied positions and zero elsewhere. For independent uniform colors per group,
\[
  {\bf E}\sum_t \operatorname{tr}((A_t^{\mathsf T} A_t)^2)=O(T n^{4-.01}).
\]
A rectangle term vanishes if any group occurs just once. Adjacent same-group
corners cost \(O(n^2 n^{.99}n)\) tuples and opposite ones \(O(n^2 n^{1.4})\),
including repeated indices.

Choose colors by conditional expectation. For a compressed column pair form its
Gram sum over occupied rows, weighting each term by the row expansion length, and
weight its square by both column expansion lengths. For \(Z_g=1_{\rm
color(g)=t}-1/T\), replace \(Z_g^2\) by \(v+(1-2/T) Z_g,\ v=(1-1/T)/T\). Under a
partial assignment the Gram sum has form \(a+\sum b_gZ_g+\sum_{g<h}c_{gh}Z_gZ_h\).
The conditional square has expectation \(a^2+v\sum b_g^2+v^2\sum c_{gh}^2\). Keep
aggregated coefficients, incidence lists and linear slots. Try all colors for each
group in turn, updating just its occurrences for all \(t\), undoing each trial and
committing a minimizing choice. The work is \(O(T^2 MK^2 w^{O(1)})=o(N)\) with
fixed powers of \(T\) clearing denominators. The operator norm per color is
\(O(n^{1-.002})\). The squared norm of centered site loads is \(O(n^{3-.004})\).
Remove positions of a color at sites of load \(>2n/T\) in that array, at cost
\(O(T^3 n^{2-.004})\) overall.

In each heavy-row array combine all rows on a given column block of a color as one
rectangle. Drop rectangles of height \(<n^{.01}\), losing \(O(Tn^{1.01})\)
positions. Use the transpose rule for heavy columns. Use the original whole
rectangles as envelopes even after site exclusions. Thus all retained labels can
be accessed within disjoint rectangular envelopes of both dimensions at least
\(n^{.01}\). Their total area is \(O(N)\).

For any union of \(t_0\) colors use reference degree \(d=nt_0/T\). Loads are
\(O(d)\). The directed matrix of same-side incidences of any sublist using each
label a bounded number of times, normalized by \(d\), is entrywise bounded by a
nonnegative matrix with entries represented as a matrix bounded by \(C/n\) plus an
error of operator norm \(O(n^{-.001})\). This follows by summing the original
centered matrices and dividing by \(d\). Transposed blocks are included when using
a symmetric partner matrix. This bound implies \eqref{eq:2.3} and also its version
for arbitrary nonnegative vectors by matrix multiplication. Weighted averages over
disjoint strata with bounded sum of coefficients obey the same estimates.

Intersect the rank groups with the ordered ranges using radix sorting. Sorting the
intersections recovers each group in range order. Within each interval concatenate
the pieces per category and merge the three categories. Concatenate intervals. All
removed labels are explicitly known and number \(O(n^{2-.001})\) for small
\(\gamma\). Sort and merge these directly. This reduces the problem to disjoint
groups of polynomial-in-\(w\) size, each confined to a color of our choice of
calendar.

\subsubsection*{Reduction to tiny groups}

Fix an arbitrarily small positive \(a\) and \(g=\lfloor w^a\rfloor\). Handle
bounded input sizes by direct sorting, so that the following rounded parameters
are large enough. For a group of size \(m>g\), cut its list into consecutive
chunks of size \(g\) and a possible shorter last chunk. Sort the chunks by the
procedure of Proposition~\ref{prop:wave}. Take every \(t=\lfloor
w^{a/5}\rfloor\)-th label of each chunk as a sample. Sort the samples by \(\one\)
at cost \(O((m/t)\log w)=O(m)\). Divide the sorted samples into full buckets of
\(b\) labels where \(b\) is the number of chunks, and a possible tail. Assign one
pivot in each full bucket to each chunk bijectively. Merge the assigned list with
each chunk's nonsamples. Classify a nonsample by the last assigned bucket passed,
or zero if none. A class lies between the first element of its bucket and the last
of the next bucket, with exterior sentinels. At most \(2b\) samples intervene.
Within a chunk, an interval containing \(k\) samples contains at most \((k+1)t\)
nonsamples. Summing over the chunks bounds the class size by \(3bt=O(mt/g)\).
Classes of the same parity are ordered. Recurse on the classes, concatenate by
parity and merge the two resulting lists with the samples.

\paragraph{Waves of small tasks.}
At a common depth collect all the chunks just described, together with all groups
of size at most \(g\) at that depth. This is one \emph{wave}. Before it starts,
all its tasks are known, their labels are disjoint and each task inherits its rank
group's color. Start the small-task algorithm afresh for each wave. The work
outside that algorithm is linear per depth, since the samples and the nonsamples
of a group are processed by scans, merges and the sample sort above. At a
recursive step the size decreases by a factor of at least \(w^{a/2}\) for all
sufficiently large \(n\), since \(t/g=O(w^{-4a/5})\). Starting at size at most
\(w^c\) therefore takes at most \(1+\lceil 2c/a\rceil\) waves. Applying
Proposition~\ref{prop:wave} to each gives Proposition~\ref{prop:ranges}.

\subsection{Interface of a predictor}\label{sec:3.2}

We describe the outer reduction before constructing its predictors. There are two
instances, denoted L and H. Each has \(B\) stages. In stage \(i\) order the
structural tests as follows.

\begin{enumerate}
\item
  \(E_i\) is a family of indicator equalities. Failure gives a dense terminal of
  index \(r=i-1\).
\item
  There is a sequence of projection tests, indexed by a digit \(j\). Failure gives
  a projection terminal \((r,j)=(i,j)\).
\item
  \(D_i\) is a family of indicator equalities. Failure gives a dense terminal of
  index \(i\).
\end{enumerate}

Passage through everything is assigned a dense terminal at \(B\). A passed
indicator means \(h1_S=0\). All structural tests are implemented by
Section~\ref{sec:1.4}, including exact terminal metadata. For an earlier stage on
a terminal pair, all its earlier tests were passed. In particular at any positive
terminal \(r\), the pair passes \(E_r\) and, if applicable, \(D_{r-1}\). A dense
terminal at \(r>0\) has passed the projection tests at \(r\).

There is a posted strong score \(p_i\) on sites after \(E_i\), and a weak score
\(b_{ij}\) on labels just before projection test \(j\). Put \(h
b_{ij}=b_{ij}(e)-b_{ij}(f)\). A positive-index pair may be subjected to a width
test at its terminal. Width uses indicator equalities and a norm of a posted
vector difference. It gives either a wide classification or a narrow guarantee
specified later. Index zero is narrow by convention.

The two levels process a tiny task until it sorts or emits a single report. On
receiving a report, sort the task immediately by \(\one\). The total work of such
direct sorts is \(O(N)\) if the number of reports is \(O(N/w^\lambda)\) for some
\(\lambda>a\), since one direct sort costs \(O(g\log g)\). All reported
orientations are given by \(\one\). The learning rules specify separately which
reports are sampled for updates.

\subsection{A series-parallel order from L}\label{sec:3.3}

In L insert a numerical key for the bin of the strong label sum just after each
\(E_i\). The bin width is one. Use shifted floors with a margin \(\eta\) from bin
boundaries, where \(\eta\) is a small inverse polynomial. Round all supplied sites
to dyadic precision much finer than \(\eta\) or use the exact posted dyadics. For
every posting and stage try \(O(1/\eta)\) equally spaced offsets. On the
rectangular envelopes of this posting count labels within \(2\eta\) of a boundary
by sorted lists of the two residues and a constant number of two-list sum counts.
The work per rectangle is its sum of side lengths times a polynomial in \(w\).
Some choice loses only \(O(\eta)\) of the aggregate area for this posting.
Directly sort groups meeting these labels. For detection in an actual group, read
sufficiently many low fractional bits by shifting to a fixed grid first, so a
boundary and its guard are decided by a joint menu of \(O(\log w)\)-bit values per
field. Equivalently count and detect on rounded sites with guard \(2\eta\),
allowing rounding error at most \(\eta/4\). A disagreement of two remaining bins
gives separation at least \(\eta\), agreement gives magnitude at most 2. The
posted bit lengths including the precision to be retained here are below
\(w^{2.3}\), and the number of L stages is below \(w^{.01}\).
Section~\ref{sec:1.4} supplies the strong trie.

Compute the first structural failure on all pairs independently of numerical keys.
Insert weak keys just before those projection tests which are the first structural
failure of some pair of this task. This uses at most \(g^2\) weak fields. Each
field uses the weak score on every label of the task. Sort the values in a field
by a table and join adjacent gaps of at most \(\theta/g\), where \(\theta\) is the
prescribed tolerance of the field. Equal classes have diameter at most \(\theta\),
and different classes have margin at least \(\theta/g\). The weak scores will be
short site sums or short inner products on the original two sites of a label. For
sums use joint site menus. For products use Section~\ref{sec:1.1} within the
rectangular envelopes of a microdate. Across all these disjoint envelopes the
preparation is \(O(N/w^A)\) for every fixed \(A\), with the polynomial menu and
number of fields paid in advance. Every label has one packed menu, costing
constant time. Values for H below may have \(O(w^{.7})\) bits per site for
additive scores. Even \(g^3\) such fields fit together. Site equality and the true
order within each shared axis of this group can be encoded by radix sorting on
(group, axis, axis rank).

At a differing numerical key impose the indicated order of children, a series
composition. At a differing structural key leave the children mutually
incomparable, a parallel composition. At an unresolved equal leaf treat all labels
as incomparable. This is a binary series-parallel order by expanding each field
into ordered bits. The two separate tries and the weak keys suffice to compute the
decomposition by table. Indeed the first differing bit of any pair in the
interleaved string is the earliest of the three corresponding first differences.
Recursive splits at the first differing position recover the compressed tree,
using local label indices. No scan of all digits per label is needed.

If a forced direction is wrong, report to L. A strong error at \(i\) satisfies
\(hp_i\le-\eta\), and a weak error at \((i,j)\) satisfies \(|hp_i|\le2,\ h
b_{ij}\le-\theta/g\). A weak error has passed all earlier tests even if it would
also pass its own structural test. It enters the unrestricted feedback channel. On
an incomparable pair L abstains. Such a pair has \(|hp_r|\le2\) when \(r>0\), and
on a projection terminal it also has \(|h b_{rj}|\le\theta\). The latter holds
since precisely these possible fields were inserted. Abstentions can be reported
on either true orientation. Only low multiplicity abstentions will be passed to L.

\subsection{Verification with a series-parallel partial order}\label{sec:3.4}

The set of overlaps on which we need the H estimates must be fixed before we
consult the weak scores of H at the current depth.

\begin{lemma}[Verifying a proposed order]\label{lem:verify}
Consider a task of \(m\le g\) labels with the decomposition of
Section~\ref{sec:3.3}. Suppose the procedure for overlapping pairs supplies
directions or stops the task for direct sorting. Unless it stops, the reduction
below either returns the true order or identifies a false direction of L or H. It
uses \(O(m)\) word operations and \(\one\) queries in addition to the batched
prediction procedures. No consistency assumption on the supplied directions is
needed.
\end{lemma}

\begin{proof}
The empty list and a singleton are already sorted. For a larger task we first
choose the labels to be inserted after a recursive call.

For a leaf \(v\) in the current binary decomposition let \(l(v)\) be its nearest
series ancestor at which it is in the right child and \(r(v)\) its nearest series
ancestor at which it is in the left child. Use two different dummy names for
missing ancestors. If \(v<z\) is a cover in this partial order, then
\(r(v)=l(z)\). At their series least common ancestor the first must be maximal on
its side and the second minimal on its side. Give the series nodes and dummies
independent fair bits just for counting. Keep \(v\) when the bit on \(l(v)\) is
zero and the bit on \(r(v)\) is one. These names are distinct, so the expected
size is a quarter of the task. No covering pair can be kept, since its common name
would have to carry both bits. Choose a subset \(R\) of at least this size
deterministically by tabulation. For any comparable \(v<z\) in \(R\) a saturated
chain has an intervening vertex outside \(R\).

Recursively sort the complement \(S\) in the restricted decomposition. A reported
error ends the task. For \(v\in R\) find its closed interval of possible gaps in
the sorted \(S\). Its lower endpoint is the last predecessor rank in \(S\),
default zero, and its upper endpoint is one less than the first successor rank,
default \(|S|\). An empty interval identifies a violated L comparison by checking
the two bounds. Comparable elements of \(R\) have disjoint intervals in the right
order, by the intervening vertex. All overlaps thus are L abstentions. Disjoint
intervals give a predicted order. For example, suppose the interval of \(v\) ends
strictly before that of \(z\) begins. If \(i\) is the first successor rank of
\(v\) and \(j\) is the last predecessor rank of \(z\) in \(S\), then \(i\le j\).
Both witnesses exist. If the two L bounds are correct, \(v\prec S_i\preceq
S_j\prec z\). A failure of \(v\prec z\) therefore exposes a wrong L bound with at
most two more queries. The statements hold for any sorted \(S\) regardless of
undetected violations inside \(S\).

Insert the intervals by left endpoint, deleting old intervals whose right endpoint
is strictly smaller. Every insertion meets the entire current active set, which is
a clique of overlaps. Use the method below to obtain predictions on every
overlapping pair. Together with the disjoint directions these form a tournament. A
directed Hamilton path exists by inserting each next vertex before the first it
beats, appending it if it beats none. Compute one by table and check its adjacent
pairs by \(\one\). A failure gives the specified L error or an H prediction error.
If all adjacent comparisons pass, transitivity of the true order certifies the
whole path, even if the tournament has cycles. On success merge \(R\) and \(S\) by
\(\one\). The total per-task work, besides digital batching, satisfies \(T(m)\le
T(\lfloor3m/4\rfloor)+O(m)\). Task states, paths, gaps and directions on local
indices use \(o(w)\) bits. Reading and writing the associated full labels takes
linear work. Batches run in the order of recursion from deepest to shallowest,
with at most \(O(\log w)\) depths. All intervals at one depth are ready before H
weak data at that depth are needed.
\end{proof}

\subsection{One long probe per interval insertion}\label{sec:3.5}

The strong scores of H are fixed for the duration of the coarse batch. For each
\(p_i\) concatenate site entries
\[
  \operatorname{round}(256\cdot 2^{-\ell}p_i(v))
\]
for \(\ell\) descending from a sufficiently large common integer to zero. The
first entries can be made zero. Denote the full array by \(A\), of polynomial
length \(p\). On a pair of labels the next absolute difference is at most twice
the preceding difference plus 8, allowing for resets. Thus the growth hypothesis
of Section~\ref{sec:2.3} holds also after the scaling below.

Number insertions by \(i=1,\ldots,g\) without decrement at deletions. Let
\[
  U_0=100,\quad D_i=4^g U_{i-1},\quad R_i=100pD_i,\quad U_i=300R_i.
\]
Take a power of two \(M>100U_g\) with \(O(g^2+g\log w)\) bits. For each active
pair maintain a position \(d\), possibly \(\infty\), so the actual differences
through it are bounded in magnitude by \(U_i\), or throughout for infinity. At
finite \(d\) store a birth number \(k\le i\) and two proxies for the residues
modulo \(M\) there. Each proxy is within circular distance \(U_{k-1}\) of its true
residue, and the two proxies are separated by at least
\[
  L_{ki}=16\cdot4^{g-i}U_{k-1}.
\]

On insertion of \(x'\) into a nonempty active set, read its residues at all finite
old positions by one menu. For each active \(y\) let \(l_y\) be the earliest
position of any incident certificate at which the new residue differs from the
proxy of \(y\) by at least \(L_{ki}\), using the birth number of that certificate.
Retain the witness and use infinity if none. Choose \(z\) maximizing \(l_z\).
Probe only \(x',z\). Apply Section~\ref{sec:2.3} to the sites \(\lfloor
A/D_i\rfloor\) at threshold \(100p\), using the rough position returned by mean
square descent. It gives infinity or a position \(t\) whose unscaled difference
has magnitude at least \((100\sqrt p-4)D_i\), with upper bound
\((256\cdot100p+4)D_i\) throughout the prefix, or throughout the vector for
infinity. The scaled growth condition follows from the preceding unscaled one with
an additive rounding error at most 4 per difference. At a finite position read the
actual two residues. Use this position and these exact proxies with birth \(i\)
for \(x',z\).

For another active \(y\) put \(d=d(z,y)\).

\begin{itemize}
\item
  If \(d\) is finite and \(d\le t\), then \(l_y\le d\). Otherwise \(l_z\ge l_y>d\)
  and both old proxies at \(d\) would be closer than \(L_{ki}\) to the new
  residue, contrary to their previous separation of at least \(4L_{ki}\). Use
  \(l_y\) with the old witness's birth number and proxy for \(y\), and the exact
  new residue.
\item
  If \(t\) is finite and \(t<d\), use \(t\) with birth \(i\) and the two residues
  from the probe. The proxy for \(y\) is that of \(z\), with error at most
  \(U_{i-1}\).
\item
  If both are infinite, give the new pair infinity.
\end{itemize}

In each case the prefix upper bound follows by the triangle inequality through
\(z\), since \((256\cdot100p+4)D_i+U_{i-1}\le U_i\). The lower bound at a new
probe exceeds \(L_{ii}\). Deleting expired vertices requires only dropping their
incidents. The state and the new residue menu have \(O(g^2(g^2+g\log w))=o(w)\)
bits. A table implements the update. Save finalized information also for expired
pairs. The total number of long probes is linear, and a probe is always on an L
abstention. The procedure needs neither the H terminal data nor the H weak scores.

If the finite certificate is in the score sequence of a stage \(i\le r\), use the
sign given by the centered proxy difference. There is no wrap ambiguity since the
true difference is bounded by \(U_g\) and \(M>100 U_g\). The actual magnitude at
this position is at least \(14U_0\), so a wrong orientation implies
\(hp_i\le-1/2\). Otherwise all positions through stage \(r\) are bounded. For
\(r>0\) read the full-scale last entry at \(r\) by residues, accurate to \(4/256\)
in score units. Use its sign if its magnitude in those units is at least 1. For
smaller values use the weak score sign at a projection terminal and an arbitrary
direction at a dense terminal. At \(r=0\) use an arbitrary direction. Exact axis
ranks can always be used instead for H pairs sharing a site. The joint menu for
final positions has at most \(g^2\) entries per label. It and all H weak menus and
structural tables are accessible as in Section~\ref{sec:3.3}. Consequently a wrong
H prediction with \(r>0\) and error-free probes has at least one of the following
certificates.

\begin{itemize}
\item
  Some \(i\le r\) has \(hp_i\le-1/2\).
\item
  \(hp_r\le2\) and, if it is a projection terminal, \(h b_{rj}\le\theta\).
\end{itemize}

One can check these alternatives directly on a sampled report, without
reconstructing the probes. When numerical data are malformed, let all local table
operations default to a valid bounded state and supply arbitrary missing
directions. The tournament verification still gives a sorted result or one true
erroneous direction. Structural tests and L directions are independent of these
numerical answers.

\subsection{Deciding which instance receives a report}\label{sec:3.6}

Use the actual probes on an insertion number across an entire L microdate at a
fixed recursion depth. Before the numerical step count all pairs across signs in
this batch. If no such pair reaches \(w^{H_0}\), stop this task and send the probe
as an L abstention to L. On a shared site in this low case one can sort the task
directly since the diagonal name \((v,v)\) has count below \(w^{H_0}\), giving at
most \(O(n w^{H_0})\) such probes per batch. Use Section~\ref{sec:2.3} for the
remaining probes. A medium probe with a shared site can likewise be handled
directly by its diagonal count. At most polynomially many coarse batches are used.

An H projection-terminal error always goes into its sparse selection. An H
dense-terminal error at \(r>0\) is held until all H weak microdates at that depth
of the L microdate are processed. Group these actual pairs by \(r\), before any
sampling. Again send low pairs to L as abstentions. Use the single width test of
Section~\ref{sec:2.3} on the others, with exact indicator tests by
Section~\ref{sec:1.4}. This width decision has an arbitrary absolute error bound
even if the earlier score probes were faulty. Dense index zero requires no width
check. These decisions may be delayed because they do not influence H weak
training. The two H channels may sample independently at the cost of a constant in
the load bounds.

For L a forced error is always sparse. All projection abstentions are sparse as
well. A dense abstention is tested for width in L on the light history described
below. Its indicator equality is exact. Its additional vector has at most
\(w^{.01}\) coordinates of at most \(w^{2.3}\) bits. Round sites after dividing by
\(2^{B_0/18}\) as in Section~\ref{sec:2.3}. Test whether every integer difference
has magnitude at most 10. Read the low six bits as candidate corrections, reject a
candidate outside the range, and check the whole vector for equality to the
corrections by the first paragraph of Section~\ref{sec:1.4}. Thus L can decide
width with the same slack and no hidden errors. The unrestricted width, used on L
weak forces, is needed only after the final sampling and can be evaluated by
direct arithmetic.

Every L abstention sent for learning or for the dense ledger has four distinct
sites. Over every batch in which it could have been sent, every fixed pair across
signs in these reports has count below \(w^{H_0}\). Hence over the entire
algorithm the raw count on these reports is at most \(w^{H_0}\) times the
polynomial number of coarse batches. There is no such restriction on L forced
errors. This distinction is used throughout.

\section{Order of computation and selection of reports}\label{sec:4}

\subsection{Time intervals and their reference degrees}\label{sec:4.1}

The following counts are local to a predictor instance. They may differ between L
and H. All outer counts are polynomial in \(w\). A macrodate is one of \(T_0\)
times. It comprises \(T_2\) eras. An era comprises blocks, which comprise periods.
The exact nesting for the two instances is below. The long strong score is fixed
through a period. The historical \(D\) and \(E\) tests are fixed throughout a
macrodate and an era, respectively.

A chronological digit divides a time interval into \(R^s\) ordered children,
viewed as a complete \(R\)-ary tree of constant depth \(s\). For each current
child, histories consist of earlier children in this interval. If the interval has
reference degree \(d_I\), give a record of an earlier child the weight \(d_I/d_J\)
where \(J\) is the least common ancestor with the current child. Every such weight
is an integer. The weighted degree is at most \(Cs d_I\) by summing the ancestor
layers, and the same holds for the partner domination after normalization. We may
use a constant multiple of \(s d_I\) for the calibration reference. The benefit is
that a joint deletion budget \(\epsilon nd_I\) in this weighted list costs at most
\(\epsilon nd_J\) in any one ancestor in unweighted counts. The same applies with
a fixed \(s\)-dependent constant. The depth is fixed independently of \(n\). If
dyadic counts are needed choose all branching factors dyadic and use a power of
two within a bounded factor for the degree reference.

Apply this convention to the macrodates and, independently within each macrodate,
to its eras. Apply it also to the sequence of projection digits of the period. For
digit \(j\), a prefix of preceding digits specifies an interval. Each child
selected by digit \(j\) keeps the same posting of its structural markers until the
end of that child. All later digits thus have fixed earlier markers on their
history and current task. The last of these subdivisions gives a leaf. The extra
activation layers of L described later subdivide no time. Within a leaf the weak
predictions change at the start of rounds. Some rounds may be subdivided for other
predictions. An elementary microdate is the finest of these intervals.

Each elementary microdate contains \(P_0P_1\) subcolors, indexed by the two
coordinates of this product. We call the \(P_1\) subcolors sharing one first
coordinate a packet. On the full-color calendar of Section~\ref{sec:3.1} use all
of the following coordinates, in the indicated order from outermost to innermost.

\begin{itemize}
\item
  L macrodate, L era, L light block.
\item
  H macrodate, H era, H block, H period.
\item
  L unrestricted block, L period, L chronological digits, L microdate.
\item
  H chronological digits, H microdate.
\item
  L packet and subcolor, H packet and subcolor.
\end{itemize}

The strong H instance restarts in each L light block. The unrestricted L blocks
restart within each H period. L light width uses the entire L era and earlier
periods in the light block. H weak instances restart in each L microdate and at
each recursive depth of Section~\ref{sec:3.4}. The chronological projection
history of H is local to just that weak instance. No strong or width data of H
change within an H period. The L weak instance uses its L period, with L updates
only at the end of an L microdate or a coarser weak round. This order permits all
coarse batches in Section~\ref{sec:3.6}. In particular for one recursion depth
first compute the active-interval probes across the entire current L microdate
using the H strong data. Then evaluate H weak decisions in H chronological order.
Group the resulting dense errors for the separate width process before closing
this recursion depth. This order is valid also when the smaller recursive tasks
were processed at the preceding depth.

The nominal reference degree in a calendar interval is \(n\) times the fraction of
all colors in it. For packet selection divide by \(P_0\), and for final subcolor
selection divide again by \(P_1\). Other coordinates that are unconstrained are
summed out. Actual load bounds follow from Section~\ref{sec:3.1} even when
different packet and subcolor choices are made at each microdate. More explicitly,
any family choosing one subcolor per elementary microdate is contained in a union
of that many complete sets of the prescribed colors. Its degree and nonnegative
partner upper bound are uniform over these choices. Strata in the H calendar may
have two selections from the two channels in Section~\ref{sec:3.6}, and the H
strong and dense instances receive data from \(O(\log w)\) depths. Use a factor
\(O(w)\) in their degree references or sum the references over depths. H weak
histories at each depth need only a constant factor. We reserve an extra
polynomial saving for these sums. No reference on an H outer interval is divided
by the number of L microdates merely because the strong scores are accessed there.
The reference for an individual H weak instance is divided by the corresponding L
calendar counts.

\subsection{Updates from verified reports}\label{sec:4.2}

Each L prediction gives one of the following reports.

\begin{itemize}
\item
  A wrong strong force at \(i\) trains the strong score of \(i\) with
  \(hp_i\le-\eta\).
\item
  A wrong weak force at \((i,j)\) has \(|hp_i|\le2\). Apply the unrestricted L
  width at \(i\). A wide report trains that strong score. A narrow report trains
  the weak score \(b_{ij}\) with \(hb_{ij}\le-\theta/g\). Its history role is
  restricted as specified below.
\item
  A light abstention has a terminal from Section~\ref{sec:3.3}. A dense terminal
  at \(r=0\) is admitted directly. For a positive dense terminal apply the light L
  width. If narrow admit it to the dense ledger, otherwise use the strong score at
  \(r\). For a projection terminal apply the light width at \(r\), sending a wide
  report to strong and a narrow one to weak. Strong feedback in these width cases
  has \(hp_r\le2\). Weak feedback has \(|h b_{rj}|\le\theta\).
\end{itemize}

The dense ledger records the actual pair and index. It gives no learner update.
All forced and projection reports are sparse candidates. Only the dense candidates
need width before the last selection.

An H prediction error has an exact structural terminal. A dense terminal at zero
enters the dense ledger. At a positive dense terminal which stayed in H, admit it
to the dense ledger when the width estimate of Section~\ref{sec:3.6} is narrow.
Admission requires no score accuracy. All remaining H reports are sparse
candidates. On selected sparse candidates directly check the alternatives of
Section~\ref{sec:3.5} in the posted data. If an earlier or current significant
negative exists, train a strong score at one such stage. Otherwise require
\(hp_r\le2\), and for a projection terminal require the weak inequality too. A
wide report then trains the strong score at \(r\) and a narrow projection report
trains the weak score there. Use direct width arithmetic on projection reports,
and on wide dense reports verify the lower bound for width. An invalid report is
omitted and charged to a faulty probe. The width estimates have one-sided slack,
so a positive dense width declaration can be verified using the weaker lower
bound. Shared-site H errors are excluded by exact axis ranks. In particular every
H strong update with no significant negative is wide. All significant negatives in
both predictors are from pairs which passed the preceding \(D\) and current \(E\)
tests.

\paragraph{Selection within a microdate.}
For either predictor choose a packet containing the largest number of reports in
the microdate, settling ties by the first packet in the fixed order. Inside that
packet keep the narrow dense ledger records, and choose the subcolor containing
most remaining sparse candidates. Only these latter reports undergo the sparse
processing just described. The direct computations on sparse reports are delayed
until this selection. With \(m_d,m_s\) the counts selected, before omitting sparse
faults, the unselected and selected reports together number at most
\begin{equation}\label{eq:4.1}
  P_0 m_d+P_0P_1 m_s .
\end{equation}
Indeed the chosen packet has \(m_d\) dense records and at most \(P_1 m_s\) sparse
candidates, since each of its subcolors has at most \(m_s\) such candidates. The
other packets have at most as many reports as this packet. This argument is
pointwise and so also applies when the reports determine both selections.

Use this separately in the two H channels. A projection wide decision made after
selection cannot affect \(m_s\). No weak update under the dense-error channel is
required. Exclusions needing only an absolute bound on total faults, including
rare dither and shared-site exceptions, may instead be charged before selection.

\subsection{The training records for each test}\label{sec:4.3}

In a fixed macrodate, the \(D_i\) calibration sees earlier macrodates' dense
entries of actual index \(r\ge i\). In an era the \(E_i\) calibration sees earlier
eras of that macrodate with \(r\ge i-1\). In the projection digit \(j\) of stage
\(i\) the calibration sees actual weak training at this same digit with actual
index \(r\ge i\) in the preceding children. Each of these is a decreasing
filtration as \(i\) increases. At an L projection digit the calibration uses just
the light abstentions among the trained weak records. The estimates of signed
balance and gap on that history use \textbf{all} its trained rows, including weak
forces. H uses all its trained weak records for both. The extra layers in L have a
separate rule. Omitted records, for instance at a frozen weak coordinate, never
enter a history of this kind.

At each snapshot an indicator family preserves a repaired sublist. As the list
decreases retain previous tests, adding indicators at their first activation. A
split is generated by an indicator of the smaller side in addition to the previous
set, and a removed site by a singleton. The cumulative tests through \(i\)
therefore enforce the current family. In particular any record at stage \(r\)
really passes every earlier projection digit through every \(i\le r\) at which it
is used, even for a forced weak error whose own digit test it never reached. The
same applies to its \(E_i\) markers. Earlier markers are fixed for the whole child
interval used in the argument. These facts are needed to use successive histories
as separate systems of equations.

A strong learner receives its selected reports by periods, one instance per stage
per unrestricted block of L, or per H block. At each stage it records certain
regular births with a persistent certificate. For the light L width retain only
regular births on light abstentions. For unrestricted L width use all regular
births within its H period. For H width use the regular births within the H era.
At the start of a width block calibrate on all these specified regulars in earlier
blocks of the same parent interval. Here the widths have just one stage per
calibration and can use unweighted histories. Within a block, new regulars from
previous periods can augment the width matrix without changing its indicators. A
regular birth remains available to its width history even if the learning
procedure later retires it.

\subsection{Accounting for numerical errors on selected tasks}\label{sec:4.4}

The absolute losses in Section~\ref{sec:2.1} and the width part of
Section~\ref{sec:2.3} may be made \(N/w^A\) for arbitrarily large \(A\) after the
counts of coarse batches and the two selection factors. It suffices to make this
choice once with slack for summing over all such batches. The H dense ledger is
allowed to contain this many false narrow declarations. The later use of this
ledger distinguishes genuine narrow records for the analysis and includes a
verified repair for one auxiliary sublist. Every recorded orientation is true.

For the other loss of Section~\ref{sec:2.3} fix an H period, recursion depth,
insertion number, tree depth of the crossing search, and one of the two sparse
channels. The strong array, the scaling for this insertion and all sign
projections of Section~\ref{sec:2.2} are fixed throughout. Select only probes
belonging to the tasks ultimately selected in this sparse channel, including any
invalid sparse reports. There is at most one such probe per task at this
insertion. Each full label occurs at most once in these probes. This sublist is
contained in the selected subcolors even if an earlier bad probe was used in a
certificate for a different pair in its task. It has load \(O(d)\) for \(d\) the
nominal H-period reference divided by \(P_0P_1\), and satisfies \eqref{eq:2.3} by
Section~\ref{sec:3.1}. Medium counts across the polynomial number of coarse
batches satisfy the cap of Section~\ref{sec:2.2}. At the fixed search depth,
assign the faulty probes to the interval of the true first crossing. Every earlier
interval was truly small. The lemma bounds the bad probes on this sublist by
\(O(nd/w^{2\kappa_m})\). We did not require the conditional distribution of a
projection given the selection to be uniform.

Summing over periods, \(O(\log w)\) recursion depths, \(g\) insertion numbers,
constantly many tree depths and the two channels gives \(O(N
w^{-\kappa_m}/(P_0P_1))\) with \(a\ll\kappa_m\), using the per-depth nominal
references for this calculation. In \eqref{eq:4.1} this costs
\(O(Nw^{-\kappa_m})\). It requires no accuracy guarantee for the signs used in a
dense admission and no charge for H errors transferred as L abstentions. Those
transfers need only an actual overlap and low pair counts, which are exact. This
separation of the two error budgets is essential.

\subsection{Execution order within a wave}\label{sec:4.5}

We describe the order of execution for one wave. The state of a task consists of
its ordered list of labels, a packed decomposition and local state, the completed
recursive subproblem if any, and either no report or its first report. The terms
``start'' and ``close'' below refer to boundaries of intervals in
Section~\ref{sec:4.1}.

\begin{enumerate}
\item
  At the start of a macrodate form the \(D\) postings on its earlier histories. At
  the start of an era form \(E\) in the same way. Start a new width block by
  computing its static matrices and tests from exactly the records in
  Section~\ref{sec:11.1}. At a strong block start reset the corresponding learners
  of Section~\ref{sec:5}. At each strong period start compute width arrays using
  prior regular births, and use the last strong post, initially zero. Each of
  these actions is applied to the instance whose boundary was reached. In
  particular a reset of the L strong learners leaves the light width history
  intact.
\item
  For a new chronological child use the weighted union of completed siblings to
  form its marker histories, then expose the postings for that digit. For a new
  final leaf reset the weak states and extra layers for that leaf. At the start of
  each weak round expose the weak posts for the classes whose round starts. Thus
  the L postings for an L microdate are available before consulting the outcomes
  of its tasks. Precompute the L structures of Section~\ref{sec:3.3} for all these
  tasks. Sort or remove any tasks covered by direct exceptions.
\item
  Form all restricted decomposition trees and the recursive splits of
  Section~\ref{sec:3.4} by the small tables. Process depths from deepest to
  shallowest. At one depth all still-needed orders of the smaller sets \(S\) are
  already verified. Compute the intervals of \(R\), reporting a violated L bound
  immediately in case of an empty interval. Run the overlap insertions across all
  remaining tasks of this depth, one insertion number at a time. Form the batch of
  actual probes for that number before computing their long numerical answers.
  This is possible because the choice of a probe at insertion \(j\) uses only
  previously stored certificates and the new label's residues at their positions.
  Send low-count probes to L or to direct handling as in Section~\ref{sec:3.6}.
  For the others update the state by Section~\ref{sec:3.5}. End a reporting task
  here, omitting all its later insertions.
\item
  In this same depth start fresh H weak states, using the H chronological children
  and rounds \textbf{within this L microdate} in calendar order. H macrodate
  through strong period data remain fixed. At each H microdate compute the H
  structural data for the participating labels, then the menus for the remaining
  pairs, build the predicted paths and check them. A correct path permits merging
  with \(S\). Record a failed disjoint bound for L. For each failed H comparison
  store its exact orientation and structural terminal. Projection-terminal
  failures form the first H channel. Select packets and subcolors for that channel
  now, directly classify selected reports and put the resulting weak updates in
  the appropriate H classes. Enter strong arrivals into the current H period's
  buffer. Close any ending H weak rounds, updating their posts for the next
  rounds. At child boundaries insert completed retained records into the
  appropriate histories. The projection channel cannot create an H dense record.
\item
  Collect the failed H comparisons of dense type from this depth. Use the width
  procedure on positive indices in batches as in Section~\ref{sec:3.6}. Low-count
  transfers again go to L. Select on the remaining H dense-type failures,
  including index zero, per original H microdate. Store the admitted dense
  records. Put directly verified sparse strong arrivals in the H buffer. This
  second H channel cannot create a weak update, which permits this delayed
  operation. Sorting a task by fallback at the time of a report, or at the end of
  its batch, gives the same information used here. Its remaining recursive work is
  cancelled.
\item
  At the end of the L microdate gather the L reports across depths, determine
  their terminal data and apply the L dense width where necessary. Select and
  classify by Section~\ref{sec:4.2}. Enter retained weak records, strong arrivals
  and dense admissions. Close L weak rounds and earlier-child buffers at their
  assigned boundaries. For the extra layers update the light counts only on
  retained narrow weak records. Closed chronological children need only retain the
  records for the given digit for visits by later siblings.
\item
  Whenever a strong period ends, process all its buffered strong arrivals
  simultaneously by Section~\ref{sec:5} and retain the regular births on the
  designated width histories. These newly stored births can affect the next
  period's width. When an era or macrodate ends, its dense ledger is available for
  the corresponding subsequent histories. At coincident boundaries finish inner
  intervals first and open new outer intervals first. In the H outer buffers, all
  L subdivisions within the H period have finished before closing that period.
\end{enumerate}

The full labels and the original clock coordinates are retained as ordinary word
records. When a tiny task has values at several successive rounds, packets of
words are grouped by the clock and insertion or depth indices needed at that step.
Each actual comparison supplies at most one training record in the entire wave. In
particular no propagation step copies a selected orientation into another
terminal's learner. The duplication of a record in a weighted calibration list is
for maintenance of that list alone.

\clearpage
\part{Predictors and their error bounds}\label{part:5}

\section{A strong predictor and its positive cone}\label{sec:5}

This section specifies exactly the numerical guarantee needed from one strong
instance. Fix the reference degree \(d=n/w^{O(1)}\) of its block after both
selections, and put \(M=nd\). In \(T\) equal periods it receives new true rows of
load \(O(d/T)\) per site, with \eqref{eq:2.3} and the partner matrix domination in
Section~\ref{sec:3.1}, including on unions. In this section \(T\) denotes this
local count. Write \(U=2^{B_0}\) for a prescribed box height, with \(B_0\ge w\) a
polynomial in \(w\). Early powers in a computational bound are independent of the
last thinning \(P_1\). The powers controlling the number \(T\) of periods will
also be independent of \(P_1\).

We use the following calibration assertions, justified in
Sections~\ref{sec:6}--\ref{sec:7}. For the solver, given any decreasing sequence
of polynomially many sublists of the block, and any prescribed early inverse
polynomial loss, one can permanently delete rows of total weight at most that loss
times \(M\). Each snapshot on the remaining sites has preserved internally
expanding indicators of membership \(m=w^{O(1)}\). Adjoin unit vectors on the
removed sites to the span \(\mathcal R\). It increases as the lists decrease and
all retained rows annihilate it. On the active sites let \(G\) be the Gram divided
by \(d\), let \(R\) have the normalized indicators as columns and put
\(\Pi=RR^{\mathsf T}\). There is a thin matrix \(W\) with early polynomial rank
bound, norm at most 2 and row lengths at most \(L/\sqrt n\), where \(L\) is early
polynomial, with
\begin{equation}\label{eq:5.1}
  A=G+\Pi+WW^{\mathsf T}\succeq a_0 I,\qquad a_0^{-1}=w^{O(1)}.
\end{equation}
The cost is \(M\) times an early polynomial plus \(n^{2-c}w^{O(1)}\) for fixed
\(c>0\). For the analytical motion estimate we use the same conclusion without the
row length bound. There the rank and coercivity powers must be chosen before the
length \(T\) of the sequence. The total support of generators adjoined over a
decreasing sequence is \(O(nw^3)\). In both uses the raw same-sign partner cap
normalized by \(d\) is \(\mu/n\) for a possibly late polynomial \(\mu\). The error
\(\xi\) in the mixed bound of Section~\ref{sec:3.1} is smaller than every inverse
polynomial in \(w\).

The algorithm posts the preceding period's final answer \(p^{\rm old}\), starting
at zero. Every received row is of one of two types, a negative with \(hp^{\rm
old}\le-\eta\), or a wide row with \(hp^{\rm old}\le2\). We may take
\(0<\eta\le1/2\). The new post, formed after receipt, is denoted by \(p\). All
posts are dyadic, of magnitude at most \(n^{O(1)}U\) and with \(O(w)\) fractional
bits. Designate some rows as regular at birth.

\begin{proposition}[Guarantees of the strong predictor]\label{prop:strong}
For any prescribed inverse polynomial \(\epsilon>0\), the strong predictor has the
following guarantees.

\begin{enumerate}
\item
  At every prefix and for every \(q\) with \(\|q\|_\infty\le U\) and \(hq\ge0\) on
  \textbf{all} rows received through that prefix, the sum of \(hq\) on the regular
  births is at most \(CM\), with \(C\) absolute up to fixed degree factors. A
  later retirement does not invalidate this bound.
\item
  If \(W_*\) is the number of regular wide births, the total number of reports
  delivered to this learner is at most \(O((W_*+\epsilon M)/\eta)\).
\end{enumerate}
\end{proposition}

We prove the claims with \(T\) sufficiently large polynomial after
\(B_0,\epsilon^{-1},\eta^{-1}\). The algorithm obtains the orientation of each row
from \(\one\) and the tie rule.

\subsection{The payoff identity}\label{sec:5.1}

Choose a large power of two \(A_0\gg\epsilon^{-1}\), put \(c_0=1/(128 A_0)\), and
define \(\phi(v)=c_0v^2/2\) for \(|v|\le2A_0\), extended by its two tangents
outside. Its dual lines for \(-\phi\) have slopes \(-d'\), \(|d'|\le2c_0 A_0\),
and intercepts \(J(d')=d'^2/(2c_0)\). A live old row has a fixed dyadic scale
\(\lambda\ge1\) and stored \(d_h\) with \(|d_h|\le c_0 A_0\). Use a different cap
\(m_h\in[0,1]\) for each new row, dyadic. With \(f=hp,\ v=hp/\lambda\), the
concave objective is
\[
  \sum_{\rm new} H_{m_h}(f)+
 \sum_{\rm live\ old}\left(d_h v-\phi(v)\right),
 \qquad H_m(f)=\min_{j\ge0}\left(2^{-j}m f+4j\right).
\]
The first breakpoint is \(8/m\). A polynomial number of lines covers the whole
range to be used, including arguments doubled for estimates below. The zero cap is
allowed as deletion.

For each solve we obtain a primal point and convex mixtures of supporting lines,
with slopes \(g\) on new terms, \((d_h-d'_h)/\lambda\) on old terms as
coefficients of \(hp\). Let \(\Delta_h\ge0\) be the gap between the chosen upper
affine function and that entry of the objective at \(p\). For old terms replace
the averaged intercept by \(J\) of the averaged dual variable, which only lowers
the upper bound. With
\[
  b=\sum_{\rm new}g h+\sum_{\rm old}(d_h-d'_h)h/\lambda
\]
the required inequalities are
\begin{equation}\label{eq:5.2}
  \sum_h\Delta_h\le\delta M,\qquad b(q-p)\le\delta M
\end{equation}
for the test points described in Section~\ref{sec:5.2}, including zero. We choose
\(\delta\) sufficiently small after \(T\).

On new terms \(0\le g\le m\). For \(f<0\), \(mf\le gf\le mf+\Delta_h\). For
\(f\ge0\), comparison with \(f/2\) gives \(gf\le16+2\Delta_h\) since
\(H_m(f)-H_m(f/2)\le8\). If \(mf\le4\), comparison with \(f+4/m\) gives \(g\ge
m(1-\Delta_h/4)\). For \(4<mf\le8\) the same comparison gives \(g\ge
m(1/2-\Delta_h/4)\). For \(mf>8\), comparison with \(2f\) gives
\(gf\ge4-\Delta_h\). On old terms the following identity holds exactly:
\begin{equation}\label{eq:5.3}
  (d_h-d'_h)v=J(d_h)-J(d'_h)-D_h+\Delta_h,\qquad
 D_h=\phi(v)-d_hv+J(d_h)\ \ge0 .
\end{equation}
Inside the quadratic region \(D_h=c_0(v-d_h/c_0)^2/2\). Outside, \(D_h\ge c_0
A_0^2/2\) and it grows at least linearly with absolute slope \(c_0 A_0\) in
\(|v|\). Testing zero and using \(J(d_h)=O(A_0)\) gives
\begin{equation}\label{eq:5.4}
  \sum_{\rm new}m_h(-f)_+ + \sum_{\rm old}(D_h+|v|)
       \le C A_0 M,\qquad bq\le C A_0 M
\end{equation}
for every tested \(q\). These are crude single-solve bounds. Telescoping
\eqref{eq:5.3} gives a stronger bound over the dates.

\subsection{Doubling the box}\label{sec:5.2}

At each period solve successively for radii \(U_r=2^r,\ 0\le r\le B_0\). The old
list and its stored parameters do not change within this continuation, except for
permanent deletions. At radius \(U_r\) test zero, the preceding radius's answer if
one exists, and all vectors \(q\) of sup norm at most \(U_r\) with \(hq\ge0\) on
all rows to date. The preceding radius's answer differs from the preceding
period's post. Only final-radius updates enter the persistent certificate.

Start new caps at 1. Choose a dyadic power \(F_0\) sufficiently large after
\(T,A_0,B_0\) and desired losses. After each solve mark new rows with
\(\Delta_h>1/10\) or with \(m_h<1\) and \(g>m_h/10\). A mark is permanent. At the
next radius a marked row receives cap at most \(g\), rounded down to a dyadic
power, possibly zero. An unmarked one receives the lesser of 1 and the dyadic
power immediately at or below \(F_0g\). An unmarked row at a cap below 1
necessarily has \(mf>8\). All unmarked rows with \(f\le4\) have cap 1 and
\(g\ge.975\). Every unmarked row with \(f>4\) has \(gf>1\).

The number newly marked at a solve is \(O((\delta+A_0/F_0)M)\). Only the second
marking criterion needs proof. If such a loss is new, the previous slope was in
\([m_h/F_0,2m_h/F_0]\). The preceding radius value \(f_-\) was positive and \(g_-
f_-\ge1\) since \(g_-<2/F_0\). Thus \(g f_-\ge F_0/20\). Testing the preceding
radius answer in \eqref{eq:5.4} gives \(\sum_{\rm new} g f_-\le C A_0 M\) since
the old scaled absolute terms were bounded there. Negative new terms here cost at
most \(C A_0 M\) in total. For preceding unmarked negative values this follows
from cap 1, and for preceding marked ones from \(g\le g_-\le m_-\). This proves
the count.

Use the following induction for constructing the solves. On the old prefix every
live row has persistent weight at least a constant divided by \(\lambda\), and the
weighted sum on the positive cone is at most \(CM\). This is true initially and
proved for each completed period below. Thus on current positive test vectors
\(\sum_{\rm old} hq/\lambda\le CM\). Also
\[
  \sum_{\rm new} m_h hq\le C F_0 A_0 M .
\]
This is immediate at radius 1. At a later radius test \(q/2\) at the preceding
solve, bound its old terms by the induction and use \(m_h\le F_0g_-\). Deletions
only remove nonnegative terms. Therefore, defining dyadic scales
\[
  l_h=\min(U_r,\lambda)\ \text{on old rows},\qquad
 l_h=\min(U_r,1/m_h)\ \text{on new rows},
\]
we have \(\sum_h|hq|/l_h\le C F_0 A_0 M\). Clamping an inverse scale to \(1/U_r\)
adds at most 4 per row. Objective slopes in \(hp/l_h\) have magnitude at most 1.
At each solve allow the calibrated permanent deletions of Section~\ref{sec:5.4} at
a budget so small that over \(T(B_0+1)\) solves their number is at most \(\epsilon
M/100\). This includes deletions on live old terms. Past persistent weights on
those terms stay unchanged.

\subsection{New rows, retirements and cumulative weights}\label{sec:5.3}

At final radius keep all new slopes in the persistent sum, even on marked rows,
except deleted terms. On unmarked rows with \(f\ge-4\) take \(\lambda\) the least
dyadic power at least \(\max(1,|f|)\), and store \(d_h=c_0 f/\lambda\). The row is
live. Designate it regular exactly when \(|f|\le4\). Other new rows receive no
future updates. For old terms accumulate \((d_h-d'_h)/\lambda\) and replace
\(d_h\) by \(d'_h\), retiring the row if \(|d'_h|>c_0 A_0\) or \(|v|\ge A_0\). A
cumulative weight is the birth slope plus the telescoped change of the stored
variable divided by \(\lambda\). It is nonnegative, bounded below by a positive
constant times \(1/\lambda\) on rows ever made live, and at least .7 on regular
births forever, including after retirement or deletion.

Sum \eqref{eq:5.2} at the final radii over any prefix of periods. Every positive
test for the prefix is a valid test at each of those solves. The old \(J\) terms
telescope in \eqref{eq:5.3}, leaving at most \(c_0/2\) per live birth as initial
cost. Every final or retired \(J\) enters with a favorable sign. Thus
\begin{equation}\label{eq:5.5}
  \sum a_h hq\le C M,\qquad
 \sum_{\rm births} gf\ge -O((1/A_0+T\delta)M),\qquad
 \sum_{\rm old\ updates} D_h+\sum_{\rm terminal}J(d'_h)\le CM.
\end{equation}
Here use \(T\delta\le1\), the new upper bounds, and zero as an admissible test for
the last two estimates. This closes the induction and proves conclusion 1.

A retirement costs \(\Omega(A_0)\) in \(J(d'_h)\), \(D_h\), or the Fenchel gap.
Indeed if \(|v|\ge A_0\) and \(|d'_h|<c_0 A_0/2\), the gap in the upper line of
\(-\phi\) is at least \(c_0 A_0^2/8\). There are \(O(M/A_0)\) retirements. For
surviving old rows at consecutive periods,
\begin{equation}\label{eq:5.6}
  \sum \bigl(h(p-p^{\rm old})/\lambda\bigr)^2
                         \le C A_0 M
\end{equation}
over the whole block. Compare \(v\) with the old \(d_h/c_0\) by \eqref{eq:5.3},
and the latter with the preceding \(v\) by that solve's Fenchel gap in the
quadratic range. The discrepancy is zero at birth. The estimate uses the actual
rounded consecutive posts.

\subsection{Constructing a domain with bounded local gradients}\label{sec:5.4}

We first prove two estimates on a calibrated snapshot. All polynomial bounds in
this subsection are early. For distinct expanding parts \(S,T\), putting \(C\) for
the normalized symmetric partner matrix, we have
\[
  |S\cap T|\le K\,1_S^{\mathsf T} C1_T,\qquad K=O(1/\alpha)
\]
where expansion is \(\alpha d\). Indeed a crossing of the intersection within one
part has the two exterior sites of the two parts as partners. If the intersection
exceeds both differences, expansion on the two differences and mixed domination
contradict small part sizes and \(\xi\ll\alpha\), unless the parts coincide.
Otherwise apply expansion to the intersection in the appropriate part. Remove
duplicate indicators.

Put \(E=R^{\mathsf T}R-I\), with zero diagonal. It is nonnegative, bounded in
operator norm and in the weighted sup norm \(\max_S |b_S|/\sqrt{|S|}\) by \(m+1\),
and \(E\le K R^{\mathsf T}C R\) entrywise. The raw bound yields
\[
  \|E e_S\|_2\le K\mu\sqrt{m|S|/n}.
\]
Crucially \(\|E^2e_S\|\le w^{O(1)}\sqrt{|S|/n}\) with an early exponent. For \(v=E
e_S\) use \(\|Rv\|_1\le(m+1)\sqrt{|S|}\) and \(\|Rv\|_2\le K\mu m\sqrt{|S|/n}\).
Against \(R|x'|\) for any unit \(x'\), the mixed bound absorbs \(\mu\) in the
error since \(\mu\xi\) is negligible.

If \(At=b\), then \((I+E)R^{\mathsf T}t=R^{\mathsf T}(b-WW^{\mathsf T}t)=c'\)
since \(GR=0\). We have \(\|t\|_2\le\sqrt{2n}\|b\|_\infty/a_0\). Use the row bound
on \(W\), followed by
\[
  R^{\mathsf T}t=c'-Ec'+E^2R^{\mathsf T}t.
\]
This bounds the weighted sup norm of \(R^{\mathsf T}t\), hence all part means,
\(\|\Pi t\|_\infty\) and \(\|Gt\|_\infty\) by early polynomial multiples of
\(\|b\|_\infty\).

For \(m'\ge2m\) dyadic and early polynomial \(J\), the map \(P=I-(I-\Pi/m')^J\)
takes values in the marker span and has both \(1\)- and \(\infty\)-operator norms
bounded by early polynomials. To see this, write \(P=R g(I+E)R^{\mathsf T}\) with
\(g(s)=(1-(1-s/m')^J)/s,\ g(0)=J/m'\). The scalar geometric sum bounds the second
derivative on \([0,m]\) by \(O(J^3)\). Taylor expansion at 1 gives
\(g(I+E)=g(1)I+g'(1)E+E^2 B\) with \(\|B\|\le O(J^3)\). Use the row bound for
\(E^2\) for inputs of bounded sup norm, then symmetry. On removed sites take \(P\)
to be the identity and set all nonmarker columns there to zero.

\subsubsection*{An inverse bound independent of the final sampling factor}

We claim \(\|A^{-1}\|_{\infty\to\infty}\le w^{O(1)}\), hence the same in 1-norm.
Suppose \(\|z\|_\infty=1\) and \(\|Az\|_\infty\) is an arbitrarily small early
inverse power. Then \(\|Gz\|_\infty,\|z\|_2/\sqrt n\) and all absolute part means
are bounded by an arbitrarily small early inverse power \(\tau\) by the preceding
calculation. Restricting to a part and using the internal Laplacian as in
Section~\ref{sec:2.2} gives
\begin{equation}\label{eq:5.7}
  \sum_{i\in S}|z_i|\le L_1(\tau |S|+1_S^{\mathsf T} C|z|),
\end{equation}
where \(L_1=w^{O(1)}\). The symmetric lazy walk needs \(O(w/\alpha^2)\) steps for
the mean-zero 1-norm contraction here.

Write \(A(s)=\{|z_i|\ge s\}\). Choose small inverse powers \(\chi,\gamma_0\) with
\(m\chi\ll a_0,\ w\gamma_0\ll a_0,\ L_1\gamma_0\ll\chi\), then a polynomial
\(J_0\gg w/(\gamma_0 a_0)\), \(b_0=1/(4J_0)\). Take an early \(\sigma\)
sufficiently small versus \(\gamma_0,b_0,1/J_0\), and \(\rho=\sigma/(1+\mu)\). The
choice of \(\tau\) can be made last independently of \(\mu\). We find \(s\ge
b_0/(10w)\) with
\[
  |A(s-8\gamma_0s)\setminus A(s)|\le O(w\gamma_0)|A(s)|.
\]
Charge rows with an active site in \(A(s)\) having a partner in \(A(\gamma_0s)\),
or with two same-sign sites both in \(A(\gamma_0s)\) of summed absolute magnitudes
at least \(s-3\gamma_0s\). The required normalized charge is at most \(\gamma_0^2
s |A(s)|\).

If \(|A(b_0)|\le\rho n\), use levels \(jb_0,\ j=1,\ldots,J_0\) and increase \(q'\)
to first contact with \(2\rho n 2^{-q'j/J_0}\). Since the last level is nonempty,
\(q'=O(w)\), and at contact \(j\ge J_0/q'\), so \(\gamma_0 j\gg1\). The strip
estimate follows by the barrier ratio. For charged pairs the positive levels
capped at \(j\) sum to at least \(j-3\gamma_0j-2\). The raw bound and barrier
products give cost \(O(J_0^2\sigma)|A(s)|\), as required for small \(\sigma\).
Also \(\|C|z|\|_\infty\le O(b_0+\sigma)\), which is as small a multiple of
\(\gamma_0 s\) as needed by increasing \(J_0\) and decreasing \(\sigma\). No part
can meet \(A(s)\) in a fraction \(\chi\) by \eqref{eq:5.7}.

Otherwise take \(t=b_0/4^i\) for \(0\le i\le\lfloor\log_4 w\rfloor\). For some
\(t\), \(|A(t/4)|\le w |A(t)|\), since \(w^{1+\lfloor\log_4 w\rfloor}>2/\rho\) for
every fixed polynomial \(\mu\) for large \(n\). Disjoint strips on \([.75t,t]\)
give the claimed estimate at some \(s\), with \(|A(s)|\ge\rho n\) and
\(|A(.4s)|\le w |A(s)|\). Every charged pair has a site in \(A(.4s)\). Mixed
domination gives normalized charge at most
\[
  O\left(w\tau^2/(\gamma_0s)^2+\xi\sqrt{2w/\rho}\right)|A(s)|.
\]
For parts meeting \(A(s)\) in at least \(\chi\) of their size, put \(H\) equal to
the sum of their sizes. Summing \eqref{eq:5.7}, separating out \(A(\gamma_0s)\),
gives
\[
  s\chi H\le L_1\left(O(\tau+\gamma_0s)H+
 O(m)\left(\tau^2 H/(\gamma_0s)^2+\xi\sqrt{2nH}\right)\right).
\]
Absorb the \(H\) terms and square. This gives \(H\ll a_0|A(s)|\) with any required
constant.

In either case put \(y=\operatorname{sgn}(z)1_{A(s)}\). Then \(y^{\mathsf T}\Pi
y\le m\chi |A(s)|+H\), and \(\|W^{\mathsf T}y\|^2\le L^2\tau^2|A(s)|/s^2\). On an
uncharged row with two active opposite occurrences, either \(hy=0\) or
\((hy)(hz)\ge s\). With one active occurrence the product is at least
\(-2\gamma_0s\), and at least \(2\gamma_0s\) unless a strip site occurs. For this,
if both opposites reach \(\gamma_0s\), their absolute values sum to less than
\(s-3\gamma_0s\), and otherwise use the larger one's distance below \(s\). Charged
rows cost at most a constant per occurrence. Testing \(y^{\mathsf T}Gz\) gives
\[
  y^{\mathsf T}Gy\le O\left(\frac{\tau+\gamma_0^2s}{\gamma_0s}+w\gamma_0\right)|A(s)|.
\]
The resulting sum contradicts \eqref{eq:5.1}. All constants just used can be
chosen in the indicated order, so the inverse bound follows.

\subsubsection*{Nested scales}

For the present solve let \(U_r=2^r\). Apply the computational calibration to the
decreasing thresholds \(l_h\le2^j,\ j=r,r-1,\ldots,0\). A row removed during
calibration is dropped permanently from the solve and from future updates. Merely
exceeding a lower threshold does not drop a row from the solve. Denote the
resulting spans by \(\mathcal R_j\), with \(\mathcal R_j\subseteq\mathcal
R_{j-1}\). Every final surviving row with \(l_h\le2^j\) kills \(\mathcal R_j\).
Let \(b_j\) be the orthogonal projection of a test \(q\) to this span. For each
threshold, with the matrices of that snapshot,
\[
  q=b_j+Y_j a_j+2^j u_j,\qquad
 Y_j=A_j^{-1}W_j,\quad a_j=W_j^{\mathsf T}(q-b_j),\quad
 u_j=2^{-j} A_j^{-1}G_j q .
\]
Indeed \(G_j b_j=0\) and \(\Pi_j(q-b_j)=0\). On removed coordinates only \(b_j\)
contributes. By Section~\ref{sec:5.2} and the inverse estimate, \(\|u_j\|_1\le n
w^{O(1)}\), since \(\|G_j q\|_1\le4d^{-1}\sum_{l_h\le2^j}|hq|\).

The residual \((I-P_j)v\) of any \(v\in\mathcal R_j\) with \(\|v\|\le 10\sqrt n
U_r\) is represented, to precision \(2^{-C(B_0+w)}\), by an early polynomial
number of known columns, with coefficients of early polynomial bit height in
magnitude. For \(v'=(I-P_j)v\) repeatedly use
\[
  v'=Y_j W_j^{\mathsf T}v'+A_j^{-1}\Pi_j v'
\]
and the same identity on \(\Pi_j^k v'\). These vectors are in the kernel of
\(G_j\) and zero on removed sites. The columns needed are \(A_j^{-k}Y_j,\ 0\le
k<t\), with \(t\) sufficiently large proportional to \(C(B_0+w)\). The remainder
\(A_j^{-t}\Pi_j^t v'\) has norm bounded by
\[
  \|v\|\max_{0\le s\le m}(s/a_0)^t(1-s/m')^J\le 2^{-t}\|v\|
\]
as soon as \(J\ge 2m't/a_0\). This uses the operator norm of \(A_j^{-1}\) alone,
without a commutativity assertion.

Telescope
\[
  q-b_r=q-b_0+\sum_{j=1}^r(b_{j-1}-b_j).
\]
Each difference \(v_j=b_{j-1}-b_j\in\mathcal R_{j-1}\) equals
\[
  P_{j-1}(Y_j a_j-Y_{j-1}a_{j-1})+(I-P_{j-1})v_j
      +2^j P_{j-1}(u_j-u_{j-1}/2).
\]
Thus in evaluating the objective on all retained rows we have an approximate
representation of every positive test point by a global linear combination of
polynomially many known columns, plus local variables with map
\begin{equation}\label{eq:5.8}
  u'_0+\sum_{j=1}^r 2^jP_{j-1}u'_j,\qquad
                 \sum_j\|u'_j\|_1\le n L_0
\end{equation}
for an early polynomial \(L_0\). For the local variables, an arbitrary linear
combination \(\sum c_h hp/l_h\), \(|c_h|\le1\), has gradient of sup norm at most
\(d w^{O(1)}\). In block \(j\) the rows of smaller scales are killed exactly and
the others have \(2^j/l_h\le1\). Use the operator bound on \(P_{j-1}\).

All global columns can be computed to the stated accuracy by a polynomial number
of sparse products. For \(A^{-1}\) use geometric iteration with a step at most the
reciprocal of a polynomial bound on \(\|A\|\) and \eqref{eq:5.1}. The products of
marker projections can use exact rational weights \(1/|S|\) rounded to a common
fine dyadic grid, taking the same rounded coefficient on an entire indicator. Each
resulting \(\Pi\) still takes values in the required span, so the local
cancellations remain exact. Repeated powers and all the bounds tolerate rounding
to \(2^{-w^{C'}}\) with a sufficiently large early \(C'\). More explicitly every
intermediate operator norm and coefficient is at most \(2^{w^{O(1)}}\), the number
of factors per product is polynomial, and sums have at most polynomial-in-\(n\)
terms per step. The telescoping difference of products gives absolute error at
most \(2^{-C(B_0+w)}\) with the indicated precision, also in the 1- and sup-norm
bounds. The full local map and its transpose use sparse passes over incidences and
marker memberships.

Bound the global coefficients by a box of radius \(2^{w^{C''}}\) containing the
representations just obtained. Also bound the sup norm of the \textbf{combined}
global site contribution by \(n^4U_r\), which is ample since \(q-b_r\) has norm
\(O(\sqrt n U_r)\) and \eqref{eq:5.8} contributes at most \(n w^{O(1)}U_r\) in sup
norm. Add a separate variable of absolute value at most 1 on the previous radius's
answer. This represents the additional test in \eqref{eq:5.2}. Its contribution is
outside the combined cap. The resulting posts have magnitude at most \(4n^4U_r\)
by geometric summation over radii. The local domain is a fixed 1-ball after
scaling, independent of the global polytope \(Z\). Its presence is the reason no
high-dimensional linear program is necessary.

\subsection{Solving to the stated accuracy}\label{sec:5.5}

For a fixed global point \(z\in Z\) maximize the concave objective over
\eqref{eq:5.8} by multiplicative weights on the signed coordinate directions and
zero, scaled by \(nL_0\). At each trial use an active affine line for each new
term, and the tangent from \(d'=\operatorname{clip}(c_0 v,\pm2c_0 A_0)\) for each
old one. These upper bounds are tight at the trial. The gradient bound just proved
allows rewards on the unscaled directions to be divided by \(D_1=d w^{O(1)}\) into
\([-1,1]\). Take a small dyadic \(\zeta\) and multiply weights by \(1+\zeta\)
times the signed reward in the sense \(w_i\gets w_i(1+\zeta r_i)\). The elementary
log inequalities give average regret at most \(2\zeta+O(w/(\zeta T'))\) for \(T'\)
iterations. Choose \(\zeta\) small and \(T'\) a sufficiently large dyadic
polynomial so the unscaled objective loss is at most \(\delta M/100\), since \(D_1
nL_0=M w^{O(1)}\). Probabilities may be rounded down to mesh \(n^{-20}\),
assigning remaining mass to zero. Use a common dyadic rounding on the rewards with
negligible loss. Products of polynomially many dyadic factors require polynomially
many bits.

Average the trial affine majorants. Maximizing over the local ball adds a known
constant, independent of the global variables. The resulting affine function
\(\ell_z\) upper bounds the optimal local value at every global point and
satisfies \(\ell_z(z)\le V_z+\delta M/100\) for the best primal trial \(V_z\).
This follows by comparing the best fixed local choice to the sequence of trials in
the regret inequality.

Run central-cut ellipsoids on the global variables. An outside point gives a
violated inequality of \(Z\), found by a scan of the thin columns. At a feasible
center save the primal and \(\ell_z\) and retain the halfspace
\(\ell_z(z')\ge\ell_z(z)\). A constant plane ends the procedure directly.
Otherwise after polynomially many cuts one has, with \(V\) the best saved trial,
\begin{equation}\label{eq:5.9}
  \max_{z'\in Z'}\min_{\rm saved}\ell_z(z')
                         \le V+\delta M/10.
\end{equation}
Here \(Z'\) contains just the initial coefficient box, the extra scalar box and
the \textbf{queried} inequalities of \(Z\). To justify this version, the initial
ellipsoid encloses the coefficient box. Both polytopes contain a ball about zero
of radius \(2^{-w^{O(1)}}\) by their explicit bounds. If a point in \(Z'\)
violates \eqref{eq:5.9}, contract it a fraction \(2^{-w^{O(1)}}\) toward zero.
Since all plane norms have logarithms polynomially bounded, a ball of radius
\(2^{-w^{O(1)}}\) around the result meets every retained condition with slack,
contradicting the volume bound. If no feasible center was seen, the inner ball
itself gives the contradiction. Only polynomially many planes and inequalities are
needed in \eqref{eq:5.9}. Ordinary rational linear programming duality gives
convex weights on the saved planes with that upper bound on \(Z'\), computable in
polynomial bit time in their description. Taking the same mixture of all
corresponding row lines and the best primal gives \eqref{eq:5.2}, with room for
rounding and the approximate representation of tests. This use of the queried
constraints avoids applying a generic polynomial-time LP to a list of \(n\)
inequalities.

For precision in the cutting procedure, pad the dimension \(k\) to at least two.
In normalized coordinates the central half-ball enclosure has center \(1/(k+1)\)
along the retained normal and radii \(k/(k+1)\) longitudinally and
\(k/\sqrt{k^2-1}\) transversely, by substitution. Its volume log factor is at most
\(-1/(2(k+1))\). Every shape update changes eigenvalue bounds by at most a factor
four with slack for rounding. For a prescribed polynomial number of steps the logs
of the radii and the magnitudes of centers are thus polynomially bounded. Centers
and shapes may be rounded after each step to an absolute mesh much smaller than
the least possible squared radius times \(1/(100k^4)\), adding \(k\) last units on
the diagonal for the shape and inflating radii by \(1+.01/k^2\). The triangle
inequality in the ellipsoid metric gives containment and the log decrease is still
at least \(.1/k\). The update needs only rational operations and an inverse square
root evaluated by bisection. A nonzero normal is a dyadic vector of polynomial bit
length. The polynomial iteration bound uses the a priori plane \textbf{magnitudes}
from the objective slopes, coefficient bounds and columns, independently of the
finer numerical precision used for centers. Evaluations at the rounded centers can
be exact on dyadic grids. Thus there is no circular precision demand.

Round final plane mixture weights on a sufficiently fine dyadic mesh correcting
their sum, keeping all weights nonnegative. Recompute the dual intercepts on old
terms as specified above. Round stored \(d'\) inside its allowed interval to mesh
\(2^{-C(B_0+w)}\) for large fixed \(C\). Round the physical posts to mesh
\(n^{-C}\) using dyadic denominators. Bounds on slopes, box magnitudes and degree
leave ample slack in \eqref{eq:5.2}. A marked cap can be set to zero once its
preceding slope is at most \(n^{-20}/U\). For unmarked caps the lower bounds on
\(gf\) or \(g\) ensure polynomial bit length directly. These conventions keep all
persistent numerical objects of polynomial bit length, and the actual scores to
\(B_0+O(w)\) bits. All passes over rows are multiplied by early polynomial factors
only.

\subsection{Counting large changes at birth}\label{sec:5.6}

Exclude marked, deleted and ever-retired rows, which cost \(O(\epsilon M)\) by
choosing \(A_0\), then \(T\), then \(\delta\) small and \(F_0\) large with slack
for \(T(B_0+1)\) solves. Consider the remaining live births with
\begin{equation}\label{eq:5.10}
  |h(p-p^{\rm old})|/\lambda\ge \eta/16.
\end{equation}
We prove their number is \(O(\epsilon M)\). Otherwise, since there are
\(O(B_0+w)\) dyadic scales, one fixed scale supplies more than \(\nu_0 M\) such
births with \(\nu_0\) a constant times \(\epsilon/(B_0+w)\). Let \(H_t\) be this
set of rows at period \(t\), \(Z_t=(p-p^{\rm old})/\lambda\) the corresponding
movement. Equation \eqref{eq:5.6} bounds
\[
  E_t=\sum_{s<t}\sum_{h\in H_s}|hZ_t|^2,\qquad \sum_t E_t\le C A_0 M .
\]

Apply the analytical calibration of \eqref{eq:5.1} to decreasing prefixes of these
sets from the full list down to empty, with total loss at most \(\nu_0 M/100\) and
rank bound \(k\) chosen before \(T\). Split the progression of prefix lengths into
consecutive intervals so that additions to the indicator spans within one interval
cost at most \(c_1\nu_0 n\) in support. Treat jumps larger than this separately,
and use greedy maximal intervals for the rest. There are \(O(w^3/\nu_0)\)
intervals and exceptional jumps. In chronological order take, for each interval,
the Gram \(G\) and indicator span at the prefix immediately before it, thus with
the fewest rows. In the reverse progression these markers include all those needed
in the interval, plus the indicated additions. Drop rows deleted at their own
prefix, all rows of exceptional jumps, and rows meeting the union of the added
supports in their interval. The load bound \(O(d/T)\) per period makes total loss
less than \(\nu_0 M/2\) for small \(c_1\) and large \(T\). Every other row in the
interval kills this fixed span \(\mathcal R\).

On \(\mathcal R^\perp\) project onto the eigenvalues of \(G\) below \(a_0/2\). The
projection \(P\) has rank at most \(k\) by \eqref{eq:5.1}. For \(z_t\) the
projection of \(Z_t\) onto \(\mathcal R^\perp\),
\[
  \|(I-P)z_t\|^2\le 2E_t/(a_0 d).
\]
On the range of \(P\) maintain \(\Lambda=2^{-4B_0} n^{-100}I\) plus the
unnormalized projected Gram of earlier remaining rows of this interval. Then
\[
  (Pz_t)^{\mathsf T}\Lambda(Pz_t)\le C E_t/a_0+o(n^{-10}).
\]
Indeed use the preceding inequality, the degree bound on the remaining rows and
the magnitude bound on the posts. At a period with determinant growth at most
\(1+\beta\) after adding that period's rows, their projected Gram is at most
\(\beta\Lambda\) by the determinant lemma. Their unprojected squared evaluations
against \(Z_t\) are consequently at most
\[
  O((\beta+1/T)E_t/a_0)+o(n^{-10}),
\]
using the current period's degree bound on the complement. Every row costs
\((\eta/16)^2\) by \eqref{eq:5.10}. In each interval there are
\(O(k(B_0+w)/\beta)\) periods with larger growth, by the initial determinant and
the total Gram norm bound. Choose inverse polynomial \(\beta\) small, then \(T\)
large enough to make the two contributions together below \(\nu_0 M/2\). This is
the desired contradiction.

On the remaining births, a value \(f>4\) would imply \eqref{eq:5.10} since
\(hp^{\rm old}\le2\) and \(\lambda<2f\). A birth \(f<-4\) contributes at most
\(-3\) to \(gf\). All others are regular. A negative arrival among them has
\(f\le-\eta+4\eta/16\) and \(gf\le-\eta/2\). The only uncharged positive
contributions are therefore from regular wide births and exceptional rows. Their
upper bounds sum to \(O(W_*+\epsilon M)\), using the Fenchel gap budget. The lower
bound in \eqref{eq:5.5} proves conclusion 2. All arguments in this section hold
independently for each predictor and stage.

\section{Calibration with unrestricted opposite multiplicities}\label{sec:6}

We specify the imported numerical results closely. Section numbers in citations
of~\cite{yin} refer to version~2. In particular~\cite[\S\S4--8]{yin} concern
deterministic operations on a supplied system of rows. We do not invoke the
admission primitive of~\cite[\S4.1]{yin} that sorts true gaps. The decreasing
lists here are given by calendar indices, observed terminals or known digital
scales. We use the numerical subroutines in those sections and give the changes
required for our parameters. Sections~\ref{sec:6} and~\ref{sec:7} concern two
different regimes.

\subsection{Statement and normalizations}\label{sec:6.1}

Consider rows with four signed occurrences, distinct partners at each sign. A site
occurring on both sides gives two occurrences. Integer weights mean repetitions.
Write \(D\) for a degree bound, padding by a constant so that \(D\) is dyadic. It
is comparable to the reference degree. We allow \(D\ge n^{1-\gamma-o(1)}\), using
a sufficiently small fixed \(\gamma>0\). Put \(M=nD\). Let \(C\) count both
directions of partners divided by \(D\). We assume that the following bounds hold
on all sublists.
\begin{equation}\label{eq:6.1}
  0\le C\le J+E\ \text{entrywise},\quad 0\le J_{ij}\le C_0/n,\quad
 \|E\|\le \xi\le n^{-c},\quad C_{ij}\le\mu/n,\quad \mu\le n^{\gamma+o(1)}.
\end{equation}
The error matrix may be signed. A common dominator for all sublists is used. The
constants \(C_0,c>0\) are fixed. Take \(\gamma\ll c\). These assumptions hold on
the weighted calendars by Section~\ref{sec:4.1}. In the few analytical uses with
different weights a common rescaling or replication is allowed, since the degree
and all normalized inequalities are unchanged.

Given an inverse power \(\epsilon\) and a size cap \(n/Q\) (with \(Q\) a
prescribed polynomial), the decreasing lists admit the following calibration. The
algorithm may enlarge \(Q\). Its total additional deletion cost over the whole
filtration is \(\epsilon M\), with deletions permanent. There is a family of
distinct nonempty parts of membership \(m=O(w^2)\) per active site, each of size
at most \(n/Q\). On every surviving row, a part is either absent or occurs once on
each side. Each part has internal undirected expansion at least \(\alpha D\),
\(\alpha^{-1}\) polynomial, measured on the smaller side of each cut. Inactive
sites are singleton tests and there are no rows incident to them. Isolated active
singletons can also be parts. New roots, smaller split sides and removed
singletons give cumulative generators of total support \(O(nw^3)\) and membership
\(O(w^3)\) over the whole lifetime. An empty list may use singleton tests
everywhere.

With \(F\) the surviving list, \(G=F^{\mathsf T}F/D\) and \(\Pi\) the sum of the
normalized part projections, the conclusion \eqref{eq:5.1} holds on the active
coordinates with the following options.

\begin{itemize}
\item
  The analytical option has rank, inverse expansion and inverse coercivity
  polynomial powers fixed before the polynomial number of snapshots. No row bound
  on \(W\) is required.
\item
  The computational option has cost \((M+n^{2-\sigma})w^{O(1)}\) for some fixed
  \(\sigma>10\gamma\). The exponent on \(M\) may depend on the number of snapshots
  and on the requested accuracies, independently of the final thinning factor in
  \(D\). When requested by Section~\ref{sec:5} it also gives the bound on row
  lengths of \(W\) with this same dependence.
\item
  For the indicator applications we can request \eqref{eq:5.1} without a row bound
  and, \textbf{on the same repaired list}, the following unsigned estimate with
  powers fixed \textbf{before} the number of snapshots. Write \(v_F(B)\) for the
  weighted count of rows with \(f1_B\ne0\). For \(|B|\le n/K_0\), meeting every
  part and every inactive singleton in at most .8 of that test,
\[
  v_F(B)\ge \alpha' D |B|.\tag{U}\label{eq:U}
\]
Here \(K_0,1/\alpha'\) are polynomials. This option still has the preceding
computational cost. The distinction between a count of calls and an exponent in
the mathematical guarantee will matter for choosing \(B\), the number of stages.
\end{itemize}

\subsection{Restoring expansion}\label{sec:6.2}

Use the procedure in~\cite[\S4.2]{yin} with a small inverse polynomial cut budget
\(\delta\). The input for a registration is a disjoint family of new sets of
individual size at most \(n/Q\). Each must overlap every old part in a fraction at
most \(\kappa_1\le w^{-5}\) of the old part, and the sum of preservation
violations together with rows having partners in the union must be at most
\(\delta D\) times the new volume. Here a preservation violation includes a row
touching the set without precisely one occurrence on each side. Delete the
indicated rows, restore expansion in the proposed sets first and register their
pieces as roots, then restore the old and new parts together. Different proposed
sets have disjoint remaining incident row lists. A split deletes its crossing rows
and contributes just the smaller-side indicator. Keep queues of the losses at the
other parts of the row. An earlier root remains preserved. Its active descendants
and its inactive singletons partition the original root.

We use the deterministic decremental procedure in~\cite[\S\S8.2--3]{korogi-pair}
in the undirected form of~\cite[\S4.2]{yin}. Here is one initialization for all
part sizes \(h\ge2\). It avoids a term quadratic in \(h\), which could introduce a
late factor when \(h>D\). A singleton needs no initialization.

Take \(H\) an even power of two of order \(n^{2b_1}\) dividing the padded degree
\(D\), with \(b_1=.02\). Replace each vertex by \(H\) sockets. On \(hH\) names
play the deterministic cut-matching game~\cite[Theorems~1.6 and 2.5]{cl}, taking
the fixed tradeoff parameter large enough for the cut player to cost
\(O((hH)^{1.2}w^{O(1)})\) in total. This is \(O(hD)\) since \(h\le2n\) and \(D\ge
n^{1-\gamma-o(1)}\). The graph may have parallel edges and has maximum degree
\(O(\log(hH))\). A cut of the prescribed smaller side at least a quarter extends
to a bisection containing that side. When an expanding core of at least half is
returned, use one final bisection with the whole complement on one side. Its
matching joins all noncore vertices to core vertices. The resulting graph of
\(O(w)\) matchings expands by an inverse polynomial in \(w\). For any cut the
smaller side is bounded by twice the smaller core count plus the number of
crossing edges of that last matching.

For a bisection with \(r_i\) left sockets at site \(i\), request \(D r_i/H\) units
of supply and \(D(H-r_i)/H\) units of demand at that site. Cancel local matches
first. Apply the truncated integral flow of~\cite[\S8.1]{korogi-pair} on the
original vertices with both edge directions and capacity \(\lceil10/\delta\rceil\)
on each direction. Use a small allowed deficit \(\sigma_1 Dh\). For details, write
\(A_f=\lceil10/\delta\rceil\), attach source and sink arcs and find blocking flows
while a shortest augmenting path has length at most \(L_f=\lceil100
A_f/\sigma_1\rceil+10\). Each blocking phase requires \(O(L_f Dh)\) work by
current-arc searches on the layering, since a successful path saturates an arc.
Reverse arcs of new flow go backwards in the layering, so there are at most
\(L_f\) phases. On a larger deficit at termination at least \(\sigma_1 h\) sites
with residual supply and at least that many with residual demand are separated by
the internal distance cuts. Their forward residual capacities sum to \(O(A_f
Dh)\), as each residual arc is forward across at most one boundary. Some such cut
has residual capacity at most \(\sigma_1 Dh\). Its net outflow is at most \(D\)
times the smaller side size \(s'\) by the terminal capacities. Thus its original
outgoing edge count is at most \(2Ds'/A_f\), and we split there. On success,
pairing the incoming and outgoing integral flow units at each site and discarding
cycles recovers all endpoint pairs in \(O(A_f Dh)\) work.

On success complete missing transports artificially. Let \(Q'\) be the directed
matrix of transports divided by \(D\), with exact row and column sums
\(r_i/H,1-r_i/H\).

Sparsify \(Q'\) to a nonnegative matrix of support degree at most \(n^{b_1}\) and
operator error \(\lambda\) any desired inverse polynomial in \(w\), with
individual sums accurate to \(n^{-c'}\) for a fixed \(c'>0\). For \(h\le n^{b_1}\)
use \(Q'\) itself. Otherwise use~\cite[\S\S5.3--4]{yin} as detailed in
Section~\ref{sec:6.4}, taking \textbf{\(h\) as the dimension parameter} and using
the integral transport units before normalization. Choose support degree
\(h^{d_s}\) in the second approximation with \(d_s<b_1/2\). The per-site count
balancing of the first sample and the Euler splits and final averages in the
second approximation give the individual sum errors. Since \(h>n^{b_1}\), power
savings in \(h\) are power savings in \(n\).

Here are the cost details for this change of dimension. In the nontrivial case
\(h^{1-\gamma-o(1)}\le D\le h^{O(1)}\) up to constants, and \(\log h\) is
comparable to \(w\). The first split has \(J_0\) of order \(h^{t_0}\). A cell
below \(h^{10t_0}\) units has scaled normalized entry \(O(h^{10t_0}/D)\), using
the count discrepancy in Section~\ref{sec:6.4}. Binary layers with nominal degree
above \(h\) can use the nominal degree \(h\) and an external multiplier. Thus all
thin rank bounds there hold, including for \(D>h\). Balancing the \(O(hD)\) units,
with sums and moments indexed up to this count, costs \(hD w^{O(1)}\). The
remaining setup of the first sample costs at most \(h^{1.9}w^{O(1)}\). The second
approximation costs
\[
  O\left((hD w^{O(1)}/J_0+h^{1.996})h^e\right)
       =O(hD w^{O(1)})
\]
for \(e<t_0/4\), since \(\gamma\ll t_0\). All entries use a common grid of
\(O(w)\) bits in the sparsification, with the cut accuracy chosen as an inverse
polynomial in \(w\).

Round down to units \(1/H\), losing at most \(O(n^{-b_1})\) in each sum and in
operator norm. Trim row and column overshoots, then complete the underfilled row
and column sums arbitrarily. The added mass is \(O(h(n^{-c'}+n^{-b_1}))\), with at
most 1 per site per role. This realizes a perfect matching on sockets. Record
additions as artificial pairs with \(D/H\) units per socket. For an original cut
of smaller size \(s'\), the crossing count divided by \(H\) is at most the \(Q'\)
crossing mass plus \(O(\lambda s')\) plus the added crossing. Indeed before
trimming it is the sum of row and column totals on the smaller side minus twice
its internal mass, with internal error bounded by \(\lambda s'\). Trimming only
decreases crossings. Choose \(\lambda\) sufficiently small compared with the
expansion of the matching graph divided by its number of rounds. Lifting whole
vertex sets to sockets and using the congestion bounds gives inverse-polynomial
expansion times \(D\) on original and artificial edges together. The artificial
additions are \(o(\sigma_1 Dh)\) beyond the intended deficit. The lower expansion
bound obtained here depends on \(\delta\) and the cut player, independently of the
allowed deficit. For a cut of original vertices, the mass of the completed
transports is carried either on physical paths with congestion \(O(w/\delta)\)
across the rounds or on the artificial pairs representing the deficits. The extra
pairs from rounding the matching are included as separate artificial edges. Thus
the required estimate concerns cuts on original vertices and does not require
every rounded socket pair to have its own physical route.

\subsubsection*{Deletions during restoration}

For precision we describe the undirected maintenance inside this operation,
following~\cite[\S\S8.2--3]{korogi-pair}. Say the initialized original and
artificial graph on \(h\) vertices expands by \(\gamma_f D\), where the power in
\(\gamma_f\) is fixed before the deficit. On each surviving vertex keep a supply
\(b_i\) equal to its artificial incidence plus the number of its lost original
edges, including edges to discarded sides. Ignore loops. Then \(b_i\le C_f D\)
with \(C_f=O(w)\), and the initial supply sum is \(O(w\sigma_1 Dh)\). On the
remaining undirected graph keep signed integral flow, initially zero, with
capacity \(B_f=\lceil100(C_f+1)/\delta\rceil\) in either direction. Erase flows on
lost edges. Use excess \(e_i\) equal to supply plus net inflow, allowing either
sign. Choose \(d_f=\lfloor\gamma_f D/40\rfloor\).

Heights start at zero and range from \(-H_f\) to \(H_f\), with descent at most one
on a residual arc. At excess above \(2d_f\), push along a residual arc descending
one level until the arc saturates or excess falls to \(d_f\). Otherwise, if no
such push is possible, raise the height by one up to the cap. At excess below
\(-2d_f\) use the rule with flow, excess and heights negated. Use a queue until
all vertices are within tolerance or blocked at a limit. Reinitialize first if
more than \(h/4\) sites or more than \(\sigma' Dh\) real edges of this
initialization have been lost.

Write \(L_f'\) for total absolute changes from initial supply and outside events,
ignoring drops at vertices removed. Up to a restart check it is
\(O((w\sigma_1+(B_f+1)\sigma')Dh)\) on the prefix before crossing the threshold.
Transfers never increase \(\sum|e_i|\) or \(\sum(|e_i|-d_f)_+\). Total
cancellation is at most \(L_f'/2\). At passive endpoints every increase in
\(\min(|e_i|,d_f)\) costs at least that much decrease in the second sum, since the
sending endpoint in the positive version stays at least \(d_f\). External changes
can pay directly for at most \(L_f'\) further increase. Thus at most
\(O(L_f'/d_f)\) vertices ever change height, and the number of reversals in
directions of relabeling has the same bound, since each reversal requires at least
\(d_f\) cancellation or outside change at that vertex. Choose \(\sigma'\), then
\(\sigma_1\) sufficiently small so at most \(h/4\) vertices have nonzero height
before a restart.

With no blocked excess, a smaller side \(S\) has lost at most \(\sum_{i\in S}
b_i\le 2d_f|S|+B_f|\partial S|\) crossings of the certified graph. Thus its
current boundary has size at least \(\gamma_f D|S|/(2(B_f+1))\). With a blocked
positive excess at \(H_f\), split off an upper tail \(S\) of strictly positive
heights with the two adjacent boundary levels of combined size at most
\(\epsilon_f |S|\), taking \(H_f\) a sufficiently large multiple of
\(w/\epsilon_f\). Otherwise the tail grows by a factor at least \(1+\epsilon_f\)
every two levels, exceeding \(h\). This tail is a smaller side. All edges crossing
away from these levels are saturated outward, and total net outflow is at most
\((C_fD+2d_f)|S|\) by the lower bound on excesses in the tail. Hence
\[
  |\partial S|\le ((C_f+1)/B_f+2\epsilon_f)D|S|\le\delta D|S|.
\]
For a negative blockage negate excesses, heights, supplies and flows in this
argument. Initialize the smaller side and continue on the remainder with its new
losses.

There are \(O(H_f L_f'/d_f)\) height changes. Each transfer decreases \(\sum
e_i\,{\rm height}_i\) by at least the amount sent. A height change costs at most
\((C_f+B_f)D\) in that potential, and removing one site at most \(H_f(C_f+B_f)D\).
External changes cost at most \(H_f L_f'\). These bounds and integrality give \(hD
w^{O(1)}\) operations for the lifetime of an initialization, storing lists of
admissible arcs and updating both endpoints of an edge. A relabel scans just one
vertex's incidence list. For a cut we read height counts and scan the side taken.
Crossing a restart threshold can be handled directly without any further
transfers.

Each initialization therefore costs \(O(hD w^{O(1)})\). In the decremental bound,
a restart charges lost edges or a constant fraction of the vertices and splits
charge smaller sides. As in the cited procedures, summing costs over a root of
original size \(h\) costs \(hD w^{O(1)}\), including update queues with the
membership factor. This uses unit occurrence lists, so parallel edges, stays and
oppositely repeated sites are allowed.

\subsection{A lifetime bound when the raw count is large}\label{sec:6.3}

For completeness we prove the membership claim for \eqref{eq:6.1}. Retire and
remove a site at \(w\) historical memberships within one factor-two size band,
deleting its incident rows and adding a singleton indicator. Simultaneous roots
are disjoint and are registered before retirements. The incidence bound in each
band holds deterministically. We must charge the cost of retirements.

As in \eqref{eq:2.5}, start with \(w\) marked roots of a single band at a
saturated site. Run the branching procedure with the latest registration in each
group, for \(T_*=w^{O(1)}\) lazy steps per nonsingleton group until it splits. The
probability that all marks separate exceeds .9. Indeed the overlap of the latest
root with an earlier one is at most \(2\kappa_1\) of the latest size, by summing
over old parts at proposal. An initial split does not increase the intersection.
Use total variation at most \(w^{-4}\). The number of specifications of tree,
waiting lengths and leaf assignments on \(r\) fixed marks is at most
\((Cw(T_*+1))^{Cr}\).

For a specification on a set \(J'\) of \(r\) roots write \(a_{J'}=\prod_{S\in J'}
|S|/n,\ l_{J'}=-\log_n a_{J'}\). Set \(h_0=c/20\) and require \(\gamma<h_0/4\).
For \(l_{J'}\le h_0\), the mean success function, summed over starts and divided
by \(n\), is at most \(C_1^{r-1}a_{J'}\). This follows inductively by the split
estimate in Section~\ref{sec:2.2}, since the mixing error \(O(\xi\sqrt{a_1a_2})\)
with the corresponding constant powers is absorbed when \(a_1a_2\ge n^{-h_0}\). At
all times the sum of root fractions is \(O(w^2)\), so \(\prod_S(1+(|S|/n)^2)\le2\)
for \(Q\) sufficiently large. Thus there are at most \(2n^{2h_0}\) such sublists.
Including tree specifications gives at most \(n^{4h_0}\) possibilities since
\(r\le h_0\log n/\log Q\) and one can increase \(Q\) after \(T_*\).

For each such specification of unrestricted success function \(f\in[0,1]^{O(n)}\),
exclude sites where the common partner dominator applied to \(f\) exceeds \(C_2^r
a_{J'}\) for a sufficiently large constant \(C_2\). The error operator in
\eqref{eq:6.1} gives at most \(O(n\xi^2 n^{2h_0})\) such sites per specification.
Denote their union by \(I\), of size \(O(n\xi^2 n^{6h_0})\). For success with all
visits outside \(I\), the mean for any specification is at most
\begin{equation}\label{eq:6.2}
  C_3^{r-1} n^{-l_{J'}+\max(0,l_{J'}-h_0)/2}.
\end{equation}
When a child at a split has \(l\le h_0\), bound its contribution pointwise at its
sibling's regular endpoint by the unrestricted bound defining \(I\). Choose
\(C_3\) large enough to absorb \(C_2^r\) on this smaller subtree and the absolute
split coefficient. When both children have \(l>h_0\), use the raw partner bound
\(\mu/n\) on the two success functions. The change in the exponent gives a spare
factor \(n^{-h_0/2}\) which pays for \(\mu\). Unsplit segments are column
substochastic. This proves \eqref{eq:6.2}. With \(r=w\), summing all fixed-input
specifications gives \(o(1/n)\), taking \(Q\) a large enough power. At any
saturated site the chance of a visit to \(I\) therefore exceeds .7.

Here is a stopping estimate to handle the changes of walk on a mark. Let a
trajectory choose from symmetric stochastic matrices \(W_j\) with \(I-W_j\)
nondecreasing in positive semidefinite order. It can choose adaptively with
nondecreasing indices. For a set \(I'\), the maximum hitting probability \(p(v)\)
within \(H'\) steps satisfies
\[
  \sum_v p(v)^2\le 2e^2(H'+1)|I'| .
\]
Put \(\lambda=H'/(H'+1)\), \(L_j=I-\lambda W_j\). Starting with \(u_{\rm
end}=1_{I'}\), work backwards minimizing \(u^{\mathsf T} L_j u\) over \(u\ge
u_{j+1}\). The minimum exists by positive definiteness and its energy is at most
\(2|I'|\) inductively. One-sided differentiation gives \(u_j\ge\lambda W_j u_j\)
pointwise. The discounted value has nonincreasing conditional expectation also
when switching to a larger index. Stop on a hit or after \(H'\) steps. Then
\(p(v)\le e\,u_1(v)\). The lower eigenvalue bound \(1-\lambda\) proves the
estimate.

On one marked root, the current latest registration can only move backwards along
its path. The internal walks on this root have that ordering because the available
edge sets increase in reverse time, with the same laziness normalization. Their
marginal on that mark is the internal walk even when other marks are present. To
be precise, select each incident row with its weight divided by twice the fixed
degree bound, using the remaining probability for a stay. Keep loop choices in
this experiment. At a site common to all marks the row list is the same for every
mark. A repeated opposite occurrence at that site forces both occurrences into
each of the containing preserved sets and hence moves none of those marks. Every
other row gives the prescribed unique internal move for each mark. Use \(H'=wT_*\)
and \(I'=I\cap S\) in the stopping estimate. At a saturated site the \(w\) hitting
probabilities sum to at least .7, hence the squares sum to at least \(.49/w\). Sum
over roots, using the membership bound on \(I\). The retirement count is at most
\(w^{O(1)}|I|=o(n/w^A)\) for every fixed \(A\).

Total root volume is now \(O(nw^2)\), and total smaller-side support is
\(O(nw^3)\) by halving. With \(\delta\ll\epsilon/w^3\), deletion costs fit the
prescribed budget with room for other repairs. The choices of internal expansion
and walk length precede the final choice of the part size cap.

\subsection{The numerical starting space}\label{sec:6.4}

Here we identify the precise numerical inputs from~\cite[\S\S5--7]{yin}. The
required statement at a snapshot is either a disjoint batch for registration of
total size \(n/w^{O(1)}\), or a projection \(Z_0\) of rank at most \(n^{1.2b}\),
\(b=.0002\), with a pin set \(U_0\) of at most \(n/w^v\) sites. There is a
computable sparse \(H'\) such that, for a dyadic inverse polynomial \(\theta\),
\begin{equation}\label{eq:6.3}
  \begin{gathered}
 G+\Pi+\theta\operatorname{diag}(1_{U_0})\preceq H'
 \preceq G+\Pi+\theta\operatorname{diag}(1_{U_0})+2\epsilon_0 I,\\
 \|(I-Z_0)z\|\le n^{-10}\|z\|+C_4\sqrt{z^{\mathsf T}H'z}.
 \end{gathered}
\end{equation}
Tiny rounding in the projection is harmless. The power in \(C_4\) is independent
of \(v\), the final thinning and \(\epsilon_0^{-1}\). We give the verification of
the changed hypotheses of the numerical subroutines. Appendix~\ref{sec:C} gives
the numerical algorithms for steps 1--3. Appendix~\ref{sec:B} develops steps 4--6
in detail starting from the sparse approximations. In particular the support caps
apply to occurrences of labels of either sign, irrespective of the number of
repeated \emph{opposite} pairs.

\begin{enumerate}
\item
  The row Gram primitive~\cite[\S5.1]{yin} for entries of size \(1/D_1\) with row
  and column support degrees \(O(D_1)\), \(n^{.465}\le D_1\le n\), gives rank
  \(O(nK/D_1)\), operator error \(O(\sqrt w K^{-1/10})\) for \(K=w^{O(1)}\)
  sufficiently large and cost \((m'+n^{1.98})w^{O(1)}\) on \(m'\) present entries.
  The additive exponent can be \(1.4\) for \(D_1\ge n^{.98}\). Its factors have
  polynomial norms. This is also the primitive used for short scores and the light
  calibration. A signed input is split into signs. A support cap larger by a
  constant is handled by rescaling or padding. Binary layers of an aggregated
  nonnegative matrix of bounded row and column sums satisfy these restrictions
  whenever its individual entries are sufficiently small. Very small layers can
  use \(D_1=n\) and an external scale.
\item
  For~\cite[\S5.3]{yin} choose a fixed \(t_0\ll b/1000\) and take \(\gamma\ll
  t_0\). Split the row occurrences into \(J_0\) colors of order \(n^{t_0}\), by
  simultaneous balancing of the sixteen role-cell counts and site counts. A count
  \(a\) has scaled-back error \(O(n^{-t_0}a+n^{6t_0})\) in every color. This
  follows from the square-root discrepancy at a bisection in~\cite[\S5.1]{yin} and
  geometric summation. Heavy cells of count above \(n^{10t_0}\) have absolute row
  and column error sums \(O(n^{-t_0})\) after normalization. For light cells both
  the original and the scaled color have bounded absolute sums and entries
  \(O(n^{10t_0}/D)\). On supports of at most \(n^{1-b/4}\) sites the resulting
  operator error is \(n^{-\Omega(1)}\), by the column norm bound and
  \(10t_0+\gamma<b/4\). Each binary layer of the light entries has
  \(D_1\ge\Omega(D/n^{10t_0})\) up to the upper cap \(n\). The total rank per
  color is thus at most \(n^{12t_0}\), including polynomial factors, for large
  \(n\). The norm selection in~\cite[\S5.2]{yin} on the centered differences uses
  only the norm approximation, the zero mean and these thin ranks. Selecting a
  polynomial number of colors with repetition gives the requested
  inverse-polynomial operator error and preserves the preceding support estimates
  and site sums to power accuracy. All work is \(M w^{O(1)}+n^{2-\sigma}w^{O(1)}\)
  since the source's extra costs are \(n^{1.4+t_0}\) and at most \(n^{1+100t_0}\)
  times polynomials. This argument applies to the transport units in
  Section~\ref{sec:6.2} using their two endpoint roles.
\item
  Apply~\cite[\S5.4]{yin} to the sampled nonnegative matrices before restoring
  signs. For arbitrarily small fixed \(d_s>0\) the support degrees become at most
  \(n^{d_s}\), with power operator accuracy in this second step and bounded
  absolute sums. The per-site sum error in the construction there is a power
  saving, from the Euler bisections down to \(n^{.47}\) and the \(O(n^{-d_s/8})\)
  error in the sparse selection at each binary layer, averaged over the choices. A
  polynomial in \(w\) of layers is harmless. Choose \(e<t_0/4\) in its running
  time \((m'+n^{1.996})n^e\). Here \(m'\le M w^{O(1)}/J_0\), so this expense has a
  power saving. For \(\Pi\) use the explicit powered walks in~\cite[\S5.5]{yin},
  summing with the membership bound. To check the omission of same-sign edges in
  the auxiliary matrix \(H_+\) of that section, observe that each positive
  normalized partner entry is at most \(O(\mu/n)\), and by Cauchy--Schwarz its
  action on a unit vector supported on \(n^{1-b/4}\) sites is \(O(\sqrt{\mu
  n^{-b/4}})\). Thus we have the same restricted error for the signed and
  auxiliary matrices, as well as the prescribed global accuracy for the signed
  one. The latter accuracy can be set after the later contraction parameters.
\item
  Use the local certificate and sparse inverse algorithms
  of~\cite[\S\S6.1--4]{yin}. To spell out where the density enters, their
  nonnegative certificate at each site tests a positive-part residual with
  \(\tau_+=n^{-1+b/2}\), adding the binary tree constraints for the means of old
  parts. Its failure gives a normalized witness with 1-norm \(w^{O(1)}n^{1-b/2}\).
  The positive level extraction in~\cite[\S6.2]{yin}, using \(L=\{|u|\ge\lambda^4
  t\}\) and \(A\) a threshold between \(t/2\) and \(t\), has \(|L|\le n^{1-b/3}\),
  \(|L|\le n^{c'/4}|A|\) for \(c'>0\) chosen below the restricted-error exponent
  and much below \(b\). The raw cost for doubles divided by \(D|A|\) is now
  \(O(\mu |L|^2/(n|A|))=n^{-\Omega(1)}\). Every resulting proposal is smaller than
  \(n/Q\). The overlap and preservation estimates use the same restricted error,
  absolute-sum bounds and mean tests as in that section. Upon reaching volume
  \(n/w^v\), the partner mass inside the disjoint union is sufficiently small by
  \eqref{eq:6.1} with \(v\) large. Otherwise the temporary set \(U_0\) has size
  below \(n/w^v\).
\item
  In the signed inverse test of~\cite[\S6.3]{yin} the witness 1-norm is
  \(w^{O(1)}n^{1-b}\). The only additional raw-density use in the estimate of its
  part means is the exterior partner term and the intersections of preserved
  parts. They are bounded by \(O(\mu |S|\|u\|_1/n)\) and \(O(m\mu
  |S|\|u\|_1/(\alpha n))\), respectively, by the intersection argument in
  Section~\ref{sec:5.4}. This gives the same power saving with \(\gamma\ll b\).
  The positive certificate on subsets of size at most \(n^{1-.6b}\) therefore
  excludes failure of the signed inverse test exactly as
  in~\cite[\S\S6.2--3]{yin}. The computed sparse identity \(I=C' H_s+T'\),
  \(H_s=H+\theta\operatorname{diag}(1_{U_0})\), has row 1-norm bound \(Q'\) on
  \(C'\), max error \(O(n^{-1+b})\) on \(T'\) and at most \(n^{1-.99b}\) entries
  in one row of either. All these parameters have the same exponents as in that
  construction. The local work bound is \(n^{2-b/2+5d_s}w^{O(1)}\) besides
  preparation, using \(d_s\ll b\).
\item
  The projection recovery of~\cite[\S6.4]{yin} now uses just this identity and the
  sparse \(H_s\). In particular it uses the weighted row selection there, with
  \({\bf1}^{\mathsf T}\sum_{j\le\lceil4w/\log_2 w\rceil}(|C'|/Q')^j\), to avoid
  any column bound on \(C'\). It gives \eqref{eq:6.3} with \(H'=H_s+\epsilon_0
  I\). All power savings of these fixed subroutines are chosen before \(\gamma\),
  decreasing \(\gamma\) if necessary. Their cost exponents on full history scans
  depend on the requested accuracies independently of \(\mu\).
\end{enumerate}

These are applications of the stated numerical subroutines with the changes above.
No comparison of any two real gaps is used. For the purely analytical calibration
simply start with the identity in place of \(Z_0\), \(H'=G+\Pi\), no pins and zero
approximation error.

\subsection{Heat and search}\label{sec:6.5}

Apply the heat procedure in~\cite[\S7.1]{yin} to \eqref{eq:6.3}. Its state is \(L
R'^{\mathsf T}\) with \(R'\) orthonormal and \(\|L\|\le1\), up to negligible
rounding. Initialize both factors to a basis for the range of \(Z_0\). A right
recompression with retained direction matrix \(V\) replaces the factors by
\(LV,R'V\), so the change in the represented operator is at most the discarded
singular norm. Recompress also before a final rank test following any row zeroing.
Use a power of \(I-H'/M'\) on the left, \(M'\ge\|H'\|\) polynomial, recompressing
by the singular directions of \(L\) on the right at cutoff \(w^{-3}\), with
constant factor slack. If the trace \(r=\operatorname{tr}L^{\mathsf T}L\) drops by
at least a quarter, repeat. Otherwise, choosing the heat power large enough, we
have
\[
  \operatorname{tr} L^{\mathsf T}H'L\le \epsilon_1 r .
\]
This uses \(\max_{0\le x\le M'} x(1-x/M')^{2s}=O(M'/s)\). If rows with squared
length at least \(R_0 r/n\) carry at least \(r/4\) of the trace, zero them, add
them to the pins and repeat. Take \(R_0=w^{v+4}\). There are \(O(w)\) repeats
before stopping or entering the search. The total number of pins is \(O(n/w^v)\).
At \(r\le r_*\), for an early polynomial cutoff, the final right factor \(W\) has
\(O(w^6 r_*)\) columns and
\begin{equation}\label{eq:6.4}
  \|z-LW^{\mathsf T}z\|\le .01\|z\|+
 C_5\big(z^{\mathsf T}(G+\Pi)z+\|z_{\rm pins}\|^2\big)^{1/2}.
\end{equation}
To see the error accumulation, if the current represented map is \(P'\) and \(C\)
is a left contraction, then \(\|z-CP'z\|\le\|z-Cz\|+\|z-P'z\|\). Thus we can
telescope from \eqref{eq:6.3} at the same vector \(z\). Each individual heat step
costs at most \(\sqrt{z^{\mathsf T}H'z/M'}\), each zeroing at most the norm on the
pins, each recompression \(O(w^{-3})\|z\|\). Take \(\epsilon_0\) small enough to
absorb all approximation costs. In particular \(C_5\) depends on the search
accuracy \(\epsilon_1\), independently of \(v\). Thin operations use the dyadic
Jacobi rotations of~\cite[\S6.4]{yin}. The analytical option can take exact
operations.

\subsubsection*{Reducing the columns before searching}

In the other case \(r>r_*\) and the trace has substantial mass at moderate rows.
The following modification dispenses with a rank-dependent random-access table on
all site pairs. Let \(d'\) be a large early polynomial and \(r_*\gg(d')^2\).
Compress to \(Y=LS/\sqrt r\) using \(d'\) columns of signs. Write
\(v_i=\|L_i\|^2\). For independent signs,
\[
  {\bf E}\sum_{v_i>0}\frac{(\|Y_i\|^2-d'v_i/r)^2}{v_i}\le2d'/r,\qquad
 {\bf E}\|Y^{\mathsf T}Y-I\|_F^2\le2(d')^2/r,\qquad
 {\bf E}\operatorname{tr}Y^{\mathsf T}H'Y\le \epsilon_1 d'.
\]
The first two follow by fourth moments and \(\operatorname{tr}\big((L^{\mathsf
T}L)^2\big)\le r\). Fix signs by conditional expectation of the sum of the three
normalized objectives, allowing a factor ten in each bound. The polynomial in
signs has degree at most four. Its coefficients can be computed by a direct
expansion per row and sparse operator entry. In the second objective first form
\(L^{\mathsf T}L\). Even rescanning for each sign costs
\(n^{1+O(b+d_s)}w^{O(1)}\), with the coefficient of \(b+d_s\) bounded by 100.
Individual dyadic \(v_i\) give rational terms of polynomial bit length and
absolute rounding \(n^{-30}\) per term suffices. In the analytical use just take a
successful choice.

Thus \(\|Y\|\le2\), and \(\sum_i|\|Y_i\|^2-d'v_i/r|\le\sqrt{20d'}\). A constant
fraction of the \(d'\) trace lies between \(d'/(32n)\) and \(2R_0 d'/n\) in
squared lengths, changing constants for the two axes. Choose a dyadic band
\([b',2b')\) carrying \(\Omega(d'/w)\). Write \(u=d'/b'\). Then \(n/(4R_0)\le u\le
64n\) and there are \(\Omega(u/w)\) candidates in the band. We work on the
original primary rows with \(\operatorname{tr}Y^{\mathsf T}(G+\Pi)Y\le
10\epsilon_1 d'\), using the domination by \(H'\). Use \(d'\) polynomial in \(w\)
so every required product can be computed directly by scanning its entries.

\subsubsection*{Finding the disjoint sets}

For a candidate \(i\) use \(f(j)=\langle Y_i,Y_j\rangle/\|Y_i\|^2\). We have
\(f(i)=1,\ \|f\|^2\le4/b'\). Temporarily discard rows with
\(\|hY\|>\epsilon_2\sqrt{b'}\). Their count is at most \(10\epsilon_1
uD/\epsilon_2^2\). All others have \(|hf|\le\epsilon_2\).

We need a bound on absolute means uniform over the chosen candidates. For any
prescribed early inverse powers \(\tau,\tau'\), all candidates obey
\begin{equation}\label{eq:6.5}
  C|f|\le \tau{\bf1}+e_0,\qquad
                     \|e_0\|_1\le\tau' u
\end{equation}
with the \textbf{same} nonnegative vector \(e_0\). Indeed put
\(v_j=Y_j/\sqrt{b'}\), split off \(\|v_j\|>B'\) at a large polynomial threshold,
and charge its norm vector via \(C\), total \(O(u/B')\). On the rest let
\(Z_j=v_jv_j^{\mathsf T}\), extended by zero, so \(\|Z\|_F\le O(B'\sqrt u)\) when
written as rows. For every unit direction \(s\),
\[
  \sum_j C_{qj}\langle s,v_j\rangle^2 1_{\|v_j\|\le B'}
              \le O(1/(nb'))+\|(E Z)_q\|_F .
\]
Use \eqref{eq:6.1} and \(\|Y\|\le2\). Cauchy--Schwarz gives the constant term
\(O(\sqrt{u/(nd')})\), small after choosing \(d'\), and the root of the error term
has 1-norm \(O(n^{3/4}(\xi B'\sqrt u)^{1/2})\), smaller than \(\tau'u/2\) for
every polynomial \(R_0\). This proves \eqref{eq:6.5}.

Exclude analytically those old parts \(P\) on which
\[
  \sum_{h\ \mathrm{touching}\ P}\frac{\|hY\|^2}{D b'}
       +|P|\frac{\|\overline Y_P\|^2}{b'}+\sum_{q\in P}e_0(q)
                     >\epsilon_3 |P|.
\]
Their total size is \(O(m(\epsilon_1+\tau')u/\epsilon_3)\). On every other part
the sum of absolute internal differences of \(f\) is at most
\(O(\sqrt{\epsilon_3}+\tau)D|P|\), by expanding each row into the internal
difference and the two exterior partner terms, then using \eqref{eq:6.5}.
Integrate cuts about a median to bound deviation from that median by
\(O((\sqrt{\epsilon_3}+\tau)/\alpha)|P|\). The signed mean has magnitude at most
\(\sqrt{\epsilon_3}\). Thus \(\sum_{q\in P}|f(q)|\) can be made an arbitrarily
small early fraction of \(|P|\), simultaneously for every candidate.

On the current working graph make each remaining row a clique. For an unused
candidate \(i\) and a positive level \(x'\), take its component \(A(x')\) induced
on \(|f|\ge x'\). Try the union of the lists \(j/(4J_1)\) and \(j/(4J_1^2)\),
\(1\le j\le J_1\), in descending order, where \(J_1\gg w/\delta_1\) for a small
inverse polynomial \(\delta_1\ll\delta\). Use the first component whose
preservation violations cost at most \(\delta_1D\) times its size. This rule
always succeeds, as follows.

Choose \(\sigma_0\) a small inverse polynomial after \(J_1,\delta_1\) and
\(\epsilon_2\ll J_1^{-2}\). If \(|A(1/(4J_1))|\le n\sigma_0/(2(1+\mu))\), use the
first list for the argument and \(V=n\sigma_0/(1+\mu)\). Otherwise use the second
list and \(V=n\sigma_0\). In this latter case all component sizes are at most
\(64J_1^4 u/d'\le V/2\) by taking \(d'\) large. For \(A_j\) the chosen list of
components, increase \(q'\) to first contact with \(V2^{-q'j/J_1}\). Then
\(q'=O(w),\ j>20\), and \(|A_{j-8}\setminus A_j|=O(w/J_1)|A_j|\). On rows touching
the component, every site of positive discretized level \(l\) capped at \(j\)
belongs to \(A_l\) since the row is a clique. Partners of positive levels with sum
at least \(j-6\) are charged by the product of barriers \(|A_l||A_k|\le 2V|A_j|\).
The normalized count is \(O(J_1^2\sigma_0 |A_j|)\) in the first case by raw
entries. In the second case it is at most
\(O(J_1^2(\sigma_0+\xi\sqrt{1+\mu})|A_j|)\) by \eqref{eq:6.1} and the lower bound
on \(|A_{J_1}|\). All remaining violations must meet the strip. Indeed the partner
of an active site is below the first level and \(|hf|\le\epsilon_2\), so either
the two opposite levels are charged or one is at least \(j-8\). This proves the
assertion, including for a singleton candidate. The imposed cap \(n/Q\) is
satisfied by increasing \(d'\).

Remove each selected component and all incident rows from the working graph. Stop
at volume \(\rho_0 n\) or when candidates are exhausted, with \(\rho_0\) a small
early inverse polynomial. Choose \(d'\) sufficiently large to bound overshoot by
\(\rho_0 n\). Total selected volume \(m'\) is between \(c_2\min(\rho_0 n,u/w)\)
and \(2\rho_0 n\). The cost of exploring the nested components by incidence lists,
using timestamps and fresh searches per level, is \(O(DJ_1 m')\) times the cost of
a dot product and fixed polynomial overhead. Initial temporary removals cost
\(o(\delta Dm')\) for \(\epsilon_1\) small compared with
\(\delta\epsilon_2^2\rho_0/w\). Later omitted rows causing violations either were
previously violations themselves, counted at most four times, or have two partners
inside the selected union. The latter cost is sufficiently small by \eqref{eq:6.1}
and \(\rho_0\). Remove from each selected set its intersections exceeding
\(\kappa_1|P|\) with old parts \(P\). By the absolute-mean estimate only the
analytically excluded parts can cause this, using the minimum tested threshold
\(1/(4J_1^2)\). Their total volume can be made \(\ll\delta m'\) by choosing
\(\epsilon_3,\tau,\epsilon_1,\tau'\) in order with slack, since \(u\le64n\). The
resulting disjoint batch satisfies Section~\ref{sec:6.2}.

All powers in \(d'\) and the decision thresholds for this search can therefore be
chosen independently of \(v\). The restart count can depend on \(v\), by the
minimum new volume and Section~\ref{sec:6.3}. The rank and inverse coercivity
bound at \eqref{eq:6.4} do not have that dependence. This proves the required
alternative.

\subsection{Removing pins while retaining a system of rows}\label{sec:6.6}

We use the flow in~\cite[Lemma~10.1, \S\S10.1--3]{korogi-pair} in its
deterministic version described in~\cite[\S8.1]{yin}, stopping before refinement
of the frozen pieces. Here is the specific consequence. Given a seed set \(B'\)
with \(|B'|/n\) sufficiently small and a desired inverse polynomial \(\tau\), it
gives a set \(U'\) with \(|U'|\le C_6|B'|\) and a sublist \(F'\) of rows avoiding
\(U'\) such that, for \(z\) vanishing on \(U'\),
\begin{equation}\label{eq:6.6}
  \frac{\|Fz\|^2}{D}+\|z_{B'}\|^2
             \le C_7\frac{\|F'z\|^2}{D}+\tau\|z\|^2 .
\end{equation}
The deleted row count is at most \(C_6D|B'|\), increasing \(C_6\) as necessary.
Both coefficients are fixed polynomials before the exponent in the seed volume.
The set \(U'\) consists of frozen sites and need not contain all seeds. This last
distinction matters for the use of \eqref{eq:6.6}.

Here is the argument specialized to zero extension. It uses the edge and booking
rules of~\cite[\S\S10.1--2]{korogi-pair}. Take small inverse polynomials
\(\beta,\vartheta,\epsilon_f\), put \(a=\lceil\beta D\rceil\), and maintain a
growing set \(W'\) initially equal to the seeds. A site in \(W'\) is active until
frozen. In this flow, ``active'' is local to \(W'\). Keep the original incidence
lists even after deletion. A row becomes double when two occurrences on one side
are inside \(W'\). Mark and delete it permanently. Each remaining row meeting
\(W'\) is an edge with one occurrence per side inside, or a stub with just one
occurrence inside. Parallel edges and loops are allowed. The following are the
admission rules for outside sites.

\begin{itemize}
\item
  Admit a site with more than \(\vartheta D\) partners inside, or more than
  \(\vartheta D\) occurrences in marked rows.
\item
  Admit a site with \(a\) pending bookings. All bookings at an entering site
  become permanent absorption. Finish admissions one at a time and recheck their
  triggers before resuming transfers.
\end{itemize}

Initialize \(D\) units of supply at each seed. Give an extra unit at each marked
occurrence on an active site, also counting previous marks on entry. A mark is
counted once per occurrence. Internal edges between active sites carry signed unit
flow, so reversing one unit first cancels the previous flow. A stub at \(v\) can
send one unit, placing a booking at \textbf{each} of the two opposite outside
sites. There is only one outstanding unit. When an opposite enters, convert the
shipment to a unit of flow from \(v\) to that site, with the absorption specified
above, and cancel the other booking. An unsent stub becomes an edge carrying zero.
If a live stub becomes double, cancel a pending shipment and restore the sender's
excess. If a live edge is erased, replace its lost unit of inflow by supplementary
supply and restore the unit of excess at its sender. For an entry with both
opposite and partner roles, convert before erasing, keeping absorption intact.
Start with all initial doubles identified.

Always maintain nonnegative excess, equal to supply plus net inflow less
absorption. Absorb first up to \(a\) at each site. Use integral heights starting
at zero, increasing only, with residual arcs descending at most one level. A stub
leads to height zero. Push excess down one level when possible, otherwise raise
the height by one. The height bound is preserved at admission since an unsent stub
has sender height at most one and a sent stub yields only reverse residual
capacity. Loops need no transfers.

At height \(H_f\) of order \(w/\epsilon_f\) take a high side \(S\) above height
one whose two boundary levels together have size at most \(\epsilon_f |S|\). Such
a threshold in the upper half exists by the geometric growth of the tails if no
such levels exist. Freeze \(S\). Delete its stubs and the edges crossing to active
sites, marking crossing edges meeting either boundary level as thin. The other
crossing edges are saturated outward, as are the stubs. Preserve all outgoing
shipments for accounting. An outgoing edge becomes fixed supply at its receiver,
and a frozen stub retains both bookings until conversion to fixed supply at the
first entering opposite site, even if a later double mark has intervened. Erase
any incoming unit on a thin edge with the usual supplementary supply in the frozen
side and restored active excess. Fix all balances there. Surviving edges inside
the frozen side can be deleted later without changing its accounting.

If \(m'\) rows are marked, the total of absorption, excess (including the frozen
balances) and outstanding shipments is between \(D|B'|\) and \(D|B'|+5m'\). In
fact each marked row pays at most four extra occurrence supplies and one
replacement on erasing live flow. A known fixed shipment cancels against its
frozen outflow. A pending shipment is counted just once and becomes either
absorption or restored excess. On every prefix
\[
  m'\le C D |W'| (|W'|/n+\xi+\epsilon_f)
\]
by \eqref{eq:6.1} and disjointness of the frozen sides. Up to size
\(10|B'|/\beta+1\), make the coefficient sufficiently small compared with
\(\beta,\vartheta\), using also a sufficiently small error if \eqref{eq:6.1} comes
from a sample. The number of admissions by bookings is then at most
\(|B'|/\beta+|W'|/10\) by their permanent absorption. Admissions by partners and
marks together cost at most another \(|W'|/10\), counting the partner pairs they
completed and the marked occurrences in the original lists. The first prefix
exceeding \(10|B'|/\beta\) is impossible. Empty seeds require no flow.

The sum of excess times height over active sites decreases by at least one per
unit pushed. Boundary operations which add excess, new supplies and height
increases can increase this sum by \(O(H_fD |W'|)\) in total since excess per site
is \(O(D)\) and every row changes status a bounded number of times. Incident
lists, booking cross-links, height counts and lists of admissible arcs as in
Section~\ref{sec:6.2} give \(O(M w^{O(1)})\) work. Scanning the height counts at
each freeze is affordable since each freeze removes at least one active site. All
these operations are deterministic.

At termination freeze no further sites. Put \(U'\) equal to the union of the
frozen sides. Discard also every remaining row incident to \(U'\), obtaining
\(F'\). In total at most \(D|W'|\) rows were lost. Any newly discarded row was
internal to a frozen side and its other two occurrences have partners in that
side. An outside site has deleted degree at most \(2\vartheta D+a\). Indeed marks
account for one threshold, partners in \(W'\) account for the other, and an
outside opposite of a deleted frozen stub either has a pending booking or has its
partner inside. At a final active site \(v\), let \(b_v\) include all its
supplies, including fixed incoming units. The deleted degree is at most
\(b_v-D1_{B'}(v)\), because every unmarked loss there was an incoming saturated
shipment from a frozen side.

For \(z\) zero on \(U'\), write \(X_0=\|z\|^2,\ T_0=\|F'z\|^2/D\). The normalized
sum \(Y_0\) of squared internal differences on remaining active edges is at most
\(3T_0+3\vartheta X_0\), by the two exterior partner terms of each such row.
Multiply the zero-excess balances of the final active sites by \(z_v^2/D\) and
sum. Internal flow contributes at most \(\sqrt{2Y_0 X_0}\), by Cauchy--Schwarz on
\(|z_v-z_u||z_v+z_u|\) and the incidence bound. Each sent active stub is still
present in \(F'\). Bound its sender's square by four times the row square plus
four times the three other squares. The outside partner is charged to partner
degree and the other two to outstanding bookings. Absorption at active sites costs
at most \(a X_0/D\). Thus
\[
  \sum_{v\ {\rm active}} b_v z_v^2/D
          \le (5a/D+4\vartheta)X_0+\sqrt{2Y_0X_0}+4T_0 .
\]
Each deleted row square costs at most four times its occurrence squares. Together
with the seed charges the preceding degree bounds give \eqref{eq:6.6}, by Young's
inequality with a small multiple of \(\tau\) and then
\(\beta,\vartheta,\epsilon_f\) sufficiently small. In particular neither the
behavior of flow within frozen sides nor their expansion is needed for
\eqref{eq:6.6}.

Apply \eqref{eq:6.6} with the pins of \eqref{eq:6.4}. The latter is a coercivity
estimate for \(G+\Pi+WW^{\mathsf T}\) with the additional pin energy. Choose
\(\tau\) sufficiently small after its coefficient and also compared to the
expansion constant. Remove \(U'\) and use \(F'\) with restricted parts. Any
nonempty restriction has size greater than half the original, by testing
\eqref{eq:6.6} on its indicator. Otherwise internal expansion contradicts its zero
energy on \(F'\). On a subcut of the restriction test its smaller side. Every
touching row in \(F'\) is internal to the part, so the transferred energy is
exactly its boundary divided by \(D\). This gives inverse-polynomial expansion of
the restrictions. On vectors extended by zero each part mean penalty only
increases after restriction, and the old parts remain preserved. One may keep
separate occurrence lists for the descendants of different roots, then retain
distinct nonempty sets for computing \(\Pi\). Even without using the intersection
estimate of Section~\ref{sec:5.4}, merging coincident restrictions can cost at
most a factor \(m\) in this comparison of penalties. In fact two distinct
expanding parts cannot have identical nonempty restrictions here, since their
intersection would exceed both differences. Equation \eqref{eq:5.1} follows for
the restricted \(W\). When a row length bound is required include sites of row
length \(>L/\sqrt n\) in the seed list and zero their rows of \(W\) before the
application. Their count is \(O(kn/L^2)\) and the extra term is bounded by a
constant times the seed mass since \(\|W\|\le2\). Take \(L\) large after \(v,k\).
All deleted rows and sites can be permanently removed. Prior generators persist by
singleton additions on removed sites. For subsequent snapshots restore the
original expansion threshold by the decremental procedure. With \(v\) sufficiently
large after the number of snapshots these additional deletions cost an arbitrarily
small fraction of \(\epsilon M\).

The expansion needed immediately after a repair is the transferred expansion. In
particular it suffices for the search in Section~\ref{sec:6.7}, which can propose
new sets against the present restricted parts before restoring the original
threshold. For implementation one can discard the internal flow states at a
repair. At the next restoration initialize on all current parts, first treating
any newly proposed sets as in Section~\ref{sec:6.2}. This costs \(O(m n D
w^{O(1)})\) for the initializations, by summing over sizes. The decremental
accounting in Section~\ref{sec:6.2} applies within a restoration, including its
cascade of splits. Restorations between snapshots and after batches of
registrations are polynomially many by the volume bounds below and in
Section~\ref{sec:6.5}. All smaller sides are still charged to the same roots
across reinitializations. Thus there is no need for a full initialization per
removed site, or for an expansion guarantee surviving an unbounded number of
successive losses without restoration.

\subsection{An unsigned estimate independent of the snapshot count}\label{sec:6.7}

For the indicator application we cannot make the small set size depend on the
bound on row lengths of \(W\) chosen after \(v\). Work after the first repair
\eqref{eq:6.6}, with \(A=G+\Pi,\ A+WW^{\mathsf T}\succeq a_0 I\). Write \(k\) for
the early column count. Use \(B=(I-A/M')^t\) with \(M'\ge 2\|A\|\) and \(t\) a
large early polynomial. The columns \(y_j=BW_j\) have norm at most 2 and
\(y_j^{\mathsf T}Ay_j\le4M'/t=\epsilon_2'\). Also
\[
  \|(B-I)z\|^2\le(t/M') z^{\mathsf T}Az.
\]
All are elementary scalar inequalities. Let \(\tau_1=\sqrt{a_0/k}/100\) up to
constant factors when \(k>0\). When \(k=0\) no further compression is needed.

For one column put \(H_i=|y_i|\) and \(S_l=\{i:H_i^2\ge l\}\). Choose an early
large \(L\) and a small \(b'>0\), and put \(T'=\{H_i\ge b'\sqrt{L/n}\}\). The
integral for \(l\ge L/n\) of the preservation-violation count on \(S_l\), divided
by \(D\), is bounded by
\begin{equation}\label{eq:6.7}
  O(\sqrt{\epsilon_2'}+b'+\sqrt{1/(b'^2 L)+\xi}).
\end{equation}
On a row write \(x_+,x_-\) for the two maxima of \(H\) on the two signs, and
\(y_+,y_-\) for the respective minima. The length of failure is at most
\(|x_+^2-x_-^2|+y_+^2+y_-^2\). Also \(|x_+-x_-|\le |fy|+y_++y_-\). Only rows with
maximum at least \(\sqrt{L/n}\) matter. Small minima below the definition of
\(T'\) cost at most \(b'^2\) times the squared maximum each. The other squared
minima are bounded in total by integrating the partner count on \(S_l\cap T'\)
from zero, using \(|T'|\le 4n/(b'^2L)\) and \(\int|S_l|\,dl\le4\). Cauchy--Schwarz
proves \eqref{eq:6.7}.

Remove from \(S_l\) all intersections with parts \(P\) exceeding \(\kappa_1|P|\).
The integrated number removed, counted with multiplicity, is at most
\begin{equation}\label{eq:6.8}
  \operatorname{poly}(m,1/\alpha,1/\kappa_1)
                            (\epsilon_2'+1/L+\xi^2).
\end{equation}
The potentially affected parts have total size at most \(4mn/(\kappa_1 L)\). Their
individual contributions are at most \((\sum_P H_i)^2/(\kappa_1^2 |P|)\), by the
threshold definition. On each part,
\[
  \sum_P H_i\le \left|\sum_P y_i\right|
       +O(1/\alpha)\left(\sum_{f\ \mathrm{touching}\ P}|fy|/D
                    +1_P^{\mathsf T} C H\right).
\]
This is the median inequality from Section~\ref{sec:6.5}. Sum squares divided by
\(|P|\). The first term uses \(\Pi\), the second Cauchy--Schwarz and membership,
and the third the common dominator \(J+E\) in \eqref{eq:6.1}. Its sum is \(O(\sum
|P|/n+m\xi^2)\). This proves \eqref{eq:6.8}.

Choose \(b'\) small, \(L\) large and \(t\) large so \eqref{eq:6.7} and
\eqref{eq:6.8} are much less than \(\delta\tau_1^2\) with slack for the degree
factor. Take \(U_1\) a sufficiently large later polynomial. If
\[
  \int_{L/n}^{U_1/n}|S_l|\,dl\ge\tau_1^2
\]
on some column, discard levels with \(|S_l|<\tau_1^2 n/(4U_1)\), which contribute
at most a quarter of the lower bound. Averaging gives a valid new proposal of
volume at least \(\tau_1^2 n/(8U_1)\) after removal of the overlaps. The extra
partner cost inside the proposal is small by its size, choosing \(L\) after the
cap. Find the level by sorting site magnitudes and sweeping, updating incident
counts and the sum of offending intersection sizes with multiplicity. Charge the
maximum degree for every removed occurrence in this upper bound. Reconstruct only
the winning set. Register and restart. The number of successful restarts is
polynomial by Section~\ref{sec:6.3}. In these restarts any previous frozen sites
of the current calibration can be kept permanently removed, provided their total
budget is respected, as specified below.

Otherwise let \(A_{\rm tail}\) be the union of sites with \(H_i^2>U_1/n\) on any
column. It has size at most \(4kn/U_1\). If \(S\) avoids it and \(|S|\le n/K_0\),
each \(y_j\) restricted to \(S\) has squared norm at most \(\tau_1^2+L/K_0\). Thus
\[
  1_S^{\mathsf T} A1_S\ge \alpha_1 |S|
\]
for early inverse polynomial \(\alpha_1\) and sufficiently large early \(K_0\).
Indeed a unit normalized indicator contradicting this has \(\|W^{\mathsf
T}z\|\ge\sqrt{a_0/2}\). Some \(|y_j^{\mathsf T}z|>10\tau_1\) by the error of \(B\)
with \(\alpha_1\ll M'\tau_1^2/t\), which is impossible. For a general small \(S\),
apply the bound to \(S\setminus A_{\rm tail}\) to get
\[
  \alpha_1 |S|\le 2\,1_S^{\mathsf T} A1_S+
          (\alpha_1+2\|A\|)|S\cap A_{\rm tail}|.
\]
Apply \eqref{eq:6.6} once more with these tail sites as seeds, with tolerance
small in terms of the displayed constants and the internal expansion. This gives
the small-indicator lower bound on the new Gram plus the new means, with early
loss only. The expansion transfers as before. Simultaneously retain the column
count in \eqref{eq:5.1}. In detail, write \(A_+,W_+\) for the new Gram plus
distinct part penalties and the restriction of \(W\), respectively. For a vector
\(z\) on the remaining coordinates extended by zero, \eqref{eq:6.6} and the mean
comparison give
\[
  a_0\|z\|^2\le z^{\mathsf T}Az+\|W^{\mathsf T}z\|^2
       \le \max(C_7,m,1)z^{\mathsf T}A_+ z
              +\tau\|z\|^2+\|W_+^{\mathsf T}z\|^2.
\]
Choose also \(\tau\le a_0/2\). This proves the simultaneous rank and unsigned
guarantees used in Section~\ref{sec:12.4} after applying Section~\ref{sec:6.8}.
Take \(U_1\) large after the number of snapshots to pay the deletions. For the
first repair in Section~\ref{sec:6.6}, choose its seed exponent \(v\) large
\textbf{after} \(U_1\) to pay for repeated first repairs in this additional
search. The count of earlier heat searches can depend on \(v\), but only a
successful stop of the heat procedure calls the first repair. Such a stop is
followed either by the final second repair or a registration of volume at least
\(\tau_1^2 n/(8U_1)\). The calibration constants used in this paragraph are
independent of \(v,U_1\). This fixes the order of the two seed budgets. The
inverse polynomial accuracy for actual sparse products can also use a common finer
grid with \(\ell_2\) errors below \(n^{-10}\) on the columns, using slack in these
inequalities.

\subsection{From coercivity to indicator approximation}\label{sec:6.8}

Write \(F\) for the repaired list. Suppose on small indicators the lower bound on
\(G+\Pi\) just proved holds with constant \(a'>0\). This follows also directly
from \eqref{eq:5.1} with a row bound \(L/\sqrt n\), by absorbing \(L^2 |S|^2/n\)
for \(|S|\le n/K_0\). For \(B\) meeting all parts in at most .8 of their size, the
mean terms on parts meeting it in at most \(a'/(10m)\) of their size sum to at
most \(a'|B|/10\). The other parts have total size at most \(10m^2 |B|/a'\).
Expansion gives
\[
  \alpha D |P\cap B|/4
 \ \le\ \#\{\text{violations of }B\text{ incident to }P\}
                   +D\,1_P^{\mathsf T} C1_B .
\]
A crossing not violating \(B\) needs a partner in \(B\) at the exterior endpoint.
Sum using membership and \eqref{eq:6.1}. The partner cost is at most \(D
w^{O(1)}(1/K_0+\xi)|B|\), which can be made sufficiently small. Since
\(1_B^{\mathsf T}G1_B\le4v_F(B)/D\), this proves \eqref{eq:U}.

For any \(S\) of size \(s\le n/K_0\) there is a subcollection of tested parts,
each of size at most \(2s\), such that
\[
  \left\|1_S-\sum_P1_P\right\|_1
       \le K\left(v_F(S)/D+(s/n+\xi)s\right).\tag{A}\label{eq:A}
\]
Here \(K\) is polynomial in the membership and the reciprocal expansion and
unsigned constants. Select all parts overlapping \(S\) in more than .8 of their
size, including the appropriate singletons. Their total size is at most \(5ms/4\).
Call their union \(V\). Summing expansion on the exterior pieces of the selected
parts bounds \(\sum_P|P\setminus S|\) by a polynomial times
\(v_F(S)/D+(s/n+\xi)s\), using the same partner argument on \(V,S\). The
intersection bound in Section~\ref{sec:5.4} and \eqref{eq:6.1} on \(V,V\) bound
the sum of pairwise intersections by a polynomial times \((s/n+\xi)s\). Thus
\(1_{S\setminus V}\) differs from \(1_S-\sum_P1_P\) by at most these errors in
1-norm. The parts are preserved, so the violation count on the remainder differs
from that on \(S\) by at most a degree factor times the error. Apply \eqref{eq:U}
to \(S\setminus V\), giving \eqref{eq:A}. The right side can always use the
original unrepaired list instead. For a subsample with normalized Gram error
\(\zeta\), use \(1_S^{\mathsf T}G_{\rm sample}1_S\le 4v_{\rm original}(S)/D+\zeta
s\) before repair, with the corresponding normalizations. This adds \(\zeta\) to
\(\xi\) in \eqref{eq:A}.

Parts after a projection or pin cleanup may be used directly as tests, expressing
them by the cumulative generators in a filtration. All intermediate additions in
this section obey the same lifetime bound, since new registrations obey the
overlap rule, split counts are charged to smaller sides and removed sites are made
inactive permanently. This completes the general calibration under the stated
numerical inputs.

\section{Calibration for light records}\label{sec:7}

Here all four occurrences of a record are distinct. Before auxiliary sampling
assume, after normalization by reference degree \(D=n/w^{O(1)}\), that
\textbf{all} two-role entries are at most \(w^{J_0}/n\), for some fixed large
\(J_0\). Same-sign matrices also satisfy \eqref{eq:6.1}. Put \(P'=w^{M_0}\)
rounded to a power of two, with \(M_0\) large after \(J_0\). A small power in this
section is \(w^{C\kappa_\ell+o(1)}\) for a constant fixed before \(\kappa_\ell\)
is made sufficiently small. Constants can depend on \(J_0,M_0\). In particular all
the small exponents below can be made less than a prescribed positive number.
Absolute polynomial exponents in \textbf{work on the sampled incidences} must be
bounded independently of \(M_0\).

We need the conclusions of Section~\ref{sec:6} with inverse small powers of loss,
internal expansion and coercivity, small powers for rank, delocalization and the
constants of \eqref{eq:A},\eqref{eq:U}, and a lifetime generator membership of
\(O_{J_0,M_0,\kappa_\ell}(\log^2 w)\). They apply to an auxiliary sample after
deletions. On the original rows \eqref{eq:A} has the sampling error term, and the
joint loss on original marker tests is controlled as below. The analytical
application with no sampling has the same claims. The proof uses bounded opposite
incidences to get the improved exponents.

\subsection{Two ways to sample}\label{sec:7.1}

For projection histories and the light width history, which are already selected
sparse records, one may use~\cite[\S5.3]{yin} as in Section~\ref{sec:6.4},
splitting the list by actual terminal index before mixing, using one common degree
reference. Choose absolute accuracy per such sublist so their summed normalized
error on each threshold is at most \(\zeta\), where \(\zeta\le w^{-.008}\) may be
an arbitrarily prescribed inverse polynomial. Take the number of colors in that
subroutine equal to \(P'\) times its fixed averaging count, both dyadic, to have
normalization \(D/P'\). This is below \(n^{t_0}\). The full degree bound follows
from balancing site counts with power accuracy and summing, also for sparse index
classes. Actual repetitions already representing the integer temporal weights are
ordinary units. The time on the original rows is per incidence a fixed polynomial
in \(w\) and \(1/\zeta\) and the number of stages, \textbf{independent} of \(P'\),
plus the stated power-saving setups. The fixed polynomial dependence on the
inverse accuracy follows from the choices of the row Gram accuracy parameter, the
norm selection count and the arithmetic for the fixed-degree matrix operations
in~\cite[\S\S5.1--3]{yin}. In particular for \(\zeta=w^{-O(u)}\) it is
\(w^{O(u+1)}\) when the stage and other early powers are bounded by \(w\). The
count exponent of the setup may depend on \(M_0\). The sample at any threshold is
the union of the samples of the eligible index classes. No guarantee is asserted
for arbitrary filters of a sampled list.

For the light dense histories \(D=n/w^{o(1)+O(\kappa_\ell)}\), we need a sampling
procedure with no fixed positive power of \(w\) in the work per unsampled
incidence. We prove it next. Process the eligible integer occurrences in
descending terminal index order so every relevant list is a prefix.

\subsubsection*{A prefix estimate in linear work}

Let \(P_*\) be any dyadic polynomial in \(w\). Given \(m\le CN\) rows of site load
\(O(n)\), one can select a sublist such that on every prefix the scaled counts
\(P_*\) times the sampled counts differ from the original by \(O(n/w^{.01})\) in
the operator norm of each role-pair matrix and in the maximum error of every site
count. The total time is \(O(m+n^{1.8} w^{O(1)})\) after a common \(O(N)\) memory
initialization, with a constant allowed to depend on the polynomial. All the
choices are deterministic.

Factor \(P_*\) into a constant number of dyadic steps \(H\le w^{.003}\). Suppose
the current scaling is \(P\), starting at 1. Write \(D_0=n/P\). The current site
load is \(O(D_0)\) by the degree errors proved below. For a keep bit \(b\), write
\(\sigma=Hb-1\). The two outcomes have mean zero at the hypothetical probability
\(1/H\). For each pair of roles and each cell of that matrix take the first
\(L=\lceil w^{.06}\rceil\) occurrences as light. Divide the rest into successive
chunks of \(r=\lceil w^{.058}\rceil\) occurrences, with a possible incomplete last
chunk. At each endpoint \(v\) keep
\[
  D_v=\sum_{\text{incident chunks }c}\left(S_c^2-\sum_{e\in c}\sigma_e^2\right),\qquad S_c=\sum_{e\in c}\sigma_e .
\]
Its next change is \(2S_c\sigma\), with current partial sum \(S_c\) before the
insertion, of mean zero and magnitude at most \(B=2rH^2\). Include also signed
degree counts with this same bound. For any one such process \(X\) use, with \(R\)
the number of remaining potential updates out of a fixed \(O(D_0)\) bound,
\[
  \Phi=X^4+8R B^2 X^2+4R^2 B^4 .
\]
The mean change is nonpositive. The fourth-power change in expectation is at most
\(8B^2X^2+3B^4\), by expanding and bounding \(4|X|B^3\le2B^2X^2+2B^4\), and
decrementing \(R\) pays this cost.

For the light counts partition the first sites in each role pair into panels of
\(k=\lceil P w^{.22}\rceil\) sites and a tail. On a panel let \(Z\) be the signed
light-count matrix and \(G=ZZ^{\mathsf T}\). Put \(\Psi=\sum G_{ab}^2\) over all
pairs of roles, panels and ordered \(a\ne b\). A change at \(a,j\) adds \(\sigma
Z_{bj}\) to its off-diagonal entries. The first-order change of \(\Psi\) has mean
zero, and the second order is \(O(k H^4 L^2)\). Choose the bit minimizing the
change of the sum of \(\Phi\)'s plus \(w^F\) times the first-order change of
\(\Psi\), using \(G\) rounded to additive \(O(n/w^{F'})\) in that first-order
change. The rounded first-order changes also have mean zero. At every prefix
\[
  \sum\Phi+w^F\Psi
 \le O(n^3 B^4+n^2 w^F k H^4 L^2+n^3 w^{F-F'} k H^2 L).
\]
For a polynomial upper exponent \(p_0\) on \(P_*\), choose \(F\) large after
\(p_0\), then \(F'\) large after \(F\). This gives \(\Psi\le n^3 w^{-100-10p_0}\),
and \(|D_v|\) and signed degree errors at most \(n^{.8}\). The number of heavy
chunks incident to a site is \(O(D_0/r)\), including incomplete ones because every
participating cell had \(L\ge r\) earlier occurrences. Cauchy--Schwarz gives
absolute row and column sums \(O(D_0 H/\sqrt r)\) on heavy entries. On light
entries,
\[
  \|Z_{\rm all}\|^2\le\sum_{\rm panels}\|G\|
 \le O(n D_0(HL)^2/k)+\sqrt{O(n/k)\Psi}
 \le O(D_0^2/w^{.08}).
\]
Thus the error per step is \(O(D_0/w^{.02})\). Sum with the previous scaling \(P\)
to get the stated bound.

For implementation, store exact word-sized heavy counters per cell, with
timestamps. For each light column-panel store the short \(Z\) entries in
contiguous groups of \(\lfloor w^{.4}\rfloor\) sites. For each panel keep the
exact \(G\) at its last refresh and store a contiguous row of its rounded copy, in
units a power of two comparable to \(n/w^{F'}\). Accumulate recent increments to
off-diagonals in a separate short array, writing \textbf{only} row \(a\) for an
event at \(a\). The two transposed contributions together give the exact
correction. Refresh after \(k^2\) light events in that panel, in \(O(k^2)\) work.
Between refreshes the error from the ignored changes is at most \(k^2 H^2 L\) per
entry, negligible compared with the rounding tolerance. All short entries have
\(O(\log w)\) bits. Tables on one group of \(w^{.4}\) of them handle the inner
product in short units, the correction update, and the light column change. Each
event costs \(O(1+k/w^{.4})=O(P)\). The choice of group exponent strictly larger
than .22 is needed for this bound. The current stream has length at most
\(m/P+n^{1.8}w^{O(1)}\) from the degree discrepancy. Multiplying the additive term
by a polynomial in \(w\) preserves the power saving. Direct-addressed arrays are
reused by timestamps, while the \(O(nk)\) panel entries can be initialized
separately per call. All costs of powers in the potential are on constant numbers
of words.

In the dense use the normalized prefix error is at most \(w^{-.008}\) for
sufficiently small light exponents. The total sample size is \(O(nD/P')\) up to
the power-saving additive term. The first sparse version gives the same
conclusions with the stronger error \(\zeta\). In both cases each normalized
sample pair matrix is within the given error of its unsampled counterpart. Thus
every sublist of the sample inherits nonnegative partner domination with error
\(\le w^{-.007}\), and a corresponding domination on \textbf{any} pair with main
term \(w^{O(J_0)}/n\). Raw sample entries are at most \(w^{M_0+O(J_0)+O(1)}/n\),
allowing also the repetitions of the sparse sampling procedure by increasing
\(J_0\) to include its averaging power.

\subsection{Sizes of the sets in the searches}\label{sec:7.2}

In this subsection use \(D_s=D/P'\) as reference or \(D_s=D\) in the unsampled
analytical version. All matrices and degrees are normalized by \(D_s\). Maintain a
minimum degree \(\beta\) by peeling, giving singleton tests on peeled sites. Here
\(\beta\) is an inverse small power sufficiently small after the desired removal
budget. When registering a proposed set \(A\) of size at most \(\sigma n\), delete
its violations and double contacts and additionally peel every site \(v\) with
\((C1_A)_v>\rho\), where \(C\) is the current normalized symmetric partner matrix.
Choose \(\rho\) small after the expansion threshold and \(\sigma\ll\rho\). The
extra number of peeled sites is \(O(\xi_s^2 |A|/\rho^2)\) by applying the partner
bound to this exceptional set and \(A\), where \(\xi_s\le w^{-.007}\) includes the
sampling error. Future sublists have the pointwise bound into this root and its
descendants at every remaining site.

Use internal undirected expansion \(\alpha\) and split whenever the cut search
below returns a boundary at most \(\delta\) times its smaller side, with
\(\delta\ll\beta\) an inverse small power and \(\alpha\) a suitable constant times
\(\delta^2\). Restore by peeling first and splitting the new set before
registration, then restore the older ones too. On a preserved part every incident
occurrence contributes to internal opposite degree. The opposite domination on
this part forces size at least \(n w^{-O(J_0+1)}\). The same is true of the
smaller side of any cut actually split after peeling, since its induced degree sum
is at least \((\beta-\delta)\) times its size. The sampling error is much smaller
than \(\beta\). The cutoff exponent is independent of \(M_0\).

We show a bound of \(O(\log w)\) historical roots through a site. In each
factor-two size band fix a large constant \(r\), to be chosen after
\(M_0,J_0,\kappa_\ell\). As before run a walk with marks from any \(r\) such roots
which meet. The common time sufficient to mix the latest root walk to variation
\(1/(100r)\) is \(t=O_{M_0,J_0,r}(\alpha^{-2}\log w)\), allowing a term
\(O(\beta^{-1}\log w)\). Indeed use the first nonidle move and the raw entry bound
as in Section~\ref{sec:2.2}. Sites are distinct in a row in this application.
Require the proposal overlap with an old part to be at most \(1/(1000r)\) of it.
The success probability of separating all marks exceeds .9.

Every successful binary splitting tree has some path with at least
\(l=\lceil\log_2 r\rceil\) splits. Prescribe only the first \(l\) groups and child
choices on that path and their waiting times. There are at most \(C_r(t+1)^l\)
prescriptions. An unsplit move has column sums at most one. For a split to the
prescribed child at a fixed destination \(y\), the other destination must lie in a
specified root of the other child. At the latest registration the pointwise
partner bound into that root at \(y\) is at most \(\rho\). At most two starts are
possible per row. Thus the transition along the chosen branch has column sums at
most \(O(\rho)\). A uniform start gives
\[
  |\bigcap_{j=1}^r S_j|\le C_r n((t+1)C\rho)^l .
\]
If \(2r\) such roots ever meet a live site when the latest registers, one fixed
\(r\)-subset has a common opposite endpoint on at least \(c_r\beta\) incident
mass, by pigeonholing. Their intersection has size at least \(c_r\beta n
w^{-M_0-O(J_0)-O(1)}\). Choose \(\rho\) with \((t+1)C\rho\le w^{-c'\kappa_\ell}\)
for fixed \(c'>0\), then \(r\) sufficiently large, giving a contradiction. The
constant dependence of the walk time on \(r\) is absorbed for large \(w\). There
are \(O_{J_0}(\log w)\) bands. A removed point of a proposal costs at most one
peeling in its lifetime. Each surviving point is charged to one registration, and
smaller sides cost \(O_{J_0}(\log w)\) per registration by the minimum sizes.
Therefore the total proposal volume is \(O(n\log w)\) and generation volume
\(O(n\log^2 w)\). These bounds also pay the additional pointwise pruning. The
standard peel and split and violation budgets fit any prescribed inverse small
power with fixed additional slack.

\subsection{Low eigenvalue searches at controlled cost}\label{sec:7.3}

We describe why a much later sampling power does not force a larger scan exponent.
The absolute values of the off-diagonal part of a Gram, or of an internal
Laplacian, are entrywise dominated by the symmetric matrix of all different-site
co-occurrences on the original sample before edits, divided by \(D_s\). This
latter matrix differs in norm by \(O(w^{-.008})\) from a bounded-sum matrix of
entries at most \(w^{O(J_0)}/n\). Its own entries are at most
\(w^{M_0+O(J_0)+O(1)}/n\). For an even \(2l\), \(l\ge 1000(M_0+C J_0+1)\), the
trace of the \(2l\)-th power of any such signed submatrix \(D'\) is bounded by
\[
  C^{2l}\left(w^{O(J_0)}+w^{M_0+O(J_0)+O(1)}(w^{-.007})^{2l-2}\right).
\]
Indeed first take absolute values in every trace product. Apply the Schatten
triangle inequality to the full dominator, using its squared Frobenius bound on
the discrepancy times the operator error to power \(2l-2\). Consequently at
threshold \(\beta/100\) the numerical rank is at most \(R=w^{C'(J_0+1)}\) with an
absolute exponent multiplier. Take \(\kappa_\ell\) small enough that
\((100/\beta)^{2l}\le w\). The value of \(l\) appears only in this analysis.

Consider \(A=G+\Pi\), or an internal combinatorial Laplacian divided by \(D_s\).
In each case the ordinary degree diagonal is at least \(\beta\) and additional
mean terms are positive semidefinite. Obtain an operator approximation of the
signed off-diagonal interaction, before the mean terms, to error \(\beta/100\)
by~\cite[\S5.1]{yin}, on dyadic weight layers. Nominal degrees are at least
\(n/w^{M_0+O(J_0)+O(1)}\), and input weights can be rounded to a sufficiently fine
common grid. The thin factor dimension can depend polynomially on \(w^{M_0}\),
with cost \(n w^{O(M_0+J_0+1)}\) for thin algebra, besides the input scan times an
absolute polynomial in \(w\) and the power-saving setup. Diagonalize in the thin
column space and drop absolute eigenvalues below \(\beta/30\), using constant
slack in the cutoffs. The retained dimension is at most \(R\) after increasing its
constant. For an orthonormal basis \(V\) of the retained span and a unit vector
\(z\) with \(z^{\mathsf T}Az\le\beta/5\), one has \(\|V^{\mathsf T}z\|\ge
c\sqrt\beta\) since a bounded-norm retained interaction must contribute at least
\(\beta/2\) in magnitude. This holds for the whole low spectral subspace.

Here are details on the reduction to \(V\). Symmetrize the thin approximation,
writing it as \(UJU^{\mathsf T}\) with \(U\) the concatenated, scaled left and
right factors and \(J\) of bounded norm. The bounds of~\cite[\S5.1]{yin} give
\(\|U\|\le n^{C_0}\) for some fixed \(C_0\). First use the thin Gram of \(U\),
discarding directions of singular value below \(n^{-C_0-40}\) with a factor-two
transition. The product changes by \(O(n^{-39})\), by the triangle inequality for
the two changed factors. Normalize only retained directions. Diagonalization on
this space to accuracy \(n^{-25}\) and a transition of width \(\beta/500\) at the
indicated cutoff thus suffice. This larger thin space is used for setup only.
Computations on the incidence list that follow this setup use the reduced \(V\).

For any desired inverse small power \(\theta\le\beta/20\), approximate the low
eigenspace projector to operator accuracy \(n^{-20}\) at some cutoff in
\([\theta,2\theta]\). We always represent a projector by an orthonormal column
basis. Divide this interval into \(2R+4\) consecutive subintervals. For each
\([l_i,r_i]\) apply to \(V\) a polynomial in \(A\) between 0 and 1 on the
spectrum, at least \(1-n^{-100}\) at and below \(l_i\) and at most \(n^{-100}\) at
and above \(r_i\). A binomial lower-tail probability on \(A/C\),
\(C\ge\max(1,\|A\|)\), at the midpoint threshold divided by \(C\), has these
properties with degree \(O(w(CR/\theta)^2)\) by the binomial tail bound.

Use a singular value cutoff at \(n^{-5}\) with a factor-two transition on the
filtered matrix \(Y_i\). If \(a_i\) is the retained count, then
\[
  \dim E_{(-\infty,l_i]}(A)\ \le\ a_i\ \le\ \dim E_{(-\infty,r_i)}(A).
\]
Indeed \(Y_i^{\mathsf T}\) has minimum gain \(\Omega(\sqrt{\beta})\) on the first
eigenspace by the coverage estimate for \(V^{\mathsf T}\) applied after filtering.
The component of \(Y_i\) on the complement of the last space has norm at most
\(n^{-100}\). Both bounds have room for matrix error \(n^{-60}\). Thus the counts
are nondecreasing, bounded by \(R\), and two consecutive counts are equal. At
their common endpoint the count equals the dimension below the endpoint and there
is no eigenvalue there. The retained left space for the lower interval has
projection onto the high space of norm \(O(n^{-55})\) by dividing the high
component by the smallest retained singular value. Equal dimensions now imply the
projector estimate, by the singular values of the matrix of inner products of the
two orthonormal bases. Only one filtered matrix and the preceding retained basis
need be kept.

Use sparse products for the polynomial filter. For example, if \(F_{h,j}\) is the
probability of at most \(j\) successes in \(h\) trials evaluated at \(P=A/C\) and
applied to \(V\), then
\[
  F_{h,j}=(I-P)F_{h-1,j}+P F_{h-1,j-1}.
\]
Set the terms with negative \(j\) to zero and those with \(j\ge h\) to \(V\). The
exact values have norm at most one. Rounding errors grow by at most two per
recurrence level plus local error, since \(\|P\|,\|I-P\|\le1\). A sufficiently
large constant times the degree plus \(O(w)\) fractional bits, with slack for
summation, suffices. The required number of fractional bits in this recurrence is
bounded independently of the initial thin factor dimension, after rounding the
reduced basis to sufficient inverse-polynomial accuracy in \(n\). The number of
actual sparse passes is polynomial in \(R,w,1/\theta,1/\beta\) with absolute
powers.

For the thin Gram calculations one can use largest-pivot Jacobi rotations. Each
exact rotation reduces squared off-diagonal Frobenius norm by a fraction
\(\Omega(1/r^2)\) in dimension \(r\). If norms are bounded by \(n^{C'}\), a
prescribed residual \(n^{-L}\) needs \(O(r^2(C'+L)w)\) rotations up to constant
slack. One stops when every entry is below the chosen off-diagonal tolerance
divided by \(r\), so the selected pivot before stopping is bounded away from zero
by that quantity. Direct two-by-two diagonalization to higher inverse-polynomial
accuracy and normalization are then sufficient. The perturbations accumulate
additively up to polynomial factors by orthogonality, comparing with the product
of the actual reference rotations. This supplies an approximately diagonal Gram in
an approximately orthonormal basis. Discarding entries of small diagonal before
inverse square roots, and taking the residual smaller than all inverse powers lost
in normalization, gives the stated singular subspaces with slack. In particular
the squared-singular-value calculation for the filters can use residual
\(n^{-150}\). These estimates require no eigenvalue spacing within a retained
subspace.

For the internal graph use threshold a small constant times \(\delta^2\). Either
the second eigenvalue is at least this threshold, giving the required expansion on
smaller sides by testing centered indicators, or a nearly mean-zero low vector can
be projected off the constant direction and swept by the ordinary Cheeger
inequality with equalized degrees through holding probabilities. It gives a cut of
cost at most \(\delta\) per smaller-side site, with strict slack in the constants.
All sweeps can count actual boundaries in the incidence lists. Singletons need no
search.

\subsection{Searching for a new part}\label{sec:7.4}

At a restored snapshot let \(Z\) be an orthonormal basis of the low space of
\(G+\Pi\) just computed. If its largest row norm is at most \(2Q_1/\sqrt n\),
stop. Then \(\operatorname{rank}Z=O(Q_1^2)\), and \eqref{eq:5.1} holds with
\(W=Z\) and a constant multiple of \(\theta\) for \(a_0\), allowing the stated
approximation. Here \(Q_1\) is a large small power. Otherwise project the
maximizing unit coordinate to the low space and normalize its sup norm to 1. The
resulting \(z\) has
\[
  \|z\|_2\le2\sqrt n/Q_1,\qquad \|(G+\Pi)z\|_\infty\le 4\theta .
\]
Indeed for the exact projector its largest diagonal is the square of the largest
row norm and the absolute entries of the restricted low operator are bounded by
\(2\theta\) times products of row norms. The numerical projector error leaves room
in these bounds.

We need small part means as in Section~\ref{sec:5.4}, now with a sampling error.
With the same \(E=R^{\mathsf T}R-I\), use \(y_j=E^j e_S\). From nonnegativity and
\(E\le O(1/\alpha)R^{\mathsf T} C R\) we have
\[
  \|y_{j+1}\|_2\le (C'/\alpha)
       \left((m+1)^j\sqrt{C'm|S|/n}+m\xi_s\|y_j\|_2\right).
\]
Here \(\|Ry_j\|_1\le (m+1)^j\sqrt{|S|}\). Since every current part has size at
least \(n w^{-O(J_0+1)}\), for a fixed \(r'=O(J_0+1)\) sufficiently large this
gives \(\|y_{r'}\|\le w^{O_{J_0}(\kappa_\ell)+o(1)}\sqrt{|S|/n}\). Iterate
\(R^{\mathsf T}z=R^{\mathsf T}(G+\Pi)z-E R^{\mathsf T}z\) that many times. By the
weighted sup bound for \(E\) and the preceding row estimate, all part means and
\(\|Gz\|_\infty\) are at most any prescribed inverse small power \(\lambda\), by
taking \(\theta\) small and \(Q_1\) large. The internal walk estimate of
Section~\ref{sec:7.2} gives
\[
  \sum_{i\in S}|z_i|\le L_1(\lambda |S|+1_S^{\mathsf T} C|z|)
\]
with \(L_1\) a small power.

Put \(A(t)=\{i:|z_i|\ge t\}\). The degree at a maximizing site gives \(|A(1/5)|\ge
c\beta n w^{-M_0-O(J_0)-O(1)}\) by the largest raw entry and the bound on \(Gz\).
For any \(v\in A(t)\), at levels \(t\) bounded below by a fixed positive constant,
incident weight \(\Omega(\beta t)\) must lead to another site in \(A(t/4)\).
Otherwise the contribution with the sign of \(z_v\) at \(v\) would exceed
\(\lambda\). Apply the all-pair domination of Section~\ref{sec:7.1} on
\(A(t),A(t/4)\). Either \(|A(t/4)|\ge c'\beta t n w^{-O(J_0)}\) or \(|A(t/4)|\ge
w^{.005}|A(t)|\), since \(\xi_s\le w^{-.007}\). Thus for some \(t_0\) bounded
below by a positive constant depending on \(M_0,J_0\) one has \(|A(t_0)|\ge n
w^{-C(J_0+1)}\) with \(C\) independent of \(M_0\).

Choose a large small power \(J_2\) after \(L_1\), the overlap bound and the cut
budget. Try \(t=t_0,t_0/J_2,\ldots\) until \(|A(t/J_2)|\le w^{.001}|A(t)|\). There
are \(O(J_0+1)\) steps, so \(1/t\) is still a small power. Use levels
\(A_l=A(lt/J_2)\), \(1\le l\le J_2\). Choose an inverse small power \(\sigma'\)
sufficiently small after the worst possible \(1/t\) and \(J_2\), and take \(Q_1\)
sufficiently large that \(|A_1|\le n\sigma'/2\) by the 2-norm estimate. Increase
\(b'\) until first contact
\[
  |A_l|\le n\sigma'2^{-b'l/J_2},\qquad
          |A_j|=n\sigma'2^{-b'j/J_2}.
\]
Since \(|A_{J_2}|\ge n w^{-C(J_0+1)}\), we have \(b'=O_{J_0}(\log w)\) and \(j\ge
J_2/b'\). Put \(s=jt/J_2,\ A_0=A_j,\ L_2=A_1\). The strip \(A_{j-4}\setminus A_j\)
has size \(O_{J_0}(\log w/J_2)|A_j|\).

As in Section~\ref{sec:2.2}, charge rows touching \(A_j\) with a same-side partner
in \(A_1\), or with both opposite sites in \(A_1\) and capped level sum at least
\(j-6\). The total normalized charge is
\[
  O\left(J_2^2(\sigma'+\xi_s w^{.001})\right)|A_j| .
\]
The product of the two barriers controls the product term. The preliminary plateau
controls the additive operator term even at a very low contact. Test
\(\operatorname{sgn}(z)1_{A_0}\) against \(Gz\). Off the charged rows the estimate
of Section~\ref{sec:2.2} gives a nonnegative product for two active opposites and,
on a single active occurrence, a product at least \(t/J_2\) except at the strip,
where it is at least \(-2t/J_2\). The normalized preservation violations are at
most
\[
  O\left(\frac{\log w}{J_2}+\frac{J_2\lambda}{t}
                  +\frac{J_2^3}{t}(\sigma'+\xi_s w^{.001})\right)|A_0|.
\]
This is small compared with the prescribed budget. All choices have exponents
bounded by fixed multiples of \(\kappa_\ell\) with \(J_0,M_0\) fixed. Thresholds
can be tested by enumerating the levels and actual violations with slack.
Computing the analytical first contact is unnecessary.

Remove intersections with parts meeting \(A_0\) in at least \(a'\) of their size,
where \(a'\) is the fixed overlap requirement from Section~\ref{sec:7.2}. Write
\(h'\) for the sum of their sizes. The internal walk estimate and \(C(S,|z|)\le
O(t/J_2)|S|+C(S,L_2)\) give
\[
  s a' h'\le L_1\left[ O(\lambda+t/J_2)h'+
                O(m)(h' |L_2|/n+\xi_s\sqrt{h' |L_2|})\right].
\]
Here one needs \(L_1/j\ll a'\), which follows from the lower bound on \(j\) and
the choice of \(J_2\). Take \(\sigma'\) sufficiently small and absorb the \(h'\)
terms. Squaring and using \(|L_2|\le w^{.001}|A_0|\) shows that the removed volume
is arbitrarily small compared with the cut budget times \(|A_0|\). The surviving
proposal satisfies all requirements, including the size cap by \(Q_1\). Each
proposal has size at least \(n w^{-C(J_0+1)}\) up to a constant factor.

The number of scans of a sampled system, counting proposals, cuts and threshold
changes, is at most \(w^{O(J_0+1)}\) for a small-power number of snapshots. This
follows from the minimum physical sizes, total volume, and the absolute-degree
polynomial work in Section~\ref{sec:7.3}. Use a queue for degree peeling. After
each threshold deletion, cut or proposal, exhaust the queue before another
eigenvalue computation. When restoring the parts, a pass examines the active parts
until it either finds a split, restarting restoration with the resulting
deletions, or certifies all current parts. In particular one does not restart a
full pass at each site peeled. Each split is charged to its smaller side of size
at least \(n w^{-C(J_0+1)}\), even if that side is subsequently peeled. During
formation of a new root, charge its initial splits to its proposal. The number of
active parts in a pass is bounded by the membership and the same size lower bound.
Thus even examining them separately by full scans adds only an absolute power of
\(w^{J_0+1}\). Incidence queues use at most the lifetime membership factor.
Initializations and thin algebra cost \(n^{2-c'}w^{O(M_0+J_0+1)}\) per call for
some absolute \(c'>0\). Choose \(M_0\) sufficiently large after the absolute scan
exponents. By Section~\ref{sec:6.8} this proves the claims on the sample and
\eqref{eq:A} with the stated error on the unfiltered histories.

Finally, a cumulative generator born at one threshold is annihilated on that
threshold's preserved list. On the corresponding original eligible list its
violations are bounded by its sampled squared-indicator energy before repair, in
the appropriate normalization, plus \(\zeta\) times the generator size. A deleted
sampled row contributes to at most four times the lifetime membership in this sum,
counting its four sites. The generator support sum is \(O(n\log^2 w)\). Summing at
the individual birth thresholds gives the joint omission bound on the original
lists for every activation index, with inverse small-power accuracy as prescribed.
In particular the chronological estimates use the \textbf{original} selected
records. The repaired sample is available for exact linear combinations of real
rows in the analysis because it consists only of such rows.

\section{Counting new disagreements over time}\label{sec:8}

This argument is combinatorial. In particular none of the auxiliary partitions in
its proof have to be computed. We give the details because a union bound over the
stages can make the parameter choices circular.

Consider \(T=R^s\) dates with the tree of Section~\ref{sec:4.1}. Write \(d\) for
the reference degree per date, \(d_I=d|I|\) at a node. There are \(m=2n\) sites.
The list of records obeys the load and partner bounds \eqref{eq:6.1} with these
reference degrees, allowing fixed constants. Each record has an index
\(r\in[1,b]\) where \(b\le T^{1/2}\). At a date we have proposed tests \(P\) with
threshold \(a(P)\in[1,b]\), so a record of index \(r\) is subject to the test if
\(r\ge a(P)\). Test size is at most \(m/Q\), and at most \(M_1\) proposals contain
any given site at the date. Assume the following.

\begin{enumerate}
\item
  Every current record being counted violates at least one applicable test,
  meaning \(h1_P\ne0\).
\item
  For each date and each ancestor \(I\), at most \(\epsilon n d_I\) earlier
  records in \(I\) violate \textbf{any} of that date's applicable tests. This is a
  bound on a union for one date. In testing an older row use its own index.
\end{enumerate}

It suffices to assume these conditions on the final sublist being counted. The
indices, sublist and proposals can be adaptive.

\begin{lemma}[First disagreements over time]\label{lem:time}
 For a desired saving \(w^{-A}\) and a given polynomial bound \(M_1\), one can
choose \(R\) a power of \(w\) up to dyadic rounding, then \(Q,1/\epsilon\)
sufficiently large powers independent of the fixed \(s\), so the count is at most
\(ndT w^{-A}\). When all rows have four distinct sites and the light opposite
bound of Section~\ref{sec:7} before sampling, one can use small powers for
\(R,Q,1/\epsilon\) for small-power \(M_1,w^A\). In the latter case the constants
in the powers need not grow with the fixed exponent of the raw light bound.
Constants in front of the estimates may depend on it. As everywhere, power choices
have slack to absorb these constants for all sufficiently large \(n\).

\end{lemma}

\subsection{Refining a family of sets}\label{sec:8.1}

Use a single node's partner measure. We present proposals of size at most \(m/Q\),
some committed and others tried and rolled back. Suppose total committed size is
at most \(U m\). A proposal is partitioned into pieces, each eventually an entire
cell of some base. A base is a fixed set with a refining partition. Distinct bases
may overlap. The insertion cost is the size of the new base plus all smaller sides
of binary cell splits. Ignore empty pieces.

We give a construction with three properties. Write \(l=w\) in general and
\(l=O(\log w)\) in the light case.

\begin{itemize}
\item
  Each site has \(O(l)\) base memberships. Total cost of commitments is
  \(O(ml^2)\). No trial contributes to this total unless committed.
\item
  Outside an exceptional set of \(o(1)nd_I\) records, at every prefix any row
  killing the committed indicators kills every resulting cell indicator. The loss
  can be made at most \(\delta nd_I\) by choosing \(Q\) large after
  \(U,1/\delta\). More precisely the main charge is \(O(d_I/F)\) times committed
  volume, for an adjustable \(F\). The negligible remaining terms can be made
  smaller than any prescribed inverse polynomial.
\item
  If a trial is rolled back with cost at most \(\lambda |P|\), \(0<\lambda<1/4\),
  old cells cover disjoint portions of \(P\) with \(O(\lambda)|P|\) omissions and
  total excess of the covering cells over their portions at most
  \(O(\lambda)|P|\). To see this discard the new base. For each old cell follow
  larger children down its splitting tree. All other descendants together cost at
  most the sum of smaller sides in the tree. Discard selected pieces other than
  that descendant and, if selected, cover it with the old cell. Counts of excess
  here allow multiplicity.
\end{itemize}

One can store a subfamily of cells for use as snapshots. Store each new base and
thereafter store a child if its size is at most \(1/(1+\lambda)\) times the size
of its most recent stored ancestor. The current cell has an available superset
with at most \(\lambda\) times its size in excess. Membership in all stored cells
is \(O(l^2/\lambda)\). Thus both the approximation for a rollback and the exact
cell decomposition for a commitment give covers by stored cells within the same
order of error. Each stored cell was an actual cell at its birth.

\subsection{Construction and exceptions}\label{sec:8.2}

For a name \(j\) use \(\alpha_j=|P_j|/m\) for the relative size of the original
proposal, even if only a remainder becomes a base. For nonempty lists of distinct
names \(J\) write \(k=|J|\), \(\ell_J=-\log_n\prod_{j\in J}\alpha_j\), and
\(h_*=c/20\), with \(\gamma<h_*/4\). Impose the capacity \(mH(J)\) on every
intersection of bases in \(J\), where
\[
  H(J)=F^{k-1}(k!)^2 n^{-\ell_J+\max(0,\ell_J-h_*)/2}.
\]
Take \(Q\ge (F(2w)^2)^4\) and \(Q\gg U\). At \(k=\lceil w\rceil\) the capacity is
below one. In the light case truncate as described shortly and \(Q\ge F^4
w^{4\kappa_\ell}\) suffices. Increase powers with slack as needed.

Insert a remainder \(S\), initially the new proposal. As long as it violates any
intersection bound, choose a violation of smallest \(\ell\) involving \(S\) and
old names \(J\). All proper sublists satisfy their bounds and \(J\) is nonempty.
Put
\[
  D'= S\cap\bigcap_{j\in J}A_j
\]
where \(A_j\) are the old bases. Split the cells of one such base along \(D'\),
assign the resulting inside pieces to the proposal and remove \(D'\) from \(S\).
At the end make \(S\) a new base. This terminates as every step removes sites. The
membership bound gives the cost bound by the halving argument for smaller sides.

Exclude any label with both endpoints in a committed proposal. The cost is
\(O((1/Q+\xi)d_I)\) times committed volume. At each violation also mark all labels
with one endpoint in \(S\cap\bigcap_{j\in V}A_j\) and the other in \(\bigcap_{j\in
J\setminus V} A_j\), for all proper \(V\subsetneq J\). Off the exclusions, a row
killing \(S\) and all current cells kills \(D'\). If one side touches \(D'\), the
other side must have an \(S\) occurrence. Any missing bases there must be supplied
by its partner, which would make a marked label. Thus the opposite occurrence lies
in \(D'\) as well. Since there is at most one occurrence per side in a base, the
two lie in the same old cell of the split base. The new cells and the remainder
are killed. This induction proves the prefix assertion. Shared occurrences are
harmless in this reasoning.

For the rectangles the two sides have capacities \(H_1,H_2\) on proper sublists of
sizes \(a,k-a\) of the full violation list of size \(k\). We have
\[
  \frac{H_1 H_2}{H}\le \frac{1}{F \binom{k}{a}^2},
\]
with another factor \(n^{-h_*/2}\) if both \(\ell\)'s are at least \(h_*\). In
this case use the raw entry bound in \eqref{eq:6.1}. Otherwise use the mixing
estimate for degrees into the low-\(\ell\) side. Here are details ensuring its
uniformity.

There are at most \(n^{2h_*}\) sublists of product at least \(n^{-h_*}\) up to a
constant, since \(\sum_J(\prod_{j\in J}\alpha_j)^2\le\exp(U/Q)\). For an upper set
involving the pending proposal, take its intersection using \(S\) at each
low-\(\ell\) violation and once after all low-\(\ell\) violations there. Each
violation empties its particular intersection and all low-\(\ell\) violations are
handled first. Hence \(O(n^{4h_*})\) possible upper sets suffice. Those used have
the required capacity, by minimality at the snapshot or by absence of low-\(\ell\)
violations at the last such snapshot. Later remainders only shrink. For fixed
bases use their actual intersections. The capacity of this side is at least
\(n^{-h_*}\). By \eqref{eq:6.1} outside \(O(n\xi^2 n^{2h_*})\) sites per upper set
the degree into it is at most a constant times \(d_I\) times its relative
capacity. Exclude all incidences at these sites. Even polynomially many systems in
\(w\) cost a power saving in \(n\). For the rest the rectangle count is \(O(md_I
H_1 H_2)\) or smaller. Summing over splits using
\(\sum_{a=1}^{k-1}\binom{k}{a}^{-1}\le 2\) and \(|D'|>mH\) costs \(O(d_I
|D'|/F)\). This proves the charge. Only commitments have been used in this
argument.

For light lists use capacities up to length \(2r_*\) for a sufficiently large
constant \(r_*\). When membership first reaches \(2r_*\) add a singleton test at
that site and ignore it in later insertions, using the singleton for its
contribution to any proposal. Leave all its original bases intact. For an eligible
row touching it, one of the opposite sites must lie in the intersection of at
least \(r_*\) of these bases, since each is killed. These intersections have size
\(O(m w^{-\kappa_\ell r_*})\) by the capacity bound, using fixed \(r_*\). Sum once
per site the raw opposite bound over the at most \(2^{2r_*}\) choices. This gives
as much inverse polynomial saving as required by increasing \(r_*\) after the raw
powers. Thus the extra singletons are killed up to the allowed exclusions. A site
ignored at a later insertion can be covered by that singleton for free. No higher
membership is possible. A trial which would produce a new saturation needs no such
singleton until commitment.

Also, whenever a cell first has size at most \(m w^{-K'}\), including at birth,
make it into singletons on commitment and store them. A row killing that cell and
touching a given site must have an opposite in it. The same raw estimate works by
choosing \(K'\) last, summing once per site per base. Terminal splitting can be
done after the ordinary trial, so it does not change the low-cost rollback
property. Charge its entire size. The number of smaller-side charges per
membership is \(O(K'\log w)\), and the number of stored ancestors along it is
\(O(K'\log w/\lambda)\). This gives the asserted light bounds, including the extra
singleton memberships. All exclusions for the light truncations can be chosen
after any polynomial number of applications. The constants in the cost of
compression itself affect only leading constants in the inequalities.

\subsection{Fixing a site and freezing the proposals}\label{sec:8.3}

Exclude current labels double in any proposal of their date at cost
\(O(M_1(1/Q+\xi))nd\) per date. Choose for each current row one witnessing
proposal and one site \(v\) in it on a side of the row, with neither opposite site
in that proposal. Keep this designation through all depths.

Fix a node \(I\) and a child \(C\). Consider the records in \(I\) before \(C\).
Take the proposals over all leaves of \(C\) whose individual violation counts on
those records of applicable index are at most \(\sigma d_I |P|\). At one leaf the
sum of violation counts is at most \(4M_1\epsilon n d_I\). By site load, witnesses
omitted this way cost \(O(M_1\epsilon/\sigma)nd\) per leaf.

Process the retained proposals together in nondecreasing activation order. Commit
only those costing more than \(\lambda |P|\). Committed volume is
\(O(ml^2/\lambda)\). Freeze all stored cells at their birth activations. Each
proposal has a cover by frozen tests already active by its activation, with total
omissions and holes \(O(\lambda)|P|\). Discard current rows touching these
exceptional sites for any proposal of the leaf at cost \(O(M_1\lambda)nd\). For
every remaining row a frozen test covers its designated site and neither opposite
site. The frozen tests have membership \(M_2=O(l^2/\lambda)\). All earlier records
before \(C\) in \(I\) kill their applicable frozen tests except at most
\[
  (\delta+O(\sigma l^2/\lambda))nd_I .
\]
Indeed at a birth, applicable rows kill the committed prefix outside the
exceptional sets and violations of the commitments. We charge the union over every
birth by the same estimate.

\subsection{Reverse order of the children}\label{sec:8.4}

In the dyadic interval tree on the padded index set \([1,b]\) decompose each
activation suffix into \(O(\log(2b))\) maximal dyadic intervals. Copy the frozen
set to these intervals. At a given child total membership per site is at most
\(M_3=O(M_2\log(2b))\). For each surviving row choose one witnessing copy on a
dyadic interval \(S\) containing its index.

For each \(S\) process the copied tests in \textbf{reverse} order of the children
of \(I\), committing all proposals, with the partner measure of \(I\). Total
committed volume summed over \(S\) is at most \(m R M_3\). Thus total rectangle
and double exclusions can be made at most \(\delta' nd_I\) by taking \(F,Q\) large
after \(R M_3,1/\delta'\). There is no multiplier \(b\) in this charge. The
exceptional sites for mixing and light truncations absorb polynomially many
systems. Earlier-record exclusions from Section~\ref{sec:8.3} cost only
\(R(\delta+O(\sigma l^2/\lambda))nd_I\). A surviving row assigned to \(S\) kills
every cell in this system just before its own child. It had to kill the copied
tests of every later child since they were applicable to it.

Mark a site for \((S,C)\) when it acquires a new base in that child, including an
extra singleton membership, or when one of its pre-child cells loses at least a
fraction \(\lambda_2\) of its size in its descendant containing that site. Each
site and \(S\) have at most \(O(l^2/\lambda_2)\) marked children by multiplicative
shrinkage and the membership bound.

For a copied set \(P\) of the child consider its disjoint cell decomposition after
the child, refining its original decomposition. Suppose its designated site is
unmarked. Its chosen cell \(D'\) then lies in a pre-child cell \(D\) of which it
occupies more than \(1-\lambda_2\). An opposite site must occur in \(D\), hence in
\(D\setminus D'\). Over such cells of \(P\) the sum of the holes is at most
\(2\lambda_2 |P|\). The same follows if cells from different bases overlap outside
their assigned pieces. An earlier extra singleton cannot contain an unmarked
surviving witness since the row kills it. By the site load at the child the total
loss for unmarked witnesses is \(O(\lambda_2 M_3)nd_I\). We can thus require the
very same designated site to be marked at every depth.

\subsection{Entropy}\label{sec:8.5}

Use one ledger of \(E\) rows surviving all exclusions at all depths. Write
\(m_{I,v}(S)\) for the count in \(I\) designated to \(v\) with index in \(S\),
regardless of the choice of witnessing copy. At a node call an assignment to child
\(C\) stable when for its witnessing interval \(S\)
\[
  m_{C,v}(S)\le H m_{I,v}(S)/R,\qquad H=R^{3/4}.
\]
By the marked-child cap, stable rows number at most
\[
  O(l^2/\lambda_2)(H/R)\sum_{v,S}m_{I,v}(S)
 \le O(l^2\log(2b)/\lambda_2)(H/R)E_I ,
\]
where \(E_I\) is the node's count. For each \(v,C\) take the disjoint maximal
dyadic intervals with the reverse strict inequality. With \(\mathcal
D(x,y)=x\ln(x/y)-x+y\) and the usual zero conventions, log-sum gives a lower bound
of \((\ln H-1)\) times the unstable count on
\[
  \sum_{I,C,v,j} \mathcal D(m_{C,v}(\{j\}),m_{I,v}(\{j\})/R).
\]
The sum telescopes to
\[
  \sum_{t,v,j}m_{t,v}(\{j\})\ln
 \frac{T m_{t,v}(\{j\})}{m_{\rm root,v}(\{j\})}
 \le E\ln(C' m d T b/E)
\]
by leaf load and concavity. Choose \(\lambda\ll w^{-A}/M_1\), then \(\lambda_2\ll
w^{-A}/M_3\) using \(\log(2b)=O_s(\log w)\). Choose \(R\) large so the stable
fraction is \(o(1)\) and \(\tfrac14\ln R\) exceeds \((A+\text{slack})\ln w\). Next
require \(\delta',R\delta,R\sigma l^2/\lambda\ll w^{-A}\) and choose
\(Q,1/\epsilon\) large enough for the foregoing estimates. Here and below \(\ll\)
between powers allows fixed positive exponent slack, arbitrarily small in the
light version.

If the original count exceeds \(ndT w^{-A}\), the losses leave at least half that
count. Consequently
\[
  (1-o(1))s(\tfrac34\ln R-1)\le
                   \tfrac{s}{2}\ln R+A\ln w+O(1),
\]
a contradiction. This proves Lemma~\ref{lem:time}.

For applications, a dense failure at \(D_r\) has index \(r\), and a failure at
\(E_{r+1}\) has index \(r+1\). In these two applications restrict to those
respective types and use the entire earlier relevant dense history for
preservation. At a projection digit the index is \(r\), with histories and counts
as in Section~\ref{sec:4.3}. In L count only abstentions there. Width mismatches
use \(b=1\) on the regular records of the corresponding kind. These conventions
ensure that condition 2 uses the actual activation on older records, including if
they failed at a later stage than the present one.

\section{Eliminating sparse sets of coordinates}\label{sec:9}

Two different assertions will be used. A single calibrated list allows integer
elimination with coefficients of either sign. A sequence of lists satisfying
suitable balance permits a bound using one-sided inequalities. The latter is
needed because a true orientation only guarantees a positive gap.

\subsection{A common integer map}\label{sec:9.1}

\begin{lemma}[Integer elimination on a small set]\label{lem:elim}
Let \(J\) be a preserved list from Sections~\ref{sec:6}--\ref{sec:7} with the
unsigned estimate \eqref{eq:U}, internal expansion and tests \(\mathcal P\) of
membership \(m\). Include inactive singletons. Use a common lower bound \(\alpha\)
for the two expansion factors, reduced by a constant to absorb degree bounds. All
choices in this lemma are for analysis. There is a radius \(\rho>0\), inverse
polynomial in the parameters of these estimates, with the following property. For
any set \(W\) of size at most \(\rho n\) there are \(U\supseteq W\) of size at
most \(3|W|\) and an integer matrix
\[
  A=I+KJ,\qquad
             \max_v\|K_{v,*}\|_1\le 2^{O(mw^2/\alpha)}
\]
such that \(A\) agrees with the identity in rows outside \(U\), and for
\textbf{every} \(f\) annihilating the parts, \(fA\) vanishes on \(U\). Integer
weights can be implemented by repeated rows. The height in the light case is
\(w^{2+O(\kappa_\ell)+o(1)}\) bits. The lemma needs no bound on pairs of opposite
occurrences.
\end{lemma}

For small parts the overlap estimate follows directly by charging crossings of the
intersection in each part to partners in the two differences. For distinct
\(P,P'\), write \(a,b\) for the difference sizes and \(j\) for the intersection
size. Then
\[
  \alpha\max(\min(a,j),\min(b,j))\le
                       1_{P\setminus P'}^{\mathsf T}C1_{P'\setminus P}.
\]
When both differences are smaller than \(j\), \eqref{eq:6.1} contradicts this for
nonzero \(\max(a,b)\) at sufficiently small sizes. Otherwise \(j\) is bounded by
the right side divided by \(\alpha\). Summing for a family of total size \(H\le
10\rho n\), using the indicator sum of squared norm at most \(mH\), gives
\begin{equation}\label{eq:9.1}
  \sum_{P\ne P'} |P\cap P'|
            \le (C'/\alpha)(H^2/n+m\xi H)\le 10^{-4}H.
\end{equation}
Take \(\rho\) sufficiently small also for \eqref{eq:U} at \(3\rho n\).

Starting with \(W\), when a part is more than .8 included, register it for the
closure and add the whole part. Each part is so registered at most once. Total
registered size stays at most \(2|W|\). Indeed at a first crossing the volume
before taking the last part is at most \(2|W|\), the last has size at most
\(3|W|/.8\), and .8 times the total is at most \(|W|\) plus the intersection sum
in \eqref{eq:9.1}. This is impossible. The closed set \(U\) has the required size.

Sites outside \(U\) are resolved. While \(Z\subseteq U\) is the set of unresolved
sites, take the family of parts more than .8 covered by \(Z\), of total size
\(H\). They were included by closure.

\begin{itemize}
\item
  If \(H<\alpha |Z|/10\), remove their union from \(Z\) to give \(S\). Apply
  \eqref{eq:U} to \(S\). Discard rows meeting \(Z\setminus S\), and those with a
  partner pair in \(Z\). The latter cost at most \(C'D(|Z|^2/n+\xi |Z|)\). With
  slack in \(\alpha,\rho\), at least a constant times \(\alpha D |Z|\) weight of
  violating rows remain, each with just one unresolved occurrence. Indeed there is
  at most one per side, and two would cancel on \(S\). Thus \(\Omega(\alpha |Z|)\)
  sites can be resolved by expressing their units using a signed row and
  previously resolved units.
\item
  Otherwise, within each part of this family discard arcs whose row has any
  additional occurrence in \(Z\) beyond its two part occurrences. The total cost
  over the family is at most
\[
  C'D(H |Z|/n+\xi\sqrt{mH|Z|})
              \le 10^{-4}\alpha DH.
\]
Each such additional occurrence has a part partner. The inequality holds with
\(\rho\) sufficiently small and \(m\xi\ll\alpha^2\), true also in the sampled
applications. Parts of total size at least \(.9H\) lose at most \(.01\alpha D
|P|\) each. In each such part there is a connected component on at least \(.9|P|\)
sites. Otherwise a union of components with size between \(.05|P|\) and \(.95|P|\)
contradicts expansion. Use that component as a core and register the part for a
pivot. A singleton is allowed. For each newly resolved site in the core its unit
can be transferred to a common pivot in the core by signed rows along a simple
path of length at most \(2n\), producing other terms only at previously resolved
sites. Resolve the union of these cores simultaneously, using an arbitrary one in
case of overlaps. At least \(\Omega(\alpha |Z|/m)\) new sites are resolved. A part
registered this way cannot be registered again.
\end{itemize}

There are \(O(mw/\alpha)\) rounds. Choose pivots after all rounds. Every nonempty
subfamily of parts registered for pivots has some core with a site in no other
part of that subfamily, by \eqref{eq:9.1}. Choose this site, remove the part and
iterate. The pivots are distinct and their incidence matrix against the parts is
triangular with diagonal one.

Substitute the resolutions recursively, stopping at the formal pivot terms and
exterior sites. Even if a pivot was itself a previously resolved site, the formal
pivot term remains a unit at that site. The path identity is valid with either
convention on other terms. Each recursive level costs \(O(n)\) rows and has
\(O(n)\) children. This gives the stated coefficient bound. The residual \(fA\) on
\(U\) is supported on the pivots and still kills all the registered parts, since
\(J\) does. All those parts lie in \(U\). Triangularity gives the desired
vanishing. We also have the useful dual assertion that \(Au\) belongs to the span
of the part indicators for every \(u\) supported on \(U\).

\subsection{Successive projection histories}\label{sec:9.2}

Fix a current comparison \(h\) passing the projection tests of stage \(i\).
Reserve digit 1 for Section~\ref{sec:9.1}. We describe how to use the remaining
digits. For each chronological digit \(j\) after the first take the entire
relevant weak training history \(F_j\) of Section~\ref{sec:4.3} with its weights.
A row in \(F_j\) kills all earlier digit tests at this stage. The current
comparison kills every test. We use \eqref{eq:A} on \(F_j\), in L by bounding the
violations on its light sublist by the full count. Thus the indicator error uses
\(v_{F_j}/d_j\), where \(d_j\) is its reference degree. The coefficient \(K_1\) in
\eqref{eq:A}, the membership, and the support threshold denominator \(K_0\) are
bounded by early powers. In L they are small powers. Use \(\xi_0=\xi+\zeta\) in
\eqref{eq:A}, with \(\zeta=0\) for unsampled lists. The partner bound of the full
list uses \(\xi\).

At some digits we have pointwise balance, at others signed matrix balance. With
\(d=d_j\) and with multiplicities in the following sums they are, respectively,
\begin{equation}\label{eq:9.2}
  \max_v|\sum_{f\in F_j} f_v|\le\delta d,\qquad
  \|S\|\le\delta,\quad
  S_{vu}=d^{-1}\sum_{f\in F_j}
  \sum_{\substack{\text{ordered partner occurrences}\\(v,u)\text{ in } f}}
                            \operatorname{sign}(v,u;f).
\end{equation}
The sign here is that of the label occurrence. These estimates are established in
Section~\ref{sec:10}. A shared site retains its two occurrences.

\begin{lemma}[One-sided elimination]\label{lem:sparse}
For every real \(q\) supported on at most \(r_0 n\) sites with
\[
  f q\ge -1
\]
throughout these histories, including the extra L layers when present,
\begin{equation}\label{eq:9.3}
  |h q|\le 2^{O(w L)}.
\end{equation}
Here \(L\) bounds the total number of digits and extra layers. The radius \(r_0\)
is an early inverse power. The histories are independent of \(q\). The real
operations in this section occur only in a proof of \eqref{eq:9.3}.
\end{lemma}

\subsection{One phase of support reduction}\label{sec:9.3}

Suppose the current support has size at most \(M=rn\), \(r\le r_0\). A phase uses
\(t\) fresh digits and a bin count parameter \(b\). At the first step the support
forms one formal set, called a bag. At subsequent steps use distinct bags chosen
from the preceding step's actual indicator tests. There is also a set of parked
sites, initially empty. The current vector is supported on the union \(U'\) of the
bags and parked sites. Let \(e\) be the sum of bag sizes minus the size of their
union. Maintain the bound that the sum of sizes plus the number parked is at most
\(2M\). Every actual bag is killed by the current history.

Order the coordinates within a bag for analysis, joining consecutive values at
gaps at most 4 into clusters. Each cluster has diameter at most \(8n\). For the
formal bag include ground of value 0 and set its cluster aside. On the other
clusters, separately on each side of ground there, make bins. A cluster larger
than the bag size divided by \(b\) is a collapsed bin by itself. Concatenate the
others greedily into bins of size at most the bag size divided by \(b\), without
breaking any cluster. There are \(O(b)\) bins as consecutive greedy bins
uninterrupted by a collapsed one have combined size larger than that limit. There
are gaps greater than 4 between bins. Use also the boundaries against the ground
cluster. Each bin indicator is a difference of cut indicators, using zero or the
entire actual bag where necessary and tails excluding ground in the formal case.

An ordinary row has at most one occurrence in \(U'\) per side. For a cut within an
actual bag, a touching ordinary row has one such site in the bag per side and its
partners have coordinate zero. For the formal bag a missing site on a side means
value zero. The inequality \(fq\ge -1\) implies monotonicity across each cut from
the negative side to the positive side, using upper cuts, or reversing signs for
lower cuts. By \eqref{eq:6.1} the total weight of nonordinary rows is \(O(d(r+\xi)
M)\).

With pointwise balance, sum over all cuts. The exceptional rows are charged at
most \(O(K_1 b)\) times each, and the imbalance terms sum to \(O(b\delta d M)\) by
the total bag size. Each ordinary violation of an individual bin is witnessed by a
crossing. It follows that
\begin{equation}\label{eq:9.4}
  \sum_{\rm bins\ B'} v_{F_j}(B')/d
                \le C K_1 b(r+\xi+\delta)M.
\end{equation}

With signed matrix balance we can avoid multiplying the partner term by \(b\). For
a boundary of an actual bag \(P\) take the midpoint \(z\) of its gap and give a
label \((v,u)\) score
\[
  (1_P(v)+1_P(u))1_{\{q_v+q_u\ge z\}} .
\]
For the formal bag use just the last indicator. A row has the same multiplicative
count on both sides by preservation. Its score difference can be negative only if
both sums are within 1 of \(z\), by \(fq\ge -1\). For a given bag this happens at
most once because the thresholds are separated by more than 4. Ordinary rows have
no negative differences and contribute one for each separating cut. For the formal
bag consider the sign of the upper cut even at negative thresholds, where the
count of crossings is unchanged by complementing. Thus all negative contributions
cost \(O(K_1 d(r+\xi)M)\). This argument covers double occurrences in an actual
bag as the multiplier is at most two.

Sum the signed differences. At each \(v\) enumerate all its \(O(K_1 b)\)
thresholds, grouping those at the same enumeration index across sites. For an
index, in column order of increasing \(q_u\) the matrix being paired with \(S\)
has a suffix in each row, starting at the threshold minus \(q_v\). Missing
thresholds give empty suffixes. Each suffix is the disjoint union of at most one
dyadic interval per level. At a level, grouping equal intervals gives rectangles
disjoint on both row and column sides. By \eqref{eq:9.2} and Cauchy their total
absolute pairing is \(O(n\delta)\). There are \(O(w)\) levels. For the formal bag
divide by two since partners are ordered. This bounds the total signed sum by
\(O(K_1 b w\delta nd)\) in absolute value. Charge nonordinary rows for actual bin
violations once per incident bin, at most \(4K_1\) per row. Consequently
\begin{equation}\label{eq:9.5}
  \sum_{\rm bins\ B'} v_{F_j}(B')/d
          \le C K_1\left(bw\delta n+(r+\xi)M\right).
\end{equation}
The use of a matrix on \emph{original labels} in this argument is important to the
time bound.

Apply \eqref{eq:A} to the bins, with \(2r_0\le 1/K_0\). In the pointwise case the
total 1-norm error is bounded by \(C K_1^2 [b(r+\xi+\delta)+\zeta] M\). In the
matrix case the bound is \(C K_1^2 [bw\delta n+(r+\xi_0) M]\). Here \(K_1\) can be
increased to dominate all fixed factors in these estimates.

For each collapsed bin subtract a representative value times the sum of its
approximating indicators from the current vector. This changes no evaluation on
later histories or on \(h\). Use as new bags the indicators selected for
uncollapsed bins, removing duplicates. Retain parked sites and park all sites with
pointwise error in any indicator approximation, as well as all those in two or
more old bags. Since errors are integers the increase in the parked count is at
most the total 1-norm error plus \(e\). Outside the new bags and parked set, the
residual has magnitude at most \(8n\), from a collapsed or ground cluster, or is
zero. Set it to zero there and divide the resulting vector by \(1+64n\). This
preserves the lower bound \(-1\) on all later rows and changes the target value
only by scaling and an additive error of at most \(32n\) before scaling.

For a common per-step error bound \(D'\), each step increases both the sum of bag
sizes and \(e\) by at most \(D'\). Indeed the new multiplicity at a site is
bounded by the old multiplicity plus the sum of absolute approximation errors
there, and excess uses its positive part above one. Total parked count after \(t\)
steps is at most \((t+t^2)D'\). Maximum bag size decreases by a factor at least
\(b/2\) since \eqref{eq:A} selects parts of size at most twice a bin. A singleton
bag collapses on the next step. These facts give the maintained \(2M\) bound and
the phase shrinkage below.

\subsection{Number of digits and required precision}\label{sec:9.4}

All stated lengths may be padded to fixed lengths. Once the support is empty the
terminal bound is proved using the histories already used.

\paragraph{The H instance.} Use at most \(\lambda w/\log_2 w\) chronological
digits for any prescribed fixed \(\lambda>0\), for sufficiently large \(n\). The
choices of \(\lambda\) and of precision can follow the stage and time parameters.
Take \(r_0=w^{-h}\) with \(h\) sufficiently large after the early constants in
\eqref{eq:A}. First use matrix phases until the support bound is at most \(n
w^{-h_1}\), where \(h_1\gg h\) is fixed later. In these phases take \(b=w^{C_1}\),
and use
\[
  t=2+\lceil\log(2n)/\log(b/8)\rceil .
\]
With inverse polynomial \(\delta\) sufficiently small after \(h_1,C_1\), the error
\(D'\) is at most \(Mr^{.70}\) while \(r\ge w^{-h_1}\). There is no sampling
error. As \(t\le w\) and \(h\) is sufficiently large, all bags vanish and the
remaining support bound is \(M r^{1/2}\). Use this upper bound as the next \(M\)
even if the actual support is smaller. There are \(O(1+\log(h_1/h))\) such phases.

For the following phases use pointwise balance with accuracy at most
\(2^{-w^{.7}}\), reducing by polynomial factors if needed. Set
\[
  E_0=\max(r,2^{-w^{.6}}),\qquad b=\lfloor E_0^{-1/5}\rfloor
\]
and take \(t\) as above. The pointwise error bound is at most \(M E_0^{.70}\), so
the next support bound is \(M E_0^{1/2}\). Before reaching the floor the number of
steps summed over phases is \(O(w/(h_1\log w)+\log w)\), by geometric growth of
\(\log(1/r)\). Thereafter \(O(w^{.4})\) phases of length \(O(w^{.4})\) suffice to
leave fewer than one site. Choose \(h_1\), then \(C_1\), large enough for the
entire bound including digit 1. We may take \(\lambda\) arbitrarily small since
the terminal length is \(o(w/\log w)\).

\paragraph{The L instance.} Write \(K_*\) for a large constant to be chosen,
\(u=K_*^{.8}\), \(J_0=K_*^{.95}\) up to rounding. Here \(r_0=w^{-h}\) with \(h\) a
sufficiently large fixed multiple of the small exponent scale \(\kappa_\ell\),
after \eqref{eq:A}. Choose \(\zeta\le w^{-10u}\). In the matrix phases use
\(b=w^u\) and \(\delta\le w^{-10u}\). Continue until \(r\le w^{-u}\). The error is
at most \(M r^{.70}\). The number of steps per phase is now \(O(1+(J_0+1)/u)\),
since every nonsingleton bag has size at least \(n w^{-O(J_0+1)}\) by
Section~\ref{sec:7} and a singleton collapses immediately. This is a fixed count.
Thus the next support bound is again \(M r^{1/2}\), even at very small positive
fixed \(h\). Use \(O(1+\log(u/h))\) phases.

Next take \(b=\lfloor w^{u/5}\rfloor\), \(\delta\le w^{-3u}\) with pointwise
balance, and keep the same \(\zeta\). The error bound is at most \(M w^{-.70u}\),
independently of how far below \(w^{-u}\) the support fraction has fallen. The
next bound is \(M w^{-u/2}\). Use \(O(1+K_*/u)\) phases of the same fixed maximum
length to reach \(n w^{-K_*}\). This completes the chronological digits of L. We
use a different final step to keep their count independent of \(n\).

\subsection{The extra L layers}\label{sec:9.5}

Within each final chronological leaf and for each stage \(i\) keep sets
\(V_0\supseteq V_1\supseteq\cdots\supseteq V_w\), starting with all sites in
\(V_0\) and the other sets empty. Each layer tests singleton indicators for the
sites missing from \(V_j\). A site is inserted in \(V_j\) at the end of a round
when the number of retained \textbf{light abstention} weak reports at this very
stage and layer containing the site first reaches \(\tau d\), where \(d\) is the
leaf reference including both selection factors. Use just the narrow retained weak
reports. These layers use no further branching. A light row reaching \(j\) has
four distinct sites in \(V_{j-1}\), preserving nesting. For a forced weak error
the earlier singleton tests guarantee that every uncancelled site belongs to
\(V_{j-1}\) at that time. A cancelled occurrence outside this set causes no
problem in the argument below. At a current time, take the prefix through the
previous round of all retained weak rows at that stage and layer, including forced
errors. The sets at the current time contain the earlier sets. Later layers have
their \textbf{uncancelled} supports inside \(V_j\). The target also has this
property.

Light failures trained at a layer charge a site missing at the beginning of their
round. Over the leaf these number at most \(O((\tau+1/T_1)nd)\) per stage and
layer, by site load \(O(d/T_1)\) in one round. No such charge is needed for forced
errors. They are paid by Section~\ref{sec:10}. We use a single common round count
\(T_1\) for these layers. Choose \(\tau\) an inverse polynomial with slack for the
\(Bw\) layers and the required total saving, and take \(1/T_1\ll\tau\). The raw
partner bound for all rows and the raw two-site bound for light rows are at most
\(\mu_s d/n,\mu_\ell d/n\) with both \(\mu\)'s at most \(w^{J_0}\) by the
parameter accounting. In particular
\[
  (\mu_s+\mu_\ell) w^{-K_*}\ll\tau .
\]

At layer \(j\) restrict the vector to \(V_{j-1}\), and let \(U'\) be its support.
In increasing order of absolute values, including 0, take the cluster at ground
with successive gaps at most 1. It has maximum at most \(2n\). Let \(S'\) consist
of all larger sites and put \(z=1_{S'}\operatorname{sgn}(q)\) coordinatewise. On a
row with at most one occurrence in \(U'\) per side we have \(fz\ge0\). In fact a
negative sign difference requires a drop of more than 1 in the corresponding real
values by the cluster gap. Cancelled occurrences may simply be deleted for this
test. All exceptional rows together weigh \(O(\mu_s d |U'|^2/n)\). Each \(v\in
S'\cap V_j\) has at least \(\tau d\) incident light rows. Except on at most
\(O(\mu_\ell d |U'|/n)\) of them no other site is in \(U'\). Such rows give
\(fz=1\) and charge distinct sites. Pointwise balance on this prefix gives
\[
  (\tau/2)|S'\cap V_j|
              \le \delta |U'|+O(\mu_s |U'|^2/n).
\]
With \(\delta\ll\tau\) this shrinks support by at least a factor four when keeping
\(S'\cap V_j\). On \(V_j\) all removed values have size at most \(2n\). Outside
\(V_j\) they are irrelevant to later layers and the target. Divide by \(1+64n\) as
before. After \(w\) layers the support is empty. Reversing the scalings and adding
the geometric error bounds proves \eqref{eq:9.3} in both regimes.

\section{Weak prediction}\label{sec:10}

The clocks are local to a chronological leaf. Use one class for each actual stage
and actual digit there, including the extra layers in L. Its reference \(d\) is
that of the selected sparse subcolor over the leaf. Use a separate class even if a
test has few actual failures. The degree bound per round of \(T\) rounds is
\(Cd/T\). References can be dyadic up to constant factors. A class receives a
verified \(h=e-f\), \(hx>0\), only in one of the following circumstances.

\begin{itemize}
\item
  The weak report is on a projection failure, \(h b\le\theta\). Denote its
  retained count by \(m_+\).
\item
  L reported a wrong weak force, \(h b\le-\theta/g\). Denote its retained count by
  \(m_-\).
\end{itemize}

The first count in L is for light abstentions only. A discarded report costs a
direct loss. For any chosen sufficiently small inverse polynomial \(\delta\) and
discard and additive count allowance \(\epsilon nd\), the following algorithms
give the respective balances, with
\begin{equation}\label{eq:10.1}
  m_-\le C g m_+ + \epsilon nd .
\end{equation}
In H the second count is zero. Choose the parameters separately for the two kinds
of digits, with slack for all polynomial sums. The opening digit needs only the
count guarantee and can use the pointwise procedure with ordinary inverse
polynomial accuracy.

\subsection{Pointwise balance}\label{sec:10.1}

Keep the cumulative signed site vector \(z=\sum h^{\mathsf T}\), initially zero.
Post \(z/d\) rounded per coordinate to within \(\omega\) at the beginning of a
round. A label takes its two-site sum. Freeze sites permanently at round end as
soon as \(|z_v|\ge\delta d/2\), dropping further records meeting a frozen site in
this class. Choose \(C/T<\delta/2\), so every prefix at a round boundary has
\(\|z\|_\infty\le\delta d\). Sum squared-norm increments. The squared norm of a
round's increment is \(O(n d^2/T^2)\) and the linear term is bounded by the posted
inequalities. Hence
\[
  0\le\|z\|_2^2
     \le 2d(\theta m_+-\theta m_-/g)
                   +O(nd^2(\omega+1/T)).
\]
The final frozen sites number at most \(O(n(\theta+\omega+1/T)/\delta^2)\). Their
entire incident load suffices to bound the discarded count. Take
\(\theta\ll\epsilon\delta^2\) and \(\omega+1/T\ll\theta\epsilon/g\). This gives
\eqref{eq:10.1}. The estimate and the prefix use of the sets in
Section~\ref{sec:9.5} refer to the retained updates, including each update which
first freezes a site.

For the last H phases take \(\delta\) sufficiently smaller than \(2^{-w^{.7}}\) to
allow for the polynomial sums, e.g. \(2^{-2\lceil w^{.7}\rceil}\). Use
\(O(w^{.7})\) bits per post and \(T=2^{O(w^{.7})}\) rounds. The cumulants
themselves are word counts. There is one pass over the arriving records and \(n
w^{O(1)}\) operations per round, so no \(T\) factor on the number of arrivals is
required. All L pointwise parameters use powers with exponents \(O(u+1)\).

\subsection{Signed matrix balance}\label{sec:10.2}

Here the target accuracies and round counts are polynomial. For the retained
training in round \(t\), form the symmetric dilation \(H_t\) of the \(X\)-by-\(Y\)
signed label matrix, with a \(+1\) at the larger label and a \(-1\) at the smaller
for each comparison, divided by \(C d/T\) for a sufficiently large fixed \(C\). We
have
\[
  \|H_t\|\le1,\qquad \operatorname{tr}H_t^4=O(1).
\]
Indeed the signed matrix is absolutely dominated entrywise by the full
selected-color envelope of that round with the same normalization. The envelope
\(D'=J+E\) in \eqref{eq:6.1} has \(\|J\|_F=O(1)\) and \(\|D'\|_F^2=O(nT/d)\le
n^{\gamma+o(1)}\) by its raw cell cap and volume. Thus \(\|E\|^2\|E\|_F^2=o(1)\),
giving bounded fourth Schatten power by the triangle inequality. The trace bound
descends to any absolutely dominated symmetric dilation by expanding fourfold
products. The selected envelopes may be determined after feedback.

Let \(G=T^{-1}\sum_{s<t}H_s\). The potential \(\operatorname{tr}G^6\) changes by
\[
  (6/T)\operatorname{tr}(G^5 H_t)+O(T^{-2}).
\]
This follows by expansion and Hölder for Schatten norms, since the fourth norms
and hence the sixth norms are bounded. The ideal post at a label is \(n\) times
the upper right entry of \(G^5\).

Use a product approximating \(G^5\) to nuclear norm \(\omega\) with polynomial
rank and two factors of bounded Frobenius norm. At the start of this round
disallow sites where either factor row has norm above \(L_0/\sqrt n\). This costs
\(O(nd/L_0^2)\) in discarded records over all rounds, by the per-round site bound,
even if the disallowed sets change. On remaining sites multiply both factors by
\(\sqrt n\) and round so the posted inner products change by at most \(\omega\)
per entry. Disallowed sites may receive zero vectors. These are the actual label
posts used for deciding forces and comparisons.

The nuclear error against \(H_t\) contributes at most \(\omega\) to the trace. The
upper right and lower left contributions are equal for the symmetric
implementation, with the same per-entry rounding bound. Thus, after summing the
potential increments,
\[
  0\le\operatorname{tr}G_{\rm final}^{\,6}
     \le \frac{12}{Cnd}(\theta m_+-\theta m_-/g)
                         +O(\omega+1/T).
\]
Choose \(L_0^{-2}\ll\epsilon\), \(\theta\ll(\delta/C)^6\) and
\(\omega+1/T\ll\min(\theta\epsilon/g,(\delta/C)^6)\). This proves \eqref{eq:10.1}
and bounds the norm of \(C G_{\rm final}\) by \(\delta\). After dyadic rounding
all short factor coordinates use \(O(\log w)\) bits with constants depending on
the powers. The vector length is polynomial in \(w\).

For the product construction apply~\cite[\S5.1]{yin} as in Section~\ref{sec:6.4}
to the accumulated off-diagonal block of \(G\) before each round. Each label
occurs at most once in the actual records of the class. Its magnitude when present
is \(1/(Cd)\), so the support and scale hypotheses hold with a degree comparable
to \(d\), adjusting constant normalizations if above \(n\). Approximate this block
in operator norm to \(\tau'\) by thin factors and symmetrically dilate. The rank
is at most \(n^{\gamma+o(1)}\). The time for each construction on \(m'\) entries
is \((m'+n^{2-\sigma}) w^{O(1)}\) for \(\sigma>10\gamma\), with fixed polynomial
dependence on \(1/\tau'\) in the incidence term.

Diagonalize the symmetric approximation in its column space. Retain absolute
eigenvalues at least \(2\tau'\) up to negligible numerical slack. The retained
\(B'\) has rank \(O((\tau')^{-4})\), fourth Schatten norm \(O(1)\) and
\(\|B'-G\|=O(\tau')\), by perturbation of the ordered eigenvalues. The telescoping
expansion of \(G^5-(B')^5\) uses four fourth norms and one operator norm in each
nuclear norm bound, giving \(O(\tau')\). Take \(\tau'\) sufficiently small after
\(\omega\). The factors of \((B')^5\) use absolute eigenvalues to power \(5/2\),
with signs on one side. Their squared Frobenius norms are bounded by the sum of
fifth absolute powers, which is \(O(1)\).

For clarity about precision, use the Gram of the stack of factor columns with
polynomial norms. Orthogonally rotate to diagonalize this Gram to absolute error
\(n^{-C'}\), discard columns of squared norm below \(n^{-C'/4}\), then normalize.
The retained columns have Gram within \(n^{-C'/2}\) of identity for large enough
\(C'\), and discarded columns contribute less than any requested polynomial
accuracy by choosing \(C'\) sufficiently large. The near-orthogonal basis differs
by the same order in norm from an orthogonal basis, by its polar factor.
Diagonalize the restriction on these columns. For both diagonalizations Jacobi
rotations on largest off-diagonal elements contract the squared off-diagonal norm
by a factor \(1-\Omega(1/r^2)\) per step at dimension \(r\), so \(O(r^2 w)\)
rotations suffice. Use additional fixed multiples of \(w\) bits, skipping pivots
already below the target precision. Each rotation is a two-dimensional computation
with absolute error controlled by the pivot lower bound. The products of the
implemented rotations have bounded norm and accumulated rounding error is at most
polynomial times the step error. This gives the asserted absolute accuracy without
any lower bound on eigenvalue gaps. All thin work costs
\(n^{1+O(\gamma)}w^{O(1)}\), using a sufficiently small \(\gamma\) for the fixed
operations here. Rounding decisions near thresholds may use a factor-two safety
margin.

\subsection{Using the estimates}\label{sec:10.3}

Each chronological history is a positive sum of whole completed classes on the
earlier leaves, with the weights of Section~\ref{sec:4.1}, restricted just by
actual stage and digit. Consequently \eqref{eq:9.2} on it follows by summing
balances with a loss of \(O(s B)\) in normalized accuracy, allowed in advance. No
orientation-dependent filtering of a balanced class is used in \eqref{eq:9.2}. The
sampled light history is used only on the right side of \eqref{eq:A} through
Section~\ref{sec:7.1}. For the tail layers pointwise balance holds on the actual
prefixes. Choose the polynomial round counts dyadic with a common refinement.
Changes of posts for a coarser class occur only at its own round boundaries. The
extra L layers may simply use the common polynomial count. Repeated passes for
matrix posts are polynomial in \(w\), and no such pass is repeated once per fine H
pointwise round.

On the records counted in \(m_+\) a chronological first projection failure at the
actual digit violates a current applicable marker with the history in
Section~\ref{sec:4.3}. The joint deletion or sampling estimate gives hypothesis 2
of Section~\ref{sec:8} by the weighted convention. Apply Section~\ref{sec:8}
separately at each digit, over all its parent intervals. In L the rows so counted
are light, and in H all rows of \(m_+\) qualify. The extra L layers are charged by
Section~\ref{sec:9.5}. The losses can be prescribed small enough for
\eqref{eq:10.1} and the final selection accounting. The count of chronological
digits is at most \(w\) in H and constant in L. The additive budgets and discard
counts of \eqref{eq:10.1} are chosen after the counts of stages and digits. In
particular in L one may use \(w^{-O(u+1)}\) tolerances throughout and still pay
for the \(w\) extra layers. The per-incidence work in L is \(w^{O(u+1)}\) with
absolute polynomial degrees. The packed label queries on the entire unsampled
inputs were accounted for in Section~\ref{sec:3}.

\section{Width tests and the number of strong reports}\label{sec:11}

The tests here use numerical matrices only on regular births in
Section~\ref{sec:5}. They have two roles. They bound how often the strong learners
can receive wide feedback, and they turn the positive-cone certificate into a
bound on actual gaps, via a low-dimensional chart in
Sections~\ref{sec:12}--\ref{sec:13}. The latter use also applies to a width based
on just some of the regular rows.

\subsection{Static and changing matrices}\label{sec:11.1}

Fix one stage \(i\) and a parent interval with a sequence of width blocks. There
are three cases.

\begin{center}
\renewcommand{\arraystretch}{1.16}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Width & Parent interval & Block & Earlier regular births\\
\midrule
Light L & L era & L light block & Light abstentions at \(i\)\\
Unrestricted L & H period & L unrestricted block & All L at \(i\) in the period\\
H & H era & H block & All H at \(i\) in the era\\
\bottomrule
\end{tabular*}
\end{center}

A width decision never uses feedback from its own current strong period. Let \(d\)
be the selected sparse reference of the parent, increasing it by fixed factors as
in Section~\ref{sec:4.1}. At block start calibrate the indicated earlier blocks,
using Section~\ref{sec:7} for the first case and Section~\ref{sec:6} for the other
two. Let \(G_s\) be the repaired Gram, normalized by the relevant degree, \(d/P'\)
when using the light sample, and \(d\) otherwise. Let \(\mathcal R\) denote the
indicator span, \(\Pi\) the sum of normalized projections including inactive
singletons. The matrices on the entire site set satisfy \eqref{eq:5.1} with
\(G_s\), extending \(W\) by zero on inactive sites. Every row of this Gram is an
actual regular comparison. That is, the Gram is a normalized nonnegative sum of
outer products of such comparisons. If selection by sampling duplicates a row, we
keep its selected multiplicity.

At the beginning of a period form
\[
  G=G_s+\frac1d\sum_f f^{\mathsf T} f ,
\]
where the sum uses the indicated regular births from earlier periods of the
\textbf{current width block} which kill \(\mathcal R\). Regular rows remain in
this sum whether or not retired in Section~\ref{sec:5}. Every included row was
acquired in the same macrodate, hence passed the same preceding \(D_{i-1}\) if
\(i\ge2\). All the Gram matrices have bounded norm by their degree estimates.
Define
\[
  \rho=2^{-\lfloor B_0/2\rfloor},\quad Q=G+\rho I,\quad
 Y=(Q+\Pi+WW^{\mathsf T})^{-1} W,\quad
 V=Y (Y^{\mathsf T} Q Y+\rho I)^{-1/2}.
\]
An equivalent right factor \(C'\) with \((C')^{\mathsf T}(Y^{\mathsf T} Q Y+\rho
I)C'=I\) gives the same row norms after multiplication. Write \(\widehat V\) for
the actual dyadic array approximating such a matrix to operator error below
\(n^{-10}\).

A mismatch on \(\mathcal R\) is wide. Otherwise use the following overlapping
guarantees.
\begin{equation}\label{eq:11.1}
  \text{narrow} \ \Longrightarrow\ \|h\widehat V\|_2\le 2^{B_0/16},
 \qquad
 \text{wide} \ \Longrightarrow\ \|h\widehat V\|_2\ge 2^{B_0/19}.
\end{equation}
Here and throughout integer rounding of exponent thresholds can be done with unit
slack in the exponent. For example, to check the exact upper bound on a dyadic
vector, compare its squared norm raised to the eighth power with \(2^{B_0}\). A
direct decision may cut at \(2^{\lfloor B_0/18\rfloor}\). In the scaled integer
probes one can use this same dyadic divisor, since both exponent gaps are
unbounded. For a putative H dense admission call it clean if it satisfies the
actual first bound together with marker equality, regardless of how it was
predicted. Index zero is always clean. L and directly checked sparse reports use
no erroneous declarations. For H the number of unclean dense admissions is at most
the arbitrary absolute allowance in Section~\ref{sec:4.4}.

The cost of forming \(\widehat V\) is a polynomial number of sparse passes and
thin operations. Use geometric iteration as in Section~\ref{sec:5.4} for \(Y\),
with enough slack for all products, solving an inverse-polynomially conditioned
system. For the thin positive matrix of the right factor one may use Cholesky
decomposition. Its successive Schur complements have eigenvalues between \(\rho\)
and a polynomial upper bound, by minimization over eliminated coordinates. Pivots
are bounded away from zero by \(\rho\). There are polynomially many operations and
each error amplification is bounded by \(2^{w^{O(1)}}\) using those pivot bounds,
so a polynomial number of bits suffices, even taking the product of the
amplifications. Square roots can use bisection. The final entries have magnitude
at most \(w^{O(1)}/\sqrt\rho\) and may be rounded with \(O(w)\) fractional bits,
within the declared error. The cost on a light sample, including later passes over
its static Gram, uses the sample size. The additive sum in \(G\) uses the original
selected sparse reference and does not require scaling up the sparse input by
\(P'\). The matrix products can apply the two contributions separately.

\subsection{Consequences of a width decision}\label{sec:11.2}

We record both consequences because they are used in different parts of the proof.
The upper bound \eqref{eq:11.2} is used in Section~\ref{sec:13.1}. The lower bound
below pays for the wide reports in Section~\ref{sec:11.3}.

Suppose \(h\) annihilates \(\mathcal R\). For any \(z\), take \(z_0\) to be its
orthogonal projection to \(\mathcal R^\perp\). Then \(z_0^{\mathsf T}Qz_0\le
z^{\mathsf T}Qz\), as \(G\) kills \(\mathcal R\). We have
\[
  z_0=Y W^{\mathsf T}z_0+u,\qquad
 \|u\|_2\le w^{O(1)}\sqrt{z^{\mathsf T}Qz}
\]
by applying the inverse in \(Y\) to \(Qz_0\). For \(a=W^{\mathsf T}z_0\), the
quantity \(a^{\mathsf T}(Y^{\mathsf T} QY+\rho I)a\) is at most
\(w^{O(1)}z^{\mathsf T}Qz\), by the same bound and \(\|W\|\le2\). Thus a clean
narrow declaration implies
\begin{equation}\label{eq:11.2}
  |hz|\le w^{O(1)} 2^{B_0/16}\sqrt{z^{\mathsf T}Qz}.
\end{equation}
Also \(V^{\mathsf T}QV\preceq I\), so a wide declaration with marker equality
implies \(h Q^{-1}h^{\mathsf T}\ge 2^{B_0/10}\) for large enough \(n\).

\subsection{Counting new regular rows classified as wide}\label{sec:11.3}

Use Section~\ref{sec:8} with a single activation on the sequence of width blocks
for marker mismatches. Only count regular wide births mismatching the width they
used. These births enter the corresponding later calibrations. They are a sublist
of the full regular births specified in the table, so earlier violations have the
required joint bound. This gives an arbitrary polynomial saving on their parent
reference in the unrestricted cases, and an arbitrary small-power saving in the
light case. The block count is chosen first for this purpose, then the marker
accuracy. No union over the periods of the block occurs.

For the remaining regular wide births fix the block and, in \(\mathcal R^\perp\),
the eigenspace of \(G_s\) below \(a_0/2\). Its dimension is at most the column
count \(k\) of \(W\) by \eqref{eq:5.1}. Suppose a period gives one such birth
\(h\). It contributes \(h^{\mathsf T}h/d\) to the next Gram, also recording this
increment formally at the end of the last period. Choose \(z\) in \(\mathcal
R^\perp\) with unit \(Q\)-energy attaining the inverse norm bound above. The
component outside the fixed eigenspace has norm at most \(\sqrt{2/a_0}\). The
component inside therefore retains response at least \(2^{B_0/21}\) and has
\(Q\)-energy at most a polynomial in \(w\). This uses the total upper bound on
\(\|Q\|\). The determinant of the restriction of \(Q\) to the fixed eigenspace at
least doubles after adding the row, since \(d=O(n\,w^{O(1)})\) and \(B_0\gg w\).
It starts at least \(\rho^k\) and remains bounded by \(O(1)^k\) up to polynomial
factors. Thus only \(O(k(B_0+w))\) periods of this width block can have any such
birth.

The reference per period is at most a constant times the width block reference
divided by the number of strong periods in that block. The latter is at least the
chosen strong period count \(T_4\), even for the light width spanning many
restarts. Choose \(T_4\) large enough for the desired savings after all these
ranks. The counts, summed over stages and the two L widths where applicable, bound
\(W_*\) of Section~\ref{sec:5}. A report with a significant negative can always be
classified as negative, and only the remaining wide reports count toward \(W_*\).
Apply conclusion 2 of Section~\ref{sec:5} with slack for \(1/\eta\). It follows
that all strong reports have the prescribed small fraction of the selected sparse
reference. This use of the negative margin does not divide any weak report budget
by the weak tolerances.

\clearpage
\part{Integer relations and the time bound}\label{part:12}

\section{Short integer representations for dense histories}\label{sec:12}

A chart for a family of tests with indicator span \(\mathcal R\), at gap bound
\(M'\), means a representation
\begin{equation}\label{eq:12.1}
  x=b+Z\theta+e,\qquad b\in\mathcal R,\quad
             Z\in\mathbb Z^{2n\times k},\quad
             \max|Z_{ij}|\le 2^{H},\quad \|e\|_\infty\le 2^H M'.
\end{equation}
Only the tests are needed by the algorithm. A chart is an assertion about the
unknown perturbed input and requires no estimate of \(M'\) by the algorithm. In H
we require polynomial \(k,H\). In L we require \(k\) a small power and
\(H=w^{2+O(\kappa_\ell)+o(1)}\). In the reverse argument the column count must
also be bounded before choosing the number of stages.

\subsection{Obtaining a clean list for signed elimination}\label{sec:12.1}

In L all admitted dense records are clean. Use Section~\ref{sec:7} on the weighted
dense histories with the prefix sample in Section~\ref{sec:7.1}. This gives
\eqref{eq:A} on the original list with the indicated small additive error,
together with a calibrated sublist of real records for Section~\ref{sec:9.1}. The
fact that its weights may differ from those of the original does not affect linear
identities. If the calibrated sublist is empty, all sites are tested individually
by \eqref{eq:U}, preservation and expansion, including inactive sites.

For H let \(F\) be the relevant list of dense records, \(F^*\) the clean ones.
Over all intervals considered here a record can acquire only polynomial weight,
and \(D=n/w^{O(1)}\). Thus the bound of Section~\ref{sec:4.4} allows the
normalized faulty weight in each history to be made smaller than any prescribed
inverse polynomial \textbf{after} all the auxiliary sampling factors. Apply
Section~\ref{sec:6} on the actual list \(F\), with accuracies and rank estimates
fixed independently of the packet thinning factor \(P_0\) in the incidence cost.
In particular the computed estimates and tests do not depend on knowledge of
\(F^*\). Write \(F'\) for the corresponding preserved sublist at this snapshot.
For \(E\) this is sufficient, since it uses only \eqref{eq:A} in the gap argument.

For each \(D_i\) after ordinary calibration, take a further sample \(J\) of \(F'\)
by~\cite[\S5.3]{yin} as in Section~\ref{sec:7.1}, with degree reference \(D/P_2\),
normalized Gram and partner errors at most \(\zeta\), and bounded degree in the
new normalization. The inverse polynomial accuracy is chosen before \(P_0\),
sufficiently small compared with the expansion, \eqref{eq:U} and flow parameters.
The factor \(P_2\) may be chosen after \(B_0\). Check every sampled record by
direct arithmetic against the saved width array and indicator posting of its
original date. This involves only the one actual stage, the known structural
terminal and the narrow test \eqref{eq:11.1}. No accuracy assumption is needed on
the earlier score decisions. Remove failures to give \(J_c\). In this sample the
total normalized faulty weight remains an arbitrarily small inverse polynomial
times \(n\), since each original occurrence is used with at most polynomial
amplification.

Choose as seeds \(B'\) sites with removed degree above \(\tau_0 D/P_2\). Apply
\eqref{eq:6.6} to \(J_c\), using partner domination with error \(\xi+O(\zeta)\).
Obtain a set \(U'\) of arbitrarily small inverse polynomial relative size and a
list \(J'\) avoiding \(U'\). In the appropriate normalizations, for \(z\) zero on
\(U'\),
\begin{equation}\label{eq:12.2}
  z^{\mathsf T}G_{F'}z\le
           C z^{\mathsf T}G_{J'}z + \tau \|z\|^2.
\end{equation}
Indeed the sampling error costs \(\zeta\|z\|^2\). The missing rows cost at most a
constant times \(\|z_{B'}\|^2+\tau_0\|z\|^2\) by the degree bound. Apply
\eqref{eq:6.6}, choosing its residual, then \(\tau_0,\zeta\), sufficiently small
after the desired \(\tau\). The constants and accuracy choices in this transfer
need no knowledge of \(P_2\). An empty seed set may of course use \(J'=J_c\).

Append singleton tests on \(U'\) to the current \(D_i\) and keep them active at
every subsequent stage in this macrodate. On \(J'\) restrict the original current
parts to the complement of \(U'\). Any nonempty restriction has size greater than
half the original by testing \eqref{eq:12.2} on its indicator, as in
Section~\ref{sec:6.6}. Internal expansion transfers by testing smaller subcuts. On
sets disjoint from \(U'\) meeting the restricted parts in at most .8 of their
size, the same holds for the original parts. Thus \eqref{eq:U} transfers via
\eqref{eq:12.2} and the inequalities \(v(S)\le\sum_f(f1_S)^2\le4v(S)\). On \(U'\)
use the singleton tests. The constants for Section~\ref{sec:9.1} can be fixed
before \(P_2\). The necessary partner estimate uses \(\xi+O(\zeta)\) taken
sufficiently small here, or \eqref{eq:6.1} with an extra polynomial factor
followed by the same argument. All these rows are clean.

At this snapshot use in Section~\ref{sec:9.1} just the original current parts and
this snapshot's extra singletons. Each restricted part is in their span. Earlier
extra singleton tests from other snapshots also remain in the actual comparison
procedure. They need not be preserved by the current \(J'\). They only further
restrict passing rows. In Section~\ref{sec:8} their joint extra loss is bounded
directly by degree times the sum of their support sizes over the polynomial number
of snapshots, which is as small as required. The extra generators are singletons,
with lifetime membership one by omitting duplicates. In particular the calibration
of the original list never has to restart on account of a late verification. If
there are no clean rows then \(J'\) is empty. As in L the current enlarged tests
contain or imply all singleton indicators.

\subsection{An analytical representation before changing indicators}\label{sec:12.2}

We give the sources and scope of the two short-relation estimates here.
Appendix~\ref{sec:A} also derives both estimates from \eqref{eq:U}, internal
expansion and the numerical incidence bounds in this paper. This allows the
representation step to be checked without assuming a separate extension of the
short-relation results to changing roles. In both cases the degree reference here
is \(n\) divided by a polynomial in \(w\), and in L divided by a small power.
Histories in this paragraph are original lists before auxiliary sampling. They
include the analytical mixtures of Section~\ref{sec:13}. The normalized partner
entry bound is a polynomial divided by \(n\), with a small power in L. Set \(M'\)
at least the largest absolute row evaluation on the clean list under
consideration.

For H,~\cite[Theorem~11.1]{korogi-pair} gives, after any prescribed inverse
polynomial fractional deletion, preserved indicator columns \(B'\) of membership
\(O(w^2)\) and
\[
  x=B'b'+Cq+e,\qquad
           \|e\|_\infty\le 2^{w^{O(1)}}M' .
\]
Here \(C\) is integral with polynomial column count and polynomial maximum row
1-norm. Scale the weights by the ratio to the theorem's degree parameter \(n\) and
request the correspondingly scaled deletion tolerance. The site count \(2n\) only
changes fixed factors. These hypotheses also allow coincident opposite sites. An
alternative source is~\cite[\S16.5]{yin}.

For L we describe the precise stronger input from~\cite[\S\S15--16]{yin}. On a
list with four distinct sites per row, same-sign pair counts at most
\(w^{O(\kappa_\ell)+o(1)}\) and any two-site count at most \(w^{O(J_0+1)}\), for a
prescribed inverse small-power deletion fraction one has, on the remaining row
matrix \(F_1\), an identity
\begin{equation}\label{eq:12.3}
  I=B'A'+C Z'+E F_1,\qquad
 r=\#\operatorname{cols}(C)\le w^2 b_1,\quad
 \max_v\|C_{v,*}\|_1\le w^2 b_1,\quad
 \max|E_{ij}|\le 2^{w^2 b_1}.
\end{equation}
Here \(b_1\) denotes a small power, \(C\) is integral, \(F_1 B'=0\), indicator
membership is \(O_{J_0,\kappa_\ell}(\log w)\), and
\[
  \dim(\ker F_1/\operatorname{im} B')\le b_1 .
\]
Add singleton indicators for peeled sites. These assertions are the matrix
identity at the end of~\cite[\S16.3]{yin} and the spectral dimension estimate
in~\cite[\S15.3]{yin}, where \(K\subseteq\operatorname{im}B'\) and \(\ker
F_1\subseteq K+V\). They are stronger for this purpose than just the final
dependence on specified short rows.

We spell out the changes to the input convention of that proof.

\begin{itemize}
\item
  Calendar weights of a single original list are integers of small-power size. For
  a mixture of histories with different references use a common normalization and
  clear denominators. The references can be powers of two, and the extra common
  denominator is at most the stage count times the largest ratio of references.
  These are small powers here. The total row count can increase by a small power.
  Equivalently divide all weights by a common small power so the degree is at most
  \(n\) and partner weight at most one. Choose the exponent called \(\kappa\)
  in~\cite[\S15]{yin} a sufficiently large fixed multiple of our small scale,
  dominating the partner and degree powers and the required loss after undoing all
  normalizations. The peeling and cut costs there are bounded by
  \(O(n^2/w^{2\kappa})\) in the original integer counts by the same estimates. For
  instance peeling at degree \(n/w^{3\kappa}\) costs \(O(n^2/w^{3\kappa})\), and
  splitting at weighted expansion \(w^{-10\kappa}n\) pays at most the removed
  support count times that bound times \(O(w^\kappa)\) after rescaling. The proof
  uses the initial count in summing coefficients over rows, where a polynomial in
  \(n\) suffices. Constants in the upper bound on arbitrary pair counts affect
  powers of \(\log w\) and fixed constants. The polynomial degrees on the small
  parameters can be taken fixed.
\item
 \cite[\S15]{yin} labels sites by four separate role copies. Here a site can
occupy different roles in different rows. In its proof the impossibility of a live
singleton follows already from four distinct sites on each row and positive live
degree. The bound on the number of high neighbors at a maximizing site uses the
total two-site bound, summing all role combinations. The conditional probability
of a neighbor on a walk's first move uses the same bound. The moving-level
argument counts partner pairs on either side. The intersection and branching
arguments charge designated occurrences, using the partner bound in either
orientation. None require that a site keep one sign across rows. For the formal
polynomial identity of~\cite[\S16.1]{yin} the variables are indexed by actual
sites. In each summand order the two sides starting at the designated occurrence
and its partner. The repeated product identity uses equality on every preserved
indicator, and all the sums for the two tensor norm estimates are over
occurrences, with the same total degree and partner bounds. Subsequent
interpolation, smoothing and common tuple arguments use these site matrices alone.
Equivalently the occurrence convention is the one explicitly given
in~\cite[\S16.5]{yin}, retaining the improved mixing and live-site estimates
of~\cite[\S15]{yin} since every row here has four distinct sites. No role
duplication of a real variable is being assumed.
\end{itemize}

\subsubsection*{First rank reduction}

Before changing to the computed markers, reduce the number of columns in L. From
\eqref{eq:12.3} we have \(x=B'b'+Cq+e\) with \(\|e\|_\infty\le 2^{w^2 b_2}M'\),
for another small power \(b_2\). Choose independent rows and pivot columns of
\(F_1 C\) for a nonsingular maximal square minor. The corresponding entries of
\(F_1 Cq\) have magnitude at most \((1+4\cdot 2^{w^2 b_2})M'\). Solve on the pivot
columns, subtract this correction from \(q\) to put it in \(\ker(F_1 C)\), and
absorb its image in the error. The determinant and all cofactors have bit length
\[
  O(r\log(2w^2 b_1))=w^{2+O(\kappa_\ell)+o(1)}
\]
by the \textbf{row} bound in \eqref{eq:12.3}. The nonzero determinant has
magnitude at least one. A basis for the nullspace can use integers of the same
height by clearing this minor. Its \(C\)-images are in \(\ker F_1\), so modulo the
marker span we need at most \(b_1\) of them. The correction, images and new error
have the required heights. A zero-rank minor uses determinant one. This step
prevents multiplication of an already large height by the unreduced \(w^2 b_1\)
dimension.

We now have in both regimes
\[
  x=B'b'+Z_0 q'+e_0
\]
with the required column and height bounds for \(Z_0\), and the corresponding
error bound. The deletion budget controls violations of all the columns of \(B'\)
simultaneously.

\subsection{Changing to the tested indicators}\label{sec:12.3}

Suppose the original history has \eqref{eq:A} on the tests in question. Include in
\(Z_0\) all analytical indicators of \(B'\) larger than \(n/Q'\), where \(Q'\ge
K_0\) is sufficiently large. This adds at most \(2Q'\) times their membership
bound. Apply \eqref{eq:A} to every smaller indicator. The sum of their violations,
in units of the reference degree, is at most \(4m'\epsilon' n\), where \(m'\) is
the membership of \(B'\) and \(\epsilon' n\) bounds the normalized weight deleted
or unclean. The indicators were preserved on all remaining clean rows. Hence, for
one set \(W'\),
\begin{equation}\label{eq:12.4}
  x=b+u+Z_0 q'+e_0,\qquad b\in\mathcal R,\quad
 \operatorname{supp}u\subseteq W',\quad
 |W'|\le C K_1 m'(\epsilon'+1/Q'+\xi_0)n .
\end{equation}
Here we used that a nonzero pointwise discrepancy of indicator sums costs at least
one. There is no bound on the unknown real coefficients of those sums. Choose
\(Q'\) large and the analytical deletion tolerance sufficiently small after the
radius of Section~\ref{sec:9.1}. The actual light dense sampling error of
Section~\ref{sec:7.1} is sufficient since its inverse has a fixed positive
exponent and we require only small powers. The faulty contribution in H can be
made arbitrarily small. With these choices \(|W'|\) is within the elimination
radius.

Use the clean preserved system of Section~\ref{sec:12.1} in Section~\ref{sec:9.1},
calling it \(J'\) also in L. It has the actual current tests (or their
restrictions as specified there). For the map \(A=I+KJ'\) we have \(Ab=b\) for the
indicators used in \eqref{eq:A}, \(Au\) in the current test span and
\[
  \|(I-A)x\|_\infty\le
                              \max_v\|K_{v,*}\|_1\, M' .
\]
It follows by adding \((I-A)x\) back to \(Ax\) that \eqref{eq:12.1} holds with
\(Z=AZ_0\). The error is \(Ae_0+(I-A)x\). The height changes by addition of \(O(m
w^2/\alpha+w)\) bits, allowed in each regime. All columns are integral even when
an eliminating row has support on many sites. This proves the forward chart on the
actual \(D_i\) tests.

\subsection{Fixing the reverse rank early}\label{sec:12.4}

For the reverse argument start with an \textbf{analytical} decreasing filtration
of original clean histories, before any new sampling, with the same bounds on
partner and two-site entries as just used. Apply the analytical calibration of
Section~\ref{sec:6} or the unsampled Section~\ref{sec:7}. The total loss, inverse
coercivity, ranks and support additions can be specified or bounded with powers
fixed independently of the number of snapshots. Write \(k_*\) for the rank bound
in \eqref{eq:5.1}. At each snapshot take the repaired list \(F^R\) and its current
indicators \(\mathcal R\).

On \(F^R\) apply Sections~\ref{sec:12.2}--\ref{sec:12.3}, including their
additional analytical deletions, using \eqref{eq:A} for \(F^R\) and
Section~\ref{sec:9.1} on \(F^R\) itself. All rows are clean. This gives \(x=b+Z_1
q+e\) with \(b\in\mathcal R\). The extra analytical deletions only justify this
representation. The preserved list, marker family and deletion accounting of the
initial calibration are unchanged. Now \(\dim(\ker F^R/\mathcal R)\le k_*\) by
\eqref{eq:5.1}, with inactive singletons included. Repeat the first rank reduction
using \(F^R Z_1\). At this point the dimension is already small in L, so even the
large integer entries of \(Z_1\) contribute only \(w^{2+O(\kappa_\ell)+o(1)}\)
bits in minors. In H all such heights are polynomial. This gives \eqref{eq:12.1}
with at most \(k_*\) columns, allowing the \textbf{height} to be chosen later.
Using the late column bound itself to prescribe the number of stages would not
justify the parameter order.

\section{Excluding a dense record that passes every stage}\label{sec:13}

Work within a single predictor over its macrodates, including its internal resets
as in Section~\ref{sec:4}. For H take one such instance in a light block. Define
\[
  M_i=\max\{hx:\ h\text{ is a clean dense ledger record
                              of index }r\ge i\}
\]
with maximum zero for an empty set. These are maxima over the \textbf{whole}
instance. They are nonincreasing by definition, independently of how any
particular history was repaired. A true oriented record has strictly positive gap.
Index zero is allowed in the ledger. Only the analyst uses these numbers.

\begin{proposition}[Termination of the dense histories]\label{prop:dense}
With the parameters of Section~\ref{sec:14}, \(M_B=0\).
In particular every clean dense admission has a first failed
structural test of type \(D\) or \(E\).
\end{proposition}

\subsection{Decrease of the maximum gap}\label{sec:13.1}

There is a separation exponent \(D_*\) which can be made a sufficiently large
polynomial in H and at least \(w^{2.1}\) up to dyadic or integer rounding in L.
Choose the strong box height parameter \(B_0\) larger as specified below. We show
for \(r\ge2\) that every clean dense record of index \(r\) and every retained
narrow weak record of actual stage \(r\) satisfies
\begin{equation}\label{eq:13.1}
  hx\le 2^{-D_*} M_{r-1}.
\end{equation}
They all passed \(D_{r-1}\) at that macrodate. If \(M_{r-1}=0\) there are no clean
earlier rows for that calibration, and Section~\ref{sec:12.1} gives all singleton
tests. Distinct labels cannot pass them. The same conclusion applies whenever the
clean earlier list is empty.

Take the chart on that \(D_{r-1}\) with \(M'=M_{r-1}>0\). All strong training rows
at \(r\) in this macrodate pass the same tests, including those in the static and
changing Grams used for the narrow declaration. Every such row is a true
orientation. For the row of interest \(h_0\) seek a vector \(z=e+Z\theta'\) with
\[
  hz\ge0\quad\text{on all those strong arrivals},\qquad
        h_0 z\ge\min(M',h_0 x).
\]
These constraints are feasible by the chart and marker equalities. They admit a
solution with
\[
  \|z\|_\infty\le 2^{H'} M',\qquad
          H'= O((k+1)(H+\log(k+2)+1)+w).
\]
To see this, choose independent columns of the constraint matrix giving its column
space and set the other variables to zero, or split variables into nonnegative
parts. A feasible polyhedron in those independent coordinates has no line and
admits a vertex. At such a point apply Cramer's rule with integral coefficients
bounded by \(4\cdot 2^H\), and right sides bounded by \((1+4\cdot2^H)M'\). Rank
zero is immediate. This argument needs no lower bound on a nonzero real gap.

Put \(q=Uz/(2^{H'}M')\), \(U=2^{B_0}\). This is in the positive cone and the box
of each of its strong learners. By Section~\ref{sec:5} every regular row used in
the width Gram satisfies \(0\le hq\le n^{O(1)}\), even if retired or repeated. Use
the prefix containing that birth, or any later prefix, on the corresponding
learner. Nonnegative summands justify the individual bound. Thus \(q^{\mathsf
T}Gq\le n^{O(1)}\). Apply \eqref{eq:11.2} to \(h_0,q\), including \(\rho\|q\|^2\)
in the energy. We get
\begin{equation}\label{eq:13.2}
  \min(M',h_0x)
   \le n^{O(1)} 2^{H'+B_0/16}(1/U+\sqrt\rho)\,M'
   \le 2^{-D_*} M' .
\end{equation}
For H take \(B_0\) sufficiently large after \(D_*,H'\). For L use \(B_0=\lceil
w^{2.2}\rceil\) and \(D_*=\lceil w^{2.1}\rceil\) with the other small exponents
sufficiently small. This proves \eqref{eq:13.1}. In particular \(M_i\le
2^{-D_*}M_{i-1}\) for all \(i\ge2\), by applying the individual statement to each
actual \(r\ge i\) and using monotonicity.

\subsection{A common set of coordinates for many stages}\label{sec:13.2}

Suppose \(M_B>0\). For every \(i\) take a clean dense \(h_i\) realizing \(M_i\),
possibly of a larger actual index. This row has passed \(E_i\) and all the
projection tests at stage \(i\). Use \textbf{its own} \(E_i\) history of earlier
eras in its own macrodate, and keep for analysis only clean entries. Denote this
list by \(F_i\), reference degree \(d_i\) with the weights of
Section~\ref{sec:4.1}. Its indices are at least \(i-1\). For \(i\ge3\) all its
gaps are at most \(2^{-D_*} M_{i-2}\).

Apply Section~\ref{sec:12.4} to the decreasing mixture
\begin{equation}\label{eq:13.3}
  \frac1B\sum_{j=i}^B\frac{F_j}{d_j},
                       \qquad i=3,\ldots,B ,
\end{equation}
where the expression denotes weighted union in units of normalized degree.
Multiplication by a common reference degree is understood. Each occurrence keeps
the identity of its contributing list. The partner bound \eqref{eq:6.1} follows by
addition, with the sum of normalized mixture coefficients at most one. The raw
bounds in Section~\ref{sec:12.2} hold since these are dense histories of
polynomial reference ratios, with small powers in L. In particular neither the
number of H weak leaves nor the final sparse thinning occurs in this calculation.
In L the bound on opposite occurrences uses the fixed large power of
Section~\ref{sec:3.6}. The same record may be copied into several summands, which
is allowed by the weights in \eqref{eq:13.3}.

Choose the total normalized deletion budget \(\epsilon_R n\). For all but at most
\(B/10\) indices the deletion from that particular \(F_i\) at its snapshot is at
most \(10\epsilon_R n d_i\) in original units. Indeed the losses for the different
summands are distinct charges to the common weighted list. Call such indices good.
Let \(\mathcal R_i^R\) be the reverse marker span at this snapshot. By
\eqref{eq:A} on the actual \(E_i\) with its original eligible lists, every
generator corresponding to a current part of \(\mathcal R_i^R\) is in the span of
\(E_i\) up to an error supported on one common set \(W_i\) for this \(i\).
Explicitly, if reverse parts have sizes at most \(\tau_R n\) and membership
\(m_R\), then
\[
  |W_i|\le C K_1 m_R
                   (\epsilon_R+\epsilon_{\rm bad}+\tau_R+\xi_0)n .
\]
Here \(\epsilon_{\rm bad}n d_i\) bounds unclean occurrences in the \(E_i\)
history, zero in L. The estimate follows as in \eqref{eq:12.4} since the parts are
preserved on the surviving summand. Inactive singletons are included. Take
\(\tau_R\le1/K_0\). In this use there is no need to append large parts, since
reverse part size is prescribed at the initial calibration.

Fix an early radius \(r'>0\) small enough for Section~\ref{sec:9.1} on the opening
projection digit and \(3r'\le r_0\) of Section~\ref{sec:9.2}. Make the preceding
estimate at most \(r'n/2\). This uses the unsigned and support estimates on
\(E_i\) and the first projection digit, fixed before the number of stages. In
particular the reverse membership factor is capped independently of
\(\epsilon_R,\tau_R\) in the powers. Now the reverse calibration gives its rank
\(k_*\). The support volume of its span additions is \(O(nw^3)\) in H and
\(O(n\log^2 w)\) in L up to fixed constants. Partition the indices into
consecutive runs with volume of transitions internal to each run at most
\(r'n/2\). A greedy partition uses at most one plus twice the total volume divided
by \(r'n\), up to a fixed factor, since each end transition together with the
preceding internal transitions would exceed the budget.

Choose \(B\) sufficiently large after these bounds. Some run ending at \(q_*\)
contains \(k_*+1\) good indices \(i\ge3\), pairwise separated by at least three,
with \(i\le q_*-3\). This follows by dropping the last three indices of each run
and greedily selecting from the good ones. \(B\) is still a small power in L. On
the repaired mixture at \(q_*\), \eqref{eq:12.1} gives a common \(Z,\theta,e\)
with at most \(k_*\) columns, and
\[
  \|e\|_\infty\le 2^{H-D_*}M_{q_*-2}.
\]
For every chosen \(i\), the marker component is in \(\mathcal R_i^R\) plus a
combination of indicators added through \(q_*\), supported on sites of total size
at most \(r'n/2\). Consequently
\begin{equation}\label{eq:13.4}
  x=b_i+u_i+Z\theta+e,\qquad
    b_i\in\operatorname{span}(E_i),\qquad
                    |\operatorname{supp}u_i|\le r'n.
\end{equation}
The coefficients in \(b_i,u_i\) need not be bounded. The common part of this
representation is the sole reason for the reverse filtration.

\subsection{An integer dependence}\label{sec:13.3}

At the opening digit of \(h_i\) use Section~\ref{sec:9.1} on its calibrated
preserved list \(J_i\), with \(W=\operatorname{supp}u_i\). Its rows are actual
narrow weak updates of stage at least \(i\). In L these are from the calibrated
light sublist. All annihilate the same \(E_i\), since the chosen projection
histories lie within the same era. Let \(A_i=I+K_i J_i\) be the common map, with
\(\max_v\|(K_i)_{v,*}\|_1\le2^{H_A}\). In L \(H_A=w^{2+O(\kappa_\ell)+o(1)}\). In
H it is an early polynomial. Let \(\mathcal F_i\) consist of \(h_i\) and all the
remaining projection histories of this comparison at stage \(i\), including the
extra L layers. Every \(f\) in it kills \(E_i\) and the opening markers. It has
positive gap at most \(2^{-D_*}M_{i-1}\) by \eqref{eq:13.1}, as do the rows of
\(J_i\). For an extra layer this uses the actual stage \(i\) alone. Equations
\eqref{eq:13.4} and Section~\ref{sec:9.1} give
\begin{equation}\label{eq:13.5}
  f A_i x=f A_i(Z\theta+e),\qquad
       |f A_i x|\le (1+4\cdot2^{H_A})2^{-D_*}M_{i-1}.
\end{equation}

Write \(L_i=\max_{f\in\mathcal F_i}|f A_i x|\). The vector \((I-A_i)x\) has
support at most \(3r'n\), and \(f(I-A_i)x\ge-L_i\) on all remaining histories
because true gaps are positive. By \eqref{eq:9.3} applied after division by
\(L_i\) we have
\begin{equation}\label{eq:13.6}
  M_i\le (1+2^{C wL})L_i .
\end{equation}
If \(L_i=0\), use any positive divisor tending to zero and obtain \(M_i=0\),
already a contradiction. No membership in a spectrum or sign constraint on \(K_i\)
was required.

Choose a maximizing \(f_i\) and write \(\ell_i=f_i A_i\). These integral rows have
1-norm at most \(2^{H_A+O(1)}\). The \(k_*+1\) rows \(\ell_i Z\) have an integer
dependence \(a\ne0\) with
\[
  \max_i |a_i|\le 2^{H_c},\qquad
       H_c=O((k_*+1)(H+H_A+\log(k_*+2)+1))
\]
by clearing a maximal minor. Let \(i_0\) be the earliest index with
\(a_{i_0}\ne0\). By \eqref{eq:13.5}
\[
  \sum_i a_i\ell_i x=\sum_i a_i\ell_i e .
\]
The earliest term on the left has magnitude at least \(M_{i_0}/(1+2^{CwL})\) by
\eqref{eq:13.6}. Each later term has magnitude at most \(2^{H_c+H_A+O(1)-D_*}
M_{i_0}\) by \eqref{eq:13.5} and nesting. The entire right side costs at most
\[
  (k_*+1)2^{H_c+H_A+H+O(1)-D_*} M_{i_0}
\]
because \(q_*-2\ge i_0\). Taking \(D_*\) sufficiently larger than the sum of these
height bounds and \(CwL\) gives a contradiction. All these heights are independent
of the final box parameter. In L the largest power required is
\(w^{2+O(\kappa_\ell)+o(1)}\), including \(wL=O(w^2)\), and the choices after
\eqref{eq:13.2} suffice.

Therefore \(M_B=0\), proving Proposition~\ref{prop:dense}. A clean dense admission
on passing the entire sequence is impossible. Every other clean dense admission
has an actual structural failure \(D_r\) or \(E_{r+1}\), including \(E_1\) for
index zero. Apply Section~\ref{sec:8} to these failures separately with the
respective activation conventions. Earlier eligible clean records are covered by
the joint omission estimate on the actual lists. The additional H singleton tests
have the negligible loss of Section~\ref{sec:12.1}. This bounds the dense part of
\eqref{eq:4.1} at the packet reference. It avoids paying any factor \(P_1\) on
those records.

\section{Parameter choices and total running time}\label{sec:14}

We give an order of choice including the distinction between a power used in the
proof of correctness and a power in an actual scan of the original data.
Polynomial factors with exponents fixed in advance can be arbitrarily large. None
is a unit-cost integer of that many bits. For bounded \(n\) below a fixed
threshold one may use ordinary \(\one\) sorting.

All fixed powers can be rational. Bounds on integer parameters can be computed by
binary search and integer powering, and logarithmic counts can be rounded outward
using bit lengths, absorbing fixed factors in the slack. For a threshold
exponential in a fractional power, round the exponent to an integer first, as in
Section~\ref{sec:2.3}. This uses polynomially many word operations in \(w\) per
parameter. The choices of exponents are constants of one machine, independent of
\(n\). We can break all algorithmic ties by a fixed ordering of the digital
indices.

\subsection{Target losses and stage counts}\label{sec:14.1}

Choose \(\gamma>0\) below the fixed power savings in Sections~\ref{sec:1.3},
\ref{sec:3} and~\ref{sec:6}, with slack by a factor greater than 100 wherever
subroutines are nested. In particular take \(\gamma\ll c/100\) in \eqref{eq:6.1},
and below the fixed density powers required in Section~\ref{sec:6.4}. We can take
the H fine calendar to have at most \(n^{\gamma/2}\) leaves including all fine
rounds, leaving slack for all the polynomial factors. The constants
\(\kappa_m,\nu\) are those of Section~\ref{sec:2.2}.

Use for example \(w^{-12}\) as the target saving for ordinary H report bounds in
normalized units, apart from the separately analyzed numerical losses in
Section~\ref{sec:4.4}. Reserve additional factors \(w^4\) whenever summing the
number of digits, depths or channels. In L aim for \(w^{-3\kappa_\ell}\) savings
with additional small-power slack. Take \(a\) in \(g=\lfloor w^a\rfloor\) positive
and sufficiently small compared with both \(\kappa_\ell,\kappa_m\). All references
to sufficiently small or large powers allow strict slack throughout.

For each predictor proceed as follows.

\begin{enumerate}
\item
  Apply Section~\ref{sec:8} to \(D,E\) and each chronological projection digit,
  with enough saving to sum over the digits and to pay \eqref{eq:10.1}. There are
  constantly many chronological digits in L and at most \(w\) in H. This fixes the
  branching factors \(R\), size caps and deletion tolerances independently of the
  number \(B\) of stages and of the tree depths \(s\). The required memberships
  are \(O(w^3)\) in H and \(O(\log^2 w)\) in L up to fixed constants. The
  exceptional H singleton additions have a separate loss. Even allowing those
  additions, they increase membership by at most one per site.
\item
  With these parameters obtain the powers for \eqref{eq:A}, \eqref{eq:U}, internal
  expansion and membership on \(E\) and the projection lists. These are the
  guarantees independent of the number of snapshots in
  Sections~\ref{sec:6}--\ref{sec:7}. Fix the radius \(r_0\) of
  Section~\ref{sec:9}, the permitted support in Section~\ref{sec:13.2}, and the
  reverse tolerance and part-size cap. Choose the rank bound \(k_*\) and
  support-addition bound of the first analytical calibration in
  Section~\ref{sec:12.4}. These choices do not use \(B\). Now choose \(B\) by the
  run argument of Section~\ref{sec:13.2}. Choose the constant depths \(s\) of the
  three kinds of chronological trees so \(B+1\le (R^s)^{1/2}\), using no more than
  a rounding step of additional depth. Hence the macrodate count \(T_0\), era
  count \(T_2\) and children per digit are fixed polynomial powers, small powers
  in L. Factors such as \(s\) in degree references are constants. The second rank
  reduction in Section~\ref{sec:12.4} is what allows this order.
\item
  In H choose \(\lambda\) of Section~\ref{sec:9.4} small enough in terms of the
  children per digit to give at most \(n^{\gamma/3}\) chronological leaves per
  weak instance. Choose the phase parameters of that section and the weak
  accuracies and counts of Section~\ref{sec:10}. The additional factor
  \(2^{O(w^{.7})}\) is allowed. In L use the two fixed-length regimes of
  Section~\ref{sec:9.4} and the extra \(w\) layers of Section~\ref{sec:9.5}. The
  latter require no additional branching. Their factor \(Bw\) is paid with
  \(\tau\) and the weak round parameters, with \(1/\tau\) an ordinary fixed
  polynomial and \(1/\tau\ll w^u\). The additive budgets of \eqref{eq:10.1} are
  fixed after the number of stages.
\item
  In L choose the guard margin \(\eta\) sufficiently small after \(B\) for
  \(O(B\eta)\) to meet the direct-sort saving. In H use \(\eta=1/2\). Prescribe
  width marker losses with slack for \(B\) and \(1/\eta\). Apply
  Section~\ref{sec:8} with one activation to choose the width block counts,
  followed by their static calibration tolerances. These give the ranks entering
  Section~\ref{sec:11}, independently of the strong period counts. Light width
  block count and rank in L are small powers. Unrestricted L width can use the
  ordinary polynomial powers of Section~\ref{sec:6}.
\end{enumerate}

For the H dense histories, the computation of Section~\ref{sec:6} and the input
scans for the extra verification sample of Section~\ref{sec:12.1} use polynomial
powers now bounded before \(P_0\). Fix \(\zeta\) there using only those
calibration parameters. Choose \(P_0\) large enough to pay these scans including
the polynomial replication and revisiting of histories. For L the original dense
histories cost linear work per weighted occurrence by Section~\ref{sec:7.1}. The
number of revisits and the temporal replication are bounded by fixed products of
\(T_0,T_2,B\) and constants. Choose \(P_0\) a sufficiently large \textbf{small}
power after these factors. The dense light reference remains
\(n/w^{O(\kappa_\ell)+o(1)}\). In both cases the projection and width histories
are already on the sparse subcolors.

\subsection{Heights, periods and final selections}\label{sec:14.2}

The dense references, including \(P_0\), now permit the late heights of
Sections~\ref{sec:12}--\ref{sec:13}. Only the raw light bound \(w^{J_0}\) is used
for the dependence on the still unspecified powers in L. For H the other outer L
counts enclosing an H instance may be bounded in advance by \(w\) each. L
microdates inside a given H period do not divide an H dense reference. The H
reverse and forward heights have no dependence on the small precision or leaf
parameters of L. Set \(D_*\) and then \(B_0\) as in Section~\ref{sec:13}. In L
\(\lceil w^{2.1}\rceil,\lceil w^{2.2}\rceil\) suffice. The actual stored strong
entries and width entries satisfy the requirements of Section~\ref{sec:1.4} since
\(B_0+O(w)<w^{2.3}\). The light rank and stage count can be made smaller than
\(w^{.01}\).

Choose the period count \(T_4\) of each learner large after the static ranks,
\(B_0\), the desired strong losses per stage and \(1/\eta\), by
Sections~\ref{sec:5.6} and~\ref{sec:11.3}. The movement estimate in
Section~\ref{sec:5.6} chooses its analytical rank before \(T_4\). Its actual solve
accuracies can follow \(T_4\). All incidence work in Section~\ref{sec:5} and the
unrestricted width computations of Section~\ref{sec:11} now has a fixed polynomial
exponent independent of the last sparse thinning \(P_1\). Each L unrestricted
instance restarts within the relevant H period. If the H period counts need an a
priori bound for the enclosing L light counts, use \(w\) per small-power factor as
above. Increase the ordinary exponents to accommodate the H period counts in the L
light width scans. A single regular birth belongs to only one learner and width
scans revisit it only polynomially many times. Choices in this paragraph for
unrestricted algorithms on L data can all be bounded by fixed ordinary powers
before \(K_*\) below.

For H choose \(P_2\) of Section~\ref{sec:12.1} sufficiently large for the direct
verification and the repair work on the secondary sample. The pre-sample cost was
covered by \(P_0\). Choose \(P_1\) large enough for all sparse incidence work,
including the exact sparse checks in Section~\ref{sec:4}. All such factors are
polynomial, including \(B\), the number of classes, the polynomial number of
rounds for matrix posts and the polynomial number of children per digit. In
particular a record in a projection history is processed on the digit at which it
was actually trained, for preceding-sibling queries within that one digit. It is
not scanned once per descendant leaf. The cost of repeated activations is
polynomial. H weak projection references can be \(n^{1-\gamma-o(1)}\). All
incidence powers for their calibration are independent of the final thinning and
of the number of L microdates. H strong and width data are shared over those L
microdates and at all recursive depths. Only the near-linear or power-saving setup
costs of H weak subroutines recur at the full fine frequency.

Finally the absolute error target on H dense width and on the grid estimates can
be chosen arbitrarily small after \(P_0,P_1,P_2\), the outer histories and all
verification accuracies. The allowance for direct checks of numerical faults also
covers all uses of a bad probe inside its task. The medium-case error is
different. Its estimate is on the actual selected list as shown in
Section~\ref{sec:4.4}, so it survives multiplication by both selection factors.

\subsection{Compatibility of the light parameters}\label{sec:14.3}

We justify the use of small powers in this order, including the bound on opposite
occurrences that was used in its analysis.

First bound all ordinary exponents independent of \(K_*\) in the preceding
paragraphs, allowing every fixed early small power to be at most \(w\) whenever
using it as input to a general polynomial-cost routine. The \textbf{number} of
early parameter steps before \(B,T_0,T_2\) and the width choices is fixed. Their
exponents are finite multiples of \(\kappa_\ell\) up to logarithmic factors for
fixed \(J_0,M_0\), by Sections~\ref{sec:7}--\ref{sec:9} and~\ref{sec:12}. The
multiplicative constants in front of counts can depend arbitrarily on fixed
parameters. Take \(K_*\) large after the ordinary exponents, \(u=K_*^{.8}\),
\(J_0=K_*^{.95}\), and \(M_0\) sufficiently large after \(J_0\) and the absolute
scan exponents of Section~\ref{sec:7}. Next take \(\kappa_\ell\) sufficiently
small after all of these, and \(a\) still smaller. These successive choices can be
made with rational exponents. We verify three bounds.

\begin{itemize}
\item
  The number of L chronological digits is
\[
  O\big((1+K_*/u)^2+(1+K_*/u)(1+\log(u/h))\big)
\]
by Section~\ref{sec:9.4}, allowing \(O(J_0+1)\le O(K_*)\). For fixed \(K_*,M_0\),
each digit has branching power exponent at most \(C_{J_0,M_0}\kappa_\ell\), with
\(h\) a fixed positive multiple of \(\kappa_\ell\). Thus even the logarithm to
base \(w\) of the whole L leaf count can be made at most 1, since
\(\kappa_\ell\log(1/\kappa_\ell)\) tends to zero. The constant number of digits
can be absorbed in any positive exponent slack. Tail layers share the timeline.
\item
  All actual L weak accuracies, round counts and per-incidence work before light
  auxiliary sampling are bounded in the appropriate direction by powers of
  exponent \(O(u+1)\), with absolute constants or constants fixed before \(K_*\).
  This follows from the fixed-degree operations in Sections~\ref{sec:7.1}
  and~\ref{sec:10}, \(\zeta=w^{-10u}\) and the bounds on the other powers. Scans
  \textbf{after} auxiliary sampling are bounded by \(w^{O(J_0+1)}\) with an
  absolute exponent multiplier independent of \(M_0\), by Section~\ref{sec:7}. The
  light width passes over the sample have only the additional earlier polynomial
  factors. Thus \(P'=w^{M_0}\) pays for all such scans. Take \(P_1\) in L with
  exponent \(O(u+1)\) large enough for the remaining sparse work. The number of L
  microdates and all polynomial factors in the number of H coarse batches now have
  exponents \(O(u+1)\). In particular the total number of L calendar coordinates
  multiplied out, disregarding H fine coordinates, has this bound on its exponent.
\item
  For the H strong and width probes, the number of postings, the polynomial
  dimensions and the bit lengths of the long arrays were bounded independently of
  \(K_*\), allowing one extra fixed exponent for \(g\) or \(g^2\) in the logarithm
  of the proxy ranges. The number of insertion numbers and total coarse batches
  increase the required inverse polynomial absolute savings per batch by exponents
  \(O(u+1)\). By Sections~\ref{sec:2.1} and~\ref{sec:2.3} the heavy threshold
  exponent \(H_0\) can therefore be \(O(u+1)\). The powers in
  Section~\ref{sec:1.1} for the eventual lookup tables and setup time savings may
  be chosen after that threshold. They do not enter the raw multiplicity bound.
  The number of appearances of any fixed pair across signs in all L light reports
  is bounded by \(w^{H_0}\) times the number of these batches. Same-side counts
  are bounded by the original label cap. Normalizing in any L history
  \textbf{before} its auxiliary sample costs at most \(w^{O(u+1)}\), including all
  temporal weights, selections and subdivisions. Indeed the H fine coordinates are
  summed over in every L history. The H macrodate through period coordinates have
  fixed ordinary powers. Consequently the raw bounds in Section~\ref{sec:7} and
  Section~\ref{sec:9.5} hold with \(w^{J_0}\), since \(O(u+1)<J_0\) for
  sufficiently large \(K_*\). The averaging counts of the sparse sample can also
  be covered in this slack.
\end{itemize}

These checks give a consistent order of choices. The only powers allowed to grow
with the late auxiliary sample exponent in a cost on the full light record lists
are constants in front of the linear term. In the dense prefix construction the
number of dyadic steps is such a constant. The large tables with exponents
depending on these choices have \(n^{o(1)}\) size per site or belong to a
power-saving setup.

\subsection{Total cost and explicit output}\label{sec:14.4}

All constant factors in the following account may depend on the fixed choices. The
complete Cartesian calendar uses at most \(n^\gamma\) colors. Each short-field
posting has cost linear in its actual requests plus a fixed power-saving setup.
This includes the total for packing actual marker tests and finding first
differences, with synchronized insertion rounds. The \(n^{\gamma+o(1)}\) fine
batches and polynomially many calls per such batch fit in \(O(N)\). For the short
inner products on the original labels at fine frequency, use the rectangles of
Section~\ref{sec:3.1}. Each is charged to its area for that calendar coordinate,
with the per-axis initializations absorbed by the smaller side length. The
possible \(O(\log w)\) repetition for recursion depths in the setup is absorbed by
the arbitrary \(w^{-A}\) saving of Section~\ref{sec:1.1}. The total number of
labels queried across the recursive calls is linear, since the considered
complementary sets in Section~\ref{sec:3.4} are disjoint, and the sum of the
recursive task sizes is geometric. The use of \(O(g^2)\) internal comparisons is
by packed tables, not by a loop of that length. In particular there is one long
probe per noninitial active insertion, and one grouped weak menu per participating
label.

All uses of actual long bit strings with shortened ranks and all uses of the long
probes of Section~\ref{sec:2} have only polynomially many coarse batches. Choose
the additive savings after these counts. The time in the linear terms sums to
\(O(N)\), since a task stops on its first report and a Hamilton path or an actual
violated direction suffices. When a coarse probe is flagged for direct work, the
absolute saving can include any polynomial cost on that task. Exceptions counted
only on selected sparse reports are handled by the same verification and sampling
algorithm and charged by \eqref{eq:4.1}.

Dense histories have total unweighted references of order \(N/P_0\) per predictor,
allowing the budgeted polynomial factors for H strata. The L pre-sample
repetitions are paid by the small \(P_0\), the H pre-sample operations by its
ordinary \(P_0\). The auxiliary samples were separately accounted for. Sparse
histories have references of order \(N/(P_0P_1)\), summed over disjoint leaves or
periods, with the same budgeted slack. Their per-incidence computations, including
the sparse direct verification and updating the posted arrays, are paid by
\(P_1\). Large numerical computations on thin matrices and all the
\(n^{2-\sigma}w^{O(1)}\) costs of Sections~\ref{sec:5}--\ref{sec:12} are allowed
at the stated frequencies by the choice of \(\gamma\). Grouping, routing and final
merges cost linear total time with lower order initializations. Arrays indexed
directly by labels use a common \(O(N)\) initialization and timestamps as needed.
Polynomial space and \(\Theta(\log n)\)-bit addressing suffice.

\subsubsection*{From selected rows to all reports}

Here are the explicit conversions for one wave. For each predictor write \(D\) for
the total number of selected dense records, \(S\) for selected sparse reports
delivered to strong learners, \(L_+,L_-\) for the two retained weak counts from
Section~\ref{sec:10}, and \(U\) for discards or invalid sparse reports. Include
all instances and both H channels in these counts. In \(S\) include strong
arrivals later deleted from a solve. The number of tasks sending a report to this
predictor, including those whose reports were not selected, is at most
\begin{equation}\label{eq:14.1}
  P_0 D+P_0P_1(S+L_++L_-+U).
\end{equation}
This is a sum of \eqref{eq:4.1} at the actual dates. An H probe transferred to L
has just one destination and is counted only there. Reports with an absolute loss
may be removed from this calculation with the corresponding separate charge.

For a fixed level in the calendar, sum the nominal \(nd\)'s on its disjoint parent
intervals, including all local instances. With packet selection this is bounded by
\(D_0=C_0 N/P_0\), and with subcolor selection by \(S_0=C_0 N/(P_0P_1)\). We can
use \(C_0=O(1)\) in L and \(C_0=O(w^2)\) in H. Indeed an L task has one first
report, the H weak instances recur on separate depths costing \(O(\log w)\), and
the H outer references allow one factor \(O(w)\) for multiple depths and channels.
A full tree level sums to its root reference. The constants in the ancestor
weights of a single digit do not grow with \(n\).

Put \(e=w^{-3\kappa_\ell}\) in L and \(e=w^{-12}\) in H. Choose the slack in the
foregoing estimates as follows.

\begin{itemize}
\item
  Apart from H numerical exceptions, Section~\ref{sec:13} excludes passing clean
  ledger entries. Each remaining entry is a \(D_r\) or \(E_{r+1}\) failure.
  Section~\ref{sec:8} gives \(D\le O(eD_0)\) for these entries, with one
  application to each of these two failures. The stage index is internal to the
  temporal estimate.
\item
  For the strong count let \(\epsilon_s\) be the per-stage loss in
  Section~\ref{sec:5}. That section gives \(S\le O((W_*+B\epsilon_s S_0)/\eta)\)
  with \(W_*\) summed over the learners. By Section~\ref{sec:11} the marker losses
  and the determinant count bound \(W_*\) by
\[
  O\left(B\left(\epsilon_{\rm marker}
           +\frac{k(B_0+w)}{T_4}\right) S_0\right).
\]
Here use the maximum static rank, allow a constant for the two L widths and use
the corresponding block counts. Choose each term in parentheses and \(\epsilon_s\)
at most \(e\eta/B\), with slack, giving \(S=O(e S_0)\). The rank is determined
before \(T_4\).
\item
  At each chronological digit Section~\ref{sec:8} bounds the first kind of weak
  report by the desired fraction of \(S_0\). Choose it below \(e/g\) with slack
  for the number of digits. The \(Bw\) extra layers of L add
  \(O(Bw(\tau+1/T_1)S_0)\), also chosen below \(eS_0/g\). Thus \(L_+=O(e S_0/g)\).
  If \(l\) is the number of digits including extra layers, choose the additive and
  discard tolerance in Section~\ref{sec:10} below \(e/(Bl)\). Summing
  \eqref{eq:10.1} and the discard bounds gives \(L_-+U_{\rm discard}=O(e S_0)\).
\item
  Unclean H dense entries and absolute numerical errors can cost \(N/w^A\) before
  \eqref{eq:14.1} for arbitrarily large \(A\), chosen after the powers of both
  selection factors. For the remaining invalid H sparse reports the estimate is
  \(O(Nw^{-\kappa_m}/(P_0P_1))\) \textbf{on the selected tasks} by
  Section~\ref{sec:4.4}. These two bounds use different quantifiers. Substituting
  them in \eqref{eq:14.1} gives at most \(O(Nw^{-\kappa_m})\) additional reports.
\end{itemize}

For L, the guard losses are \(O(B\eta N)\) labels and hence at most that many
direct-sort tasks, with \(B\eta\le e\) by choice. The shared-site and other direct
exceptions have been budgeted separately. We obtain \(O(Nw^{-\lambda})\) report or
guard tasks for \(\lambda=\min(\kappa_m,\kappa_\ell)/2>a\). This \(\lambda\) is
independent of the length parameter in Section~\ref{sec:9.4}. The cost
\(O(g\log(2g))\) per such task gives \(O(N)\) total work.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:wave}]
By Lemma~\ref{lem:verify}, a task that finishes without a report returns the true
order. We sort a stopped task directly, so the claim about the output holds for
every sequence of predictions. The tasks in a wave are disjoint. Their
verification and merge costs sum to \(O(N)\), and the preceding bounds allow
\(O(N)\) for all preparation, predictions and direct sorts in that wave.

Every averaging argument used to make a computational choice is implemented
deterministically. The remaining probability spaces occur only in the analysis of
a fixed list. The only input comparisons are between original labels. Even the
uses of \(hx\) in the proof do not require access to its value or comparison to
any numerical threshold. Combining the waves as in Section~\ref{sec:3.1} and
writing the \(N\) index pairs therefore gives the claimed total time.
\end{proof}

\subsection{Independent verification of the output}\label{sec:14.5}

The following optional implementation separates correctness from the time
analysis. It also gives a bound on an individual execution when the cost of the
predictions is unknown.

For one wave let \(\mathcal B\) be the tasks sent to direct sorting, counting each
task once, and \(m_Q\) the number of labels of task \(Q\). Count all operations of
the proposed completion procedure except the direct sorts in \(T_{\rm other}\),
including earlier preparation and the final merges. Summing over waves, the work
through production of the candidate list is at most
\[
  T_{\rm other}+
              O\left(\sum_{\rm waves}\sum_{Q\in\mathcal B}
                                   m_Q\log(2m_Q)\right).
\]
For this inequality one needs no prediction estimate. It is also valid if a large
number of the reports happen in very short tasks. In particular the sufficient
report count in Section~\ref{sec:14.4} is stronger than the weighted bound
actually needed here.

To check a proposed answer, first require length \(N\). Clear an array of \(N\)
bits. For each label check \(1\le i,j\le n\), and reject if the bit at
\((i-1)n+j-1\) was already set. Set that bit. For each consecutive pair check the
strict order of Section~\ref{sec:3} by \(\one\) and integer tie breaking. There
are at most \(N-1\) queries. On acceptance all labels occur exactly once by
cardinality, and transitivity gives the required order. This entire check,
including the initialization, takes \(O(N)\) work. The accepted list can now be
written sequentially. The check applies without change when all original sums
coincide.

Given the ordered ranges, interleave one instruction of the proposed completion
procedure with one instruction of ordinary merge sort within the ranges followed
by concatenation. Each procedure works in a separate array and includes the
preceding check, storing its output privately until acceptance. Invalid indices
are rejected before any input access. Stop on the first acceptance. This is a
sequential deterministic simulation with constant overhead. Write \(T_{\rm acc}\)
for the time of the proposed procedure through acceptance, taken as infinity if it
never accepts. On ranges of sizes \(b_1,\ldots,b_q\), the resulting cost after
partitioning is
\[
  O\left(N+\min\left\{T_{\rm acc},
                         \sum_{j=1}^q b_j\log(2b_j)\right\}\right).
\]
Thus given the promised ranges one has the bound \(O_c(N(1+\log w))\) even without
the report estimates. For the proposed quadratic bound the essential steps remain
the bounds on \(T_{\rm other}\) and on direct sorting in Section~\ref{sec:14.4}.
Verification alone has no implication that a fast candidate list will be produced.

\clearpage
\bookmarksetup{startatroot}
\appendix
\part*{Appendices}
\addcontentsline{toc}{part}{Appendices}

\section{The integer representation on the original sites}\label{sec:A}

This appendix gives a second way to check the input to Section~\ref{sec:12.2}. It
derives it from the unsigned calibration proved above, using the formal expansion
and finite smoothing method of~\cite[\S\S15--16]{yin} and the interpolation and
graph argument of~\cite[\S\S11--13]{korogi-pair}. We include the argument because
the distinction between sites and occurrences matters and because a factor from
the opposite multiplicity in a degree estimate could invalidate the light height
bound. This is a proof on a fixed list. None of the formal series, distributions
or tuple graphs below is constructed by the machine.

\subsection{Assumptions and the maximum norm}\label{sec:A.1}

Apply the unsampled analytical calibration with \eqref{eq:U} to the clean input
list of Section~\ref{sec:12.2}, using a single snapshot and its prescribed
deletion budget. This is an additional analytical calibration for the
representation only. In L use Section~\ref{sec:7} without any auxiliary sampling.
Rows kept on the active sites form a matrix \(F\) with weights \(\omega_f\) in
units of the reference degree, scaled by a constant to have occurrence degree at
most 1. Write \(B\) for the distinct current indicators, with sites indexing the
rows. Omit inactive sites, restoring their singleton columns at the end. The empty
site set needs no argument. Let \(m\ge1\) bound membership. Here \(m=O(w^2)\) in
H, and \(O(\log w)\) in L by the bound on roots at a single live site in
Section~\ref{sec:7.2}.

In this appendix \(b\) denotes a bound \(w^{O(1)}\) in H, and a small power in L,
allowed to increase a fixed number of times. In particular \(b\) can absorb fixed
powers of \(m\). Partner weights are bounded by \(\mu/n\) with \(\mu\le b\). In L
opposite weights are at most \(w^{O(J_0+1)}/n\), possibly much larger. In H we use
no opposite bound. The inverse expansion \(1/\alpha\) and the constants in
\eqref{eq:U} are at most \(b\). In L each active site has degree at least \(1/b\),
and each part has size at least \(n/w^{O(J_0+1)}\). These claims use only the
unsampled history, including its repetitions. The light hypotheses apply to an
analytical mixture after giving each summand its stated normalization.

Write \(L=F^{\mathsf T}\operatorname{diag}(\omega)F\). We first deduce
\begin{equation}\label{eq:A.1}
  \|z\|_\infty\le b\left(\|Lz\|_\infty+
       \|z\|_2/\sqrt n+\max_{S\in B}|\overline z_S|\right).
\end{equation}
An empty maximum is zero. Normalize the left side to one and suppose all three
quantities are at most \(1/Q\), with \(Q\) a sufficiently large bound of the
allowed form. For each part, the internal normalized Laplacian applied to \(z_S\)
has 1-norm at most \(O((1+\mu)|S|/Q)\), by the partner bound. The mixing estimates
of Sections~\ref{sec:5.4} and~\ref{sec:7.2} give \(\sum_{i\in S}|z_i|\le b'|S|/Q\)
with \(b'\) chosen before \(Q\). For H a time \(O(w/\alpha^2)\) suffices. For L
the first move gives the logarithm of the raw opposite factor, so this time is at
most a small power.

Use \(A_j=\{|z|\ge j/J\}\) up to \(j=J\) in H, or \(\lfloor J/6\rfloor\) in L. The
last level is nonempty in H. In L it contains at least \(n/w^{O(J_0+1)}\) sites,
by the maximizing-site argument of Section~\ref{sec:2.2} using the minimum degree
and distinctness. Increase \(q\) from zero until first contact with
\(nK^{-1}2^{-qj/J}\), with \(K\) large after \(J\) and \(Q\) large after \(K\). At
contact \(q=O(w)\) in H and \(O_{J_0}(\log w)\) in L. The initial norm bound gives
\(j\ge J/q\) by taking \(Q^2\ge 2KJ^2\). As in Section~\ref{sec:2.2}, rows with an
active partner at level at least 1 or with two positive opposite levels summing to
at least \(j-6\) cost \(O(\mu J^2/K)|A_j|\) in normalized weight. Here the
positive levels are clipped at \(j\), and the product of the corresponding two
barrier sizes is at most \(O(n|A_j|/K)\). The strip of four levels below contact
costs \(O(q/J)|A_j|\). Testing \(Lz\) by \(\operatorname{sgn}(z)1_{A_j}\) bounds
the violations by
\[
  O(J/Q+q/J+\mu J^3/K)|A_j|.
\]
The same row inequality holds with a shared occurrence, counting both occurrences,
since they cancel in both factors. Choose \(J\), then \(K\), then \(Q\) to make
this smaller than \eqref{eq:U}, and \(|A_j|\le n/K_0\). Its relative intersection
with every part is at most \(b'J/Q\). This contradicts \eqref{eq:U}, proving
\eqref{eq:A.1}. All powers have the required form.

\subsection{Intersections and linear operators}\label{sec:A.2}

For any \(r\) distinct current parts we have
\begin{equation}\label{eq:A.2}
  \frac{|\bigcap_{j=1}^r S_j|}{n}\le b^r\prod_{j=1}^r\frac{|S_j|}{n}.
\end{equation}
For two parts the crossing argument of Section~\ref{sec:9.1} gives intersection at
most \(\mu |S||T|/(\alpha n)\). Indeed if both differences are smaller than the
intersection and their maximum is positive, the inequality on the differences
forces the smaller difference to be at least \(\alpha n/\mu\), giving the stated
bound as well. For \(r>m\) the intersection is empty. Omit from the intersection
estimate any part larger than \(\alpha n/(1000\mu (m+1)^2)\), paying the
reciprocal fraction per omission. If no part remains, the ambient size is at most
\(2n\), which can be absorbed in the displayed constant. On a nonempty remaining
family use the splitting walk of \eqref{eq:2.5} on this single snapshot, starting
each group with any fixed one of its marks. The preceding intersection estimate
makes the relative overlap at most \(1/(1000(m+1)^2)\). Use mixing to this same
accuracy. Each group splits with failure probability at most \(1/(100(m+1)^2)\).
The split estimate for fixed destinations now uses the raw partner bound \(\mu/n\)
with no additive term. The number of specifications per mark is bounded by a
polynomial in membership and mixing time, of the required form. This proves
\eqref{eq:A.2}.

Let \(R\) consist of the normalized columns of \(B\) and let \(D=R^{\mathsf
T}R-I\). Its row at \(S\) has length \(\le b\sqrt{|S|/n}\) by the two-part bound
and membership. Let \(P\) project in the column coordinates to eigenvalues at
least \(1/2\) of \(I+D\), and \(J\) be the inverse on that subspace, zero
elsewhere. Put \(\mathcal K=\operatorname{im}(RP)\), \(P_{\mathcal K}=R J
R^{\mathsf T}\). We record two estimates.

\begin{itemize}
\item
  For \(z\perp\mathcal K\), the part means are at most \(b\|z\|_2/\sqrt n\) in
  absolute value. Indeed \(R^{\mathsf T}z\) belongs to the complement of \(P\),
  where \(D\) has inverse norm at most two. Apply the row bound to that inverse
  image.
\item
  For \(\|a_S\|\le \sqrt{|S|}\), the site entries of \(RJa\) have norm at most
  \(b\), including for vectors in a Hilbert space. Use \(J=P-DJ\), writing
  \(Pa=a-(I-P)a\). Bound both corrections by the preceding row estimate for \(D\),
  using \(\|a\|_2\le\sqrt{2mn}\), and sum over memberships. Scalar testing gives
  the vector version.
\end{itemize}

Choose the spectral space \(\mathcal V\) in \(\mathcal K^\perp\) of \(L\) at
eigenvalues at most \(1/(2b_0)\), where \(b_0\) is the constant in \eqref{eq:A.1}.
This complement is invariant as \(LB=0\). Maximizing an absolute coordinate over
unit vectors in \(\mathcal V\) as in Section~\ref{sec:2.2} and using
\eqref{eq:A.1} gives row lengths at most \(b/\sqrt n\) for an orthonormal basis.
Hence \(\dim\mathcal V\le b\) and \(\dim(\ker F/\operatorname{im} B)\le b\). Put
\(\mathcal H=(\mathcal K+\mathcal V)^\perp\). All three orthogonal projections
have absolute row sums at most \(b\), using the preceding two estimates. Also
\(X=L_{\mathcal H}^{-1}P_{\mathcal H}\) has operator norm and maximum absolute row
sum at most \(b\), by applying \eqref{eq:A.1} to \(Xv\) with \(\|v\|_\infty\le1\).

\subsection{A finite identity}\label{sec:A.3}

For a vector of homogeneous polynomials of degree \(k\) in variables \(u_i\) on
the active sites, write the coefficient matrix with ordered \(k\)-tuples as
columns. One may symmetrize by averaging. Use two bounds
\[
  \begin{split}
 \mathsf I_k&:\quad \|C\|\le b^k n^{-(k-1)/2},\\
 \mathsf {II}_k&:\quad \max_i\|C_{i,*}\|_2\le b^k n^{-k/2}.
 \end{split}
\]
The second implies the first on \(O(n)\) sites. Products below are pointwise
unless specified. A factor of the second kind multiplies either kind, preserving
that kind at the sum of the degrees. For the first kind, apply its operator to one
block of input indices, then contract the remaining indices at each output using
the second bound. Also \(P_{\mathcal V}\) turns the first into the second by its
row lengths.

We need two more product estimates, both using only partners or preserved parts.

\begin{enumerate}
\item
  The matrix with columns \(\prod_{a=1}^r R_{*,S_a}\) on ordered distinct parts
  has norm at most \(b^r n^{-(r-1)/2}\). On rows in \(S\) with \(S\) excluded from
  the tuples the bound improves to \(b^r\sqrt{|S|} n^{-r/2}\). Use \eqref{eq:A.2}
  on the squared column lengths and Cauchy--Schwarz on at most \(m^r\) entries per
  row.
\item
  Average \(v_j h_{if}\) at a site \(i\) over its occurrences in rows \(f\), with
  weights \(\omega_f\) and \(j\) the partner of the particular occurrence. If
  \(v\) has the first bound and \(h\) has the second uniformly over occurrences,
  the result has the second. After applying the first operator to an input block,
  the remaining vectors \(d_j\) have sum of squared norms bounded by the square of
  the first bound on a unit input. The weighted average of their norms at a fixed
  \(i\) is at most \(\sqrt{(\mu/n)\sum_j\|d_j\|^2}\). This gives the extra factor
  \(1/\sqrt n\). The estimate includes \(h=1\). With \(v=1\) just use the row
  bound.
\end{enumerate}

Write \(Y_i=1+u_i\). For an array \(y\), put
\[
  \Phi_f(y)=y_i y_j-y_k y_l,\qquad
 \mathcal E(y)=F^{\mathsf T}\operatorname{diag}(\omega)\Phi(y)
\]
using the positive and negative labels of \(f\). Introduce unknown formal series
\(a=Pa,\ d\perp\mathcal K\) without constant terms, and set
\[
  g_S=1+a_S/\sqrt{|S|},\quad G_i=\prod_{S\ni i}g_S,\quad
 \widehat Y_i=G_i(1+d_i),\quad r_i=\mathcal E_i(\widehat Y)/\widehat Y_i .
\]
Impose \(Y-\widehat Y\in\mathcal H\) and \(r\perp\mathcal H\) coefficientwise. In
the occurrence at \(i\) denote its partner by \(j\) and the other label by
\(k,l\), independently of the occurrence sign. Since \(G_iG_j=G_kG_l\), this
occurrence contributes to \(r_i\) the expression
\begin{equation}\label{eq:A.3}
  \omega_f G_j
           \left(1+d_j-\frac{(1+d_k)(1+d_l)}{1+d_i}\right).
\end{equation}
Two occurrences at a shared site are both included. This identity is unchanged
when a site occupies different roles on different rows.

At degree one \(Ra=P_{\mathcal K}u,\ d=P_{\mathcal V}u\). At higher degrees first
remove the known nonlinear terms of \(\widehat Y-1\) from the required projections
on \(\mathcal K,\mathcal V\). This specifies \(Ra\) and the \(\mathcal V\) part of
\(d\). Invert \(R\) on the range of \(P\), where its least singular value is at
least \(1/\sqrt2\). The linear term of \eqref{eq:A.3} summed at each site is
\(Ld\). Apply \(-X\) to the known nonlinear terms to find the \(\mathcal H\) part
of \(d\). This gives unique series.

The coefficients of \(a,G-1,\widehat Y-1\) satisfy the first bound, those of
\(d,r\) the second. In addition, on \(i\in S\) the array
\[
  W_{iS}=(G_i/g_S)(1+d_i)-1
\]
has norm at degree \(k\) at most \(b^k\sqrt{|S|}n^{-k/2}\) for fixed \(S\). To
verify these claims induct on degree using the two product estimates. Expand \(G\)
over distinct sets, contracting their product matrix against tensor products of
the corresponding coefficients of \(a\). Restricting to \(S\) without its own
factor gives the improved estimate for \(W\), including a pure \(d\) term by its
row bound. In \eqref{eq:A.3} the parentheses have zero constant term. Their
nonlinear products of \(d\)'s have the second bound and the factor \(G_j-1\) is
averaged over partners. Apply the row-sum bound for \(X\) and the projection
estimates. The resulting \(Ld\) still satisfies the second bound by bounded
degree. Uniformity of \(b^k\) follows by expanding the recursion into ordered
trees. The nonlinear steps have at least two positive-degree children and the
intervening linear solves take a bounded number of operations. An operation with
\(r\) children costs at most \(b^{O(r)}\), including the geometric series in
\eqref{eq:A.3}. There are \(O(k)\) edges and \(2^{O(k)}\) tree shapes. Increasing
\(b\) absorbs this cost.

To express the remaining discrepancy in terms of row equations put
\(D_0=Y-\widehat Y\), \(\Psi v=(Xv,P_{\mathcal V}v)\), and define the bilinear map
\[
  \mathcal B(v,z)=F^{\mathsf T}\operatorname{diag}(\omega)
                        (v_i z_j-v_k z_l)_f
\]
in fixed label orders. This takes two first-kind terms to the first kind by
absolute row sums \(O(1)\) and absolute column sums \(O(\mu/n)\) on the tensor
product. Write
\[
  \begin{split}
 \mathcal E(Y)&=L D_0+\mathcal B(D_0,u)+\mathcal B(\widehat Y-1,D_0)
                                      +r+(\widehat Y-1)r,\\
 c_S(z)&=-|S|^{-1/2}\sum_{i\in S} W_{iS} z_i.
 \end{split}
\]
We have \(R^{\mathsf T}r=c(r)\) by summing \(\widehat Y_i r_i\) on each preserved
part and cancelling \(g_S\). Hence
\[
  \begin{split}
 (D_0,r)&=\Psi\mathcal E(Y)+\mathcal T(D_0,r),\\
 \mathcal T(v,z)&=-\Psi\left(\mathcal B(v,u)+\mathcal B(\widehat Y-1,v)
                   +(\widehat Y-1)z\right)+(0,RJc(z)).
 \end{split}
\]
The operator raises degree and preserves the pair of first and second bounds. For
\(c_S(z)\), multiply the restricted operator bound for \(W\) by the Frobenius
bound on the rows of \(z\) in \(S\), then divide by \(\sqrt{|S|}\). The result has
the second bound times \(\sqrt{|S|}\), which suffices by the vector estimate on
\(RJ\).

Take \(q=\lceil C_q w\rceil\) with \(C_q\) sufficiently large. Truncate \(a,d\) to
degrees below \(q\) before forming the product \(\widehat Y\), keeping the full
resulting product. Take \(A_0\) to be the first block of the truncation below
total degree \(q\) of \(\sum_{j<q}\mathcal T^j\Psi\). We have the exact polynomial
identity
\begin{equation}\label{eq:A.4}
  Y-\widehat Y=A_0\mathcal E(Y)+N_0.
\end{equation}
The remainder starts in degree \(q\), ends by \((m+3)q\), and has the first bound
throughout. For the last assertion the estimates hold separately for the product
of the truncated series and for the retained compositions applied to each of the
two degrees of \(\mathcal E(Y)\). There are at most \(2^{O(k)}\) compositions of
the positive increments through degree \(k\). The absolute sum of scalar
coefficients in a row of \(A_0\) is at most \(2^{w^2 b}\). Indeed a factor of
increment \(j\ge1\) has at most \(n^{O(j+1)}\) choices of entries and intermediate
indices, with coefficients bounded by \(n^{O(j+1)}b^{O(j+1)}\). In the
compositions both the number of factors and the sum of increments are at most
\(q\). This argument uses the truncation of the operator by total degree.

\subsection{Smoothing and integral coefficients}\label{sec:A.4}

Let \(T_i\) be the unit mass at the \(i\)-th coordinate vector of the integer site
lattice. Products are convolution. Let \(M\) average the \(T_i\)'s over the \(l\)
active sites and \(M_S\) average them on \(S\). Let \(W_0\) be the distribution of
a sum of all rows of \(F\) with independent coefficients uniform on the integers
from zero to \(U=\lceil2^{w^2 b_U}\rceil\). Translation by a row changes this
measure in 1-norm by at most \(2/(U+1)\). Coefficients \(b_U\) of the allowed form
can be chosen as large as needed below.

Formally substitute \(Y_i=T_i/M\), clearing all denominators with powers of \(M\)
before evaluation. For a scalar degree-\(k\) tensor \(c\) in \(u=Y-1\), after
multiplying by \(M^h\), \(h\ge k\), the 1-norm of the evaluated measure is at most
\begin{equation}\label{eq:A.5}
  l^{k/2}\binom{h}{k}^{-1/2}\|c\|_2 .
\end{equation}
Indeed test by a function of the sum of \(h\) uniform draws, bounded in magnitude
by one. In the product probability space project it onto functions centered
separately on a particular \(k\)-subset of positions and averaged on the others.
The projections are orthogonal over the subsets, with equal norms by symmetry.
Their entries are the integrals against the chosen centered factors \(T_i-M\) and
the remaining uniform factors. Cauchy--Schwarz on the ordered tensor proves
\eqref{eq:A.5}.

Choose \(h=wb_h\) sufficiently large to bound the second-kind terms of each degree
\(k\le(m+4)q\) by \((C b\sqrt{k/h})^k\le4^{-k}\). Their sum over positive degrees
is \(O(b/\sqrt h)\) by using the \(k\)-dependent base for one factor. For a
first-kind term at a specified site there is an extra \(\sqrt n\), still giving a
sum \(\le n^{-20}\) over degrees at least \(q\). These estimates hold also at any
larger smoothing length. With \(W_0 M^h\) the contribution of \(A_0\mathcal E(Y)\)
is at most \(n^{-20}\) on choosing \(b_U\) large. After clearing two \(M\)'s in
the equation \(\Phi_f\), the two translations differ by \(f\), and the bound
\(2/(U+1)\) pays the coefficient sum and a factor two per centered variable. Thus
\eqref{eq:A.4} holds with a smoothed residual at most \(2n^{-20}\) when dropping
its right side.

It is important to control the separate factors \(g_S\), whose unsmoothed
coefficients may be large on small parts. Put
\[
  H_S=1+\frac1{|S|}\sum_{i\in S}W_{iS},\qquad U_S=M_S/M .
\]
The positive degrees of \(H_S\) have the second bound by the restricted estimate.
The same holds for the truncation \(B_S\) below degree \(q\) of
\(\sum_{j<q}(1-H_S)^j\), counting the compositions as before. Use
\[
  g_S-U_SB_S=(g_SH_S-U_S)B_S+g_S(1-H_SB_S).
\]
The first parenthesis is an average of errors from \eqref{eq:A.4}, with \(W_0
M^h\) allocated to it and another \(M^h\) to \(B_S\). The last term starts in
degree \(q\) with the first bound by the product estimates. Thus after multiplying
by \(W_0 M^{2h}\) the 1-norm cost of replacing \(g_S\) by \(U_S\) is \(O(b/\sqrt
h+n^{-20})\), including the replacement of \(B_S\) by 1. The cost for \(1+d_i\) is
at most the same. Allocate this smoothing to each factor of \(\widehat Y_i\). Its
factors then have 1-norm at most one plus the stated error. Telescoping their
product, and using \eqref{eq:A.4} once on the common smoothing, gives for any
tolerance \(\epsilon\) of allowed inverse size, with \(p+1=2h(m+2)\) and \(m_i\)
the membership of \(i\),
\begin{equation}\label{eq:A.6}
  \left\|W_0^{m+2}M^pT_i-
 W_0^{m+2}M^{p+1-m_i}\prod_{S\ni i}M_S\right\|_1\le\epsilon .
\end{equation}
Here \(b_h\) is increased so that the individual errors sum to at most
\(\epsilon/4\). Thus \(p\le w b\). There is no power of the reciprocal of the
smallest relative part size in this bound.

\subsection{Two applications of a finite graph}\label{sec:A.5}

We recall the counting device for completeness. On a uniform tuple space of size
\(U'\) with a value assigned to each vertex, suppose each type supplies a matching
of size at least \(cU'\) between two copies, with fixed \(c>0\). Identify the
copies. Retain a type and add all its edges if every matched pair has old distance
greater than \(2L+1\), \(L=\lceil4\log_2(2U')\rceil\). Otherwise a matched
difference of this type is the sum of signed edge differences on an old path of
length at most \(2L+1\). There are \(O_c(L)\) retained types. For each added edge,
at least \(L/2\) radii from 1 through \(L\) have both previous balls growing by a
factor at most four from the previous radius, by their total growth. At such a
radius the smaller old ball grows by at least a factor \(5/4\) after adding the
edge, since it gains the disjoint opposite ball of one smaller radius. Each
center-radius can be charged twice per step and \(O(L)\) times in total. This
proves the assertion. Edges may carry a certified error in a subgroup, in which
case these errors add along the path.

First obtain an integral matrix \(A\) of row 1-norm at most \(b\) with
\[
  AB=I-E_0
\]
where \(E_0\) is supported on at most \(b\) columns. Use tuples of length \(h_0\le
b\) of independent letters. Give each part \(S\) probability between
\(|S|/(16mn)\) and \(|S|/(8mn)\), leaving blank probability at least half. Realize
the distribution with a common denominator of order \(mn/\min|S|\), by rounding
down at sufficient resolution. Thus each equiprobable copy index uses \(O(w)\)
bits in H and \(O_{J_0}(\log w)\) in L, and the logarithm of the tuple population
is at most \(b\) in the corresponding convention. Take the value of the tuple to
be its vector of part counts.

For type \(S\) choose a uniform site \(i\in S\). Overwrite random distinct
positions with the other part names containing \(i\), and at the same positions of
a second copy put blanks. Start both from the same uniform tuple and draw copies
of each prescribed letter uniformly. The resulting difference is
\(B_{i,*}-e_S^{\mathsf T}\). Each marginal density has bounded second moment for
sufficiently large \(h_0\le b\). For two independent prescriptions that moment is
the expected product of reciprocal letter probabilities at common positions, with
zero for a mismatch. Fix the first prescription. For a nonempty set of \(r\) of
its occupied positions, the probability of a second site carrying all the required
other letters \(S_j\) is at most \(b^{r+1}\prod_j(|S_j|/n)\) by \eqref{eq:A.2}
with \(S\) included. The probability of assigning the required positions is at
most \((2/h_0)^r\). Reciprocal probabilities cancel the sizes. For the blank
endpoint the corresponding product with probabilities is at most \((4m/h_0)^r\).
Sum over at most \(\binom mr\) subsets, and take \(h_0\) large. A maximal matching
in the support has endpoints covering all the mass, so Cauchy--Schwarz on the two
marginals gives a constant-fraction matching. If there are no parts the
interpolation is vacuous.

For a nonretained type, rearrange its path identity to express \(e_S^{\mathsf T}\)
as an integral combination of at most \(O(L)\) site rows of \(B\) plus a
combination of retained unit letters. For retained types take the zero combination
of site rows. This gives \(A,E_0\) as claimed.

Now put \(D_i=e_i^{\mathsf T}-B_{i,*}A\), so \(D_iB\) is supported on just the
exceptional letters. Let \(b_D\le b\) bound \(\|D_i\|_1\). We construct a
probability measure \(Q'\) with
\[
  \|Q' T(D_i)-Q'\|_1\le 1/4 \quad\text{for all }i,
\]
where \(T(v)\) is translation by the lattice vector \(v\). Start with
\(W_0^{m+2}M^{p+b_D(m+1)}\) and compare translations by the positive and negative
lists of \(D_i\). Apply \eqref{eq:A.6} one term at a time to both. The spare
copies of \(M\) suffice at every step, so the common \(W_0^{m+2}\) is used
throughout. The cost on each side is at most \(b_D\epsilon\). The resulting powers
of the nonexceptional \(M_S\)'s agree. The total absolute discrepancy in exponents
of \(M\) and all exceptional \(M_S\)'s is at most \(2b_D(m+1)\). Add to the
initial measure an independent uniform number of copies from 0 through \(L'\) for
each of these distributions. Shifting these lengths by the discrepancies costs at
most \(4b_D(m+1)/(L'+1)\) in 1-norm by comparing uniform intervals. This gives
\(Q'\) by taking \(\epsilon\) small and \(L'\le b\) large, then translating back.

The draws apart from \(W_0^{m+2}\) are a function of a uniform tuple of at most
\(wb\) symbols of \(O(w)\) bits, including the lengths and all potentially used
draws. Thus the new \(U'\) has \(\log_2 U'\le w^2 b\). Couple the two
distributions to agree with probability at least \(7/8\) and lift to their
underlying draws by conditional sampling. Upon agreement the tuple values differ
by \(D_i\) modulo an integral combination of rows, with individual coefficient at
most \((m+2)U\). Forget the draws for \(W_0\). The agreeing pairs form a
subcoupling with marginal masses at most \(1/U'\) per vertex. Greedy matching
gives at least \(7U'/16\) pairs for each type \(i\). In particular the very large
row coefficients do not contribute to the logarithm of the tuple space.

The graph argument gives every \(D_i\) as a sum of at most \(w^2 b\) signed
retained \(D_j\)'s plus a combination of \(F\) with coefficients at most \(2^{w^2
b}\) in absolute value. The number of retained types is at most \(w^2 b\). Stack
their \(D_j\)'s in \(Z'\) and restore inactive singletons. We have obtained
\[
  I=BA+C Z'+E F
\]
with the integral coefficient bounds of \eqref{eq:12.3} and with the kernel
dimension bound of Section~\ref{sec:A.2}. This proves the representation used in
Section~\ref{sec:12.2} on the actual sites in both regimes. All further changes of
tests and reductions of rank are those of Sections~\ref{sec:12.2}--\ref{sec:12.4}.

\clearpage
\section{Recovering a subspace from a sparse operator}\label{sec:B}

Here we give the details of the projection step in Section~\ref{sec:6.4} to make
the quantitative reliance on~\cite[\S6]{yin} explicit. We follow the positive and
signed certificate argument and the weighted recovery method of that section. In
particular we do not assume an approximate inverse with bounded column sums. The
input to this appendix consists of the sparse matrices from steps 1--3 of
Section~\ref{sec:6.4} and the current indicator lists. All the powers denoted by
\(\operatorname{poly}(w)\) in the bounds on the quality of certificates can be
fixed independently of the pin volume exponent \(v\) and the late thinning factor.

\subsection{Two certificate searches}\label{sec:B.1}

Retain \(b=.0002\) and take \(d_s\ll b/1000\) for the final support degree
exponent of the operators (decreasing the original exponent for individual
components if necessary). The matrices are a symmetric \(H_+\) with nonpositive
off-diagonal entries approximating \(G\) on small supports, and a symmetric \(H\)
approximating \(G+\Pi\). Each has at most \(n^{d_s}\) entries per row, absolute
sums \(O(w^3)\) and restricted error at most \(n^{-c'}\) on supports of size at
most \(n^{1-b/4}\), where \(0<c'\ll b\). The global error for \(H\) is at most
\(\epsilon_0\).

Begin with an empty set \(U_0\). On sites outside it form a dictionary \(\mathcal
B\) of columns including \(H_+\) restricted to these sites. Add a binary tree of
averages for each part, height \(O(w)\), leaving removed leaves at zero. The tree
columns test the weighted average of two child values minus the parent value, with
weights proportional to the original numbers of leaves. Add a column testing the
root value. The tree nodes other than leaves are auxiliary coordinates. For each
real site \(i\) outside \(U_0\) seek
\[
  e_i\ \le\ \mathcal B a+d+2\tau_+\mathbf 1,\qquad
 a,d\ge0,\quad \|a\|_1\le Q_+,\quad\|d\|_1\le 1/4,\quad
 \tau_+=n^{-1+b/2}.
\]
With \(z=(e_i-\mathcal B a-d)_+\), use the objective \(\|z\|^2/2\). Write
\(x=\|z\|_\infty\). The first-order gain in the direction of the best vertex of
the domain is
\[
  Q_+\max(0,\max\mathcal B^{\mathsf T}z)+x/4-z_i+\|z\|^2.
\]
This follows by taking the inner product of \(z\) with the current image
\(\mathcal B a+d\). If \(x\le 2\tau_+\) we can accept. If \(x>\tau_+\) and the
gain is at most \(x/12\), then \(u=z/x\) has
\[
  0\le u\le1,\qquad u_i\ge1/6,\qquad
 \|u\|_1\le n^{1-b/2}\operatorname{poly}(w),\qquad
                    \mathcal B^{\mathsf T}u\le (2/Q_+)\mathbf1 .
\]
The tree columns imply true means \(O(w/Q_+)\) on all parts. In this case
Section~\ref{sec:B.2} extracts a proposal containing \(i\). Add its sites to
\(U_0\) and continue until reaching the registration volume \(n/w^v\) or
exhausting the sites. A preceding certificate persists upon restriction. Drop the
removed \(H_+\) columns, which contributed nonpositively off their own sites, and
keep the internal tree variables. Each site needs only one search.

Suppose registration volume was not reached. For any \(A\) outside \(U_0\), of
size at most \(n^{1-.6b}\) and meeting each part in at most a \(1/(10Q_+)\)
fraction,
\begin{equation}\label{eq:B.1}
  1_A^{\mathsf T}G1_A\ge |A|/(4Q_+).
\end{equation}
For a nonempty \(A\), take a nonnegative bottom eigenvector of \(H_+\) restricted
to \(A\), which exists by minimizing on absolute values. Scale its largest entry
to one. Extend by zero and the exact tree means, and test the certificate at a
largest site. Tree differences vanish, root values are at most \(1/(10Q_+)\), and
the \(H_+\) values off \(A\) are nonpositive. The term \(2\tau_+\) costs
\(O(\tau_+(1+mw)|A|)=o(1)\). The eigenvalue \(\lambda\) therefore satisfies \(1\le
Q_+\max(0,\lambda)+1/10+1/4+o(1)\). Restricted approximation gives \eqref{eq:B.1}.

Next put \(H_s=H+\theta\operatorname{diag}(1_{U_0})\), with \(\theta>0\)
sufficiently small in terms of expansion and membership. At every site seek a
signed vector \(a\) with \(\|a\|_1\le Q\) and \(\|e_i-H_s a\|_\infty\le 2\tau\)
for \(\tau=n^{-1+b}\). Here \(Q\ge w\) is local to this proof. For \(z=e_i-H_s a\)
use the same descent with gain \(Q\|H_s z\|_\infty-z_i+\|z\|^2\). A small-gain
failure would give \(u\) of sup norm one, 1-norm at most
\(n^{1-b}\operatorname{poly}(w)\), and \(\|H_su\|_\infty\le 2/Q\). We exclude this
below.

In both searches start at zero. Outside the accepted or small-gain cases, a dyadic
step of order \(x/\operatorname{poly}(w)\) toward the best vertex decreases the
objective by \(\Omega(x^2/\operatorname{poly}(w))\), since the squared length of
the full direction in image space is polynomial in \(w\) and the gradient there is
1-Lipschitz. The objective is also at most \(x\operatorname{poly}(w)\) by the
absolute sums. Above the tolerance this gives a geometric sum of step counts by
dyadic objective bands. Below it use \(x\) at least the tolerance. The total steps
per site are at most \(\operatorname{poly}(w)\) divided by the respective
tolerance.

\subsection{Obstructions to the two certificates}\label{sec:B.2}

For a small inverse polynomial \(\lambda\) take successive
\(t=1/10,\lambda^4/10,\ldots\), using only site coordinates of \(u\), and put
\(A(t)=\{|u|\ge t\}\). There is a choice in \(O(1/c')\) trials with
\(T=A(\lambda^4t)\) of size at most \(n^{c'/4}|A(t)|\). Otherwise successive
growth would exceed the universe. The first set is nonempty in both cases above.
The 1-norm bound gives \(|T|\le n^{1-b/3}\) in the positive case and \(\le
n^{1-.8b}\) in the signed case. Some \(s\in[t/2,t]\) has
\[
  |A(s-8\lambda t)\setminus A(s)|\le O(w\lambda)|A(s)|
\]
by multiplying the size ratios over consecutive strips. Take \(A=A(s)\),
\(y=1_A\operatorname{sgn}(u)\). For the appropriate approximation error
\(D_e=G-H_+\) or \(G+\Pi-H\) we have
\[
  |y^{\mathsf T}D_e u|
 \le O(n^{-c'}\sqrt{|A|\,|T|}+w^3\lambda^4 t |A|).
\]
Use the restricted operator on \(T\) and the absolute sums on its complement.
Apply \eqref{eq:6.1} to bound the normalized weight of rows having two partners in
\(T\) by \(O(\mu |T|^2/n)\), at most \(n^{-\Omega(b)}|A|\). This bound uses
\(\gamma\ll b\). On every other row at most one occurrence per side is in \(T\).
Two active occurrences give nonnegative product \((fy)(fu)\). With one active
occurrence the product is at least \(-2\lambda^4 t\), and at least \(\lambda t\)
unless a coordinate is in the strip. This is the same comparison of magnitudes
used in Section~\ref{sec:2.2}.

In the positive search \(u\) vanishes on the previous \(U_0\) and \(y^{\mathsf
T}H_+u\le 2|A|/Q_+\). Thus the normalized weight of violations of preservation,
divided by \(|A|\), is at most
\[
  O\left(w\lambda+w^3\lambda^3+
          (1/Q_++n^{-\Omega(c')})/(\lambda t)\right).
\]
The overlap fraction on an old part is \(O(w/(Q_+t))\). Choose \(\lambda\) small,
then \(Q_+\) large, fitting both budgets with slack. The set contains \(i\). The
disjoint union first reaching target size is of size at most \(2n/w^v\) and its
additional partner cost is small by \eqref{eq:6.1}. This gives the registration
promised by Section~\ref{sec:6.4}.

For the signed search take a fresh \(\lambda\) after \(Q_+,\theta\). Write
\(e=(G+\Pi+\theta\operatorname{diag}(1_{U_0}))u\). We need
\begin{equation}\label{eq:B.2}
  \sum_P\frac{|P\cap A|}{|P|}\sum_{j\in P}|u_j|
       \le K'(1/Q+\lambda^4t+n^{-c''})|A|,
\end{equation}
where \(K'\) is polynomial independently of \(Q,\lambda\) and \(c''>0\) is fixed.
With \(e\) on the left the inequality follows by using \(\Pi1_A\) in the
approximation argument. Its 1-norm is at most \(m|A|\) and its 2-norm at most
\(m\sqrt{|A|}\). On a part \(P\), \(Gu\) is the internal normalized Laplacian of
\(u_P\) plus terms of 1-norm \(O(\mu |P|\|u\|_1/n)\). The means of all other parts
contribute at most \(O(m\mu |P|\|u\|_1/(\alpha n))\) by the crossing bound. The
inverse of the internal Laplacian plus its own mean projection has induced 1-norm
\(O(1+w/\alpha^2)\), by summing powers of the centered lazy walk in blocks giving
1-norm contraction at least a factor two. Absorb the pin term \(\theta\|u_P\|_1\)
by choosing \(\theta\) small. Multiply by \(|P\cap A|/|P|\) and sum. The raw
errors have a power saving from \(\mu\|u\|_1/n\le n^{-b+\gamma+o(1)}\). This
proves \eqref{eq:B.2}.

In \(y^{\mathsf T}H_s u\) the mean term costs at most \eqref{eq:B.2}, and the pin
term is at least \(\theta t|U_0\cap A|/2\). Combining with the strip estimate
makes the normalized violations relative to \(|A|\) and the pinned fraction as
small as prescribed by taking \(\lambda\) small and then \(Q\) large. The left
side of \eqref{eq:B.2} is also at least \((t/2)\sum_P |P\cap A|^2/|P|\). Thus
removing the pinned sites and intersections with relative overlap exceeding
\(1/(10Q_+)\) removes an arbitrarily small fraction. Each removed site costs at
most a constant in normalized incident weight. The resulting nonempty subset
contradicts \eqref{eq:B.1} since its indicator energy is at most four times the
normalized violation weight. This proves success in the signed case.

\subsection{Sparse implementation}\label{sec:B.3}

For the two descents keep the residual before applying the positive part, the
residual used for the gain, its squared norm and the dictionary scores. On moving
a fraction \(\eta\) to a vertex, the first residual is multiplied by \(1-\eta\)
and updated only on the distinguished coordinate and the chosen columns. The
positive part commutes with multiplication by a nonnegative scalar. Scale the
scores together, then correct the columns incident to changed coordinates. Trees
with a lazy common nonnegative multiplier per subtree maintain extrema and point
values. Untouched nodes have initial zero values, except for explicit
initialization at the distinguished coordinate. Auxiliary rows and columns cost
polynomial factors in \(w\). Thus the total time is
\(O(n^{2-b/2+5d_s}\operatorname{poly}(w))\), including recomputing final residuals
from the chosen coefficients and examining their supports for the strips. The
strip test needs no scan of the full row list.

Numerically, compare with the exact sequence for the implemented choices of
vertices and dyadic steps. Rounding errors in products of multipliers are at most
the sum of their elementary errors. The residual update is contractive and taking
the positive part is nonexpansive. Scores and norm sums thus incur at most a
polynomial in \(n\) times the absolute mesh error over the run, by adding the
sparse corrections and using the absolute-sum bounds. For example, test the gain
at \(x/16\) and the residual maximum at \(1.5\) times its tolerance, maintaining
additive errors below \(n^{-10}\). Recompute before using a failure vector, or
round final signed coefficients and recompute their residuals exactly. A
sufficiently fine common inverse-polynomial grid in \(n\) suffices.

Let \(C'\) stack the signed coefficient rows. With a constant increase of \(Q\)
and the tolerance,
\[
  I=C'H_s+T',\qquad \max_i\|C'_{i,*}\|_1\le Q,\qquad
                        \max_{ij}|T'_{ij}|=O(n^{-1+b}).
\]
Every row of \(C'\) and \(T'\) has support at most \(n^{1-.99b}\) by the signed
step count and \(d_s\ll b/1000\). In particular every row of \(T'\) has absolute
sum polynomial in \(w\). The next step handles the possible concentration of
columns.

\subsection{Recovering the subspace}\label{sec:B.4}

Put \(p=\lceil 4w/\log_2 w\rceil\) and compute
\[
  \mu^{\mathsf T}=\mathbf1^{\mathsf T}\sum_{j=0}^p(|C'|/Q)^j .
\]
Absolute values here are entrywise. These weights are at least one and sum to at
most \(2n(p+1)\). For \(j\le p\) the row bound and Cauchy--Schwarz give
\[
  \|(C')^j v\|\le Q^j\|\operatorname{diag}(\sqrt\mu)v\|.
\]
We select at most \(n^{1.1b}\) actual rows of \(T'\) in a matrix \(S\) so that
\begin{equation}\label{eq:B.3}
  \|\operatorname{diag}(\sqrt\mu)T'v\|
         \le .05\|v\|+n^{C_1}\|Sv\|.
\end{equation}
The following gives the selection details, including the savings in the presence
of high column degrees.

Group weights into dyadic bands \([a,2a)\). A band of \(l\) rows has \(la\le
2n(p+1)\). Let \(R\) be a power of two of order \(n^{1.04b}\). Keep all rows when
\(l\le 2R\). Otherwise divide into \(P'\) leaves of a binary tree with \(R\le
l/P'<2R\). Balance the number of rows and the counts of columns occurring in fewer
than \(l n^{-.10b}\) rows of this band. The sign moment balancing
in~\cite[\S5.1]{yin} yields \(O(R)\) rows per leaf and \(O(R n^{-.10b})\)
occurrences in each such light column. There are \(O(n^{1-.89b})\) other columns
by the row support bound.

At each merge let \(U'\) be the entering matrix of \(O(R)\) rows \(u_i\). With
\(\lambda=R/(la)\), write \(B=U'^{\mathsf T} U'+\lambda I\). The matrices
\(B^{-1/2}u_i^{\mathsf T}u_i B^{-1/2}\) sum to at most \(I\) and each has norm at
most \(n^{-.03b}\), since \(\|u_i\|^2\le n^{-1+b}\operatorname{poly}(w)\). Append
by direct sum a scalar \(1/R\) for the row count and one scalar per light column,
its incidence divided by \(R n^{-.10b}\), all with dyadic rounding within constant
factors. Their sums are bounded by constants by induction. There is a
deterministic signing of these summands with operator discrepancy at most
\(\eta=n^{-.004b}\) for large \(n\).

For the signing, multiply the summands by a common \(L\) comparable to
\(n^{.02b}\), giving \(0\preceq Y_i\preceq I,\ \sum Y_i\preceq O(L)I\). For a
dyadic \(\vartheta\) comparable to \(1/\sqrt L\) use the sum of the two
exponential traces of
\[
  \pm\vartheta\sum_{\rm assigned}\sigma_iY_i+
                  \vartheta^2\sum_{\rm unassigned}Y_i .
\]
For the update on one \(Y_i\), the average exponential of either signed increment
is at most \(I\) by the scalar cosh bound on its eigenvalues. The Golden--Thompson
inequality bounds the average new trace by the preceding one. Choosing the smaller
trace sum to absolute error \(n^{-10}\) keeps the potential \(O(n)\), giving
discrepancy \(O(w/\sqrt L)\) before the common scaling, as required.

Keep the positive rows \(U''\). The scalar tests propagate the count bounds with
relative-scale additive errors \(O(\eta)\) per level and \(w\eta=o(1)\). We have
\[
  -\eta B\preceq 2 U''^{\mathsf T}U''-U'^{\mathsf T}U'\preceq\eta B .
\]
Restoring the factors of two at successive levels gives a relative error
\(O(w\eta)\) plus \(O(w\eta P'\lambda)\|v\|^2\) on squared norms. Indeed at each
level the number of merges times the factor already restored is at most \(P'\).
Since \(P'\lambda\le1/a\), multiplying by \(2a\) and summing over \(O(w)\) bands
proves \eqref{eq:B.3} for a fixed \(C_1\).

To compute the signs, first form \(U'U'^{\mathsf T}\). On light columns the total
work per level up to logarithms is at most
\[
  n^{2-.99b} R n^{-.10b}.
\]
This sums the column outer products using the light cap. Heavy columns use square
blocking with exponent less than 2.81 for matrix multiplication, costing across
merges at most
\[
  O\left((n^{2-.89b}R^{.81}+nR^{1.81})\operatorname{poly}(w)\right).
\]
Both costs save more than \(n^{.03b}\) over \(n^2\). The Gram of whitened rows
equals \((U'U'^{\mathsf T}+\lambda I)^{-1}U'U'^{\mathsf T}\). Compute it on a
common rational grid by minors or fraction-free elimination, with
\(O(R\operatorname{poly}(w))\) bits. Evaluate traces of positive powers by cyclic
permutation on this small Gram with diagonal coefficients, and the constant trace
separately. Taylor degree \(O(L+w)\) suffices by the norm bound \(O(L)\).
Recomputing these small traces even at every sign trial fits
\(n^{1+100b}\operatorname{poly}(w)\) by ordinary polynomial arithmetic. For the
scalar blocks tabulate the trace contributions for assigned signed counts and
unassigned counts up to \(O(R)\), to absolute error \(n^{-20}\) per contribution.
Hence updating a light incidence needs only \(\operatorname{poly}(w)\) time. This
proves the claimed power saving for the selection.

Finally the exact identity
\[
  I=\sum_{j<p}(C')^j T' H_s^j+(C')^p H_s^p
\]
shows that on the spectral subspace \(E\) of \(H_s\) for \(|\lambda|\le Q^{-2}\),
the stack \(W\) of \(S H_s^j\), \(0\le j<p\), has minimum gain \(n^{-C_2}\) or
larger for a fixed \(C_2\). In detail the last term is bounded by
\(\sqrt{2n}Q^{-p}\) using the row sums. The first terms are bounded by
\eqref{eq:B.3} applied to \(H_s^j v\) and multiplied by \(Q^j\). Their small
contributions sum to at most \(.05\sum_j Q^{-j}\|v\|\) and \(Q^p=n^{O(1)}\). Also
\(\|W\|\le n^{O(1)}\). Thus \(P_E W^{\mathsf T}\) has a right inverse on \(E\) of
polynomial norm.

Take a dyadic \(M'\ge\|H_s\|\) polynomial in \(w\) and apply
\[
  (I-H_s^2/(M')^2)^{\lceil C_3 w (M')^2 Q^4\rceil} W^{\mathsf T}.
\]
Outside \(E\) the filter has norm at most \(\exp(-C_3 w)\), and on \(|\lambda|\le
Q^{-3}\) it has minimum gain at least \(1/2\) for large \(n\). Undo it on this
inner space and use the right inverse. For large \(C_3\), every unit vector there
is approximated within \(n^{-30}\) by a column combination of polynomial norm.
Discard singular values below a sufficiently small inverse power of \(n\) by the
Gram procedure of Section~\ref{sec:7.3}, preserving accuracy \(n^{-12}\). There
are at most \(n^{1.2b}\) columns, so forming the filtered columns and carrying out
this thin algebra costs \(n^{1+O(b+d_s)}\operatorname{poly}(w)\), with the
exponent multiplier below 100. Sparse products and polynomial-length powers can
use a common dyadic grid with polynomially many bits in \(w\).

Take \(\epsilon_0\ll Q^{-3}\). Then \(H'=H_s+\epsilon_0 I\) is positive
semidefinite, dominates the pinned operator and has eigenvalues at least
\(Q^{-3}/2\) off the inner space. The projector \(Z_0\) on the retained columns
satisfies \eqref{eq:6.3}, for instance with \(C_4=2Q^{3/2}\) up to absolute
constants. This completes the projection construction without imposing a column
condition on \(C'\).

\clearpage
\section{Computing the matrix approximations}\label{sec:C}

This appendix follows the numerical constructions of~\cite[\S\S5.1--5]{yin}. We
give the details determining the dependence on the sampling and accuracy
parameters. These are algorithms for given integer or dyadic matrices. To avoid
confusing arithmetic on these matrices with access to the real input, we spell out
what is supplied to each step. Matrix dimensions are \(O(n)\). An absolute sum
bound applies to every row and column. Symmetric dilation of a rectangular matrix
\(Z\) uses \(Z,Z^{\mathsf T}\) off the diagonal and zero diagonal blocks.

\subsection{Balanced lists and low-rank products}\label{sec:C.1}

For a collection of incidence lists, assign one sign to each object, seeking
signed sums \(O(\sqrt{aw})\) on each list of size \(a>0\). The number of lists and
objects is polynomial in \(n\). Bound the expectation of the sum of the \(2w\)-th
powers divided by \((C^2aw)^w\) with independent signs. The numerator expectation
per list is at most \((2wa)^w\) by pairings, so the bound can be made \(o(1)\).
Fix signs by conditional expectation. For each number of unassigned signs up to
the longest list precompute moments through order \(2w\) by the binomial
recurrence for adding one sign. Use the binomial formula for the assigned offset.
Numerators and denominators per term have polynomially many bits in \(w\), and
inverse-polynomial absolute rounding in \(n\) with sufficient slack pays for all
terms. Work is linear in objects, lists and incidences times a fixed polynomial in
\(w\). Repeating at bisections costs a logarithmic factor. A count with initial
value \(a\) at depth \(j\) is \(O(a/2^j+w)\), by taking square roots before
iterating the recurrence.

Take a matrix \(Z\) on \(m'\) present entries of magnitude \(\le1/D_1\), with both
support degrees at most \(D_1\), \(n^{.465}\le D_1\le n\), allowing constant
adjustments. Its entries are given on a common polynomial grid. Put \(T=n/D_1\).
Use \(K\) a sufficiently large fixed power of \(w\), or \(K\) of order \(n^k\),
\(0<k<.0001\). The goal is a product of inner dimension \(O(TK)\) within \(O(\sqrt
w K^{-1/10})\) in operator norm, in particular within \(n^{-k/12}\) in the second
regime. Padding with zero rows or columns changes only constants.

Let \(r\) have order \(TK\), and \(P\) a power of two with \(r\le n/P<2r\).
Balance the rows of \(Z\) to \(P\) leaves, using their total count and the support
counts per column. There are \(O(r)\) rows and \(O(K)\) per column at each leaf.
Merge upwards, retaining approximately half the entering rows at every merge. For
a row \(z_i\) the quantity to balance is the positive semidefinite direct sum
\[
  D_1 z_i^{\mathsf T}z_i\ \oplus\
       \operatorname{diag}(1_{\operatorname{supp}z_i})\ \oplus\ (1/T).
\]
Partition the entering rows into \(L\asymp\sqrt K\) groups by the same count
balancing. Each group sum has norm \(O(K/L)\). In the first block use the absolute
row sum bound one and column sum bound \(O(K/(LD_1))\) on that group's matrix.
Divide the group sums by a common upper bound of order \(K/L\), obtaining matrices
between zero and identity with sum \(O(L)I\) in the semidefinite order. The trace
signing argument of Section~\ref{sec:B.4} gives discrepancy \(O(w\sqrt L)\) on
this scale. In original units it is \(O(wK/\sqrt L)\le K^{4/5}\). Keep the
positive groups. The column counts change from half by \(O(K^{4/5})\), the row
count by \(O(TK^{4/5})\). These bounds propagate through the merges since
\(wK^{-1/5}=o(1)\).

Write \(S\) for the final retained matrix. Restoring factors of two level by
level, where the factor at any one level times the number of merges is at most
\(P\), gives
\[
  \|Z^{\mathsf T}Z-P S^{\mathsf T}S\|
        \le O(w P K^{4/5}/D_1)=O(wK^{-1/5}).
\]
Take a dyadic \(\lambda\asymp K^{-1/5}\). Use the product
\[
  (Z S^{\mathsf T})(S S^{\mathsf T}+(\lambda/P)I)^{-1}S .
\]
Its difference from \(Z\), up to sign, is \(Z\lambda(P S^{\mathsf T}S+\lambda
I)^{-1}\). Square its norm and use the Gram estimate and
\(x\lambda^2/(x+\lambda)^2\le\lambda\) for \(x\ge0\). This proves the error bound.

The entering row Gram at every merge is computed by summing column outer products.
Per level the total is \(O((m'+n)K)\) operations before logarithmic factors. The
same bound computes the sparse contributions to \(Z S^{\mathsf T}\), with an
additional \(O(nr)\) for initialization of its thin output. The scalar blocks need
only touched columns. Positive powers in the trace calculation can cycle onto the
entering Gram, of size \(O(r)\), using a diagonal of row coefficients. Taylor
degrees \(O(K+w)\) suffice as in Section~\ref{sec:B.4}. Clearing common
denominators gives bit lengths at most \((K+w)w^{O(1)}\) even with factorials. Use
square blocking with Strassen's seven-product recursion~\cite{strassen}. Products cost \(O(n
r^{1.81})\) over the merges, up to polynomial factors in \(K,w\). The recursion on
a common integer scale adds only \(O(w)\) bits to the lengths for an ordinary
product. This bound also pays for products with the thin factors.

For the small inverse use recursive block inversion. Principal blocks and Schur
complements of a positive matrix with spectrum in \([l,h]\) have spectrum in the
same interval, by restriction and minimization. Here \(l^{-1},h\) are polynomial
in \(n\). At a node form the first block inverse recursively, form the Schur
complement, invert it recursively and assemble the answer. The perturbation bound
for an inverse follows by differencing the two inverses with the matrix error
between them. Thus each node amplifies the sum of its child and rounding errors by
at most \(n^{O(1)}\), with eigenvalue bounds enlarged by a fixed factor. To
justify these bounds induct on the recursion, allowing \(n^{-C}\) perturbation of
the spectral endpoints per level with \(C\) sufficiently large. At depth \(O(w)\)
a sufficiently large multiple of \(w^2\) fractional bits makes every returned
error smaller than \(n^{-C}\) times any needed fixed inverse polynomial, and the
computed child inputs meet their bounds. Round the final polynomial-norm factors
on a common fine grid.

Since \(r\le n^{.536}\), the cost is \((m'+n^{1.98})\operatorname{poly}(K,w)\),
using \(1.4\) in place of \(1.98\) for \(D_1\ge n^{.98}\). In particular the
polynomial degree is absolute. Thin algebra can also be charged separately when
\(K=w^{O(1)}\). For the power regime the extra factor is \(n^{O(k)}w^{O(1)}\).

\subsection{Choosing a mean by linear scores}\label{sec:C.2}

For even \(p\) write \(\|\cdot\|_p\) for the Schatten norm. Let \(A\) be the sum
of discrepancies chosen so far divided by the final choice count \(J\). The goal
is \(\|A\|\le z\le1\). Each candidate discrepancy \(\Delta\) is symmetric of
bounded norm. Its score is \(\operatorname{tr}(A^{p-1}\Delta)\). If candidates
have mean zero, one score is nonpositive. We can choose using approximations to
\(A,\Delta\) of operator error \(\eta\), or by a chain of \(O(w)\) binary choices
in which the mean of the children is the parent and the root discrepancy is zero.

Expansion and trace Hölder bound the second directional derivative of
\(\operatorname{tr}(A^p)\) by \(p(p-1)\|A\|_p^{p-2}\|\Delta\|_p^2\) in magnitude.
The same expansion bounds a change of the score through \(A\) by \((p-1)\) times
the maximum intermediate Schatten norm to power \(p-2\), times the Schatten norms
of the change and of \(\Delta\). Use \(\|\Delta\|_p=O(n^{1/p})\) and assume \(p
n^{1/p}(\eta+1/J)=o(z)\). While \(\|A\|_p\le z\), the factor after perturbations
and during a step is \(O(z^{p-2})\). One comparison of approximate scores loses at
most \(O(p n^{2/p} z^{p-2}\eta)\) in true score. Thus the total positive error
allowed by all first and second order terms over \(J\) updates is
\[
  O\big(p^2 n^{2/p} z^{p-2}(w\eta+1/J)\big).
\]
If this is \(o(z^p)\), induction starting at zero ensures no step exits the ball.
This applies also when another algorithm supplies a discrepancy of nonpositive
score against the approximate gradient.

For the sampled lists of Section~\ref{sec:6.4} step 2, use \(p\) even comparable
to \(w\) and \(z\) the requested inverse polynomial in \(w\) with slack for
aggregation. Choose \(1/\eta,J\) sufficiently large fixed powers of \(w/z\). The
candidates are the dilated differences of the scaled colors from the original, in
direct sum over role pairs. Compute scores by cycling powers onto the thin
products given there. Stage counts, rounding and all original incidence work thus
have fixed polynomial dependence on \(w,1/z\), independent of the number of
original colors. Extra setup for trials and calls on individual colors uses the
separate power savings in Section~\ref{sec:6.4}. Balancing whole occurrences uses
their incidence and role-cell lists, so each original occurrence is assigned just
one color.

\subsection{A sparse operator on the same support}\label{sec:C.3}

Here is the greater accuracy calculation of~\cite[\S5.4]{yin}. For fixed
\(e,d>0\), arbitrarily small, assume a nonnegative matrix on \(m'\) entries with
absolute sums at most one and a common dyadic grid of \(O(w)\) bits. We obtain a
nonnegative matrix on a subset of the entries, with support degrees at most
\(n^d\), errors in operator norm and in every row and column sum at most
\(n^{-c_0}\) for some \(c_0>0\), in \(O((m'+n^{1.996})n^e)\) time. This is the
step used \textbf{after} sampling. Take \(d\) small enough below, decreasing it if
needed.

\subsubsection*{Preliminary thinning}

Use binary weight layers of weight \(1/D_1\) and support degree at most \(D_1\),
capping the nominal degree at order \(n\) with an external multiplier at most one.
A bisection with degree discrepancy at most one uses alternating edges along paths
and even cycles of the bipartite graph, obtained by pairing incident edges.
Doubling weights on a child keeps the parent as the average. Through successive
splits to nominal degree \(D'\) the degree is at most \(D'+2\), and incident sums
have changed by \(O(1/D')\).

For a layer above a dyadic degree of order \(n^{.47}\), make \(J\asymp n^{k/100}\)
selections of a path down to that degree with \(k\) sufficiently small after
\(e\). Use Section~\ref{sec:C.2} with the original layer subtracted,
\(\eta=n^{-k/13},\ z=n^{-k/1000}\) and fixed even \(p\) with \(1/p<k/20000\). All
the approximations are available by Section~\ref{sec:C.1}, since nominal degrees
exceed \(n^{.465}\) up to constants. The combined inner dimension for the
approximate score matrices is below \(n^{.54}\). Thus cyclic products cost
\(O(n^{1+.54(1.81)}w^{O(1)})\) per trial, and all work is
\((m'+n^{1.98})n^{O(k)}w^{O(1)}\). Average the selections, with counts rounded to
powers of two. Each layer now has degree at most \(n^{.471}\). Keep lower layers
intact and re-expand into \(O(w^2)\) layers altogether, reducing nominal degrees
to \(O(n^{.471})\) by taking out bounded external multipliers. Every new layer has
absolute sums bounded by a constant.

\subsubsection*{A selection constrained by one score}

Use symmetric dilation. Fix one resulting layer \(M\) and a scalar linear score
matrix \(W\) supplied on its support. We will obtain a sparse \(B_1\) on the same
allowed support with
\begin{equation}\label{eq:C.1}
  \langle W,B_1-M\rangle\le0,\qquad
        \|(B_1-M)v\|\le n^{-c_1}\|v\|
                    \quad (|\operatorname{supp}v|\le n^{.51}),
\end{equation}
for a fixed \(c_1>0\). The support degree will be at most \(n^{d/2}\), with
incident sum errors \(O(n^{-d/8})\). Keep layers of nominal degree at most
\(n^{d/4}\) unchanged.

Take \(u\asymp n^{.52}\), \(s\asymp n^\sigma\) dyadic for
\(0<\sigma\ll\min(d,.00001)\). Take fixed integers \(l,q\) with \(l\sigma\ge8,\
4/q<\sigma\) and \(q\) even. Put \(b_0=1/(us), S_0=b_0^q\). For symmetric \(A\)
with absolute sums at most one define
\[
  \Phi(A)=\sum_{i=0}^l s^{-q(l-i)}
                      \sum_{v,t}|(A^{2^i})_{vt}|^q .
\]
In a direction \(H\) with bounded absolute sums the derivative and second
derivative are bounded by \(O(s)(\Phi+S_0)\) and \(O(s^2)(\Phi+S_0)\). To verify
this, multiplication on either side by a bounded-sum matrix costs only a constant
in entrywise \(q\)-norm by convexity. For \(j=2^i\ge2\), a first derivative of
\(A^j\) leaves a contiguous run of \(j/2\) copies in each term. For \(j\ge4\) a
second derivative leaves at least \(j/4\) copies. The corresponding lower powers
of \(A\) in \(\Phi\) bound the entrywise norms at a cost \(s\) or \(s^2\) after
weighting. For shorter products use the bound \(O(n^{1/q})\) and \(s^{-l}\le
O(n^{-8})\). Apply ordinary Hölder to the entries with zero, one or two
differentiated factors. All degrees here are fixed.

For \(\Phi\le S_0\) one can compute a gradient \(G\) with score error at most
\(O(n^{-3\sigma}S_0)\) against every such \(H\). For detail, compute the powers by
successive sparse multiplications, dropping entries of magnitude below \(b_0
n^{-8\sigma}\) after each. The entrywise maximum error stays \(O(b_0
n^{-8\sigma})\), hence the entrywise \(q\)-norm error is \(O(b_0 n^{-7\sigma})\).
Form
\[
  Q_j=q s^{-q(l-i)}(\widehat{A^j})^{\circ(q-1)},\qquad j=2^i ,
\]
where the power on the right is entrywise. The absolute sum over all entries is
\(O(n^{2/q} S_0/b_0)\). The error in the entrywise dual norm is
\(O(n^{-7\sigma}s^{-(l-i)} S_0/b_0)\), by the difference of powers and Hölder. The
run bound for the derivative of \(A^j\) makes the score error
\(O(n^{-6\sigma}S_0)\).

Compute the adjoints \(A^a Q_j A^{j-1-a}\) for \(0\le a<j\) by multiplication with
threshold \(S_0 n^{-4\sigma}/n\), summing and symmetrizing. Their additional score
error is \(O(S_0 n^{-4\sigma})\), by the maximum error and total absolute sum
\(O(n)\) of \(H\). Thresholds may be rounded within constant factors. The retained
powers have \(O(nu n^{9\sigma})\) entries by absolute sums. The adjoints have
\(O(nu n^{6\sigma})\) by the total absolute sum estimate for \(Q_j\). As \(A\)
will have degree \(O(n^{.471})\), a gradient costs \(O(n^{1+.52+.471+10\sigma})\)
up to logarithmic factors.

Start \(A=0\) and make \(J_2\asymp n^{6\sigma}\) updates by adding discrepancies
divided by \(C J_2\) with \(C\) a large constant keeping absolute sums at most
one. For one update start with \(M\). Bisect by the preceding alternating-edge
rule to nominal degree of order \(n^{d/8}\). At each depth retain a mixture of at
most two candidates with exactly the original \(W\) score and the least possible
\(G\) score among mixtures of the current children. There are at most four
children. The parent mixture is attainable in mean so this minimum cannot
increase. Two weights suffice by the single score constraint and normalization,
and can be obtained by comparing choices and interpolating their two scores
afresh. At the last depth round the mixing weight on a dyadic mesh of order
\(n^{-6\sigma}\) toward the smaller \(W\) score. The gradient cost of this
rounding is \(O(n^{-5\sigma}S_0)\) by the derivative bound.

The increase in \(\Phi/S_0\) per step up to first contact with one is therefore
\(O(n^{-3\sigma}/J_2+n^{2\sigma}/J_2^2)\) by Taylor's theorem. The sum is
\(o(1)\), ruling out contact. Take \(B_1\) to be the average. The degree and sum
claims follow from \(J_2 n^{d/8}=o(n^{d/2})\) and the bisections. All entries of
the final \(A^{2^l}\) have magnitude at most \(b_0\). Thus a unit vector on at
most \(u\) coordinates has absolute Rayleigh quotient for \(A\) at most \((u
b_0)^{1/2^l}\) by spectral power means. For a unit vector on at most \(n^{.51}\)
sites, the image has 1-norm \(O(n^{.255})\) and thus 2-norm \(O(n^{-.005})\) off
its largest \(u/2\) entries. On their union with the original support apply the
principal matrix bound. Undoing the constant \(C\) proves \eqref{eq:C.1}, for some
fixed \(0<c_1<.001\). The \(J_2\) steps cost \(O(n^{1.993})\) with the above
choice of \(\sigma\). All powers and scores use polynomial grids, since the
degrees are fixed. In particular interpolation of two scores uses exact rational
comparison before the last dyadic rounding.

\subsubsection*{Extension to arbitrary vectors}

Let \(A\) now denote a partial sum of such discrepancies divided by the eventual
number of choices. It satisfies the support estimate of \eqref{eq:C.1} and has
bounded absolute sums and degree \(O(n^{.471})\), since no new positions were
used. We show how to approximate \(A\) in operator norm within \(n^{-c_2}\) by a
symmetric product of rank at most \(n^{.50}\), for some fixed \(c_2>0\), in
\(O(n^{1.991})\) work.

Fix even \(h\ge2/c_1\). Represent successive powers through \(A^h\) by a sparse
piece \(S_i\), starting with identity, and a list of thin products. Multiply thin
pieces on the left by \(A\). Compute \(A S_i\) exactly, keeping as \(S_{i+1}\)
only entries above \(C_h n^{-.51}\) in absolute value. Choose \(C_h\) larger than
all intervening absolute sum bounds. Then each column of \(S_i\) has at most
\(n^{.51}\) entries and
\[
  \|S_{i+1}\|_F\le n^{-c_1}\|S_i\|_F .
\]
The exact sparse step costs \(O(n^{1+.471+.51})\) incidences. Expand the omitted
piece into \(O(w)\) signed binary layers, each with nominal degree at least a
constant times \(n^{.51}\) and actual degrees bounded by a constant times that
nominal degree. Use Section~\ref{sec:C.1} with sufficiently small fixed \(k\) to
replace these by thin products. The time is below \(n^{1.99}\) with slack,
accumulated rank below \(n^{.50}\), and total operator error a negative power of
\(n\), since the number of iterations is fixed and \(\|A\|\) bounded.
Multiplication of the current factors by \(A\) costs \(O(n^{1+.471+.50})\)
operations. Discard \(S_h\) by its Frobenius bound.

Thus \(\|A^h-U V^{\mathsf T}\|\le n^{-z'}\) for some fixed \(z'>0\), with
polynomial-norm factors. Use
\[
  P=U(U^{\mathsf T}U+\xi I)^{-1}U^{\mathsf T},\qquad
 0\preceq P\preceq I,\quad \|(I-P)U\|\le\sqrt\xi .
\]
For a sufficiently small inverse polynomial \(\xi\) in \(n\),
\(\|(I-P)A^h\|\le2n^{-z'}\). Spectral power means on \((I-P)v\) give
\(\|A(I-P)\|\le(2n^{-z'})^{1/h}\). Hence \(PAP\) works, using the inverse and
product precision of Section~\ref{sec:C.1} and symmetrizing, with slack in \(c_2\)
and rank.

Choose a dyadic count \(J_3\asymp n^\beta\) with
\(0<\beta<\min(.0001,c_2/10,d/10)\), and an even \(p\) with \(1/p<\beta/20\).
Before each selection compute the preceding approximation \(A'\). On the support
of \(M\) take \(W=(A')^{p-1}\), computing entries on a common polynomial grid from
the rounded factors by cycling the inner products first. Each required entry then
costs \(O(n^{.50})\) arithmetic operations. Use the constrained choice
\eqref{eq:C.1}. Section~\ref{sec:C.2} applies with
\(z=n^{-\beta/5},\eta=n^{-c_2}\). Average the resulting choices. The time for this
step over all layers is below \(n^{1.996}\), and total degree is bounded by
\(O(w^2 n^{\beta+d/2})\le n^d\). Combining all layer errors and preliminary errors
gives the claimed \(n^{-c_0}\) with a smaller positive \(c_0\). Take the initial
\(k\) sufficiently small relative to \(e\). All degree and accuracy parameters in
this construction are constants fixed independently of \(n\).

\subsection{Mean projections}\label{sec:C.4}

For a set of size \(l\) use a Margulis--Gabber--Galil graph on a square of side
\(\lceil\sqrt l\rceil\), assigning at least one and at most four names per site.
Identify copies and add loops to a constant dyadic degree, with laziness at least
one half. Cuts expand by a constant since both preimages have at least the
original side sizes. Thus the transition matrix has a constant spectral gap and
its power of order \(c w\) approximates the mean projection to error
\(n^{-\Omega(c)}\). A singleton uses its exact projection. Choose \(c>0\)
sufficiently small that listing walks from each site costs less than \(n^{d/2}\),
with slack for degree and common denominators of \(O(w)\) bits. Sum over the
parts, allowing a membership factor by Cauchy--Schwarz on restrictions to them.
This completes the digital matrix inputs to Section~\ref{sec:6.4}. In particular
neither the signing nor the operator approximation uses access to any comparison
beyond the given list of records.

\paragraph{Sources of the auxiliary results.}
For background on the expander graphs and the spectral
inequalities used here, see Hoory, Linial and Wigderson~\cite{hlw}.
The cut player and the cut-matching game used in
Section~\ref{sec:6.2} are from~\cite{cl}.
The constructions in Appendices~\ref{sec:B} and~\ref{sec:C}
follow the numerical procedures in~\cite[\S\S5--6]{yin}.
They take integer or dyadic data computed from the comparison
records. The range construction used in the introduction is
from~\cite{korogi-det}. We give the version dates below
for the two pair-sum comparison drafts
\cite{korogi-pair,korogi-det}, because these drafts may change.

\clearpage
\bookmarksetup{startatroot}
\phantomsection

\end{document}